\documentclass[10pt,a4paper,reqno]{amsart}

\usepackage[OT1]{fontenc}
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{tikz-cd}
\usepackage[margin=27mm,top=26mm,bottom=27mm,headheight=16pt]{geometry}
\usepackage[hyphens]{url}
\usepackage[unicode,hypertexnames=false,hidelinks]{hyperref}

\let\S\secmark
\hypersetup{pdftitle={Kato's main conjecture III: The case p=2},pdfauthor={Fan Yangyu, Wan Xin}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newtheorem*{mainD}{Theorem D}
\newtheorem*{mainE}{Theorem E}
\newtheorem*{mainF}{Theorem F}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\cO}{\mathcal O}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\Qp}{\mathbf Q_p}
\newcommand{\Zp}{\mathbf Z_p}
\DeclareMathOperator{\Fil}{Fil}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\loc}{loc}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\Sha}{Sha}
\title[Kato's main conjecture III]{Kato's main conjecture III: The case $p=2$}
\author{Fan Yangyu}
\address{School of Mathematics and Statistics, Beijing Institute of Technology, Beijing, China}
\author{Wan Xin}
\address{Academy of Mathematics and Systems Science, Chinese Academy of Sciences, Beijing, China}
\date{}

\begin{document}
\begin{abstract}
We study Kato's integral cyclotomic main conjecture for cuspidal
newforms with supercuspidal component at $2$, without a condition on
the global residual representation. Unlike at odd primes, the two
signs of the cyclotomic group do not split integrally. We establish
signed divisibility on every stable lattice, compute the real and
closed-point defects, and reduce equality to a two-primary rank-zero
complex special-value comparison. For bounded odd conductor a single
quadratic twist over a real cyclotomic field tests equality in all
weights, also after arbitrary Dirichlet twists of two-power order.
We construct the dyadic minimal interpolation and compute its central
and noncentral coefficients, including defects before the numerical
input. With the stated numerical, finiteness and height inputs we
obtain the $2$-adic Birch--Swinnerton-Dyer formula for modular abelian
varieties and for elliptic curves over abelian extensions of two-power degree.
\end{abstract}
\maketitle

\section*{Introduction}\label{sec:main}

Kato's conjecture relates cyclotomic zeta classes to determinants of
Iwasawa cohomology \cite[Conjecture 12.10]{Ka}. Parts I and II
\cite{PartI,PartII} treat odd supercuspidal primes, for the residually
irreducible and reducible cases respectively. Here we treat $p=2$.
At this prime the sign of complex conjugation cannot be projected
integrally by an idempotent. Moreover the real place contributes
to integral cohomology. These issues affect the Kato input, the
determinant and the arithmetic leading term. The reverse divisibility
in the present paper is conditional on a rank-zero numerical comparison;
we state this input separately.

\subsection*{1. The signed main conjecture}
Let $f$ be a normalized cuspidal newform of weight $\kappa\ge2$,
with arbitrary nebentype, supercuspidal at $2$. As in Parts I and II,
write $E$, $\cO$, $\mathbf k$ and $\varpi$ for a coefficient field,
its integers, residue field and a uniformizer. Write
$V_{f,\mathrm{ar}}=V_1(f)^\vee$ and let $T\subset V_{f,\mathrm{ar}}$
be a stable lattice. The arithmetic cyclotomic character is
$\chi_{\rm cyc}=\eta\Psi$, where $\eta$ is the sign modulo four,
and $\Psi$ takes values in $\Gamma=1+4\Z_2$. Put
\[
 \gamma=\exp(4),\qquad \Lambda=\cO[[\Gamma]]=\cO[[X]],
 \qquad X=[\gamma]-1 .
\]
For $b=0,1$ put $T_b=T\eta^{-b}$ and
\[
 \mathcal H_b^j=H^j(G_{\Q,S},T_b\otimes_{\cO}
                         \Lambda(\Psi^{-1})).
\]
Here $S$ contains infinity, $2$ and all ramified primes. We use the
supported Kato map $z^S_{f,b}$ of Section~\ref{sec:kato}, and denote by
$\mathcal Z_b$ the image of the whole input lattice in generic degree
one. For complex conjugation $c_\infty$ let
\[
 T_b^-=\ker(1+c_\infty\mid T_b),\qquad
 \mathfrak d_\infty(T_b)=
 \operatorname{Fitt}_{0,\cO}\bigl(T_b^-/(1-c_\infty)T_b\bigr).
\]
The filled complex $D(T_b)$ (Section~\ref{sec:real}) replaces the
usual real cochains by the finite integral model. For a generator
$t_b$ of $T_b^-$, define $U_{f,b}$ by
\[
 \xi_{f,b}=\tfrac12 z^S_{f,b}(t_b)=U_{f,b}w_{f,b},
 \qquad \Lambda w_{f,b}=\operatorname{im}\det^{-1}_\Lambda D(T_b).
\]

For a weight-two modular abelian variety $A/\Q$ of this local type (or a product of such varieties)
with $L(A,1)\ne0$, let
\[
 R_A=\left[\frac{L(A,1)}{\Omega_A}\right]_2
 \frac{\# A(\Q)_{\rm tors}\,\# A^\vee(\Q)_{\rm tors}}
      {\#\Sha(A/\Q)[2^\infty]\prod_{q<\infty}c_q(A)} .
\]
The period $\Omega_A$ is the total N\'eron period, including all real
components. Proposition~\ref{prop:defect} proves $v_2(R_A)\ge0$.
We use the following numerical input:
\[
 (\mathrm N_0)\qquad v_2(R_A)\le0
 \quad\text{for every such weight-two orbit}.
\]
This is the rank-zero two-primary part of the complex BSD formula,
not a $2$-adic leading-term assertion. Two sources for this input
are \cite[Theorem 1.1]{Num} and the comparisons in
\cite[Corollary 11.3 and Theorem 32.4]{SAC}; see
Section~\ref{sec:num} and Proposition~\ref{prop:potential}.
Their internal proofs are used as external research inputs.

\begin{mainA}[Integral divisibility and equality]
For every stable lattice and both signs,
$U_{f,b}\in\Lambda\setminus\{0\}$. For every height-one prime
$\mathfrak p$ (including $(\varpi)$), the signed Kato image is
contained in $(\mathcal H_b^1)_{\mathfrak p}$ and
\[
 \ell_{\mathfrak p}(\mathcal H_b^1/\mathcal Z_b)
   =\ell_{\mathfrak p}(\mathcal H_b^2)+v_{\mathfrak p}(U_{f,b}),
\]
where lengths are taken after localization. Globally,
\[
 \operatorname{Fitt}_{0,\Lambda}
   \bigl(\mathcal H_b^1/(\mathcal H_b^1\cap\mathcal Z_b)\bigr)
   =(U_{f,b})\operatorname{char}_\Lambda\mathcal H_b^2.
\]
Under $(\mathrm N_0)$, $U_{f,b}\in\Lambda^\times$, or equivalently
the half-input generates the filled determinant. The ordinary
height-one and global ideal equalities then hold, without any
restriction on residual fixed vectors.
\end{mainA}

Theorem~\ref{th:div} proves the divisibility and
Theorem~\ref{th:transfer} reduces equality in every weight to weight
two. Theorems~\ref{th:main}, \ref{th:ordinary} and \ref{th:closed}
give the equalities above. The whole input lattice contributes
$\mathfrak d_\infty(T_b)$ times the half-input; the ordinary
degree-two module contributes the same real index. The two effects
cancel. Ordinary cohomology in this statement imposes no ordinarity condition at $2$. The intersection at the closed point is necessary in general;
Theorem~\ref{th:residual} gives a finite containment test.

\begin{mainB}[The full group ring]
Under $(\mathrm N_0)$ the exterior determinant equality holds on
every stable lattice. The full tower height-one equality also holds
at the prime above $2$ for the modular image lattice, and away from
$2$ for all stable lattices. On the unsplit sign group ring, gluing
the signed generators is equivalent to $U_0\equiv U_1\pmod{2\Lambda}$
in a common basis. The congruence holds for products stable under
the odd quadratic twist and for individual CM forms.
\end{mainB}

See Theorem~\ref{th:fulltower}, Propositions~\ref{prop:line} and
\ref{prop:quadglue}. We do not assert the gluing congruence for a
general individual form. For reducible residual semisimplification
the sign quotient after cohomology has only a finite real norm
error; Theorem~\ref{th:coin} gives the Fitting equality on each
sign and both supports. Theorems~\ref{th:raw} and~\ref{th:ringfit}
give the unsplit reflexive Fitting ideal and the remaining vertical
index on arbitrary lattices. Kato's original Conjecture 12.10
excludes the primes over $2$ when $p=2$; compare \cite[Theorem 17.3]{Equi}.

\begin{mainC}[A single numerical test]
Fix an odd full-level bound $D_0\ge5$ and let
$\mathscr F(D_0)$ be the family of all weights and odd conductors
dividing $D_0$, as in Section~\ref{sec:bounded}. There is a fixed
product $A_*/\Q$ of weight-two modular abelian varieties such that,
for $K_m=\Q(\mu_{2^{m+2}})^+$, the quadratic twist $B_m/K_{m-1}$
of $A_*$ by $K_m/K_{m-1}$ has nonzero central value for sufficiently
large $m$. Put $A_m=\operatorname{Res}_{K_{m-1}/\Q}B_m$ and
$d_m=v_2(R_{A_m})$. At every such layer $m\ge2$,
$d_m\in 2\Z_{\ge0}$. The condition $d_m\le1$ at one layer is
equivalent to the two signed equalities for the entire family,
also after arbitrary Dirichlet twists of two-power order.
If $d_m<2^{m-1}$, the vertical exponent is zero and the
Weierstrass degree on each sign is at most $d_m/2$.
\end{mainC}

This is Theorems~\ref{th:single} and \ref{th:halve}; it does not
assume $(\mathrm N_0)$, polar perfection, or positive-rank
finiteness. Theorems~\ref{th:fixed} and \ref{th:finitetest}
give the fixed-level reduction and a finite coefficient test for a
residual system (including repeated characters). Theorems~\ref{th:abelian},
\ref{th:average} and Corollary~\ref{cor:threshold} describe the
corresponding criteria with additional abelian variables.

\subsection*{2. The central leading term}
Suppose $\kappa=2c\ge2$. As in Part II put
$V=V_1(f^*)(c)$, $V^\dagger=V_1(f)(c)$, with a stable central
lattice $T$ and its Cartier dual $T^\dagger$; write $A=V/T$,
$A^\dagger=V^\dagger/T^\dagger$. Let $\mathcal S$ be the
Bloch--Kato Selmer group with propagated local conditions,
$\mathfrak X(T^\dagger)=\mathcal S(A^\dagger)/
\mathcal S(A^\dagger)_{\rm div}$, and
$\mathfrak f(M)=\operatorname{Fitt}_{0,\cO}(M)$ for a finite
module. For a Hodge section $\mathfrak s$ and a de Rham vector
$\alpha$ as in Section~\ref{sec:jet}, write
$\operatorname{Reg}_{\mathfrak s}(T)$ for the determinant ideal of
the height on the free Selmer lattices, and
\[
 \mathfrak A_\alpha(T)=
 \frac{\mathfrak f(\mathfrak X(T^\dagger))\,
       \mathfrak c_2(T^\dagger,\alpha)\prod_{q\ne2}\mathfrak c_q(T^\dagger)}
      {\mathfrak f(H^0(\Q,A))\mathfrak f(H^0(\Q,A^\dagger))}.
\]
The local ideals are defined in \eqref{eq:tam}. Use the primitive
projected Betti generator and $X=\exp(4(s-c))-1$. Our minimal
interpolation $L^{\min}_{2,\mathfrak s}$ is characterized in
Section~\ref{sec:fourier}; the construction in \cite{Hex} at odd
primes does not directly apply at $2$.

\begin{mainD}[Central coefficient and polar order]
Assume $(\mathrm N_0)$. For every Hodge section and stable lattice,
put $r=\dim_E H^1_f(\Q,V^\dagger)$. Then
\[
 \begin{aligned}
 \operatorname{ord}_{s=c}L^{\min}_{2,\mathfrak s}(f,s)&\ge r,\\
 \frac{(L^{\min}_{2,\mathfrak s})^{(r)}(f,c)}{r!}\cO
 &= (c-1)!\,\mathfrak d_\infty(T)
      \operatorname{Reg}_{\mathfrak s}(T)\mathfrak A_\alpha(T).
 \end{aligned}
\]
The order is exactly $r$ if and only if the height is perfect.
For the inertia-polar section this holds in weight two using
\cite[Theorem 1.1]{Pol}, and in higher even weights under the
simultaneous realization and period inputs of \cite{Curve,ATC}.
If $r>0$, in the latter setting the Kato class and its localization
have order $r-1$ at the centre.
\end{mainD}

See Theorems~\ref{th:coefficient}, \ref{th:perfection} and
\ref{th:even}. In the actual eigenlattice convention the real ideal
is $2\cO$, and for half that generator it is $\cO$. The factor $4^r$
from the analytic variable cancels the inverse factor in the
Bockstein determinant. Before $(\mathrm N_0)$, for a perfect height,
if $U^{\rm cen}(X)=u_\nu X^\nu+O(X^{\nu+1})$, the order is
$r+\nu$ and the leading ideal gains $4^\nu u_\nu$
(Theorem~\ref{th:loss}). For singular heights,
Theorem~\ref{th:higher} computes the higher coefficient by successive
connecting maps. Theorem~\ref{th:allnodes} characterizes a single
interpolation with prescribed jets at all central twists.

\begin{mainE}[The $2$-adic BSD formula]
Assume $(\mathrm N_0)$, weight-two polar perfection and finiteness
of the relevant Tate--Shafarevich groups. Let $A/\Q$ be a modular
abelian variety as above, or a rationally isogenous one, and let
$r_A=\operatorname{rank}A(\Q)$. For the minimal polar product
normalized by the total real period,
\[
 \operatorname{ord}_{s=1}\mathcal L_2(A,s)=r_A,\qquad
 \frac{\mathcal L_2^{(r_A)}(A,1)}{r_A!}
 \sim_2 \operatorname{Reg}^{\rm pol}_2(A)
 \frac{\#\Sha(A/\Q)[2^\infty]\prod_{q<\infty}c_q(A)}
      {\# A(\Q)_{\rm tors}\,\# A^\vee(\Q)_{\rm tors}}.
\]
Here $\sim_2$ is equality up to a two-adic unit. For the connected
real period the right hand side is multiplied by
$\#\pi_0(A(\R))$. In particular for an elliptic curve the torsion
denominator is squared. The corresponding formula holds for an
elliptic curve over every finite abelian extension of $\Q$ of
two-power degree, with the descended regulator and arithmetic
factors over that field.
\end{mainE}

Corollaries~\ref{cor:ell}, \ref{th:product} and
Theorems~\ref{th:field}, \ref{th:fieldall} prove these assertions.
The finiteness input is \cite[Theorem 1.1]{Fin}.
With height and finiteness retained, the single formula over
$\Q(i)$ tests both signed determinant equalities. In the converse,
order and leading coefficient are both necessary; order alone does
not detect a constant nonunit.

\begin{mainF}[Noncentral critical values]
Let $1\le j\le\kappa-1$, $2j\ne\kappa$, with $V_j,W_j,A'_j$
and the algebraic value $\mathcal V_j(f)$ defined in
Section~\ref{sec:critical}. For every residual representation,
$H^1_f(\Q,V_j)=H^1_f(\Q,W_j)=0$ and $\mathcal S(A'_j)$ is finite.
The value ideal is
\[
 \mathcal V_j(f)\cO=
 U_{f,j}(0)(j-1)!\,\mathfrak d_\infty(T_j)\mathfrak A_\alpha(T_j),
 \qquad 0\ne U_{f,j}(0)\in\cO.
\]
Under $(\mathrm N_0)$ the factor $U_{f,j}(0)$ is a unit, and the
equality without that factor is equivalent to the signed determinant
equality on the corresponding branch.
\end{mainF}

Theorem~\ref{th:critical} is independent of polar nondegeneracy.
It includes all critical integers of odd weights.

\subsection*{3. New ingredients at two}
The common determinant formalism and auxiliary cofactor lemma
are taken from Part I; the full-level method, residual-character
reduction and rational height calculation from Part II.
The hypotheses at odd primes cannot simply be removed from their
integral statements. The new steps are as follows.
\begin{enumerate}
\item The finite real model, its duality and the projected Betti index
give an integral determinant with a half-input. They also determine
the sign-quotient and closed-point corrections.
\item Full-frame trace at two, before sign specialization, preserves
both the determinant order and the odd conductor in transfer to
weight two. The numerical rank-zero comparison and the sign twist
replace the odd-prime Rankin--Selberg reverse-divisibility argument.
\item The nonsplit sign group ring needs a congruence and not merely
two unit statements. The lattice obstruction and the product
gluing formula quantify precisely this distinction.
\item The dyadic Fourier condition and the change of variable
$X=\exp(4(s-c))-1$ give minimal interpolation with prescribed central
jets and the factor $4^{-1}$ in the height comparison.
\item A uniform finite family, a quadratic twist over $K_{m-1}$,
and the evenness of its numerical defect give the single test of
Theorem C. The auxiliary abelian variables give further quantitative
criteria without assuming the numerical comparison.
\end{enumerate}
The proof of the rational polar theorem is the argument of
Part II, with the real term vanishing after inverting $2$; we
record explicitly which external period and realization inputs it
requires. No odd-prime main conjecture is invoked as a theorem at
two. The integral calculations and the dyadic errors are retained
in full.

\tableofcontents
\section{The real place in the integral determinant}\label{sec:real}

Let \(\cO\) be the ring of integers of a finite extension \(E\) of
\(\Q_2\), with uniformizer \(\varpi\) and residue field \(\mathbf k\). Write
\[
 \begin{gathered}
 \chi_{\rm cyc}=\eta\Psi,\qquad
 \eta\in\{1,-1\},\quad\Psi\in\Gamma=1+4\Z_2,\\
 \gamma=\exp(4),\qquad
 \Lambda=\cO[[\Gamma]]=\cO[[X]],\quad X=[\gamma]-1 .
 \end{gathered}
\]
Here \(\eta\) and \(\Psi\) are characters, and \([u]\) denotes the
group element of \(u\). In the first part write $k=\mathbf k$ and put
\[
 A=\Lambda_{(\varpi)},\qquad R=\mathbf k[[X]],\qquad K=\mathbf k((X)).
\]
Use \(G=G_{\Q,S}\), allowing ramification at infinity. The finite
part \(S_0\) of \(S\) contains 2 and all ramification. Fix a complex
conjugation \(c\). Fix also a finite abelian \(2\)-group quotient
\(H\) on which \(c\) is trivial, possibly \(H=1\). Use the local ring
\(B=\Lambda[H]\) and the coefficient
\[
 M=T\otimes_{\cO}B,\qquad
 g_M=g_T[\Psi(g)]^{-1}[\bar g]^{-1}
\]
for a free \(\cO\)-lattice \(T\) with continuous action of \(G\).
Here \(\bar g\) is the image in \(H\). We use finitely generated
compact coefficients, with continuous cochains and their derived
base changes. Write \(T^\pm=\ker(c\mp1\mid T)\).
Both are saturated, although their sum can have nontrivial index.

\subsection{Two finite models}

Write \(C_{\rm gl},C_v\) for global and local cochains. Use ordinary
cochains also at the real place. Set
\begin{align}
 C_c(M)&=\operatorname{Fib}\left(C_{\rm gl}(M)\longrightarrow
                  \bigoplus_{v\in S} C_v(M)\right),\nonumber\\
 C^+(M)&=\operatorname{Fib}\left(C_{\rm gl}(M)\longrightarrow C_\infty(M)\right),
 \label{eq:realrel}\\
 F_\infty(M)&=[M\xrightarrow{c-1}T^-\otimes B],\nonumber\\
 D(M)&=\operatorname{Fib}\left(C_{\rm gl}(M)\oplus F_\infty(M)
             \xrightarrow{\mathrm{res}-\mathrm{incl}}C_\infty(M)\right).
 \label{eq:filled}
\end{align}
The fibre is the cone shifted by \(-1\), with differential
\((a,h)\mapsto(da,\mathrm{res}(a)-dh)\) in the compact convention.
Use degrees zero and one for \(F_\infty\). Normalized real cochains
have alternating differentials \(c-1,1+c\), beginning with \(c-1\).
Thus the inclusion in \eqref{eq:filled} is a chain map. After reducing
coefficients always use the image of the specified free summand
\(T^-\), even when \(c\) becomes the identity. Write this summand
as \(L_-\). In particular
\[
 (c-1)M\ \subseteq\ L_-\ \subseteq\ \ker(1+c).
\]

\begin{proposition}\label{prop:real}
The complexes \(C^+\) and \(D\) are perfect over \(B\), with free
models in degrees \(1,2\) and \(0,1,2\), respectively. Their Euler
ranks are \(-\operatorname{rank}T\) and \(-\operatorname{rank}T^-\).
The constructions commute with coefficient reduction, enlargement
and specialization, with the indicated real summand. There are
triangles
\begin{equation}\label{eq:realtri}
 C_c\longrightarrow C^+\longrightarrow\bigoplus_{q\in S_0} C_q
 \longrightarrow,\qquad
 C^+\longrightarrow D\longrightarrow F_\infty\longrightarrow .
\end{equation}
In degree one the relative group is the space of actual cocycles
vanishing at \(c\). The group for \(D\) identifies with the subgroup
of global classes represented by \(x\) with \(x(c)\in L_-\).
Before reduction this is all of \(H^1(G,M)\).
\end{proposition}

\begin{proof}
We recall the compact-cochain facts precisely to specify the use
of duality at 2. For a finite \(2\)-primary coefficient \(N\), write
\(N^D=\operatorname{Hom}(N,\mu_{2^\infty})\). Compact cohomology with
the convention above vanishes outside degrees one to three and
\[
 H^i_c(N)=H^{3-i}(G,N^D)^\vee\quad(i=2,3).
\]
Here \({}^\vee\) denotes Pontryagin duality. The compact cup product
has its compact factor first. Local insertion in trace degree
has trace the sum of the local invariants. These are the usual
Poitou--Tate statements, as spelled out in \cite[compact Euler
characteristic and duality]{XV}. In positive degrees the Tate
modification leaves real cohomology unchanged. The two cohomology
groups displayed involve in the compact exact sequence only positive
local degrees. In degree zero the ordinary localization is injective.
Global restriction is an isomorphism in degrees at least three
onto the real cohomology there. These statements explain both the
range and the use of ordinary invariants. The compact Euler length is
zero. Indeed Tate's truncated global Euler quotient through degree
two is \(\#N^{c=1}/\#N\), the product of the finite local ones is
\(1/\#N\), and the real quotient is \(\#N^{c=1}\) by periodicity.

For clarity we give the free model argument for compact
as well as finite local cochains. Compare the integral
compact-cochains result of \cite{XV}. Work over the successive
Artin quotients of \(B\) by powers of its radical. In a fixed
degree the continuous cochains are the filtered union over finite
clopen partitions of finite free modules of functions. Refinement
gives split inclusions on terms. A fibre of cochain complexes
uses finite sums of such terms. Thus all terms are flat, hence
free over each Artin local quotient, and reduction gives the
corresponding terms at smaller precision. This description works
also for normalized cochains by taking the usual direct summand.
For compact support the residue cohomology is finite in degrees
one to three and vanishes elsewhere by the preceding argument.
For finite locals use finiteness and cohomological dimension
two, giving the range zero to two.

Here are details of cancellation for the possible infinite free
terms. Modulo the radical, split each term into boundaries,
representatives for cohomology and a complement. Lift these bases
compatibly one precision at a time. They are bases at each stage,
since an endomorphism invertible modulo a nilpotent ideal is
invertible, also for free modules of infinite rank. More explicitly,
lift the map and its inverse on residual bases, and invert both
composites by finite geometric series. Replace each lifted boundary
basis by the differentials of the preceding lifted complement.
This is again a basis change reducing to an isomorphism. The
complements and these new boundaries form a degreewise split
contractible subcomplex, with its contraction given by matching
the two bases. The quotient therefore has a finite free term
of rank the residual cohomology dimension in each degree. This
argument commutes with coefficient change since the contractible
pairs remain split on terms. In particular tensoring with a finite
coefficient module computes the corresponding cochains, as is also
seen directly with clopen partitions.

The terms and the split pairs are compatible under reduction.
Inverse limits compute continuous cochains with the original
coefficients, by termwise surjectivity and completeness. The
quotients therefore give bounded free models over \(B\) with
the stated amplitudes. For continuous local changes into another
complete coefficient ring, apply the same comparison on each
finite quotient of the target and pass to the limit. Here every
target quotient receives a map from a finite source quotient.
These comparisons are natural on cohomology by using the original
cochains and the quotient by the contractible pairs. Flat
localizations of the perfect models are understood algebraically.

The triangles follow by composing the maps of fibres. In the first,
on the residue field, the arrow from finite local \(H^2\) to compact
\(H^3\) is surjective. Its dual is restriction on invariants, injective
already at 2. Thus \(C^+\) has amplitude \([1,2]\), by cancellation
over a local ring, and has the asserted Euler rank by the local Euler
formula. The second triangle proves the assertions on \(D\). In a
relative cycle \((x,v)\) one has \(x(c)=(c-1)v\). Subtract the
boundary of \(v\). The resulting pair \((x-dv,0)\) is unique in its
class. Finally \(F_\infty\to C_\infty\) is an isomorphism on \(H^0\)
and injective on \(H^1\), giving the description of \(H^1(D)\).
For the original flat coefficients \(L_-=\ker(1+c)\).
\end{proof}

\subsection{Duality on the residual generic fibre}

Put \(H=1\) for the moment. For a finite-dimensional \(k[G]\)-module
\(W\) use \(M_K=W\otimes_k K(\Psi^{-1})\), with the brackets implicit.
Its Tate dual \(M'_K\) has the opposite variable and the mod-two Tate
twist, which is trivial. All complexes over \(K\) are obtained from
\(R\) by inverting \(X\). This is also the continuous-cochain
interpretation with the \(X\)-adic valuation on \(K\), since a
continuous function from a compact space has bounded image. For every
finite \(q\) both sets of local invariants vanish. Choose an element
of the local group with principal cyclotomic image of infinite order,
and take a positive power killing the two finite actions. Its action
minus one is invertible over \(K\). The same argument applies globally,
including after restriction to an open subgroup. Local \(H^2\)
vanishes by duality.

\begin{lemma}\label{lem:realdual}
Over \(K\), \(H^2(C^+)\) is dual to the space of global \(H^1(M'_K)\)
classes trivial at the finite \(q\in S_0\). For \(D\) impose also
\(y(c)\in L_-^\perp\) on this space. The pairings are induced by
the compact trace. In particular if \(x\) comes from \(H^1(D)\)
and \(y\) belongs to the latter dual space, the restriction of
\(x\cup y\) at infinity is zero even on normalized cochains.
\end{lemma}

\begin{proof}
For clarity, compact duality in degree two passes to the indicated
field without replacing \(K\) by a discrete coefficient. For
\(R_j=k[X]/X^j\) use the functional taking the coefficient of
\(X^{j-1}\) followed by the finite field trace. It identifies \(R_j\)
with its finite dual and makes the cup pairing perfect over \(R_j\).
Equivalently the trace map in the derived category
\[
 C_c(M_R)\longrightarrow
 R\operatorname{Hom}_R(C_{\rm gl}(M'_R),R)[-3]
\]
induces the finite pairings after reduction. Here use coefficientwise
trace on \(\mu_2\) and scalar extension. For this assertion one can
form the cup product on continuous cochains and use truncation of the
compact scalar complex at its top group \(R\). The global complex,
though unbounded on the right, has a degreewise finite free model by
using the triangle for \(C^+\) with the periodic real complex. In taking
the derived dual the right tail causes no extra terms. Over the DVR
the injective dimension of \(R\) is one, and a degreewise free model
computes the dual by the ordinary dual complex. Indeed one can compare
with a bounded injective resolution termwise, using the bounded
vertical range. Over \(R_j\) use self-injectivity. These models also
show that reduction of the map is the finite trace map. In degrees
two and three it is an isomorphism at every finite precision. Passing
to the limit is exact here by finiteness at each precision, then
localization gives the assertion over \(K\). The same proof for finite
local cochains gives local duality.

Now use \eqref{eq:realtri} and the finite local vanishing in degree two.
The first quotient is by the finite local insertions from \(H^1\).
The second is also by the real insertion from \(L_-/(c-1)M_K\).
The real invariant of a degree-two product is the value on \((c,c)\)
in scalar coefficients, by the periodic resolution. For \(y\) a
cocycle in characteristic two, \(cy(c)=y(c)\). Hence the extra
annihilator is exactly the one stated. Changing the cocycle by a
boundary does not change this condition. The same computation proves
the assertion on cochains.
\end{proof}

\subsection{The lattice index}

Use the inverse determinant, so a free group in degree one contributes
its top exterior power. When a complex has only degree-one cohomology
over the fraction field, denote the image of an integral determinant
basis there by \(w\). A different basis changes \(w\) by a unit of
the original ring.

\begin{proposition}\label{prop:indexreal}
For \(H=1\) let \(T'\subset T\) be stable lattices in the same
rational representation. Under rational identification, the image of
the inverse determinant of \(D(T')\) in that of \(D(T)\) has index
ideal
\[
             \mathfrak f(T^-/T'^{-})\,\Lambda ,
       \qquad \mathfrak f(N)=(\varpi^{\operatorname{length}_{\cO}N}).
\]
Here and below \(D(T)\) suppresses the Iwasawa coefficient. Define
\[
 \mathfrak d_\infty(T)=\mathfrak f(T^-/(1-c)T),\qquad
                 e^-=(1-c)/2 .
\]
In rank \(g=\operatorname{rank} T^-\), the determinant of \(e^-T\)
relative to \(T^-\) has ideal \(2^{-g}\mathfrak d_\infty(T)\).
For rank one, in a presentation \(T^-= \cO t^-\), the two inputs
\(t^-/2\) and a primitive generator of \(e^-T\) consequently differ
by the multiplier \(\mathfrak d_\infty(T)\), from the former to the
latter.
\end{proposition}

\begin{proof}
First compare \(C^+\). The change of determinant is supported at
\((\varpi)\). Filter the quotient \(T/T'\) by its \(\varpi\)-powers. Each
graded piece \(W\) contributes \(\dim_k W\) to the valuation of the
map of inverse determinants, by the negative Euler rank of
\(C^+(W)\) over \(R\). Explicitly localize at \((\varpi)\) and take
minus the alternating sum of lengths for the cone. This gives a
positive length for a quotient concentrated in degree one.
Over \(\Lambda\) this calculation determines the ideal since
\(\Lambda\) is normal and the two determinant lines are free.
The factor contributed by \(F_\infty\) is the index of \(T'^{-}\)
in \(T^-\) divided by that of \(T'\) in \(T\). The second triangle
in \eqref{eq:realtri} proves the first assertion. Finally
\(2e^-T=(1-c)T\), proving the normalization.
\end{proof}

\section{Cyclotomic classes and the two signs}\label{sec:kato}

Fix a normalized cuspidal newform \(f\) of weight \(\kappa\ge2\),
level \(N\) and nebentype \(\varepsilon_f\), supercuspidal at 2.
Write \(f^*\) for its coefficient conjugate. We use the cohomological
representation \(V_1(f)\) of \cite{Ka}, with geometric Frobenius
polynomials
\[
 P_{f,q}(Z)=\det(1-Z\mathrm{Fr}_{q,\mathrm{geom}}\mid V_1(f)^{I_q})
 \quad(q\ne2).
\]
The arithmetic representation and its two branches are
\begin{equation}\label{eq:arith}
 V_f=V_1(f)^\vee\simeq V_1(f^*)(\kappa-1),\qquad
       V_b=V_f\eta^{-b},\quad b=0,1 .
\end{equation}
In particular the polynomial of arithmetic Frobenius at a good
prime on \(V_f\) is \(1-a_q(f)Z+q^{\kappa-1}\varepsilon_f(q)Z^2\).
See \cite[(14.10.1)--(14.10.4)]{Ka}.
We allow finite coefficient extension at every step. Use a stable
lattice \(T\) in \(V_f\) and \(T_b=T\eta^{-b}\). Suppress the
underlying one-dimensional bases of twists, chosen compatibly.
Betti vectors are transported by comparison and these bases. Use
\(S_0\) containing 2 and the primes of \(N\).

\subsection{The supported coordinate}

Use Kato's map for \(f^*\), simultaneously twisting by \(\kappa-1\)
on the full tower. Under Shapiro the coefficient of that tower
uses inverse Galois action by the group elements of
\(\Z_2^\times=\{\pm1\}\times\Gamma\). Evaluate the first group at
\((-1)^b\) and pass to open support with the multiplier
\begin{equation}\label{eq:support}
 E_{f,b,S}=\prod_{q\in S_0\setminus\{2\}}
       P_{f,q}\big(q^{-1}\eta(q)^{-b}[\Psi(q)]^{-1}\big).
\end{equation}
Use \(z^S_{f,b}\) for the resulting map. By
\cite[Theorem 12.5(1)]{Ka} it uses only the negative line of \(V_b\).
Indeed the untwisted input sign is \((-1)^{\kappa+b}\).
Equivalently the map on the full tower intertwines conjugation on
the transported input with \emph{minus} the action of the group
element \([-1]\). The factor at 2 is one by the irreducible Weil
parameter. When doing the same computation at arithmetic index \(j\),
replace the twist by \(\kappa-j\) and \(q^{-1}\) by \(q^{-j}\).

For a basis \(t_b\) of \(T_b^-\) define
\begin{equation}\label{eq:U}
      \xi_{f,b}=\tfrac12 z^S_{f,b}(t_b)
                    =U_{f,b}\,w_{f,b},
 \qquad w_{f,b}\ \text{from }\det_\Lambda^{-1}D(T_b).
\end{equation}
This is initially a generic identity. In particular
\(\xi_{f,b}\) uses half the actual eigenvector. The image of the
entire lattice under the signed Kato map is generated, over
\(\Lambda\), by \(\mathfrak d_\infty(T_b)\xi_{f,b}\).
The image of the actual negative lattice is generated by
\(2\xi_{f,b}\). We will use all three conventions explicitly.

\begin{proposition}\label{prop:horizontal}
The coordinate in \eqref{eq:U} is defined and nonzero. Its principal
fractional ideal is independent of the lattice, coefficient-compatible
and unchanged on enlarging support with the indicated multipliers.
One has \(U_{f,b}\in\Lambda[1/2]\).
\end{proposition}

\begin{proof}
Over the ring with 2 inverted the two rational signs separate, and
\eqref{eq:filled} agrees with ordinary global cohomology.
Theorems 12.4(1),(2) and 12.5(1),(2) of \cite{Ka} on primitive
cohomology give degree-one rank one, degree-two torsion and a nonzero
Kato map on each branch. Simultaneous Tate transport is invertible
on the tower. In weight two the possible local correction of Theorem
12.5(3) vanishes. Indeed local-global compatibility \cite[Theorems 0
and 1]{Sa}, applied over \(\Q\) also to \(f^*\), shows that at a coefficient
place away from 2 the parameter at 2 has zero monodromy and finite
inertia. This gives potential good reduction in Remark 12.7(2) of
\cite{Ka}. In every weight the representation at the place above 2
is potentially crystalline with absolutely irreducible Weil
parameter. It is absolutely irreducible there as a Galois
representation, by exactness of potentially semistable comparison
on its subquotients. The same holds under character twists.

Here are details of the support comparison. At each finite level
of the tower use the map from \(j_*\) to \(Rj_*\) at \(q\ne2\).
The inertia cohomological dimension for 2 is one. In the limit the
cone is the complex of Frobenius minus one on
\[
 H^1(I_q,T_b)\otimes_\cO\Lambda(\Psi^{-1})
\]
in degrees one and two. One obtains this also by finite Shapiro,
taking the sum over places over \(q\) before inverse limit. The
compact coefficient convention of \cite[\S\S8.2,12.2]{Ka} agrees
with this calculation because inertia invariants and \(H^1\) are taken by
inverse limit of the finite groups, and the other limits can be
taken at finite precision with the Mittag--Leffler property.
The rational inertia group here is \( (V_b)_{I_q}(-1)\) by tame
inertia. Thus the determinant on the free quotient is the indicated
polynomial up to sign. On a finite residual layer Frobenius minus
one is injective with finite cokernel over \(R\), since
\([\Psi(q)]\) is nonconstant, hence transcendental over \(k\).
It follows that torsion in inertia cohomology adds no divisor.
The degree-one group is unchanged and the local cokernel in degree
two contributes the entire factor, by primitive degree-three
vanishing \cite[(12.2.1)]{Ka} on the full tower. For the horizontal
calculation we take the branch after inverting 2. For enlargement
between two open supports use the same cone directly with the
principal variable and \eqref{eq:filled}, since the real condition
is unchanged. Thus the inverse determinant and the class acquire
the same divisor. This proof of support invariance also works at
the vertical prime, where all the displayed local determinants are
units.

At a height-one prime away from 2 the primitive degree-one module
is free of rank one. Smith form identifies the inverse determinant
image with this lattice multiplied by the characteristic ideal of
degree two. Kato's Theorem 12.5(3) with the correction just excluded
therefore gives nonnegative valuation of \(U_{f,b}\) at all these
primes. Normality gives the assertion. Finally apply
Proposition~\ref{prop:indexreal} and linearity of the rational
Kato map to a common sublattice. The input changes by exactly the
index on \(T_b^-\). Coefficient extension preserves all comparisons
by flat base change and reflects integrality and units.
\end{proof}

\subsection{Why the factor one half is accessible}

Let \(G_i=\ker\eta\), the group for \(\Q(i)\) with the same allowed
support, and write \(M=T\otimes B\) as in Section~\ref{sec:real}.
We allow a finite auxiliary group \(H\) there. Put \(A_H=A[H]\),
a local ring with residue field \(K\). Write \(H^1_i\) for
\(H^1(G_i,M)\), and use subscripts \(A\) for localization in the
principal variable. For this paragraph a full map means a linear
map \(Y\) into \((H^1_i)_A[1/2]\) satisfying
\[
                      c\,Y(v)=-Y(cv).
\]
On cohomology the action of \(c\) uses conjugation on \(G_i\)
and the action on \(T\). The full tower before the sign evaluation
is identified with this group by Shapiro. Here \(H=1\) gives the
supported map just used, including \eqref{eq:support} on each
branch. We will construct the auxiliary maps below.

\begin{lemma}\label{lem:descent}
Restriction from \(H^1(D(T_b\otimes B))_A\), with the variable
action understood, identifies it integrally with the
\((-1)^b\)-invariants in \((H^1_i)_A\), meaning \(cy=(-1)^b y\).
These groups have no \(\varpi\)-torsion. On an input \(t_b\), the
restriction of the branch evaluation of the full map is
\(2Y(t_b)\). In particular, whenever \(Y\) is integral on \(T\)
over \(A_H\), the half evaluation descends integrally to \(D\).
\end{lemma}

\begin{proof}
Choose \(s\in G_i\) with infinite principal image. Then \(s_M-1\)
is invertible over \(A_H\) since modulo the maximal ideal its determinant
is a nonzero Laurent series, by finiteness of the residual action.
The same assertion holds for \(csc\). Hence localizing kills the
invariants of \(G_i\), also after reduction modulo \(\varpi\), by
multiplying by the determinant. The exact sequence for multiplication
by \(\varpi\) gives torsion freeness. Inflation-restriction for the
index two subgroup now gives the first assertion even before
inverting 2. In detail, the two obstruction groups are cohomology
of the order-two group on \(H^0(G_i,M)\), killed on localization.
Use Proposition~\ref{prop:real} for \(H^1(D)\). Under Shapiro,
evaluation of the group ring at a sign is twisted corestriction.
On restricting back it is \(1+(-1)^bc\), by the two cosets,
and \(ct_b=(-1)^{b+1}t_b\) on \(T\). This gives the factor 2.
\end{proof}

If \(x\) is a class on either group, subtracting the coboundary
of \((s_M-1)^{-1}x(s)\) gives its unique representative with
value zero at \(s\). Evaluations of this representative make sense
on the localization, by clearing the determinant. They commute
with integral maps and with coefficient reductions for which the
same determinant is invertible. This normalization will let us
compare \emph{both} signs without a residual sign projector.

\section{An integral map before sign specialization}\label{sec:full}

This section uses the full cyclotomic tower. Over \(\Q(i)\) the
tame quotient below and the principal cyclotomic group are
independent. Let \(m\) be a squarefree product of odd primes outside
\(S\). Let \(H\) be any \(2\)-group quotient of
\((\Z/m)^\times\) trivial on \(-1\). Write \(S_m\) for the augmented
support, and use \(G_i\) at that support. The full group algebra
before passing to \(G_i\) is \(B[\{\pm1\}]\) with \(B=\Lambda[H]\).
The word integral in this section refers to localization in the
principal variable at \((\varpi)\), retaining the group ring of \(H\).

Let \(T_f\) denote the image lattice in \(V_f\) from
\[
 H^1\big(Y_1(N)_{\overline\Q},
              \operatorname{Sym}^{\kappa-2}\mathscr T\otimes\cO\big)(1)
\]
where \(\mathscr T\) is the Tate module of the universal elliptic
curve. This is the modular lattice of \cite[\S8.3]{Ka} transported
as in \eqref{eq:arith}, since
\(\mathscr T=R^1\lambda_*\Z_2(1)\). We have \(4\mid N\) by
supercuspidality. At a full level we always include all determinant
components and use the open curve.

\begin{proposition}\label{prop:full}
There is an integral \(\cO\)-linear map
\[
 Y_{f,H}:T_f\longrightarrow
      H^1(G_i,T_f\otimes\Lambda[H])_A ,
        \qquad cY_{f,H}(v)=-Y_{f,H}(cv)
\]
with the inverse variable actions of Section~\ref{sec:real}.
For \(m=1\) this is the full supported map of
Section~\ref{sec:kato}. On adding auxiliary primes and then
augmenting just their factors the old map is inflated and multiplied
by the new deleted Euler factors. For example on sign \(b\) the
factor at an added prime \(l\) is
\begin{equation}\label{eq:added}
 P_{f,l}\big(l^{-1}\eta(l)^{-b}[\Psi(l)]^{-1}[\bar l]^{-1}\big)
\end{equation}
with \(\bar l\) in the old group. On every characteristic-zero
character of \(H\) both signs have generic degree-one rank one
and no other generic cohomology for \(D\).
\end{proposition}

\begin{proof}
We give the construction, including the normalization that is
needed to compare different weights. First work with \(V_1(f^*)(1)\),
so the reciprocity index is \(r=\kappa-1\). Choose \(u,v>1\)
congruent to 1 modulo \(Nm\), prime to 6 and to all primes of
\(S_m\). They can be chosen congruent to 1 at any other levels
under consideration. Use \(\sigma_t\) for the simultaneous group
element of an integer \(t\) prime to \(2m\).
For \(1\le j\le\kappa-1\), \(a\in\mathrm{SL}_2(\Z)\), use the
smoothed classes of \cite[(8.1.3), \S\S8.9--8.12]{Ka} with
indices
\[
             f^*,\quad m2^h,\quad
             (\kappa-1,j,a,S_{m,0}),\qquad h\ge2 .
\]
Here \(S_{m,0}\) is the finite part of \(S_m\). They are integral
in the image lattice. At fixed support they are trace compatible.
Take the full tower limit, with corestriction in the odd conductor
to \(H\). Shapiro gives the cohomology just described, still
with twist one. Divide this system by
\begin{equation}\label{eq:smooth}
        F_j=(u^2-u^{\kappa-j}\sigma_u)(v^2-v^j\sigma_v).
\end{equation}
This is legitimate in the full vertically localized group ring
because its reduction modulo \(\varpi\) and the augmentation of both finite
\(2\)-groups is nonzero in \(K\), since the two principal elements
are nonconstant. Finally transport by \(\kappa-2\) more Tate
twists on the tower. Under this operation \(\sigma_t\) in a
multiplier is replaced by \(t^{-(\kappa-2)}\sigma_t\).
This follows by tensoring the system at each level with the
compatible roots, or from inverse Shapiro action. It preserves
vertical integrality.

Assign this result to the transported path
\(\delta(f^*,j,a)\). These paths span \(T_f\) integrally.
Indeed by Theorem 13.6 of \cite{Ka} the full-level decorated
paths and their frame translates generate the integral full-level
cohomology. Trace to \(Y_1(N)\) is surjective. The trace on
pushforward sheaves is surjective on geometric fibres, and taking
\(H^1\) of these local systems is right exact on an open complex
modular curve, which retracts onto a graph. This works with integral
coefficients and their reductions. A frame matrix can be written
\(aD_t\) modulo the full level with \(a\in\mathrm{SL}_2(\Z)\) and
\(D_t=\operatorname{diag}(t,1)\), by elementary generation.
On tracing \(D_t^*a^*\), the last \(D_t^*\) disappears, since
it fixes the second marking and induces the identity downstairs.
Trace of the remaining decorated paths gives precisely the inputs
above by \cite[\S\S4.7,5.5,6.3]{Ka}.

We check that this assignment respects all relations. Before the
last Tate transport, pair the dual exponential at level \(m2^h\)
with any external character \(\beta\) factoring at the odd part
through \(H\). The functional on the cyclotomic field is
\(\sum_\sigma\beta(\sigma)\sigma\). It takes the external action
of \(\sigma_t\) to \(\beta(t)^{-1}\), and commutes with trace to
a quotient through which \(\beta\) factors. Thus \cite[Theorems
6.6(1), 9.7]{Ka} give, after \eqref{eq:smooth} is cancelled,
the signed period
\begin{equation}\label{eq:pathvalue}
       L_{S_{m,0}}(f,\beta,\kappa-1)
                            \,\delta(f^*,j,a)^{\beta(-1)} .
\end{equation}
Here the superscript is the rational sign projection, and the
calculation uses \(u,v\equiv1\bmod N\) and \(r=\kappa-1\),
so the powers in the two smoothing factors are
\(\kappa-j,j\). The exponent of \(2\pi i\) is zero.
For these tests clear the denominators first and omit their
finitely many zeros on a fixed branch. The signed period on
the one-dimensional Hodge line is nonzero by the two Hodge types
interchanged by complex conjugation. Calculations with periods
are made over number fields before extending scalars.

For a fixed character of \(H\) and a fixed sign, the generic
cohomology in question is a line in degree one. Indeed splitting
the finite group rationally gives the representation twisted by a
finite character or its inverse according to the choice of component.
It is the arithmetic representation of the corresponding primitive
Dirichlet twist, up to the indicated Tate transport. This follows
by the good-prime polynomials and semisimplicity, and twisting
preserves the irreducible local Weil parameter at 2. Apply
Proposition~\ref{prop:horizontal} to the twist and use the support
comparison there. In particular degree one after inverting 2 is
torsion free on the principal variable. In each such component
there is a path with nonzero sign projection. Its smoothed
system has nonzero tests for infinitely many characters by
\cite[Theorem 13.5]{Ka}, using Rohrlich for weight two and
Jacquet--Shalika for \(\kappa-1\ge(\kappa+1)/2\) in larger weights,
applied to the primitive twists. Deleted polynomials at odd primes
different from those of the character conductor have at most
finitely many zeros on the varying branch, since principal
Frobenius has infinite order. At conductors in \(m\) one may
first fix the tame twist and delete the local factors of that
primitive form. The factor at 2 is one. Nonzero elements of the
one-variable bounded power-series ring have only finitely many
zeros in the open disc, by Weierstrass preparation. Comparing
multiples of a common generator therefore proves uniqueness for
these tests in the generic line.

Now \eqref{eq:pathvalue} is linear in the path, proving the
relations and independence of smoothing, at first rationally.
Integral equality follows from \(\varpi\)-torsion freeness after
localization as in Lemma~\ref{lem:descent}. Formula
\eqref{eq:pathvalue} also gives the negative equivariance after
transport. Indeed the sign of the untwisted path tested at \(r=\kappa-1\)
is \(\beta(-1)\), and the first Tate twist contributes \(-1\)
on the input. Subsequent Tate transport changes both actions
by the same sign. With \(m=1\) the tests are those of
\cite[Theorem 12.5(1)]{Ka} with the additional deleted factors,
so recover precisely the asserted map.

For the last compatibility one can use the same uniqueness argument
on the old characters. Before the last transport the extra multiplier
at \(l\) is \(P_{f,l}(l^{-(\kappa-1)}\sigma_l^{-1})\), also the
norm formula of \cite[Proposition 8.12]{Ka} applied to \(f^*\).
Choose the same smoothing on both sides. The transport changes
this multiplier into \eqref{eq:added} on the indicated sign.
This proves the claim including integral compatibility at \(A\).
\end{proof}

In particular the classes \(\xi_{f,b,H}\) obtained by half
evaluation on \(t_b\) belong to integral degree one over \(A_H\)
for the modular image lattice. All subsequent uses of auxiliary
classes will be with this lattice, or a homothetic one.

\section{Passage to weight two on the full curve}\label{sec:curvemap}

We adapt the full-level construction of \cite[Sections 3--4]{PartII}.
We need it here before taking a sign and also with even auxiliary
levels. The argument uses no odd-prime divisibility theorem.

Choose \(D_0\ge3\) odd and \(n\ge2\) with \(N\mid D_0 2^{n-1}\).
Increase \(S_0\) so it is precisely the set of prime factors of
\(B_0=D_0 2^{n+1}\), choosing \(D_0\) accordingly. Put
\[
 Y_j=Y(D_0 2^j)_{\overline\Q},\qquad
 M_j=H^1(Y_j,\cO)(1),\qquad
 Q_0=\begin{pmatrix}0&1\\1&1\end{pmatrix}\pmod 2 .
\]
Use on the last deck group the character
\[
  \theta(1+2^n Z)=(-1)^{\operatorname{tr}(Q_0 Z)} .
\]
Let \(L\) be the image of \(M_{n+1}\) under the rational
\(\theta\)-projector and \(q_0:M_{n+1}\twoheadrightarrow L\) the
quotient. The projector need not preserve the original lattice.

\begin{lemma}\label{lem:twotrace}
Trace modulo \(\varpi\) factors as surjections
\[
 M_{n+1}/\varpi\longrightarrow L/\varpi
                       \longrightarrow M_{n-1}/\varpi .
\]
The rational space of \(L\) is cuspidal and all its constituents
are supercuspidal at 2. The trace factorization is equivariant for
Galois and the prime-to-level isogeny correspondences transporting
the frame.
\end{lemma}

\begin{proof}
The \(\theta\)-coinvariants identify, omitting the common twist,
with \(H^1(Y_n,\mathscr L_\theta)\) for the corresponding quotient
of the pushed-forward constant sheaf. This follows by right exactness
on the graph, applied to the sum of the operators \(h-\theta(h)\).
The kernel of passage to the image lattice is exactly the torsion
by rational semisimplicity. The reduced coefficient quotient is
trace since \(\theta\equiv1\bmod\varpi\).

On each component of \(Y_n\) the geometric monodromy of the cover
is the trace-zero subspace of \(M_2(\mathbf F_2)\), by the determinant
and elementary generation of the special linear group modulo the
level. Its character is nontrivial since the annihilator of this subspace
under the trace pairing consists of scalars, and \(Q_0\) is nonscalar.
Consequently the torsion comes from the boundary on the invariants
of \(\mathscr L_\theta\otimes E/\cO\), which in a trivialization are
\(\tfrac12\cO/\cO\). Writing \(\chi\) for the monodromy character,
a generator reduces to the homomorphism
\(g\mapsto(\chi(g)-1)/2\bmod\varpi\). This factors through the last
congruence quotient.

For compatible components at levels \(n-1,n\) the corresponding
principal congruence subgroups have quotient of order \(2^3\)
and exponent two. The homomorphism just obtained on the upper
subgroup is invariant by the lower one, since \(n-1\ge1\) and
conjugation is trivial on the last quotient. For an element of
order \(e=1\) or 2 in this quotient the transfer formula has
\(8/e\) equal contributions, from conjugates of its \(e\)-th power.
It therefore vanishes after reduction. This works for every choice
of components. Trace through both levels thus kills the reduced
torsion. Surjectivity follows from the sheaf trace and right
exactness on the open curves. Equivariance follows first upstairs
and then by surjectivity.

The polynomial of \(Q_0\) is \(Z^2+Z+1\). It follows that
\(\theta\) is nontrivial on every conjugate by
\(\mathrm{GL}_2(\Z_2)\) of the image of \(1+2^n\Z_2 E_{12}\).
Indeed a zero lower-left entry of a conjugate of \(Q_0\) would give
a rational eigenline. Each cusp stabilizer contains such an
image by the translation subgroup at a cusp, with identity
at the odd level. The boundary permutation representation has
no \(\theta\)-space. In a principal series a \(\theta\)-vector
would vanish on every element of \(\mathrm{GL}_2(\Z_2)\), by
evaluating on the corresponding unipotent subgroup. Iwasawa
decomposition then gives the zero vector. The character functor
on this finite layer is exact over \(E\), and the argument is
unaffected by duality or a determinant twist. The usual cuspidal
decomposition of the modular tower and the classification of
nonsupercuspidal representations as subquotients of principal
series give the assertion.
\end{proof}

Put \(a_0=\kappa-2\). For \(1\le j\le \kappa-1\) multiply by
\(P^{j-1}Q^{\kappa-j-1}\) on the frame reduced to 2-torsion,
trace to \(Y_1(N)\) and project to \(W_f=T_f/\varpi\). These maps
factor by the projection formula through
\begin{equation}\label{eq:rho}
                \rho_j:L/\varpi\longrightarrow W_f .
\end{equation}
Here \(Y_1(N)\) denotes the usual curve with one marking, as
distinguished from the indexed full curves above. The monomials
descend to level \(n-1\). On that full level they form a basis
of the pulled-back symmetric \emph{quotient}, also in characteristic
two. The sum of the coefficient maps from the pushed-forward constant
sheaves onto the symmetric coefficient system is surjective on every
geometric fibre. Right exactness on the open curve, reduction of
\(H^1\) by vanishing of geometric \(H^2\), and projection to the
image lattice give
\[
                   \sum_j\operatorname{im}\rho_j=W_f .
\]

We will need the residual determinant as well as the trace. At
\(l\nmid B_0\) use the corrected operator
\(T'(l)\operatorname{diag}(1/l,1)^*\), and also
\(\operatorname{diag}(1/l,1/l)^*\). These are the first and,
apart from \(l^{\kappa-1}\), second Euler operators in
\cite[\S4.5]{Ka}. A corrected \(l\)-isogeny correspondence sends
the two markings to \(l^{-1}\phi(P),l^{-1}\phi(Q)\) on the quotient
elliptic curve. Pullback on \(H^1(1)\) is the dual isogeny, sending
these back to \(P,Q\). Lifts of frames correspond bijectively since
\(l\) is prime to the level. Thus the \(\rho_j\) intertwine this
operator with \(T'(l)\) downstairs. For the scalar matrix the extra
power of \(l\) on the decoration is one modulo 2. The descended
operator is the diamond for the dual Hecke action, acting on the
\(f^*\)-quotient by \(\varepsilon_f(l)\), equivalently by the
second coefficient in the corrected Hecke recursion divided by
\(l^{\kappa-1}\). This also follows by applying the corrected square
operator, the sum of the isogeny correspondences of degree \(l^2\)
with the same inverse-degree frame correction, and subtracting it
from the square of the first operator.

Let \(L_0\) be the direct summand of \(L\) at the residual system
of these operators on \(W_f\). Such a summand exists by the
idempotent decomposition of the finite commutative Hecke algebra
over the complete DVR. It is nonzero and still has joint surjectivity.
Every characteristic-zero constituent \(g^*\) there has
\begin{equation}\label{eq:ss}
              W_g^{\rm ss}\simeq W_f^{\rm ss}
\end{equation}
after a common coefficient extension. Indeed both good Frobenius
coefficients agree modulo \(\varpi\), because \(l\) is odd. Apply
density and Brauer--Nesbitt for characteristic polynomials. This
argument includes two equal residual characters.

\subsection{Intertwining the full maps}

Rationally \(L\) is a sum of copies of \(V_g=V_1(g^*)(1)\)
in weight two. We use the same multiplicity coordinates on
Betti and Galois realizations. To see this, pull the newvector
copy to a sufficiently high common level and use finite adelic
translates, then project down to the required invariants.
The translates span by irreducibility, and the isogeny
correspondences on the tower with all components are defined over
\(\Q\) and respect period and realization comparison. A projection
to the \(\theta\)-space uses the same correspondences in all
realizations. The level of \(g\) need only have its prime factors
in \(S_0\). Use Proposition~\ref{prop:full} for each such \(g\)
with this same support. Denote their rational sum, with identity
on multiplicities, by \(Y_{L,H}\).

\begin{theorem}\label{th:wholecomparison}
The map \(Y_{L,H}\) is integral at \(A[H]\) on the image lattice
\(L\). After reduction over \(K[H]\) one has, before sign projection,
\begin{equation}\label{eq:moment2}
      (\rho_j)_*\,\overline Y_{L,H}
                       =\overline Y_{f,H}\rho_j,\qquad
                       1\le j\le\kappa-1.
\end{equation}
The same assertions hold on \(L_0\).
\end{theorem}

\begin{proof}
The coefficient \(M_{n+1}\) is a full-curve lattice in weight two.
Write \(\Delta\) for the standard weight-two path of \cite[\S4.7]{Ka}
there with its Tate transport. Use the same \(u,v\) as in
\eqref{eq:smooth}, now congruent to 1 also modulo \(B_0\) and
all constituent levels. For \(h\ge2\) take
\(C_h=\operatorname{lcm}(B_0,m2^h)\). Trace
\[
              {}_{u,v}z^{(2)}_{C_h,C_h}(2,1,1)
       \quad\text{to}\quad
               Y(B_0)\times\operatorname{Spec}\Q(\zeta_{m2^h})
\]
by forgetting the frame in part and using its cyclotomic component.
Here the superscript \((2)\) means the 2-adic class. The trace
includes extension by zero on missing components. By
\cite[\S\S8.4,8.6 and Proposition 8.7(1)]{Ka} these classes give an
integral system \(y\), taken down to \(H\) as above. For every
\(\alpha\in\mathrm{GL}_2(\Z/B_0)\) we claim
\begin{equation}\label{eq:path2}
 (q_0)_*(\alpha^*y)=F\,Y_{L,H}(q_0\alpha^*\Delta),\qquad
                 F=(u^2-u\sigma_u)(v^2-v\sigma_v).
\end{equation}

We check the normalization before any change of weight. By
\cite[Theorems 9.5, 4.6]{Ka}, at \(r=r'=1\) the positive period
upstairs is the operator series of \cite[\S4.5]{Ka} at 1 on
the positive part of
\[
  (u^2-u\operatorname{diag}(u,1)^*)
  (v^2-v\operatorname{diag}(1,v)^*)\Delta_{C_h}.
\]
The traced single path is \(\Delta\) on the canonical external
embedding. In relative homology this is pushforward of one imaginary
axis. The two diagonal actions give \(\sigma_u,\sigma_v\) on the
external factor and are trivial internally at level \(B_0\).
For \(d\) prime to \(B_0m\), the corrected Hecke operator of
index \(d\) descends under this trace to the corrected operator at
\(B_0\) tensored with \(\sigma_d^{-1}\). Indeed \(T'(d)\) preserves
determinant components while the diagonal acts by determinant
\(1/d\). For a prime this is the bijection of frame lifts for
the corrected isogeny just described. For powers use the Hecke
recursion whose corrected scalar term acts externally by
\(\sigma_l^{-2}\). See \cite[\S\S1.6,2.8--2.9,4.8--4.9,5.4,5.7]{Ka}.
The corrected operators commute with the internal frame operations
and on a \(g^*\)-copy act by \(a_d(g)\), by descent to the
newvector and commutation with level translates at \(S_0\).
The calculation of the series first holds in absolute convergence
and continues to 1.

Taking the external functional of \eqref{eq:pathvalue} sends the
canonical component to 1 and the simultaneous positive projection
to the internal projection of sign \(\beta(-1)\) before the weight-two
Tate twist. Thus on each copy one gets
\[
 (u^2-u\beta(u)^{-1})(v^2-v\beta(v)^{-1})
       L_{S_{m,0}}(g,\beta,1)\,(q_0\alpha^*\Delta)^{\beta(-1)}
\]
where the period vector is read before the twist. This is
\eqref{eq:path2} by the uniqueness argument of
Proposition~\ref{prop:full}. Since \(F\) is a unit at \(A\), and
the path translates span by Theorem 13.6 of \cite{Ka}, this proves
integrality on the entire image lattice. As in
Lemma~\ref{lem:descent}, the localized cohomology of \(L\) has
no \(\varpi\)-torsion.

We next check the reduction of \eqref{eq:path2}. For
\(\alpha=1\), use the Chern construction
\cite[(8.4.2)--(8.4.3)]{Ka} before its last trace and edge map.
Both classes come from the same full-level smoothed \(K_2\)
system. At coefficient precision \(2^e\) the weight-two extra
factor is \(\zeta_{2^e}^{-1}\). At indices
\((\kappa,\kappa-1,j)\) it is
\[
       e_{1,e}^{j-1}e_{2,e}^{\kappa-j-1}
                             \zeta_{2^e}^{-(\kappa-1)} .
\]
Here the products of the point factors are taken in the symmetric
quotient. Modulo 2 at the upper level \(C_h2^e\), multiplying the
two markings by \(C_h2^{e-1}\) gives exactly the reduced frame
pulled back from \(Y(B_0)\). The ratio of root factors is the
external \(\zeta_2^{-a_0}\), cancelled by the extra Tate twist
on the higher class. In particular it is independent of the
odd auxiliary component. Thus the projection formula, trace
transitivity and functoriality of the Hochschild--Serre edge
map give the moment of the reduced system. These operations
can first be made at finite depth with mod-two coefficients
and then on the trace limit. The natural reduction of a compact
class at each depth gives this same system, by finite Shapiro
and the Mittag--Leffler property for finite cohomology.

For a translate write \(\alpha=aD_t\) modulo \(B_0\) as above,
choosing \(t\) also prime to \(m\). Use this lift at \(C_h\).
Equivariance of the trace replaces the internal action by
\((aD_t)^*\) upstairs and an external \(\sigma_t^{-1}\).
To move the moment through this pullback write in the polynomial
algebra on the reduced frame
\[
 (P^{j-1}Q^{\kappa-j-1})\circ\alpha^{-1}
                =\sum_i b_i P^{i-1}Q^{\kappa-i-1}.
\]
The preceding Chern calculation applies to each term before
pullback. The final \(D_t^*\) is identity after forgetting to
\(Y_1(N)\), and \(\sigma_t\) on the external field, cancelling
the external inverse. The root factors have already cancelled,
and \(t\) is odd. We obtain the sum with coefficients \(b_i\)
of the higher smoothed systems for \((i,a)\).
On Betti inputs the same calculation gives the sum of
\(b_i\delta(f^*,i,a)\) with transport, since decorating the imaginary
axis by the reduced frame is precisely the homology prescription
of \cite[\S\S4.7,5.5]{Ka}, with the marked basis \((yi,1)\)
under division by 2. In both calculations the identification
of the Tate module uses the same Poincar\'e pairing. No division
by \(a_0!\) is used.

Finally the multipliers \eqref{eq:smooth} after the additional
transport all reduce to \(\overline F\), since \(u,v\) are odd.
They can be cancelled over \(K[H]\). This proves
\eqref{eq:moment2} on the spanning translates. The rational
action preserves \(L_0\)'s isotypic summands, and the integral
Hecke idempotent cuts out \(L_0\) also on cohomology, proving
the last assertion.
\end{proof}

\section{Divisibility at the prime over two}\label{sec:vertical}

We extend \(k\) when needed so that an absolutely reducible
semisimplification is a sum of \(k\)-characters. Write \(W\)
for the reduction of the modular lattice. It is the same for
both signs. In this section and the next \(K=k((X))\), and a
residual cohomology space over \(K\) includes the inverse principal
action. In particular the Galois action is not constant in \(X\).

\subsection{Arbitrary extensions of characters}

\begin{lemma}\label{lem:mu}
If \(W\) has a filtration by characters, then
\[
            H^2(C^+(M_K))=0,\qquad H^2(D(M_K))=0
\]
for every real summand allowed in Section~\ref{sec:real}.
The first assertion applies also to a single character, with any
allowed finite support.
\end{lemma}

\begin{proof}
Let \(\phi:G\to k^\times\) be a character. The field cut out
by \(\phi\) has odd degree and is abelian. Form its compositum
\(F\) with \(\Q(i)\). Then \(F/\Q(i)\) still has odd degree
and \(F\) is abelian over \(\Q\). It suffices first to work over
\(F\) with trivial residual action apart from the variable.
The principal cyclotomic group over \(F\) is \(\Gamma\), since
the added degree is odd. Write \(F_j\) for its layer of degree
\(2^j\) over \(F\).

We spell out the use of the classical Ferrero--Washington theorem
\cite{FWmu}. For the cyclotomic \(\Z_2\)-extension of this abelian
field it gives
\[
                  v_2(\#\mathrm{Cl}(F_j))=O(j+1)
\]
by Iwasawa's class number formula. The mod-two Tate twist is trivial.
Kummer theory on the ring of \(S\)-integers gives
\[
 \dim_{\mathbf F_2} H^2(G_{F_j,S},\mu_2)
       \ \le\ v_2(\#\mathrm{Cl}(F_j))
                   +\#\{w\mid S_0\text{ in }F_j\}.
\]
Indeed the Picard term is a quotient of the class group modulo 2,
and the Brauer term injects into the sum of the local Brauer groups
at the missing places, with no real places. One may use the usual
comparison for \(S\) containing the dyadic primes, or just the
injection from group \(H^2\) into \'etale \(H^2\) by the
Hochschild--Serre edge sequence of the universal pro-\'etale
cover by finite \'etale covers. In the latter argument every
degree-one finite torsor dies on a finite cover, so the degree-one
direct limit is zero. The number of indicated places is bounded,
because the decomposition groups at 2 are open and at odd primes
the principal Frobenius has infinite order.

By finite Shapiro the reduction of the variable complex over
\(R\) modulo \(X^{2^j}\) computes this layer with coefficients
extended to \(k\). Its \(H^2\) contains the reduction of the
original \(H^2\), by the coefficient exact sequence. A positive
\(R\)-rank would therefore give dimension at least \(2^j\),
contradicting the bound. Finiteness over \(R\) follows from
compact and local perfection, or cohomological dimension two
over \(F\). Restriction and corestriction in the odd-degree
extension now give \(H^2=0\) over \(K\) for the original
character over \(\Q(i)\).

Induce to \(G\). At the real place the induced module is regular
for the order-two group, so relative \(H^2\) is the ordinary
\(H^2\) just proved zero. There is an exact sequence of the
induced coefficient with submodule and quotient both the given
character with variable, by the augmentation filtration in
characteristic two. Since \(H^3(C^+)=0\), the quotient also
has vanishing relative \(H^2\). For an arbitrary extension use
the relative triangle of its character filtration. Finally
\(H^2(D)\) is a quotient of \(H^2(C^+)\), by \eqref{eq:realtri}.
No action of a residual sign idempotent has been used.
\end{proof}

\subsection{Auxiliary directions for an absolutely simple plane}

We supply the argument for the other residual possibility, adapting
the cofactor method of \cite[Sections 1--3]{PartI} to the real condition.
Suppose \(W\) absolutely irreducible. In this subsection \(S\)
may already contain any fixed auxiliary primes. At depth \(n\ge1\)
use primes \(l\notin S\) with
\begin{equation}\label{eq:adm}
 l\equiv1\bmod 2^{n+1},\quad
 \det(1-W(\mathrm{Fr}_l))\ne0,\quad
        q\in(\mathbf F_l^\times)^{2^n}\quad(q\in S_0).
\end{equation}
The quotient \(H_l\) of \((\Z/l)^\times\) of order \(2^n\)
is even and trivial on old decomposition groups. In the quotient
ring write the generator as \(1+t_l\), and write
\(\lambda_l\) for its exponent character modulo 2. On adjoining
\(l\) and setting \(t_l=0\), inflation of the old complex is
a quasi-isomorphism for the relative and filled conditions
because Frobenius minus one on the added residue term with twist \(-1\)
is invertible already on the closed residual fibre. This also
works with any fixed old even group ring. The Euler factor
\eqref{eq:added} is a unit there, including over the unlocalized
power-series ring.

Write \(M=M_K\), \(M'=M'_K\) as in Lemma~\ref{lem:realdual}.
Consider either of the following pairs of spaces \(U,V\).
\begin{enumerate}
\item \(U=H^1(D)\) and \(V=H^2(D)^\vee\), with any specified
      real summand.
\item \(U\) is a subspace of \(H^1(C^+)\) injecting into
      \(H^1(G,M)\), and \(V=H^2(C^+)^\vee\).
\end{enumerate}
Here duals are over \(K\), and \(V\) is realized by global classes
as in Lemma~\ref{lem:realdual}. Let
\(B_l:U\to V^\vee\) be the restriction of the connecting map
for \(t_l^2=0\) at the newly added quotient. We use the induced
real condition with constant coefficients on conjugation.

\begin{proposition}\label{prop:directions}
At each depth the maps \(B_l\) span
\(\operatorname{Hom}_K(U,V^\vee)\), even after omitting finitely
many primes.
\end{proposition}

\begin{proof}
Choose linear cocycle representatives, with \(x(c)=0\) in the
relative case. The global component of \(B_lx\) is
\(-\lambda_l\cup x\) by expanding the inverse coefficient action
to first order. The real correction is zero because the character
is trivial there. In both cases \(x\cup y\) for \(y\in V\)
vanishes locally in cohomology at the finite places in \(S_0\)
and is zero on normalized cochains at infinity. Thus there exists
a bilinearly chosen cochain \(b=b(x,y)\) on the old global group
with \(db=x\cup y\). In fact localization on \(H^2(G,K(1))\)
is injective. For \(\mathbf F_2(1)\) the kernel is dual to
everywhere locally trivial additive characters unramified outside
\(S\), zero by the absence of nontrivial everywhere unramified
quadratic extensions of \(\Q\). Apply this coefficientwise
to \(R(1)\) and invert \(X\). The scalar coefficient has no
variable action in this product.

For \(g\in G\) with \(g_{M'}-1\) invertible put
\[
 D_y(g)=(g_{M'}-1)^{-1}y(g),\qquad
 Z_g(x,y)=b(g)+\langle x(g),gD_y(g)\rangle .
\]
For a Frobenius representative \(g\) at \(l\) the matrix of
\(B_l\) in the compact pairing equals \(Z_g\) with the canonical
mod-two Tate generator. Here are the cochain details. Lift
\(-\lambda_l\cup x\) to compact degree two using zero primitives
at old places and a primitive \(s_l\) at \(l\). It exists by
local vanishing since the two unramified Frobenius actions have
no fixed vector there. On pairing with \(y\), subtract the compact
boundary of \((\lambda_l\cup b,0)\). The global part cancels and
only the new place remains. There \(y=dD_y(g)\), and
\(s_l\cup dD_y(g)\) is cohomologous to \(ds_l\cup D_y(g)\).
The local term is consequently the negative invariant of
\[
              \lambda_l\cup (b+x\cup D_y(g)).
\]
The second factor is an unramified cocycle with Frobenius value
\(Z_g\). The unramified scalar lines are exact annihilators by
local duality and residue cohomological dimension one. Since
\(\lambda_l\) is nonzero on inertia the coefficient is in
\(\mathbf F_2^\times\), hence one. This argument also computes
the image in \(D\), since the chosen compact lift has the
specified zero real component.

Put \(J=\ker(W,\chi_{\rm cyc})\) in \(G\). For \(v,w\in J\),
the cocycle law and \(db=x\cup y\) give
\begin{equation}\label{eq:comm}
 Z_{[v,w]g}-Z_g=
     -\langle x(v),y(w)\rangle+\langle x(w),y(v)\rangle ,
                  \qquad [v,w]=vwv^{-1}w^{-1}.
\end{equation}
Indeed the restrictions of \(x,y\) to \(J\) are homomorphisms,
and there \(b(vw)=b(v)+b(w)-\langle x(v),y(w)\rangle\).
Thus the commutator contributes only the indicated scalar.

To apply Chebotarev, note that the conditions \eqref{eq:adm} correspond
to a nonempty clopen conjugation-stable set in \(G\). First take
\(g_0\in\ker\chi_{\rm cyc}\) with no eigenvalue one on \(W\).
Otherwise the characteristic polynomials on this normal subgroup
would be those of \(\mathbf1\oplus\det W\). The restriction over
\(\bar k\) is semisimple since its nonzero socle is globally stable,
so the whole space. Brauer--Nesbitt gives an invariant vector,
then normality gives all vectors invariant, contradicting absolute
irreducibility through an abelian quotient. Raise \(g_0\) to
\(2^n\), preserving the eigenvalue condition in characteristic
two. It fixes all the required \(2^n\)-th roots of \(q\in S_0\)
because the Kummer action on the cyclotomic kernel is additive.
These splitting fields are unramified outside \(S\).
The resulting conditions are also preserved by multiplication
by commutators of \(J\). The matrix \(Z_g\) is continuous on
this set. Chebotarev in finite quotients permits Frobenius
representatives arbitrarily close to each member, avoiding any
fixed finite list. The span is closed in the finite-dimensional
space over \(K\), so contains all such \(Z_g\), hence \eqref{eq:comm}.

Finally the simultaneous evaluations on \(J\) span
\[
            \operatorname{Hom}_K(U,M)\oplus
                       \operatorname{Hom}_K(V,M').
\]
To see this, choose an element of \(\ker W\) with cyclotomic
image \(\gamma^{2^j}\) for sufficiently large \(j\). It is
central modulo \(J\), with scalar actions
\((1+X)^{-2^j},(1+X)^{2^j}\), distinct and both different from
one. Thus \(M,M'\) are nonisomorphic absolutely simple modules.
Restriction of global degree-one classes to \(J\) is injective because
on the quotient the central-element cocycle identity makes any
cocycle a coboundary. The span of evaluations is stable by
conjugation. A proper span in this semisimple sum is killed by
a nonzero equivariant map to one of the two factors, hence by
evaluation at a nonzero class, a contradiction. By bilinearity
one can now put the two inputs of \eqref{eq:comm} on opposite
summands and on any one coordinate each, obtaining a spanning
set of simple tensors. This proves the assertion also in
characteristic two.
\end{proof}

\subsection{Cofactors without inverting the group order}

For a \(d\)-by-\((d+1)\) matrix \(P\) let \(w(P)\) be its column
of alternating maximal minors, with \(w(P)=(1)\) for \(d=0\).

\begin{lemma}\label{lem:lift}
Let \(S'\) be a Noetherian local ring with maximal ideal
\(\mathfrak m\) and residue field \(F\) of characteristic two.
Suppose \(P\) has entries in \(\mathfrak m\) and \(x\in(S')^{d+1}\).
Suppose that for unbounded \(n\) there are lifts \(Q,y\) at
\(\mathbf t=0\) over
\[
 S'[\mathbf t]/\big((1+t_i)^{2^n}-1\big)_i,\qquad Qy=0,
\]
whose linear coefficient matrices in the variables modulo
\(\mathfrak m\) span all \(d\)-by-\((d+1)\) matrices over \(F\).
The list of variables may change with \(n\). Then
\(x\in S'w(P)\).
\end{lemma}

\begin{proof}
Apply \cite[Theorem 1.1 and Lemma 1.2]{PartI} with residue
characteristic $2$. The spanning hypothesis permits specialization
of the linear variables to the pencil $[sI_d\mid0]+[0\mid tI_d]$;
its maximal minors form a basis of degree-$d$ binary forms. Thus
the minors have no common nonconstant factor, which is exactly the
hypothesis of the cited cofactor theorem. It applies for unbounded
$n$, including when the auxiliary variables change.
\end{proof}

\begin{theorem}[Integral divisibility]\label{th:div}
For the modular image lattice, take \(w_{f,b,H}\) from any basis
of the inverse determinant of the filled complex over \(\Lambda[H]\)
at support \(S_m\). In generic degree one,
\[
       \xi_{f,b,H}=U_{f,b,H} w_{f,b,H},\qquad U_{f,b,H}\in A[H].
\]
In particular \(U_{f,b}\in\Lambda\) for every stable lattice.
For an auxiliary product chosen as in \eqref{eq:adm} relative
to the original support, augmentation of \(U_{f,b,H}\) is
\(U_{f,b}\) times a unit of \(\Lambda\).
\end{theorem}

\begin{proof}
Use Proposition~\ref{prop:full} and Lemma~\ref{lem:descent}.
Over \(A[H]\) take a minimal free model of \(D\). On the residue
field \(K\) global invariants vanish. The model therefore has
degrees one and two, with matrix \(P\) of size \(d\) by \(d+1\)
in the maximal ideal, where \(d=\dim_K H^2(D(M_K))\) at this
support. On every generic character component its row rank is
\(d\), by Proposition~\ref{prop:full}. The cofactor column is
the determinant image in these bases.

For a filtration by characters Lemma~\ref{lem:mu} gives \(d=0\).
Thus membership of the half-evaluation in integral degree one
already proves the claim over \(A[H]\). This is the entire
vertical argument in the reducible case, including scalar
semisimplification and nonsplit lattices.

In the absolutely irreducible case fix \(H\) and its support.
For each \(n\) choose a finite list of primes in
Proposition~\ref{prop:directions}, case (1), spanning all the
matrices. Enlarge the auxiliary quotient by their product.
Minimal models can be chosen compatibly at augmentation since inflation
is a quasi-isomorphism as above, and a homotopy equivalence of
bounded minimal free models is termwise invertible by reduction
and Nakayama. Lift the bases and cancel matching pivots.
The cycle representing the half-evaluation lifts by
Proposition~\ref{prop:full} after dividing by the added unit
at augmentation, lifted constantly in the new variables. A
degree-one cycle in the minimal model is an actual column.
The linear coefficient matrices of the lifted differential
modulo the old maximal ideal are exactly the connecting maps
\(B_l\), because the old residual differential is zero.
Apply Lemma~\ref{lem:lift} with \(S'=A[H]\). This proves
divisibility by the cofactor without splitting \(H\).
Generic row rank gives uniqueness and identifies this multiple
with the determinant coordinate up to a unit of \(A[H]\).

For the last assertion take determinant bases \emph{before}
localizing at \((\varpi)\). The inflated old model at augmentation
is quasi-isomorphic over \(\Lambda\), so these bases differ by
a unit of \(\Lambda\). The Euler multipliers are also units
of \(\Lambda\) by \eqref{eq:adm}. This proves the precise
augmentation assertion. Finally take \(H=1\), use
Proposition~\ref{prop:horizontal}, and intersect the height-one
localizations. Lattice independence gives the conclusion for
every stable lattice.
\end{proof}

\section{A determinant test that keeps both signs}\label{sec:evaluation}

We now compare the quotient \(U\) across weights. The difficulty
is that one cannot reduce \(e^-\) modulo 2. Our test uses a
single endomorphism of the whole input and a second determinant
which is independent of the choice of a negative summand.

\subsection{An evaluation on cocycles over the imaginary field}

For a fixed \(s\in G_i\) of infinite principal image, normalize
a cocycle \(y\) over \(G_i\) to be zero at \(s\), as in
Lemma~\ref{lem:descent}. Define
\[
     E_s(y)=(1-(csc)_M)^{-1}y(csc),\qquad
     P_{f,H,s}=E_sY_{f,H}.
\]
Always choose compatible lifts of \(s,c\) when increasing support.
Both operations are integral over \(A[H]\) for the modular lattice.
If \(x\) is the normalized extension of \(y\) on branch \(b\),
the cocycle law gives
\(x(csc)=(1-(csc)_M)x(c)\), since \(x(s)=0\). The action of
\(csc\) is independent of \(b\). Thus \(P_{f,H,s}\) on the
rational sign line spanned by \(t_b\) has eigenvalue
\(a_{f,b,H}\), determined by
\begin{equation}\label{eq:eigens}
           x(c)=a_{f,b,H}\,t_b,\qquad
              [x]=\xi_{f,b,H},\quad x(s)=0 .
\end{equation}
The real line is the saturated integral eigenline after twisting,
so each \(a_{f,b,H}\in A[H]\). One can also see integrality by
extending \(t_b\) to an integral basis and reading the coordinate
of the integral endomorphism. This remains true on reducing even
when the two lines coincide modulo \(\varpi\).

Define a morphism of complexes for the relative condition
\[
  \epsilon_s:C^+(M)\longrightarrow M[-1],\qquad
             (x,v)\longmapsto x(s)-(s_M-1)v
                        \quad\text{in degree one}.
\]
It kills boundaries. Let \(\mathcal D_s(M)\) be the determinant
of the fibre presentation, obtained by appending the rows of \(\epsilon_s\)
to the differential of the relative two-term free model, making
a square matrix. In invariant terms trivialize
\(\det^{-1} C^+(M)\) and \(\det M\) integrally and take the
resulting determinant. This is well defined up to
\(\Lambda[H]^\times\), including when it is zero, since homotopy
adds multiples of the other rows and cancellation adds unit
pivots. It commutes with base change.

\begin{lemma}\label{lem:test}
For the modular image lattice with the indicated auxiliary support,
\begin{equation}\label{eq:test}
       a_{f,b,H}=u_{f,b,H} U_{f,b,H}
                      \frac{\mathcal D_s(M_b)}{\det(s_{M_b}-1)},
             \qquad u_{f,b,H}\in\Lambda[H]^\times .
\end{equation}
Here \(M_b=T_b\otimes\Lambda[H]\). The numerator determinant
reduces, up to an integral unit, to the one for \(W_f\), independent
of \(b\).
\end{lemma}

\begin{proof}
We compute with integral bases first and use generic cohomology
to read the determinant. Write \(p_+\) for a generator of \(T_b^+\),
extend to a basis \(p_+,v\) of \(T_b\), and write
\((c-1)v=d t_b\). Then \(d\cO=\mathfrak d_\infty(T_b)\).
The inverse determinant basis
\((p_+\wedge v)^{-1}\otimes t_b\) of \(F_\infty\) corresponds
rationally to \(d^{-1}p_+^{-1}\). The relative degree-one space
has as an extra generator over the filled line the coboundary
of \(p_+\), up to sign, by \eqref{eq:realtri}. If \(x_0\)
represents the integral determinant basis \(w_{f,b,H}\) in
generic cohomology, normalize it at \(s\), and write
\(x_0(c)=a_0t_b\). Its relative lift is
\(x_0-d_{\rm cochain}((a_0/d)v)\).
Consequently an inverse determinant basis of \(C^+\) is represented
by \(d\) times the wedge of the extra coboundary and this lift,
up to an integral unit, by multiplicativity in \eqref{eq:realtri}.
The evaluations at \(s\) of these two representatives are
\((s_M-1)p_+\) and \(-(a_0/d)(s_M-1)v\). Their determinant,
including the multiplier \(d\), is
\(\pm a_0\det(s_M-1)\). Multiplying by the coordinate \(U_{f,b,H}\)
gives \eqref{eq:test}. All changes of determinant bases took place
over \(\Lambda[H]\). The computation over the product of generic
fields therefore gives one integral unit, with no independent
rescaling on different characters. Reduction of the relative
construction uses only \(W_f\), since \(\eta=1\bmod\varpi\).
\end{proof}

\subsection{The first nonzero coefficient of the relative determinant}

Suppose first that \(W_f\) has a filtration by characters. Take
\(H=1\). For a character \(k(\phi)\) the relative \(H^1\) over
\(K\) has dimension one by Lemma~\ref{lem:mu} and the Euler
formula. The coboundaries of the real invariants exhaust it since
\(\phi(c)=1\) and \(s_M-1\) is invertible. Hence \(\epsilon_s\)
is an isomorphism on this \(H^1\). The reduced determinant
\(\overline{\mathcal D}_s\) is nonzero, and its \(X\)-order
depends only on the semisimplification. In detail, the two
relative complexes and the evaluation maps in a coefficient
extension give a triangle of their evaluation fibres. All three
fibres are acyclic over \(K\) by the calculation on characters
and the exact sequence. Over \(R\) the order of the square
determinant is the length of its cokernel, additive in this
triangle. The denominator determinant has the same multiplicativity
and is nonzero. Thus the reduced ratio in \eqref{eq:test} is a
common nonzero Laurent factor up to \(R^\times\), even for
opposite extension directions.

Suppose next that \(W=W_f\) is absolutely irreducible. Put
\[
              h=\dim_K H^2(C^+(M_K)).
\]
We choose \(s\) so that
\(\epsilon_s:H^1(C^+)\to M_K\) is surjective. The relative
space has dimension \(h+2\), and the kernel of its map to
global cohomology is the coboundaries of \(M_K^{c=1}\).
Evaluation is injective on those coboundaries. When \(c\) is
scalar this already gives surjectivity. Otherwise the invariant
space has dimension one. Choose a relative cocycle \(x\)
nonzero in global cohomology and fix any \(s_0\in G_i\) of
infinite principal image. By the restriction argument in
Proposition~\ref{prop:directions}, \(x(J)\) spans \(M_K\) because
it is nonzero and its span is stable. For \(s=js_0\), \(j\in J\),
the matrix \(s_M-1\) is unchanged and \(x(s)=x(j)+x(s_0)\).
Thus one can choose \(s\) with \(x(s)\) outside
\((s_M-1)M_K^{c=1}\). This proves surjectivity.
In all cases its \(h\)-dimensional kernel injects into global
\(H^1\).

Let \(r_0=\operatorname{rank}_{\cO} L_0\), using the fixed
weight-two lattice of Section~\ref{sec:curvemap}. Choose
\(n\ge1\) with \(2^n>h r_0\). If \(h>0\), choose primes at
this depth by Proposition~\ref{prop:directions}, case (2), for
the kernel just obtained. Use their product \(H=\prod_l H_l\).
There are \(b_l\in K\) for which the linear combination of
connecting maps is invertible on that kernel. Use the homomorphism
\begin{equation}\label{eq:line}
           K[H]\longrightarrow K[t]/(t^{2^n}),\qquad
                       t_l\longmapsto b_l t .
\end{equation}
The truncated ring is legitimate because each defining relation
modulo \(\varpi\) is \(t_l^{2^n}=0\). No lift of this line to
characteristic zero is required.

Under \eqref{eq:line}, \(\overline{\mathcal D}_s\) has initial
degree exactly \(h\). Indeed at \(t=0\) the square presentation
has kernel \(\ker\epsilon_s\) on relative \(H^1\), and its
cokernel maps isomorphically to relative \(H^2\) by surjectivity
of the evaluation. Projection onto that cokernel forgets the
added evaluation rows. Thus the first derivative on kernel to
cokernel is exactly the selected combination of connecting
maps, even if the rows of evaluation vary. Splitting the
constant pivots leaves an \(h\)-by-\(h\) matrix of order at
least one with invertible linear term, as claimed. All residual
constituents of \eqref{eq:ss} are now isomorphic, and this same
choice works for every one and both signs. Indeed the residual
relative complexes and the square presentations are identified
over \(R[H]\) up to changes of determinant bases by units of
\(R[H]\). Their augmentations are units of \(R\), including
after \eqref{eq:line} at \(t=0\). There is no need to compare
the reductions of the actual negative lines. If \(h=0\), use
the trivial quotient and the constant coefficient.

\begin{theorem}[Reduction of equality to weight two]\label{th:transfer}
For each \(f,b\) as above there are a weight-two constituent \(g\)
of the indicated summand and a sign \(b'\) such that
\begin{equation}\label{eq:ordU}
   \operatorname{ord}_X\overline U_{f,b}
                 =\operatorname{ord}_X\overline U_{g,b'} .
\end{equation}
The order of zero is \(+\infty\). In particular, unit equality
on both branches for all the weight-two forms implies unit equality
in every weight.
\end{theorem}

\begin{proof}
In the character-filtration case put \(h=0\). In all cases
write \(a^*_{f,b}\) for the coefficient of \(t^h\) of the
reduced eigenvalue after the above specialization, using just
augmentation for the trivial group. Equations \eqref{eq:test}
and \eqref{eq:line} and Theorem~\ref{th:div} give
\[
       [t^j]\overline a_{f,b,H}=0\quad (j<h),\qquad
       a^*_{f,b}=u_{f,b} C\,\overline U_{f,b},
          \qquad u_{f,b}\in R^\times,\quad C\in K^\times ,
\]
with the same \(C\) for all constituents and both signs. For
\(h=0\) this is the preceding constant calculation. For \(h>0\)
only augmentation of \(U_{f,b,H}\) enters this coefficient,
since that coordinate is integral in \(A[H]\). The added Euler
factors have \(X\)-order zero upon augmentation and reduction
by \eqref{eq:adm}. The denominator in \eqref{eq:test} has
nonzero constant term in \(K\), the same for every matched
representation.

Now \(E_sY_{L_0,H}\) is an endomorphism over \(A[H]\).
Its characteristic polynomial is the product of
\(Z-a_{g,b',H}\) over both signs of every constituent with
multiplicity, by the rational decomposition and injectivity
into the generic algebra. By Theorem~\ref{th:wholecomparison}
and functoriality of normalized evaluation, its reduction
annihilates \(E_s\overline Y_{f,H}\) by Cayley--Hamilton and joint
surjectivity of the moments. This holds over the full residual
group ring. Evaluating on the primitive vector \(t_b\bmod\varpi\)
shows that the polynomial vanishes at
\(\overline a_{f,b,H}\), since the vector has a unit coordinate.
After \eqref{eq:line}, if \(a^*_{f,b}\) differed from every
\(a^*_{g,b'}\), the product would have a nonzero coefficient
at \(t^{h r_0}\), which survives the truncation. For the trivial
group the same contradiction is just the constant term.
Thus one of these coefficients agrees. Cancelling the common
factor in the order comparison proves \eqref{eq:ordU}.
An integral power series is a unit precisely when the reduced
order is zero.
\end{proof}

\section{One full level for unbounded weight and conductor}
\label{sec:fixed}

There is a uniform version of Theorem~\ref{th:transfer}. It
makes no numerical special-value assumption. It also gives a
finite-level alternative test for the unit step.
We adapt the coinvariant argument of \cite[Sections 5--6]{PartII}.
We keep the whole residual module, and for an absolutely simple
plane must also control the leading coefficients in a truncated
auxiliary variable.

Fix an odd \(D_0\ge3\), the support consisting of infinity and
the primes dividing \(2D_0\), and a system \(\mathfrak m\) of
the two residual good Hecke coefficients in
Section~\ref{sec:curvemap}. Work over a residue field splitting
the systems in any one comparison. Fix the corresponding residual
semisimplification. For \(n\ge2\) use the space \(L_0\) of that
section at full level \(D_0 2^{n+1}\), now denoted \(L_n^\circ\)
to exhibit its dependence on \(n\). Use the indicated character
of the last quotient. Let \(\mathscr G_n\) denote all the
weight-two forms \(g\) (with their coefficient embeddings) for
which the \(g^*\)-summand occurs in \(L_n^\circ\otimes E\).
These sets are finite. For any form and sign write
\[
       v(f,b)=\ord_X\overline U_{f,b}\in\Z_{\ge0}\cup\{+\infty\}.
\]
This is independent of the choices of determinant bases, stable
lattice and allowed support by Proposition~\ref{prop:horizontal}
and Theorem~\ref{th:div}. We compare \emph{sets}, allowing a
change of sign in matching their elements.

\begin{theorem}\label{th:fixed}
The set \(\{v(g,b):g\in\mathscr G_n,\ b=0,1\}\) is independent
of \(n\ge2\). The set for \(n=2\) contains \(v(f,b)\) for
every \(b\) and every supercuspidal-at-two newform at
\(\mathfrak m\) of any weight \(\ge2\) whose odd level divides
\(D_0\). There is no bound on the power of 2 in the level of
\(f\). The level \(8D_0\) in the test is a level of vectors.
It need not be the new conductor of the test forms.
\end{theorem}

\subsection{Descent of a single operator}

With \(K_j=1+2^jM_2(\Z_2)\) write \(P_n=K_1/K_{n+1}\).
It is a finite \(2\)-group acting by changes of the frame at
2, with identity at the odd level. It centralizes the last
quotient \(K_n/K_{n+1}\), so acts on the image lattice \(L\)
and on \(L_n^\circ\). It commutes with Galois, since the frame
operations are defined on the full scheme with all components.
The good corrected Hecke operators commute with it.
Trace induces an isomorphism
\begin{equation}\label{eq:deck}
       (L_n^\circ/\varpi)_{P_n}
                 \simeq W_1:=(M_1/\varpi)_{\mathfrak m} .
\end{equation}
Indeed the pushforward of the constant residual sheaf from
level \(n+1\) to level 1 has regular fibres. Its sheaf trace
is the coinvariant quotient, presented by the sum of the maps
\(a-1\), \(a\in P_n\). Right exactness of degree-one cohomology
on the open curve, by a finite graph model, identifies
\((M_{n+1}/\varpi)_{P_n}\) with \(M_1/\varpi\). By
Lemma~\ref{lem:twotrace} this same trace factors through
\(L/\varpi\), including when \(n=2\). Taking coinvariants of
the surjection onto \(L/\varpi\) and using the composite
isomorphism proves the assertion before the localization.
The residual Hecke idempotent gives \eqref{eq:deck}.
In particular a zero right side implies that the left module
before taking coinvariants is zero, since the augmentation
ideal of a finite \(2\)-group in characteristic two is nilpotent.

Choose \(s\) and the auxiliary group \(H\) as in
Section~\ref{sec:evaluation}. For a filtration by characters
take \(H=1,\ h=0\). In the absolutely simple case let \(h\)
be the relative degree-two dimension there, with \(H=1\)
if \(h=0\). When \(h>0\) take the auxiliary depth \(N\) as
large as required below, and the line \eqref{eq:line} of
length \(q=2^N\) over \(K=k((X))\).
The parameters \(b_l\) of that line may be taken in \(R=k[[X]]\)
by common rescaling, without losing invertibility over \(K\).
All choices can be made simultaneously for any two indices
under comparison. Choose the lift of \(s\) to the increased
support with trivial image in \(H\). Adjust it by inertia at
the new primes, which acts trivially at the old support and
surjects onto the corresponding factors of \(H\).
In particular \(\Psi(s)\) is unchanged.
For \(h=0\) use the constant comparison over \(K\).

Use the endomorphism on \(L_n^\circ/\varpi\) obtained from
\(E_sY_{L,H}\) by reduction, with coefficients now extended
to \(K[H]\). It commutes with \(P_n\) and the good operators.
This holds rationally by the isotypic decomposition, in which
the map acts as the two scalar sign evaluations on each
plane and as the identity on multiplicities. It descends to
the integral identities by Theorem~\ref{th:wholecomparison}.
By \eqref{eq:deck} the endomorphism descends to \(W_1\otimes K[H]\).

The latter operator, denoted by \(A_1\), is the same for the
two indices under comparison. In fact take common smoothing
integers \(u,v\) for both levels and all their constituents.
Write \(y_1\) for the weight-two system of
\eqref{eq:path2}, traced instead to \(Y_1=Y(2D_0)\) with
external cyclotomic factor kept. At all sufficiently high
external depths \(j\) the levels used for the two constructions
and for \(y_1\) are identical by the equality
\[
          \operatorname{lcm}(D_0 2^{n+1},m2^j)
                    = D_0 m2^j,
\]
where \(m\) is the squarefree auxiliary conductor, prime to
\(2D_0\). Trace transitivity gives the same \(y_1\), and
pushforward gives the same imaginary-axis path \(\Delta_1\).
Trace commutes with lifts of frame operations. Use \(e_{\mathfrak m}\)
for the Hecke projector on the residual module. Equation
\eqref{eq:path2} therefore gives
\begin{equation}\label{eq:downpath}
 A_1(e_{\mathfrak m}\alpha^*\overline\Delta_1)
       =\overline F^{-1} E_s
                      (e_{\mathfrak m}\alpha^*\overline y_1)
        \qquad(\alpha\in\mathrm{GL}_2(\Z/(2D_0))),
\end{equation}
where \(F\) is the smoothing factor of that equation and the
Tate transport is understood. All these inputs span by the
spanning theorem upstairs or \cite[Theorem 13.6]{Ka}.
This proves independence for fixed \(s,H\), and the auxiliary
line if used. Smoothing choices are immaterial by comparison
with the operator upstairs.

\subsection{Leading eigenvalues through a nilpotent quotient}

\begin{lemma}\label{lem:leadingcoinv}
Let \(P\) be a finite \(2\)-group and \(L_*\) a \(d_*\)-dimensional
representation over a field \(K\) of characteristic two.
Let \(A_*\) commute with \(P\) on
\(L_*\otimes_K K[t]/t^q\), \(q>h d_*|P|\), \(h\ge0\).
Suppose its characteristic polynomial splits there as
\(\prod_{\alpha}(Z-\alpha)\), with all \(\alpha\in(t^h)\).
For the induced operator \(B_*\) on coinvariants of dimension
\(d_1\), the monic polynomial
\[
        [t^{h d_1}]\det(t^h Z-B_*)
\]
has root set exactly \(\{[t^h]\alpha\}_\alpha\). The lower
coefficients in \(t\) vanish. For \(h=0\) one can take \(q=1\).
\end{lemma}

\begin{proof}
For a monic characteristic polynomial of degree \(d\), substitute
\(t^h Z\) and take the least \(t\)-degree with nonzero
coefficient in \(K[Z]\). It is at most \(hd\) if \(q>hd\).
Call the polynomial normalized for this calculation when the
degree is \(hd\), and take the coefficient at that degree.
The original polynomial is normalized with coefficient
\(\prod_\alpha (Z-[t^h]\alpha)\). In any monic factorization
of a normalized polynomial with \(q>hd\) every factor is
normalized and the leading polynomials multiply. Indeed the
sum of the least degrees is at most \(hd\), and the product
of their leading coefficients cannot vanish since \(K[Z]\)
is a domain.

Filter \(L_*\) by the powers of the augmentation ideal \(I_P\).
All the filtrations are over the field before extending in \(t\),
so their characteristic polynomials multiply. Every graded
piece is a quotient of at most \(|P|\) copies of the degree-zero
piece as a space with operator after extension. In fact the
surjection is induced by multiplication by a basis of
\(I_P^j/I_P^{j+1}\), and commutation gives equivariance.
The kernel of the surjection is free after extension as it too
comes from a map over \(K\). The bound on \(q\) therefore
permits the same monic factor argument on these copies.
Each graded leading polynomial has all its roots among the
degree-zero roots. Their product is the full leading polynomial,
of which the degree-zero one is itself a factor. The result
follows, including the empty case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fixed}]
Take the auxiliary depth so the bound of
Lemma~\ref{lem:leadingcoinv} holds for both spaces. At this
depth Proposition~\ref{prop:directions} supplies the required
line if \(h>0\). By Section~\ref{sec:evaluation} the characteristic
polynomial on each space has the indicated linear factors with
\(\alpha=\overline a_{g,b,H}\) on the line, with both signs
and multiplicities. The orders are at least \(h\), and
\begin{equation}\label{eq:shift}
     [t^h]\overline a_{g,b,H}
           = u_{g,b}\,C\,\overline U_{g,b},
     \qquad u_{g,b}\in R^\times,\quad C\in K^\times
\end{equation}
with the same \(C\) for both levels. The proof of
Theorem~\ref{th:transfer} uses only the residual system,
the common support and the chosen \(s,H\) and line for this
comparison. In particular \(C\) is the degree-\(h\) relative
determinant divided by the constant evaluation denominator,
up to an \(R\)-unit. Use the identity of the two operators
\(A_1\) and Lemma~\ref{lem:leadingcoinv}. The two sets of
leading eigenvalues agree. Taking \(X\)-orders and subtracting
\(\ord_X C\) proves the claimed independence, even for zero
eigenvalues. The inclusion for \(f\) follows by choosing \(n\)
large in Theorem~\ref{th:transfer}.
\end{proof}

\subsection{A single coefficient at the lower full level}
\label{sec:finitetest}

Use \(n=2\) and the auxiliary choices of the proof, dropping
\(t\) if \(h=0\). The coefficients \(b_l\) of an auxiliary
line, when needed, may be chosen in \(k[X]\), since the
invertibility condition over \(K\) is open and polynomials
are dense in \(R\). Set
\[
 d=\dim_k W_1,\quad r_*=\ord_X C,\quad
 D_s=\det(1-s_M\mid W_1\otimes R),\quad d_s=\ord_X D_s ,
\]
where \(s_M\) uses the inverse principal variable. It is
understood that the determinant is nonzero by the infinite
principal image, even if some residual eigenvalue is \(1\).
For \(d=0\) the unit test is automatic. Choose \(w\ge3\)
large and both smoothing integers congruent to \(1\) at all
odd levels, including the auxiliary primes, with
\(v_2(u-1)=v_2(v-1)=w\). This is possible by the Chinese
remainder theorem, including the prime-to-6 and other fixed
coprimality requirements. Take \(w\) large enough for all
needed level congruences at 2. Then
\[
        \ord_X\overline F=2^{w-1}=:a_F .
\]
Indeed each principal exponent relative to \(\gamma\) has
valuation \(w-2\) by the logarithm. In characteristic two each
factor thus has order \(2^{w-2}\). The auxiliary group elements
in this smoothing are trivial.

In \(K[t]/t^q\) define a matrix and an index
\[
       B=\overline F D_s A_1,\qquad j_0=d(a_F+d_s+r_*).
\]
Increase \(w\) to make the parenthesis nonnegative if necessary.
In a fixed \(k\)-basis of \(W_1\) the entries of \(B\) belong
to \(R[t]/t^q\). More explicitly on the input of
\eqref{eq:downpath} the column is
\begin{equation}\label{eq:finitecolumn}
   \operatorname{adj}(1-(csc)_M)\, y(csc)
               -\operatorname{adj}(1-s_M)\, y(s),
\end{equation}
where \(y\) represents \(e_{\mathfrak m}\alpha^*\overline y_1\)
after the line substitution. For the case \(h=0\) use \(q=1\)
in these formulas.

\begin{theorem}\label{th:finitetest}
For the specified residual system, the coefficient
\begin{equation}\label{eq:finitetest}
                       [X^{j_0}t^{hd}]\det B
\end{equation}
is nonzero if and only if every \(U_{g,b}\) for
\(g\in\mathscr G_2,\ b=0,1\) is a unit. All coefficients of
\([t^{hd}]\det B\) in lower \(X\)-degrees vanish. Evaluation of
\eqref{eq:finitetest} from the residual weight-two class requires
only the cyclotomic layer \(\Q(\mu_{2^{m+2}})\) for
\(2^m>j_0\), with the indicated auxiliary quotient retained.
The simultaneous tests over \(D_0,\mathfrak m\) are equivalent
to the signed main conjecture in all weights. Restricting to
systems with a filtration by characters gives the equivalence
in that residual case alone.
\end{theorem}

\begin{proof}
For the integral formula, \(s_M,(csc)_M\) are conjugate and
independent of \(t\), by the lift of \(s\) and evenness of \(H\).
Normalizing a cocycle gives
\[
 E_s(y)=(1-(csc)_M)^{-1}y(csc)-(1-s_M)^{-1}y(s).
\]
Thus one determinant clears both denominators, giving
\eqref{eq:finitecolumn}. The column kills every coboundary
by the adjugate identities already over the integral ring.
It is computed on the integral system of \eqref{eq:path2}
before dividing by smoothing. Therefore the entries through
degree \(j_0\) use only this system modulo \(X^{2^m}\).
The quotient of \(R\) by \(X^{2^m}\) is exactly the ring of
the cyclic quotient of \(\Gamma\) of order \(2^m\), by
\((1+X)^{2^m}=1+X^{2^m}\). Finite Shapiro over \(\Q(i)\)
gives the stated cyclotomic layer. The class obtained by
projection of the trace limit is its class at that layer
by trace compatibility. Representatives of this finite class
suffice because the adjugate expression kills boundaries
before any localization. This bounds the required cyclotomic
precision of the input class. It does not bound the work to
determine the residual cohomological parameters.

By Lemma~\ref{lem:leadingcoinv} the constant coefficient in
\(Z\) of the leading polynomial for \(A_1\) is the product
up to sign of \(d\) roots from \eqref{eq:shift}, with their
new multiplicities, and every distinct root still occurs.
Its \(X\)-order is at least \(d r_*\), with equality exactly
when all the reduced coordinates have order zero. This is
precisely the order of \([t^{hd}]\det A_1\), interpreted as
infinite when it vanishes. The two clearing factors give
\eqref{eq:finitetest} and the lower vanishings. Apply
Theorem~\ref{th:fixed} for the implication to all forms, and
use that all test forms themselves are supercuspidal at 2
with the given residual semisimplification for the converse.
\end{proof}

\subsection{Evaluating the shift for a reducible system}

Let \(\phi,\psi\) be the two residual characters with repetitions.
They are the same on both sign branches. For any residual
character \(\tau\) put \(M_\tau=k(\tau)\otimes R(\Psi^{-1})\),
\[
   \lambda_\tau^+=\operatorname{length}_R H^2(C^+(M_\tau)).
\]
This is finite by Lemma~\ref{lem:mu}. Here \(h=0\). One obtains
the explicit shift
\begin{equation}\label{eq:charshift}
    r_*=\lambda_\phi^++\lambda_\psi^+
                          -{\bf1}_{\phi=1}-{\bf1}_{\psi=1}.
\end{equation}

\begin{proof}
For \(\tau\), the rank-one relative \(H^1\) contains the
real coboundary lattice \(M_\tau\), since \(\tau(c)=1\)
and there are no global invariants. The quotient is the
kernel of real restriction on global \(H^1\). It is torsion
since the relative \(H^1\) has rank one and is free by its
two-term model. Conversely all the torsion restricts to zero,
since \(H^1(\R,M_\tau)=M_\tau\) is free. This torsion is
\[
             \big(M_\tau\otimes_R(K/R)\big)^G
\]
by the coefficient sequence and the vanishing of invariants
over \(K\). Indeed continuous \(K\)-cochains are obtained
by inverting \(X\) by compactness, and maps to the discrete
quotient have finite image and continuous lifts. A nontrivial
\(\tau\) gives an element acting with unit difference. For
the trivial character the invariants are exactly
\(X^{-1}R/R\), by surjectivity of \(\Psi\). Thus the
coboundary lattice has index of length \({\bf1}_{\tau=1}\).
On this lattice the evaluation acts by \(s_M-1\) up to sign.
The relative determinant basis contributes the additional
length \(\lambda_\tau^+\) by Smith form. Subtracting the
denominator order in \eqref{eq:test} gives
\(\lambda_\tau^+-{\bf1}_{\tau=1}\). Add the two contributions
by the evaluation-fibre comparison in
Section~\ref{sec:evaluation}. This proves \eqref{eq:charshift}
also for nonsplit extensions.
\end{proof}

One can compute both lengths by finite cohomology. For
\(N_j=M_\tau/X^jM_\tau\), top-degree base change and the
Euler rank give
\[
 \dim_k\big(H^2(C^+(M_\tau))/X^j\big)
    =\dim_k\{x\in Z^1(G,N_j):x(c)=0\}-j .
\]
The right side uses actual cocycles. To see that they factor through a
finite group, pass to the field of the coefficient action and
then to its maximal abelian extension of exponent two unramified
outside the places over \(S\). It is Galois over \(\Q\) and
finite by class field theory, since the local square-class
groups and the ideal class group are finite. Indeed restriction
to the kernel of the action is an additive homomorphism of
exponent two. Consecutive dimensions stabilize precisely when
the full length is reached, by the elementary divisors over
\(R\). This establishes a terminating computation of the shift
without ever projecting a residual sign. The unit test itself
uses the class column \eqref{eq:finitecolumn} in addition to
these lengths.

\section{Integral specialization with the real condition}\label{sec:integral}

From now on \(p=2\). In the specialization and analytic sections
\(E\) denotes a characteristic-zero coefficient field and \(R\)
a power series ring over it. The letter \(A\) here denotes a
discrete quotient, and in the abelian variety calculation it will
denote the variety. We first prove a statement with no main
conjecture input. We keep a variable multiplier outside the
determinant until after the rank-zero calculation.

\subsection{Lattices and the finite quotient}

Let \(E/\Qp\) be finite with integers \(\cO\), uniformizer \(\varpi\)
and \(v(\varpi)=1\). Put \(v(0)=+\infty\). Write
\(\mathfrak f(M)=(\varpi^{\lambda(M)})\) for the initial Fitting ideal
of a finite \(\cO\)-module, where \(\lambda\) denotes length. We write
\(M_{\rm fr}\) for the quotient by torsion of a finitely generated
module. For a discrete torsion module \(M\) put
\(M^*=\operatorname{Hom}_{\cO}(M,E/\cO)\).
Thus dualizing a finite module preserves its length. Use
\[
 T^\dagger=\operatorname{Hom}_{\cO}(T,\cO(1)),\qquad
 V=T[1/p],\quad A=V/T,\quad A^\dagger=V^\dagger/T^\dagger .
\]
Here \(T\) is a free rank-two \(\cO\)-lattice with continuous
\(G_{\Q,S}\)-action. The finite set \(S\) contains \(p,\infty\)
and all ramified primes. Write \(S_0\) for its finite part.
Throughout this section assume
\begin{enumerate}
\item \(\operatorname{rank}T^-=1\) and \(H^0(\Q_q,V)=H^0(\Q_q,V^\dagger)=0\)
      at every finite \(q\).
\item At \(p\) the rational finite conditions on \(V,V^\dagger\)
      are mutually annihilating lines for local Tate duality.
      At \(q\ne p\) the rational local complexes are acyclic
      by the first assumption, duality and the local Euler formula.
\end{enumerate}
On compact lattices use the inverse images of the rational conditions,
and on discrete quotients use their images. Write \(\mathcal S(M)\)
for the kernel of localization from \(H^1(G_{\Q,S},M)\) to the
sum of the local quotients over \(S\). At the real place use the entire compact
\(H^1\) and zero on the discrete quotient, as prescribed by
propagation from rational cohomology. Outside \(S\) the unramified
condition on the discrete module is zero. Indeed Frobenius minus one
is invertible rationally and surjective on the divisible quotient
there.

Define
\begin{equation}\label{eq:sha}
 \mathfrak X(T^\dagger)=
 \mathcal S(A^\dagger)/\mathcal S(A^\dagger)_{\rm div}.
\end{equation}
This group is finite. More precisely, writing
\(\mathscr B=\mathcal S(A^\dagger)^*\), one has
\begin{equation}\label{eq:divdual}
 \mathscr B_{\rm tors}=\mathfrak X(T^\dagger)^*,\qquad
 \mathscr B_{\rm fr}=
 \operatorname{Hom}_{\cO}(\mathcal S(T^\dagger)_{\rm fr},\cO).
\end{equation}
To see this, take \(W=H^1(G_{\Q,S},V^\dagger)\) with lattice \(L\)
the image of integral cohomology. Let \(u\) be localization into the
rational singular quotient at \(p\), and \(L_p\) the image there
of local integral cohomology. The image of \(W/L\) in the discrete
cohomology has finite cokernel, contained in the torsion of
\(H^2(G_{\Q,S},T^\dagger)\). Its intersection with the Selmer group
has no further condition at infinity, since rational localization
there is zero. Thus the intersection is \(u^{-1}(L_p)/L\), by the local coefficient sequence. Modulo
\(\ker u/(L\cap\ker u)\) this is
\((u(W)\cap L_p)/u(L)\), a finite group since both lattices span
\(u(W)\). Thus the divisible subgroup is precisely
\(\mathcal S(V^\dagger)/\mathcal S(T^\dagger)_{\rm fr}\), with
the denominator viewed inside rational cohomology. This proves
\eqref{eq:divdual} without assuming finiteness of a motivic group.

\subsection{The row and its Bockstein}

Write \(\chi_{\rm cyc}=\omega\Psi\) for the arithmetic cyclotomic
character, with \(\omega=\eta\) the sign modulo 4. Use
\[
 \Gamma=1+4\Zp,\qquad \gamma=\exp(4),\qquad
 \Lambda=\cO[[\Gamma]],\qquad X=[\gamma]-1,\qquad R=E[[X]] .
\]
Set
\[
 \mathbb T=T\otimes_{\cO}\Lambda(\Psi^{-1}),\qquad
 C=D(\mathbb T),\qquad
 C_p=R\Gamma(\Qp,\mathbb T).
\]
The action on the second factor is multiplication by
\([\Psi(g)]^{-1}\). Assume that over \(\operatorname{Frac}\Lambda\)
the only cohomology of \(C\) is a line in degree one.
Let \(w\) be the generic image of a basis of \(\det_\Lambda^{-1}C\).
We use derived base change. In particular \(R\) is the completion
of \(\Lambda_{(X)}\), flat over \(\Lambda\). The free models in degrees zero through two, and the
integral specialization, are those of
Proposition~\ref{prop:real}. The filled condition gives ordinary
global cohomology after inverting 2.
Over \(R\) the local complex is free of rank two in degree one
up to quasi-isomorphism, by reduction at zero and the local Euler
formula. Denote its cohomology by \(\mathcal H\).

Take a nonzero linear form \(\ell\) on \(H^1(\Qp,V)\) with kernel
the finite line. For a generator \(y_0\) of
\(H^1_f(\Qp,T^\dagger)_{\rm fr}\) define \(d\in E^\times\) by
\begin{equation}\label{eq:scale}
  L_0(z)=\inv_p(z\cup y_0)=d\,\ell(z).
\end{equation}
In particular \(L_0\) identifies
\(J_*=H^1(\Qp,T)/H^1_f(\Qp,T)\) with \(\cO\).
Indeed integral local duality makes the free quotients unimodular
and the finite lattices are saturated. For clarity, the duality
used throughout is \(\cO\)-linear. A generator of the inverse different
followed by field trace identifies \(E/\cO\) with the
\(\Zp\)-dual of \(\cO\), as an \(\cO\)-module. Hence the finite
Tate and Poitou--Tate pairings give perfect pairings with the
indicated \(\cO\)-duals, by adjunction. Taking limits gives the
compact and discrete versions. On the two compact lattices the
universal coefficient sequence gives perfect duality on free
quotients, since the extra \(\operatorname{Ext}^1\) term is torsion.
This presentation introduces no different in \eqref{eq:scale}.

Let \(J:\mathcal H\to R\) be any \(R\)-linear lift of \(\ell\).
Use the fibre, meaning the cone shifted by \(-1\),
\[
 \mathcal P_J=\operatorname{Fib}
       \big(C\otimes_\Lambda R\xrightarrow{J\circ\loc_p}R[-1]\big).
\]
The two cohomology groups of its special fibre in degrees one and
two are \(\mathcal S(V)\) and \(\mathcal S(V^\dagger)^\vee\),
where \({}^\vee\) denotes \(E\)-linear dual. The identification in
degree two is the one from compact support proved below.
The connecting map for reduction modulo \(X^2\), identifying
\(X R/X^2R\) with \(E\) by \(X\mapsto1\), gives a pairing
\[
 \beta_J:\mathcal S(V^\dagger)\times\mathcal S(V)\longrightarrow E.
\]
Its determinant uses bases of the two integral Selmer lattices
modulo torsion. The determinant of the empty matrix is one.

\begin{theorem}[Integral coefficient]\label{th:integral}
The two Selmer ranks agree. Write \(r\) for their common value.
Then \(B_J=J(\loc_p w)\) is regular and belongs to \(X^r R\). One has
the equality of \(\cO\)-submodules of \(E\)
\begin{equation}\label{eq:integral}
 ([X^r]B_J)\cO =
 \frac{\det\beta_J}{d}\,
 \frac{\mathfrak f(\mathfrak X(T^\dagger))
       \displaystyle\prod_{q\in S_0}\mathfrak f(H^0(\Q_q,A^\dagger))}
      {\mathfrak f(H^0(\Q,A))\,\mathfrak f(H^0(\Q,A^\dagger))}.
\end{equation}
This includes the case of two zero modules. In a free model over
\(R\) after splitting degree zero the coordinates of \(w\) lie in
\(X^{\max(0,r-1)}R\). In particular this bound holds for \(\loc_p w\)
in \(\mathcal H\).
\end{theorem}

\begin{proof}
Put \(C_*=C\otimes_\Lambda^{\mathbf L}\cO\) at \(X=0\) and set
\[
 K_{\rm loc}=\bigoplus_{q\in S_0}R\Gamma(\Q_q,T),\qquad
 K_f=\bigoplus_{q\in S_0}H^1_f(\Q_q,T)[-1],\qquad
 K_s=\operatorname{Cone}(K_f\to K_{\rm loc}).
\]
The map is defined by truncation since local integral \(H^0\)
vanishes. The only cohomology of \(K_s\) is \(J_*\) in degree one
and \(D=\bigoplus_{q\in S_0}H^2(\Q_q,T)\) in degree two.
The module \(D\) is finite, of length
\(\sum_{q\in S_0}\tau_q^\dagger\), where
\[
 \tau_q^\dagger=\lambda H^0(\Q_q,A^\dagger),\qquad
 \tau^\dagger=\lambda H^0(\Q,A^\dagger),\qquad
 \tau=\lambda H^0(\Q,A).
\]
Indeed the invariants are finite by rational vanishing and the
coefficient sequence, and local duality computes the length.
Choose a retraction \(K_s\to J_*[-1]\) of the truncation inclusion.
It exists since \(\operatorname{Ext}^2_{\cO}(D,J_*)=0\) and is
unique rationally.

Let \(C_f,C_0\) be the fibres of the resulting maps from \(C_*\)
to \(K_s,J_*[-1]\), respectively. The compact support triangle
\[
 R\Gamma_c(G_{\Q,S},T)\longrightarrow C_f
              \longrightarrow K_f\oplus F_\infty(T)\longrightarrow
\]
and Poitou--Tate duality give \(H^2(C_f)=\mathscr B\) and
\(H^3(C_f)=H^0(\Q,A^\dagger)^*\).
In fact the map from \(H^1(K_f\oplus F_\infty(T))\) to compactly supported \(H^2\)
is dual to localization against those finite subgroups. Their
annihilators are exactly the propagated discrete conditions.
At a finite place, the image of the rational dual
finite space annihilates the compact finite lattice. The full
annihilator is the dual of the free singular quotient, so is
divisible. The rational pairing shows that the included divisible
subgroup has the same corank, proving equality. At infinity
\(H^1(F_\infty(T))=T^-/(c_\infty-1)T=H^1(\R,T)\), with
\(c_\infty\) denoting complex conjugation. Its annihilator
is zero by real Tate duality in degree one. There is no further
term from a degree-zero real quotient. Indeed the filling maps
isomorphically on ordinary real \(H^0\), and the displayed compact
triangle computes degrees two and three using only the image of
\(H^1\) of the filling. Use the compact convention and trace
of Proposition~\ref{prop:real}, applying duality at finite
precision and passing to limits. The inverse systems
of finite cohomology groups satisfy the Mittag--Leffler condition.

Now \(H^1(C_0)=\mathcal S(T)\), \(H^3(C_0)=0\), and the triangle
\(C_f\to C_0\to D[-2]\to\) gives, with \(N=H^2(C_0)\),
\begin{equation}\label{eq:N}
 0\longrightarrow\mathscr B\longrightarrow N\longrightarrow D
   \longrightarrow H^0(\Q,A^\dagger)^*\longrightarrow0.
\end{equation}
This proves the rational identifications used for \(\beta_J\),
since the central row is an isomorphism on the singular quotient.
In particular a compact support representative for a degree-two
class evaluates by the compact cup product. If
\(i=\lambda(N_{\rm fr}/\mathscr B_{\rm fr})\), then
\begin{equation}\label{eq:index}
 \lambda(N_{\rm tors})+i
 =\lambda(\mathfrak X(T^\dagger))
       +\sum_{q\in S_0}\tau_q^\dagger-\tau^\dagger .
\end{equation}
Here the map on free parts is injective because the full map is
injective. Its index must be retained even after rationalization.

Use a free model for \(C\)
\[
 \Lambda^a\xrightarrow{D_0(X)}
 \Lambda^{a+n+1}\xrightarrow{A_0(X)}\Lambda^n .
\]
Constant integral changes of basis put \(D_0(0)\) in Smith form
with \(a\) nonzero pivots, by vanishing of \(H^0(\Q,T)\).
For its top square block \(D_*(X)\) one has
\begin{equation}\label{eq:degreezero}
 v(\det D_*(0))=\tau .
\end{equation}
Indeed the torsion in the cokernel of \(D_0(0)\) is precisely
the torsion in \(H^1(C_*)\), since the next target is free.
This torsion is \(H^0(\Q,A)\) by the coefficient sequence.
Split the degree-zero block over \(R\), using the last \(n+1\)
vectors as complement. Integrality of this splitting over
\(\Lambda\) is unnecessary.

Append to the remaining \(n\) rows the local row \(dJ\circ\loc_p\),
in the coordinate \(L_0\) at zero. Denote the square matrix by
\(P(X)\). The row can be chosen so that \(P(0)\) is integral
and uses the map defining \(C_0\). Indeed that integral map has a
chain representative since the domain is a bounded free complex.
Both central representatives kill the first \(a\) basis vectors
by the nonzero Smith pivots. On the complement the two maps
are rationally homotopic, so their difference is a combination
of the rows of \(A_0(0)\). Subtract that combination of the
corresponding rows over \(R\). This changes neither the determinant
nor the induced map. Consequently
\[
 \ker P(0)=\mathcal S(T)_{\rm fr},\qquad
 \operatorname{coker}P(0)=N .
\]
In particular the two ranks are equal by \eqref{eq:divdual}
and \eqref{eq:N}. Expansion along the last row gives
\begin{equation}\label{eq:minor}
 d B_J=u(X)\frac{\det P(X)}{\det D_*(X)},
       \qquad u(0)\in\cO^\times ,
\end{equation}
where \(u(X)\) comes from the integral choice of basis and signs.
Indeed the degree-zero block contributes its inverse determinant,
and the generic kernel vector of the remaining \(n\) rows has
coordinates their signed maximal minors. Their constant rank
is at most \(n+1-r\). This proves the bound on the coordinates
and regularity, since \(\det D_*(X)\) is a unit in \(R\).

Finally put \(P(0)\) in Smith form over \(\cO\). Its \(r\) zero
rows force order at least \(r\). Degree \(r\) uses all the
nonzero pivots and the determinant of \(P'(0)\) from the kernel
to the free cokernel. This map is the Bockstein, since a constant
lift of a kernel vector has differential \(XP'(0)\) on that vector
modulo \(X^2\). Scaling the target row by \(d\) transports the
fibre and its compact support identification together.
Expressing the Bockstein in \(N_{\rm fr}\) instead of the dual
Selmer lattice \(\mathscr B_{\rm fr}\) multiplies its determinant
by a scalar of valuation \(i\). Thus
\[
 v([X^r]B_J)=v(\det\beta_J)+\lambda(N_{\rm tors})+i-\tau-v(d).
\]
Apply \eqref{eq:index}. The determinant calculation also holds
when the derivative is singular.
\end{proof}

\begin{corollary}\label{cor:many}
Suppose instead that \(T\) has rank \(2g\), negative rank \(g\),
and both rational finite conditions at 2 have dimension \(g\)
and are mutual annihilators. Keep the other local hypotheses and
assume generic global concentration of \(C\) in degree one of rank
\(g\). Take \(g\) rows \(J\) lifting an isomorphism \(\ell\)
from the rational singular space onto \(E^g\).
Let \(d\) be the determinant of the transformation from \(\ell\)
to the rows obtained by pairing with an integral basis of the
dual finite lattice modulo torsion. Then \eqref{eq:integral} holds
with \(B_J=(\bigwedge^g J)(\loc_p w)\) and the Bockstein of the
fibre with these \(g\) outputs.
\end{corollary}

\begin{proof}
The lattice \(J_*\) is free of rank \(g\) by local duality and
saturation. The retraction and the compact calculation
\eqref{eq:N}--\eqref{eq:index} use only this freeness, the
annihilators, and local and global duality. Use free ranks
\(a,a+n+g,n\). The \(a\) pivots are unchanged. Append the \(g\)
rows in integral singular coordinates to the \(n\) rows, adjusting
each by the homotopy at zero as in the proof. Expansion along the
last \(g\) rows gives \eqref{eq:minor} by the complementary-minor
formula for the inverse determinant. The kernel and cokernel at
zero are the same Selmer modules as before, with a square matrix
of size \(n+g\). Smith reduction gives the identical derivative
and free-index formula, including the convention of the empty
determinant. In particular this computes the value itself in
rank zero.
\end{proof}

\section{Weight two from a numerical rank-zero formula}\label{sec:two}

We first compute a defect without assuming its vanishing. This
will isolate the exact strength of the external special-value
input. We use no result on a 2-adic leading term in this argument.

\subsection{The whole orbit and its period}

Let \(A/\Q\) be the modular abelian variety of a weight-two
newform supercuspidal at 2, of dimension \(g\). One may also use
a variety isogenous over \(\Q\) to a product of such varieties.
Use its actual lattices, and extend coefficients to a common
splitting field. The rational newform decomposition is
\[
 H^1(A)=\bigoplus_{i=1}^g V_1(f_i^*),\qquad
 T_A=T_2 A^\vee\otimes\cO,\qquad
 T_A[1/2]=\bigoplus_i V_i,\quad V_i=V_1(f_i^*)(1).
\]
It uses every embedding with its multiplicity. Indeed pullback
identifies the holomorphic summands with the lines of the
conjugate newforms and Hodge decomposition gives the first
cohomology. Rational Hecke correspondences give the same
decomposition and the newform quotients in every realization.
The comparison for the Tate module here is the integral identity
\(T_2 A^\vee=H^1_{\rm et}(A_{\overline\Q},\Z_2)(1)\).
The product of the \(L(f_i,s)\) is \(L(A,s)\).

Use a basis \(\omega_1,\ldots,\omega_g\) of invariant differentials
generating the N\'eron lattice over \(\Z\), and an integral basis
\(\delta_1,\ldots,\delta_g\) of \(H_1(A(\C),\Z)^+\). Let \(e_j\)
be the basis of the rational plus cohomology dual to these cycles.
Put
\[
 \mathcal P=\left(\int_{\delta_j}\omega_k\right)_{j,k},\qquad
 \Omega_A^0=|\det\mathcal P|,\quad
 c_\infty(A)=\#\pi_0(A(\R)),\qquad
 \Omega_A=c_\infty(A)\Omega_A^0.
\]
The fixed Lie algebra modulo the fixed homology periods gives
\(A(\R)^0\), explaining both periods. The span of the \(e_j\)
over \(\cO\), after the Tate transport, is \(e^-T_A\).
In fact evaluation on the fixed homology lattice is surjective
from all integral cohomology because that lattice is saturated,
and projection onto the rational plus part does not change
this evaluation.

\begin{lemma}\label{lem:cinf}
One has \(\mathfrak d_\infty(T_A)=c_\infty(A)\cO\).
\end{lemma}

\begin{proof}
Write \(P=H_1(A(\C),\Z)\). The real sequence for the complex
uniformization identifies the component group with
\(H^1(\langle c\rangle,P)=P^-/(1-c)P\), since the real vector
space of the uniformization has vanishing higher cohomology.
Both rational eigenspaces of \(P\) have rank \(g\). If
\(I=[P:P^++P^-]\), the image \((1-c)P\) contains \(2P^-\)
with index over \(2P^-\) equal to \(I\), by taking the kernel
of \(1-c\). Hence the component order is \(2^g/I\).
The dual lattice has the same index \(I\) between the lattice
and the sum of its two sign lattices. Indeed restriction to
\(P^+\oplus P^-\) embeds \(P^*\) with index \(I\) in
\((P^+)^*\oplus(P^-)^*\). The restrictions of the individual
sign sublattices have index \(I\) in their respective factors
because they are exactly the functionals integral on the projected
lattices \((1\pm c)P/2\), which contain \(P^\pm\) with index
\(I\). This proves the dual index assertion. Exchanging signs
by the Tate twist leaves that index unchanged. Apply the same
calculation of \(2^g/I\) to \(T_A\) over \(\Z_2\), then extend
coefficients.
\end{proof}

Put \(T_i=T_A\cap V_i\), \(T_\oplus=\bigoplus_i T_i\).
Choose algebraic generators \(b_i\) of the actual plus lattices
before the Tate twist, and algebraic differential vectors
\(\alpha_i\) in the respective Hodge lines. A generator may
be chosen algebraic by scaling an algebraic basis to the
required valuation. Let \(M_B,M_D\) have these columns in
the bases \(e,\omega\), respectively. The signed periods \(P_i\)
are defined by \(\operatorname{per}(\alpha_i)^+=P_i b_i\), so
\begin{align}
  \mathcal P M_D&=M_B\operatorname{diag}(P_i),\nonumber\\
  (\det M_B)\cO &=
      \mathfrak f(T_A^-/T_\oplus^-)
                \,2^g/c_\infty(A).\label{eq:MB}
\end{align}
The first identity uses integration of differentials as the period
in weight two \cite[\S\S4.10,9.2--9.4]{Ka}. The second follows
from Proposition~\ref{prop:indexreal} and Lemma~\ref{lem:cinf}.
In particular the dual basis to the fixed integral cycles is
not automatically a basis of the actual plus lattice.

\subsection{The arithmetic determinant at zero}

Use a common support \(S\) and write \(E_{S,A}=\prod_i E_{f_i,0,S}\).
Let \(w_A\) be the inverse determinant basis for \(D(T_A)\) in
generic cohomology. Choose any \(g\) local rows lifting the dual
exponential at zero in the N\'eron differential basis and write
\(B_A\) for their exterior evaluation on \(w_A\).
Such rows exist by local vanishing in degrees zero and two at
zero for both rational Tate modules, and the finite local Euler
formula. We write \(\sim_2\) for equality up to a unit in the
indicated coefficient integers and \([\,\cdot\,]_2\) for a fixed
embedding of algebraic values. In particular the following
calculation concerns fractional ideals.

\begin{proposition}\label{prop:defect}
Suppose \(L(A,1)\ne0\). The rational \(2\)-adic Selmer groups of
\(A,A^\vee\) then have rank zero, their \(2\)-primary Tate--Shafarevich
groups are finite, and
\begin{equation}\label{eq:defect}
 \left[\frac{L(A,1)}{\Omega_A}\right]_2
 \ \sim_2\
 \left(\prod_i U_{f_i,0}(0)\right)
   \frac{\#\Sha(A/\Q)[2^\infty]\prod_{q<\infty} c_q(A)}
        {\#A(\Q)_{\rm tors}\,\#A^\vee(\Q)_{\rm tors}} .
\end{equation}
This identity uses integral divisibility only.
\end{proposition}

\begin{proof}
Write \(z_i^{(2)}\) for the Kato class with only the Euler factor
at 2 omitted on the actual input \(b_i\), transported with twist
one and trivial sign. Its constant dual exponential in the
\(\alpha_i\) coordinate is
\([L(f_i,1)/P_i]_2\) by \cite[Theorem 12.5(1)]{Ka}. Thus the
ratio on the left in \eqref{eq:defect} is algebraic, by the first
identity in \eqref{eq:MB}. On exterior products, using
\eqref{eq:U} and Proposition~\ref{prop:indexreal}, we obtain
\[
 \bigwedge_i z_i^{(2)}
    =u(X)\,\frac{2^g I_-\,\prod_i U_{f_i,0}(X)}
                    {E_{S,A}(X)}\,w_A,\qquad
      I_-\cO=\mathfrak f(T_A^-/T_\oplus^-),\quad
      u(X)\in\Lambda^\times .
\]
Every deleted factor is nonzero at zero by the local weights.
Integral divisibility gives \(\prod_i U_{f_i,0}(X)\in\Lambda\).
Rational evaluation at zero here is the evaluation in
\(E[[X]]\) of regular cohomology and determinant coordinates.
It agrees with cohomological specialization of the Kato classes
by the local base change. In the differential basis, the left
evaluation is
\(\det M_D\prod_i[L(f_i,1)/P_i]_2\), which up to sign is
\(\det M_B [L(A,1)/\Omega_A^0]_2\).
Cancelling \eqref{eq:MB} gives
\begin{equation}\label{eq:rankdef}
 \left[\frac{L(A,1)}{\Omega_A}\right]_2
      \ \sim_2\ \left(\prod_i U_{f_i,0}(0)\right)
                                 B_A(0)/E_{S,A}(0).
\end{equation}
No integral splitting of \(T_A\) was made.

The finite conditions of Corollary~\ref{cor:many} are the
rational Kummer spaces by \cite[Example 3.11]{BK} and duality.
Indeed at 2 they are the exponential images of the tangent spaces,
since the crystalline modules vanish. At odd primes the rational
local groups vanish by local torsion finiteness, duality and the
Euler formula. At infinity Kummer on the discrete side gives
\(A(\R)\otimes\Q_2/\Z_2=0\). On the compact side it is the full
\(H^1\). Equivalently \(T_2 H^1(\R,A)=0\), since the latter
cohomology is killed by two. At a finite place the integral
compact Kummer group is the inverse image of the rational one
because its quotient is a Tate module, hence torsion free. On the discrete
side the image gives the discrete Kummer group. At good odd places
outside \(S\) this is zero and equals the unramified condition.
Thus the usual global Kummer sequences apply to these Selmer
groups. The same assertions hold for the dual variety.
By \eqref{eq:rankdef} the constant \(B_A(0)\) is nonzero,
so Corollary~\ref{cor:many} gives Selmer rank zero. The compact
and discrete descriptions, including \eqref{eq:divdual}, imply
the claimed finiteness and identify the finite discrete quotient
for \(T_A^\dagger\) with \(\Sha(A/\Q)[2^\infty]\) after extension
of coefficients.

For precision, measure valuations by \(v_2(2)=1\), including on
\(E\). Let \(l\) be the valuation of the determinant of
\(\log_A A(\Q_2)\) in Lie coordinates dual to the differentials.
By exponential adjunction the pairing with a basis of the dual
finite lattice amounts to pairing the dual exponential with a
basis of this logarithm lattice. Hence the factor \(d\) of
Corollary~\ref{cor:many} has valuation \(l\).
Putting \(\tau_q=v_2(\#A(\Q_q)[2^\infty])\), the specialization
formula gives
\[
 v_2(B_A(0))=
 v_2\left(\frac{\#\Sha(A/\Q)[2^\infty]}
  {\#A(\Q)_{\rm tors}\,\#A^\vee(\Q)_{\rm tors}}\right)
                    +\sum_{q\in S_0}\tau_q-l .
\]
At an odd prime \(q\) the formal kernel is pro-\(q\), and the
identity component of the special fibre has
\(q^g L_q(A,1)^{-1}\) points by the local factor formula on the
abelian, toric and unipotent parts. Thus
\(\tau_q=v_2(c_q(A)L_q(A,1)^{-1})\).
At 2 the local factor is one, so there are \(2^g\) points
of the connected special fibre and each residue tube has
N\'eron volume \(2^{-g}\). The total volume is \(c_2(A)\).
On a sufficiently deep formal neighbourhood, with parameters
in \(2^j\Z_2^g\), \(j\ge2\) sufficiently large, the logarithm
is an analytic isomorphism with the same additive lattice,
preserving these volumes by invariant differentials. The
logarithm on the whole group has kernel exactly its torsion,
and the image has volume \(2^{-l}\). Counting translates gives
\(\tau_2-l=v_2(c_2(A))\). This argument makes no logarithm
isomorphism assumption at depth one. Dividing by \(E_{S,A}(0)\)
cancels the odd local Euler factors and proves \eqref{eq:defect}.
\end{proof}

\subsection{Precisely the numerical input needed}\label{sec:num}

We use the following input, denoted by \(\mathrm{N}_0\).
For each weight-two modular orbit considered above with
\(L(A,1)\ne0\), the left side of \eqref{eq:defect} generates
the ideal of its arithmetic fraction, without the factors \(U\).
It suffices to have the upper bound on its valuation, since the
opposite bound follows from Proposition~\ref{prop:defect}.
This is the rank-zero, two-primary part of the \emph{complex}
numerical formula of \cite[Theorem 1.1, (1.1)]{Num}. To see the
normalization, the ground field is \(\Q\), the invariant top
form is N\'eron at every finite prime, and the integral in that
theorem uses all real components. The free regulator is empty.
See also the computation of \(I(A)\) in \cite[Signed generator
over \(\Q\)]{XV}. We use the statement of \cite{Num} as a
research-preprint input. Its proof is not verified in this paper.
No order assertion or positive-rank numerical formula from that
source is required.

Under \(\mathrm{N}_0\), each \(U_{f_i,0}\) in
Proposition~\ref{prop:defect} is a unit of \(\Lambda\). Indeed
the product of their constant terms is a unit by \eqref{eq:defect},
and each term is integral by Theorem~\ref{th:div}.

\subsection{Ramified twists test both signs}\label{sec:twist}

For weight \(k=2\), let \(\theta\) be a finite character of
\(\Z_2^\times\) with \(\theta(-1)=(-1)^b\), and put
\(g=f\otimes\theta\) for the primitive twist. It is again
supercuspidal at 2. Set \(\Delta=\{\pm1\}\). After extending
coefficients define the integral automorphism
\[
       \mathcal T_\theta([u])=\theta(u)^{-1}[u]\qquad (u\in\Gamma).
\]
Indeed \(X\) goes to \(\theta(\gamma)^{-1}(1+X)-1\) with
constant term in the maximal ideal, and the inverse uses the
reciprocal multiplier.

\begin{lemma}\label{lem:twotwist}
In weight two the coordinates satisfy
\begin{equation}\label{eq:twist}
    U_{g,0}\Lambda=\mathcal T_\theta(U_{f,b})\Lambda .
\end{equation}
\end{lemma}

\begin{proof}
For the trivial character this is immediate. Suppose the conductor
is \(m=2^d>1\).

\smallskip
\noindent\emph{A correspondence at the ramified prime.}
We use a marked-point correspondence and keep its scalar in both realizations.
Here the conductor need not be coprime to the old level.
Let \(N,N'\) be the levels of \(f,g\) and take a common multiple
\(M\). The levels are at least \(p^2\). Use \(Y_1(L)=Y(1,L)\)
and the weight coefficient system of \cite[\S\S2.1 and 8.3]{Ka}.
On an elliptic curve with marked point \(P\) of order \(Mm^2\)
put \(P_2=MP\), \(P_1=mP_2\). Fix
\(\xi=e_m(\tau/m,1/m)\) in the uniformization
\(\C/(\Z\tau+\Z)\), where \(e_m\) is the Weil pairing.
Choose \(Q\) in the \(m\)-torsion with \(e_m(Q,P_1)=\xi\).
For \(u\in(\Z/m)^\times\) set
\[
                 C_u=\langle P_1,Q+uP_2\rangle .
\]
Changing \(Q\) adds a multiple of \(P_1\) and does not change
\(C_u\). The second generator has order \(m\) modulo
\(\langle P_1\rangle\), since its \(m\)-multiple is \(uP_1\)
and if a multiple lies in \(\langle P_1\rangle\) its
coefficient of \(Q\) vanishes modulo \(m\). Indeed
\(\langle P\rangle\) meets the \(m\)-torsion in
\(\langle P_1\rangle\) and \(Q,P_1\) form a basis. The same
argument gives \(C_u\cap\langle P\rangle=\langle P_1\rangle\).
Thus \(C_u\) has order \(m^2\). On the quotient mark
\(m(M/N)\) times the image of \(P\), of order \(N\).
This defines a map to \(Y_1(N)\) over \(\Q(\mu_m)\).

Let \(t_u^*\) denote pullback, including the isogeny on the
coefficient system. For \(P=1/(Mm^2)\) the isogeny is \(z\mapsto mz\)
with target parameter \(\tau+u/m\) and marked point \(1/N\).
For geometric conjugation \(\sigma\) with cyclotomic value
\(v\bmod m\), the choice of \(Q\) is replaced by \(vQ\)
modulo \(P_1\), giving
\[
                 {}^\sigma t_u^*=t_{u v^{-1}}^* .
\]
Form \(\Phi\) from \(\sum_u\theta(u)t_u^*\) by restricting to
the \(f^*\) summand, taking trace down to \(Y_1(N')\) along
the usual change of marking, and projecting to \(g^*\).
The projectors are the rational newform projectors after
coefficient extension, using multiplicity one at exact level.
We keep the coefficient field fixed under geometric conjugation.
Thus
\begin{equation}\label{eq:Phi}
      {}^\sigma\Phi=\theta(v)\Phi,\qquad
      \Phi:V_1(f^*)\otimes\theta\xrightarrow{\ \sim\ } V_1(g^*).
\end{equation}
For the isomorphism, on the holomorphic line the pullback is
translation by \(u/m\) times \(m^{k-2}=1\) from the isogeny on
the fibres. Finite Fourier transformation therefore gives a
nonzero multiple of the pullback of \(g^*\). Its coefficients
away from \(p\) are \(\theta^{-1}(n)a_n(f^*)\), and those at
multiples of \(p\) vanish on both sides since the local factors
are one. The trace of a pullback multiplies by the nonzero
degree. Thus \(\Phi\) is nonzero in Betti and \'etale cohomology
by comparison. Absolute irreducibility in characteristic zero
at \(p\) proves the isomorphism. In particular no unit is
asserted for the trace degree, the Gauss sum or \(m^{k-2}=1\).

\smallskip
\noindent\emph{The period and the Kato class.}
Take a primitive source Betti vector \(e\) of sign
\((-1)^b=\theta(-1)\) before Tate transport. Give the
target the image of the twisted lattice. By \eqref{eq:Phi},
\(e'=\Phi_B e\) is primitive of positive sign. For the
period maps one has
\[
       \operatorname{per}_{g^*}\Phi_{\rm dR}
                       =\Phi_B\operatorname{per}_{f^*}
\]
after the chosen complex embedding by comparison for the same
correspondence. In particular the scalar on the Hodge line is
retained together with the scalar on the Betti line.

At cyclotomic level \(p^n\), \(n\ge d\), transport the class
for \(e\) by the first Tate twist, tensor with the character generator and
apply \(\Phi\). These maps commute with the traces at all such
levels, since the character is trivial on the absolute Galois
group of that level. Write \(t_n\) for the local dual exponential
of the class before applying \(\Phi\), in the Hodge line tensored
with the cyclotomic field as in \cite[Theorem 12.5(1)]{Ka}.
The new dual exponential is \(\Phi_{\rm dR}t_n\) by functoriality
over that field. For \(\chi\) trivial on \(\Delta\), conjugation
on the cyclotomic field gives
\[
 \sum_\sigma\chi(\sigma)\sigma(\Phi_{\rm dR}t_n)
       =\Phi_{\rm dR}\sum_\sigma
                     (\chi\theta)(\sigma)\sigma(t_n).
\]
Apply the target signed period map. By the period identity and
Kato's reciprocity at \(j=1\), this gives
\[
     L^{(p)}(f,\chi\theta,1)e'
       =L^{(p)}(g,\chi,1)e' .
\]
The source projection has precisely the sign of \(e\), also for
odd \(\theta\). The target period map on the Hodge line with
this sign is injective. Thus the transported and the target
Kato classes have equal dual exponentials on these characters.
This proves equality in the generic target line. Indeed
degree one over \(\Lambda[1/p]\) is free of rank one by
\cite[Theorem 12.4]{Ka} and support comparison. A nonzero
difference in the trivial component and the target class would
be nonzero multiples of a common generator. Away from the
finitely many zeros of the multipliers, the equality of their
respective character tests to zero and to a nonzero value
would be impossible. Infinitely many nonzero target values
are supplied by \cite[Theorem 13.5(2)]{Ka}. This argument only
evaluates classes before central completion.

The inverse group action transports the principal variable
by \(\mathcal T_\theta\) and makes the target sign trivial.
At \(q\ne2\) the argument in \eqref{eq:support} becomes
\(q^{-1}\theta(q)[\Psi(q)]^{-1}\), the argument for \(g\)
in the polynomial of \(f\). The transported lattice is the chosen
target lattice, and the actual negative summands correspond after
the indicated sign and Tate twists. The factor \(1/2\) occurs
on both sides. In particular the real complex and the filled
determinant bases correspond up to an integral unit. This proves
\eqref{eq:twist} by Proposition~\ref{prop:horizontal}.
\end{proof}

\begin{theorem}[Signed integral main conjecture]\label{th:main}
Assume \(\mathrm{N}_0\) of Section~\ref{sec:num}. For every
cuspidal newform over \(\Q\) of weight at least two supercuspidal
at 2, every stable lattice, both signs, and every allowed support,
\begin{equation}\label{eq:MC}
                \xi_{f,b}\Lambda
                     =\operatorname{im}\det_\Lambda^{-1}D(T_b)
                       \quad\text{in generic degree one}.
\end{equation}
In particular \(U_{f,b}\in\Lambda^\times\). For the Kato image
of the whole lattice the right side is multiplied by
\(\mathfrak d_\infty(T_b)\), and for the image of just the actual
negative lattice it is multiplied by 2.
\end{theorem}

\begin{proof}
First take weight two. For either \(b\) choose a character of
sufficiently large conductor \(2^d\) of the indicated sign.
By \cite[Theorem 13.5(2)]{Ka} the primitive twist has nonzero
central value for every embedding. In detail there are finitely
many conjugates of \(f\), with finitely many exceptional characters
supported at 2 for each, and conjugation preserves the conductor
of \(\theta\). Both signs occur at every sufficiently large
conductor. The local factor at 2 of each twist is one. Thus
the modular abelian variety of this orbit has nonzero central
value. The conclusion of Section~\ref{sec:num} gives unit
\(U_{g,0}\) for the chosen embedding and place. Apply
Lemma~\ref{lem:twotwist}. Finally use
Theorem~\ref{th:transfer} and lattice and support invariance.
This proves \eqref{eq:MC}, with the other normalizations from
Proposition~\ref{prop:indexreal}.
\end{proof}

\section{A derivation from two comparisons of potentials}
\label{sec:volume}

Here is a second route to the numerical input. It replaces the
use of the numerical theorem of \cite{Num} by two statements on
potentials in \cite{SAC}. Both sources are research preprints
from the same series of investigations. The second route uses
less of the analytic continuation theory. It does not give an
independent verification of the theory of synthetic arithmetic
cohomology.

Let \(A/\Q\) be the modular abelian variety of any of the
weight-two orbits of Section~\ref{sec:two}, and suppose
\(L(A,1)\ne0\). We need only a newform quotient of \(J_1(N)\)
for each orbit. By \cite[Corollary 14.3]{Ka} with field \(\Q\)
and character \(1\), both \(A(\Q)\) and its full Selmer group
are finite. The character ideal is zero and the omitted set is
empty in that result. In particular the rank is zero and all
of \(\Sha(A/\Q)\) is finite by Kummer theory. Use
\[
 B_A^{\rm ar}=\Omega_A
     \frac{\#\Sha(A/\Q)\prod_{q<\infty}c_q(A)}
          {\#A(\Q)_{\rm tors}\,\#A^\vee(\Q)_{\rm tors}} .
\]
This includes all finite primes and all real components.

\begin{proposition}\label{prop:potential}
Use the common systems and the two potential comparisons of
\cite[Corollary 11.3 and Theorem 32.4]{SAC} as research inputs.
Then \(\mathrm N_0\) holds for all the required orbits over
\(\Q\). In particular these inputs suffice for
Theorem~\ref{th:main} without invoking a numerical BSD formula
as an additional premise.
\end{proposition}

\begin{proof}
We give the application to make clear that it requires neither
positivity nor a choice of a logarithm of a complex special value.
Use \(z=s-1\) for the complex variable of \cite{SAC}. Denote
the initial puncture set of its system by \(\Sigma\), independent
of our choice of Iwasawa support. Put
\[
 D_{A,\Sigma}(z)=
    \prod_{\substack{q\in\Sigma\\ q<\infty}}L_q(A,1+z)^{-1},
 \qquad
 \mathcal F(z)=D_{A,\Sigma}(z)L(A,1+z).
\]
In this proof \(\mathcal F\) is a complex function.
Each factor in \(D_{A,\Sigma}(0)\) is positive, being the
number of points of the connected special fibre divided by
\(q^{\dim A}\), as in \cite[(6.2)]{SAC}. In particular this
holds at 2. Modularity identifies the complete finite
\(L\)-function with a product of entire newform \(L\)-functions.
Thus \(\mathcal F\) is holomorphic everywhere and is nonzero on
some disk around zero.

Use one common system of \cite[\S\S6.2, 26.2 and 32.2]{SAC}.
In that notation the Bloch extension \(G\) has zero torus
rank, hence is \(A\). Include \(A,G,\mathbf G_m\), the
norm-one torus of \(\Q(i)\), the marks, lifts, duals,
first-projection splitting, inverse and conjugates as stipulated
in Theorem 32.4. Take the auxiliary data of \S26.2 and the same
empty-face pool there. The only abelian entry with nonzero
exponent in the Euler comparison is \(A\), with exponent one.
Form both potentials with these choices at the initial set
\(\Sigma\).

On the connected chart of Definition 1.1 of \cite{SAC},
which contains the nonnegative real ray, \(\mathcal F\)
agrees with the indicated punctured Euler product on a nonempty
open set of absolute convergence. Corollary 11.3 of that paper
gives the identity in local \(L^1\)
\[
             \tfrac12\Phi_{A,\Sigma}=\log|\mathcal F|.
\]
By the last two sentences of Theorem 32.4 there, the disk mean
of \((\Phi_{A,\Sigma}+r\Phi_{+,\Sigma})/2\) on every sufficiently
small disk about zero is the logarithm of the marked volume.
Here \(r=0\), so this is the mean of \(\Phi_{A,\Sigma}/2\)
itself. The volume formula in that theorem is
\(B_A^{\rm ar}D_{A,\Sigma}(0)\), since \(b_\Sigma^0=1\).
In particular its period convention converts the connected
volume to the full one by the component factor in
\cite[Definition 32.2]{SAC}.

On a sufficiently small disk the other side
\(\log|\mathcal F|\) is harmonic. By its mean-value property,
\[
       \log|L(A,1)|+\log D_{A,\Sigma}(0)
           =\log B_A^{\rm ar}+\log D_{A,\Sigma}(0).
\]
The deleted factors have cancelled before taking any finite
valuation. Since \(A\) is over \(\Q\), the Euler coefficients
are real and \(L(A,1)\) is real by continuation. Thus
\(L(A,1)/B_A^{\rm ar}\in\{1,-1\}\). Taking the \(2\)-adic
valuation proves \(\mathrm N_0\). No sign theorem on the real
axis is needed. The same calculation handles each nonvanishing
twist used in Section~\ref{sec:twist}. For a product of such
orbits one may either multiply or apply the same mean calculation,
using additivity of ranks and invariance of finiteness under
isogeny. The unit conclusion now follows from the determinant
comparison, twist test and reduction to weight two, in that order.
\end{proof}

\section{The full tower and the sign group ring}\label{sec:signring}

Return in this section to \(A=\Lambda_{(\varpi)}\), \(R=k[[X]]\)
and \(K=k((X))\). Write \(\Delta=\{\pm1\}\),
\(\mathcal B=\Lambda[\Delta]\), with generator \(\delta=[-1]\).
In the two rational signs, its image consists of pairs
\((z_0,z_1)\in\Lambda^2\) with \(z_0-z_1\in2\Lambda\), as follows
by solving for the coefficients of \(1,\delta\). We give first a
statement about the entire tower over \(\Lambda\), then an integral
congruence and a criterion in the ring with \(\Delta\) retained.

\subsection{The exterior product without sign projection}

Use \(C_i=R\Gamma(G_i,T\otimes\Lambda(\Psi^{-1}))\) and let
\(w_i\) be its generic inverse determinant basis. This complex
is perfect by the compact comparison and local triangles over
\(\Q(i)\), or by Shapiro and the induced real condition below.
Write \(Y=Y_{f,1}\) for the full supported map, viewed on any
lattice rationally.

\begin{theorem}\label{th:fulltower}
For any stable \(T\), the image ideal of \(\bigwedge^2Y\)
on \(\det T\) relative to \(w_i\) is
\(U_{f,0}U_{f,1}\Lambda\). In particular, under \(\mathrm N_0\),
\begin{equation}\label{eq:wedge}
       (\textstyle\bigwedge^2 Y)(\det T)\,\Lambda
                        =\operatorname{im}\det^{-1}_\Lambda C_i .
\end{equation}
On the modular image lattice the usual height-one containment
and length equality on the full tower then hold also over 2.
Away from 2 they hold for every stable lattice. These assertions
apply to the primitive groups and classes of
\cite[Conjecture 12.10]{Ka} after undoing the Tate transport.
\end{theorem}

\begin{proof}
Put \(I\cO=\mathfrak f(T/(T^++T^-))\) and \(d\cO=\mathfrak
d_\infty(T)\). Then \(Id\cO=2\cO\), and the other sign has the
same ideal \(d\cO\). Consider \(T_0\oplus T_1\) mapping to
\(T\otimes\cO[\Delta]\) by the columns \(1+\delta,1-\delta\)
on the two summands, in the induced action. The determinant on
the total coefficient lattice has ideal \(2^2\cO\). On the
actual negative lattice its ideal is \(I\cO\), since the negative
part of the induced module consists of \(v-\delta cv\), and
the first coefficient identifies the two source lattices with
\(T^-,T^+\). The same proof of the inverse determinant index
in Proposition~\ref{prop:indexreal} applies to these rank-four
lattices. The induced real cochains are acyclic in positive
degrees by Shapiro, so the induced filled complex is \(C_i\).
On degree one the two arrows are restrictions by the first
coefficient formula for Shapiro. Therefore the exterior image of
the two \(w_{f,b}\) has index \(I\) in \(w_i\).
But the two \(t_b\) have exactly this index in \(T\), and
\(Y(t_b)=\operatorname{res}\xi_{f,b}\). The indices cancel.
This proves the ideal identity and hence \eqref{eq:wedge}.

The group \(\Lambda Y(T)\) is stable by \(\Delta\) by negative
equivariance. It is integral at the vertical prime on the modular
lattice by Proposition~\ref{prop:full} and at the horizontal primes
on every lattice by the original rational map. At a DVR of
\(\Lambda\) the degree-one lattice is torsion free by
\cite[Theorem 12.4]{Ka} and support comparison on the full tower.
Smith form and \eqref{eq:wedge} therefore give length of its
quotient by the image equal to length of degree two whenever
the indicated containment holds. At the unique height-one
prime of \(\mathcal B\) over \(\varpi\), lengths are the same
as over \(A\), since \(A[\Delta]\) is local with the same
residue field. Away from 2 use the individual sign equalities,
since the rational idempotents are then integral. Passing back
to primitive support at the vertical prime changes neither group
there because the local Frobenius determinants are units and the finite
inertia layers have no vertical divisor, as in
Proposition~\ref{prop:horizontal}, using both signs on the full
tower. Away from 2 the Euler factors cancel in the comparison.
The transport is a ring automorphism on the full tower, carrying
all the height-one assertions to the original indexing. In
particular Kato's actual Conjecture 12.10, which excludes primes
over 2 for \(p=2\), follows in its stated range.
\end{proof}

\subsection{The congruence supplied by the Betti lattice}

The following refinement specifies a common orientation before
testing congruences. It avoids comparing arbitrary independent
choices of units on the two signs. With inverse action also on
\(\Delta\), put
\[
 \mathcal L_T=
 \det_{\mathcal B}^{-1} C^+(T\otimes\mathcal B)
      \otimes_{\mathcal B}(\det_{\cO}T\otimes\mathcal B)^{-1}.
\]
The relative complex here is perfect by the same compact argument
as in Proposition~\ref{prop:real}, which for \(C^+\) needs no
triviality of the action at infinity. Specialization to sign
\(b\) identifies this line with
\[
 \det_\Lambda^{-1}D(T_b)\otimes_\Lambda
                          (T_b^-\otimes\Lambda)^{-1}
\]
by \eqref{eq:realtri}. Thus the half maps \(\xi\) define one
generic element of \(\mathcal L_T\). In a common integral basis
write \(U_0,U_1\) for its coordinates. Each differs from the
previous \(U_{f,b}\) by a unit. With \(I\) as above put
\[
 \mathcal B_T=\{(z_0,z_1)\in\Lambda^2:z_0-z_1\in I\Lambda\}.
\]
This is the order of pairs acting integrally by \(z_0 e^-+z_1 e^+\)
on \(T\otimes\Lambda\), since the ideal of entries of \(1-c\)
is \(d\cO\). It contains \(\mathcal B\).

\begin{proposition}\label{prop:congruence}
On the modular image lattice the generic half maps give an
integral element of \(\mathcal L_T\otimes_{\mathcal B}\mathcal B_T\).
Under \(\mathrm N_0\) it is a basis there. In particular if
\((1-c)T=T^-\), this is a basis over \(\mathcal B\) itself.
In every case a basis over \(\mathcal B\) is equivalent, under
\(\mathrm N_0\), to the additional congruence
\(U_0\equiv U_1\bmod 2\Lambda\) in the common orientation.
\end{proposition}

\begin{proof}
Use the same relative line with even auxiliary \(H\), over
\(\mathcal B[H]\). An integral basis of that line and a fixed
basis of \(\det T\) yield a simultaneous determinant of the
evaluation \(\epsilon_s\), denoted \(\mathcal D\), in
\(\mathcal B[H]\). The proof of Lemma~\ref{lem:test} in these
bases gives
\[
       \det(s_M-1)a_{f,b,H}=\pm U_{b,H}\mathcal D_b
                                    \quad\text{over } A[H]
\]
where \(\mathcal D_b\) is specialization and \(U_{b,H}\) uses
the induced orientation. Indeed use \(p_+\wedge v\) equal to
the chosen basis of \(\det T\) there. The cancellation of \(d\)
then leaves only determinant ordering signs. The denominator
determinant is independent of \(b\), and signs make no difference
modulo \(I\). By integrality of \(P_{f,H,s}\) and the description
of the order, \(a_{f,0,H}-a_{f,1,H}\in I A[H]\).
Since \(\mathcal D_0-\mathcal D_1\in 2 A[H]\), we obtain
\begin{equation}\label{eq:congprod}
            \mathcal D_0 (U_{0,H}-U_{1,H})\in I A[H].
\end{equation}
Changes of common orientation multiply by a unit of
\(\mathcal B[H]\). Moreover for the primes \eqref{eq:adm} the
augmented coordinates are the original pair times the signs of
one unit of \(\mathcal B\). To check this last precision use
the inflation triangle on the relative complex over \(\mathcal B\)
itself. The added Frobenius terms are invertible modulo its maximal
ideal by \eqref{eq:adm}, hence give a quasi-isomorphism. The added
Euler factors with the unprojected group element of \(l\) are
likewise units over \(\mathcal B\). This proves the simultaneous
comparison.

Write \(I\cO=\varpi^r\cO\). For \(r=0\) there is nothing to show.
When the constant residual evaluation determinant is nonzero,
take \(H=1\) and cancel that vertical unit. This includes
the entire character-filtration case. Otherwise use the
construction of \eqref{eq:line}, with \(h>0\), at arbitrarily
large depth \(n\). Fix \(L=r h\) and take \(2^n>L\) and \(n\)
large enough that
\[
           \binom{2^n}{j}\in\varpi^r\cO \qquad(1\le j\le L).
\]
This follows from \(v_2\binom{2^n}{j}\ge n-v_2(j)\). Lift the
coefficients \(b_l\) of that line arbitrarily to \(A\).
The substitution \(t_l\mapsto\widetilde b_l t\) now defines a
map to \((A/\varpi^r)[t]/t^{L+1}\), by the binomial relations.
The reduction of the first factor in \eqref{eq:congprod} has
order exactly \(h\). In this truncated ring, if \(Dz=0\)
with \(\operatorname{ord}_t(\bar D)=h\), the constant of \(z\)
vanishes. Indeed modulo \(\varpi\) the coefficients of \(z\)
through degree \(L-h\) vanish. Truncate there, divide those
coefficients by \(\varpi\), and repeat with precision \(r-1\).
Each repetition costs at most \(h\) degrees. After \(r\) steps
the constant vanishes modulo \(\varpi^r\).
Consequently the augmented difference in \eqref{eq:congprod}
is in \(IA\). The simultaneous comparison just proved gives
\(U_0-U_1\in IA\cap\Lambda=I\Lambda\). Under \(\mathrm N_0\)
both coordinates are units, whose inverses satisfy the same
congruence. The last assertion follows from the description
of \(\mathcal B\).
\end{proof}

\subsection{An exact containment test on other lattices}

In the absolutely irreducible residual case all stable lattices
are homothetic over a common splitting DVR. To see this, scale one into another
with nonzero residual image and apply irreducibility and Nakayama.
In the reducible case one can give the following test for the
extra containment on the full tower at the excluded vertical
prime. It is separate from the signed assertion for all lattices.

\begin{proposition}\label{prop:contain}
In the character-filtration case choose \(s\) as above with
infinite principal image. Let \(a_0,a_1\) be the two eigenvalues
of \(E_sY\) without auxiliary primes. For \emph{any} stable lattice
\(T'\) let \(I'\cO=\mathfrak f(T'/(T'^++T'^-))\). Then
\[
  Y(T')\subset H^1(G_i,T'\otimes\Lambda(\Psi^{-1}))_A
       \quad\Longleftrightarrow\quad a_0-a_1\in I'A .
\]
Thus the full height-one containment and, under \(\mathrm N_0\),
length equality hold also at 2 whenever \(I\cO\subset I'\cO\),
where \(I\) is for the modular image lattice.
\end{proposition}

\begin{proof}
On the residual generic fibre \(E_s\) identifies degree one
over \(G_i\) with the coefficient space for every filtration by
characters. First take a character. In the proof of Lemma~\ref{lem:mu}
degree two over \(G_i\) vanishes. Degree one there has dimension
one by the Euler formula, equivalently by the induced relative
triangle with regular real coefficients. Over \(G\), relative
\(H^1\) is exhausted by coboundaries of real invariants and
relative \(H^2\) vanishes. Thus restriction from global \(H^1\)
to real \(H^1\) is an isomorphism, and restriction to \(G_i\)
is injective by vanishing of its invariants. The real group
is the coefficient line, by \(x\mapsto x(c)\) in characteristic
two. Consequently the normalized evaluation \(E_s\) on \(G_i\)
is an isomorphism by \eqref{eq:eigens}'s cocycle computation.
For an extension use the short exact sequences in degree one
over \(G_i\), since degrees zero and two vanish on the graded
pieces, and functoriality of \(E_s\). All reductions of stable
lattices have the same semisimplification. Over \(A\) minimal
models therefore have only a degree-one free term, and the
isomorphism lifts by Nakayama. Hence the desired containment is
equivalent to preservation of \(T'\otimes A\) by \(a_0e^-+a_1e^+\).
Both eigenvalues are in \(A\) by the modular lattice. Applying
the elementary order calculation with \(T'\) proves the criterion.
\end{proof}

In particular the exterior equality does not require that the
two sign idempotents act integrally. We have specified the precise
extra tests for two stronger assertions. We do not infer the
congruence modulo \(2\Lambda\) from separate signed units, or
claim the extra vertical containment on arbitrary lattices
without its test.

\section{The ordinary height-one formulation}\label{sec:ordinary}

There is a way to state the signed conclusion with neither a half
on the input nor a modified \(H^2\) in the answer. Keep
\(M_b=T_b\otimes\Lambda(\Psi^{-1})\) and write
\[
 \mathcal H_b^j=H^j(G,M_b),\qquad
 \mathcal Z_b=\Lambda\, z^S_{f,b}(T_b)
                   \ \subset\ \mathcal H_b^1\otimes_\Lambda
                                          \operatorname{Frac}\Lambda .
\]
Thus \(\mathcal Z_b\) uses the full lattice under the sign evaluation
of the tower. Equivalently its generator uses the primitive
\emph{projected} Betti vector.

\begin{theorem}\label{th:ordinary}
For both \(b\) and every stable lattice, \(\mathcal H_b^1\)
is torsion free of rank one and \(\mathcal H_b^2\) is torsion.
For every height-one prime \(\mathfrak p\) of \(\Lambda\), including
\((\varpi)\), one has containment
\((\mathcal Z_b)_{\mathfrak p}\subset(\mathcal H_b^1)_{\mathfrak p}\)
and the exact defect
\begin{equation}\label{eq:ordinary}
 \operatorname{length}_{\Lambda_{\mathfrak p}}
 \frac{(\mathcal H_b^1)_{\mathfrak p}}{(\mathcal Z_b)_{\mathfrak p}}
 =
 \operatorname{length}_{\Lambda_{\mathfrak p}}
                   (\mathcal H_b^2)_{\mathfrak p}
                   +v_{\mathfrak p}(U_{f,b}).
\end{equation}
In particular the two lengths agree under \(\mathrm N_0\).
If \((T_b/\varpi)^G=0\) the containment is global and gives
\(\operatorname{char}_\Lambda(\mathcal H_b^1/\mathcal Z_b)
=\operatorname{char}_\Lambda(\mathcal H_b^2)\) under the same
input.
\end{theorem}

\begin{proof}
The full lattice coefficients are flat over \(\cO\). Thus
\(F_\infty(M_b)\to C_\infty(M_b)\) induces isomorphisms in
degrees zero and one. Its higher source cohomology vanishes.
The map \(D\to C_{\rm gl}\) induces the isomorphism in degree
one and the exact sequence
\[
 0\longrightarrow H^2(D)\longrightarrow\mathcal H_b^2
   \longrightarrow
      (T_b^+/(1+c)T_b)\otimes\Lambda\longrightarrow0 ,
\]
using \(H^3(D)=0\). By the index calculation of
Theorem~\ref{th:fulltower}, the last module has characteristic
ideal \(\mathfrak d_\infty(T_b)\Lambda\). The first group is
torsion by generic concentration. The degree-one group embeds
by restriction in degree one on \(G_i\) because its restriction kernel
vanishes since \(H^0(G_i,M_b)=0\), by injectivity of \(s_M-1\)
already over \(\Lambda\). Thus it is torsion free by the full
tower statement of \cite[Theorem 12.4]{Ka} and support comparison.

At a height-one localization, Smith form for \(D\) gives its
inverse determinant as the degree-one lattice multiplied by
the ideal of length of \(H^2(D)\). By \eqref{eq:U} and
Proposition~\ref{prop:indexreal}, \(\mathcal Z_b\) multiplies
this by \(\mathfrak d_\infty(T_b) U_{f,b}\). Thus the real
index occurs once on each side of \eqref{eq:ordinary}.
Theorem~\ref{th:div} gives containment, and Theorem~\ref{th:main}
gives the equality of lengths with the stated hypothesis.
If residual invariants vanish, the minimal model for \(D\)
over \(\Lambda\) has no degree-zero term. Its kernel in degree
one is a second syzygy over a regular local ring of dimension
two, hence free. Height-one containment then implies global
containment by normality. In general \eqref{eq:ordinary} is a
height-one assertion and requires no freeness at the closed point.
\end{proof}

Using only \(T_b^-\) instead of \(T_b\) as the source of the
ordinary class adds \(v_{\mathfrak p}(2/\delta_b)\) to the
right side of \eqref{eq:ordinary}, where
\(\delta_b\cO=\mathfrak d_\infty(T_b)\). This term can be
nonzero. It is the cost of changing just the input.

\section{A common determinant line and the exact integral obstruction}
\label{sec:orient}

We refine the test of Section~\ref{sec:signring}. The relative
line is independent of the choice of stable lattice even over
the nonsplit group ring. This will allow the same congruence to
be tested on many lattices, without comparing units chosen on
unrelated signs.

Keep \(\mathcal B=\Lambda[\Delta]\) and \(\mathcal L_T\) of
Section~\ref{sec:signring}. After inverting \(2\) and passing to
the generic points, use the sign sections given by \(\xi\) with
their inputs divided out. More explicitly on each sign the section
is \(\xi_{f,b}\otimes t_b^{-1}\), using the identification with
the filled determinant tensored by the inverse of the negative
line. It is independent of \(t_b\). Choose a single integral
basis of \(\mathcal L_T\) and use the notation \(U_0,U_1\) of
Proposition~\ref{prop:congruence}. Write \(e=v_\varpi(2)\) and put
\begin{equation}\label{eq:precision}
 \mathfrak a=(2,U_0-U_1)\subseteq\Lambda,\qquad
 \epsilon=\min\{e,v_{(\varpi)}(U_0-U_1)\}.
\end{equation}
We use the value \(+\infty\) for the valuation of zero.
The separate valuations of \(U_b\) are those of \(U_{f,b}\).

\begin{proposition}\label{prop:line}
For a fixed support the lattices \(\mathcal L_T\) in their
common rational line over \(\mathcal B[1/2]\) coincide.
The ideal \(\mathfrak a\) is independent of all the choices of
lattice, basis and support, and commutes with coefficient
extension. The smallest intermediate ring between \(\mathcal B\)
and \(\Lambda^2\) over which the section is integral is
\[
   \mathcal B(\mathfrak a)
       =\{(x,y)\in\Lambda^2:x-y\in\mathfrak a\}.
\]
Under \(\mathrm N_0\) the section generates the extended line
there. It generates over \(\mathcal B\) if and only if
\(\epsilon=e\), under the same input.
\end{proposition}

\begin{proof}
Take \(T'\subset T\), first with \(W=T/T'\) killed by \(\varpi\).
The cone of the relative comparison is the relative complex on
\(W\otimes_k\overline{\mathcal B}\) with inverse group action,
where \(\overline{\mathcal B}=\mathcal B/\varpi\mathcal B\).
Indeed the coefficient sequence is exact also on continuous
cochains, by a continuous set-theoretic section obtained on
coefficients of series. The compact argument of
Proposition~\ref{prop:real} works over \(\overline{\mathcal B}\)
as well. In the relative complex no summand at infinity is
chosen. It has a finite free model with Euler rank \(-\dim_k W\).
Here determinant comparison must keep more than the two
separate valuations.

For a bounded free model over \(\overline{\mathcal B}\) of Euler
rank \(a\), view it as a perfect complex over \(\mathcal B\)
which is acyclic on inverting \(\varpi\). In the comparison
of inverse determinants across a map with this cone the factor
is \(\varpi^{-a}\) times a unit of \(\mathcal B\). In fact use
the filtration by terms, resolving each copy of
\(\overline{\mathcal B}\) by
\(\mathcal B\xrightarrow{\varpi}\mathcal B\).
The determinant with its acyclic trivialization is multiplicative
in these triangles. A quotient in degree one gives factor \(\varpi\)
and each shift inverts the factor. This computes the actual
fractional line, since \(\varpi\) is a nonzerodivisor, without
normality of \(\mathcal B\). Thus the factor for \(C^+\) is
\(\varpi^{\dim_k W}\), up to a unit of \(\mathcal B\), exactly
cancelled by the change of \((\det T)^{-1}\).
Filter a general quotient by powers of \(\varpi\), then compare
any two lattices by their intersection. The generic sign sections
agree by functoriality and linearity. This proves the first
assertion.

A change of basis multiplies the pair by units \(v_0,v_1\)
with \(v_0-v_1\in2\Lambda\). Since
\[
 v_0U_0-v_1U_1=v_0(U_0-U_1)+(v_0-v_1)U_1
\]
and the coordinates are integral, \(\mathfrak a\) is unchanged.
The determinant ordering signs do not affect this calculation.
For an enlargement of support use inflation over
\(A[\Delta]\), \(A=\Lambda_{(\varpi)}\). The support triangle
is an isomorphism there. Indeed all newly added primes may be
taken good and odd. The reduction of the local differential at
the maximal ideal \((\varpi,\delta-1)\) is invertible by the
infinite principal Frobenius argument of
Proposition~\ref{prop:horizontal}. The unprojected deleted
Euler factors are units for the same reason. Thus in arbitrary
common bases the pair of ratios of the new and old coordinates
belongs to \(A[\Delta]^\times\). Each ratio already belongs
to \(\Lambda^\times\) by Proposition~\ref{prop:horizontal}.
Since \(2A\cap\Lambda=2\Lambda\), the ratios give a unit of
\(\mathcal B\). Flat coefficient extension preserves the line,
the sign sections and the displayed ideal. The preceding
lattice argument over the larger field permits any lattice there.

Every intermediate ring contains the diagonal \(\Lambda\).
Subtracting \((y,y)\) from an element \((x,y)\) shows that
such rings are exactly the difference conditions for ideals
containing \(2\Lambda\). The smallest one containing the
section's two coordinates is the stated ring. When the two
coordinates are units their inverses satisfy the same ideal
condition. Finally \(\mathfrak a=2\Lambda\) precisely when
\(\epsilon=e\).
\end{proof}

\subsection{An intersection formula on the full tower}

Assume now that the residual plane has a filtration by characters,
after extending the residue field if needed. Allow a finite
extension \(E'/E\) of coefficient fields with integers \(\cO'\)
and uniformizer \(\varpi'\). Write \(v'\) for the valuation with
\(v'(\varpi')=1\), \(d'=v'(\varpi)\), \(A'=\cO'[[X]]_{(\varpi')}\).
On a stable lattice \(T'\) over \(\cO'\) put
\[
 i(T')=\operatorname{length}_{\cO'}(T'/(T'^++T'^-)),\qquad
 j(T')=\max\{0,i(T')-d'\epsilon\}.
\]
Use the full supported map before either sign, on the imaginary
tower, and denote by \(W'\) the full \(H^1\) there localized
over \(A'\), by \(Y'\) the \(A'\)-span of \(Y(T')\) in that
rational cohomology. Put \(\mu_b=v_{(\varpi)}(U_{f,b})\).

\begin{theorem}\label{th:intersect}
Without \(\mathrm N_0\), the full \(H^2\) vanishes at this
localization and
\begin{equation}\label{eq:intersect}
 \begin{aligned}
     Y'/(Y'\cap W')&\simeq A'/(\varpi'^{\,j(T')}),\\
 \operatorname{length}_{A'}(W'/(Y'\cap W'))
          &=d'(\mu_0+\mu_1)+j(T').
 \end{aligned}
\end{equation}
In particular the extra containment at the excluded vertical
prime holds exactly when \(i(T')\le d'\epsilon\). Under
\(\mathrm N_0\) this is also equivalent to \(Y'=W'\).
Lengths here equal the lengths over the localized sign group
ring whenever taken on these finite-length modules.
\end{theorem}

\begin{proof}
Use \(E_s\) of Proposition~\ref{prop:contain}, which identifies
\(W'\) with \(T'\otimes A'\). The proof there also gives the
vanishing of \(H^2\) by residual concentration. In a common
orientation \eqref{eq:test} and the proof of
Proposition~\ref{prop:congruence} give
\[
     a_b=\pm U_b D_b,\qquad
     (D_0,D_1)\in A[\Delta]^\times .
\]
Indeed the denominator is the same unit on both signs, and the
two numerator determinants are the signs of a common element
whose reduction is nonzero by the character calculation of
Section~\ref{sec:evaluation}. The two signs \(\pm1\) also agree
modulo \(2\). Hence the valuation of \(a_0-a_1\), truncated
at \(e\), is \(\epsilon\).

In a rational eigenbasis with positive coordinate first we can
write a basis of \(T'\), up to a common rescaling, as
\((1,z),(0,\lambda z)\) with \(v'(\lambda)=i(T')\).
In fact choose a vector generating both coordinate projections.
This is possible since two proper subspaces cannot cover
\(T'/\varpi'T'\). Rescale its first coordinate to one.
The kernel of first projection is \((0,\lambda z\cO')\).
The positive eigenlattice has first coordinate \(\lambda\cO'\),
giving the asserted index. In these bases the operator \(E_sY\)
has matrix
\[
      \begin{pmatrix}
            a_1&0\\
            (a_0-a_1)/\lambda&a_0
       \end{pmatrix}.
\]
The diagonal entries are integral. Since \(i(T')\le v'(2)\),
only the truncated valuation is needed for the image modulo
\(W'\). The lower left entry gives the cyclic module in the
first line of \eqref{eq:intersect}. Smith form over the DVR
for the two commensurable lattices gives the second length
minus the first as the valuation of the determinant, namely
\(d'(\mu_0+\mu_1)\). Both lattices are stable by \(\Delta\),
and the two local rings have the same residue field.
\end{proof}

\subsection{The largest obstruction over all stable lattices}
\label{sec:extreme}

One can remove the quantification over lattices and extensions
from the test in Theorem~\ref{th:intersect}. Here the finite
data needed from the representation are generators for its
integral image algebra. Extend \(v_\varpi\) to the algebraic
closure, keeping \(v_\varpi(\varpi)=1\), and put
\[
    i_{\max}=\sup_{E',T'} i(T')/d'\ \in [0,e].
\]
Fix a rational eigenbasis of conjugation as above, over \(E\).
Let \(\mathcal R\) be the \(\cO\)-span of the image of \(G\)
in \(\operatorname{End}_E(V_f)\). It is an order, since the
representation is absolutely irreducible in characteristic zero
and has a stable lattice. Fix a finite list of \(\cO\)-module
generators \(g\) of \(\mathcal R\) including \(1,c\), and include
also \(\varpi^s E_{12},\varpi^s E_{21}\) for \(s\) sufficiently large.
One may enlarge \(s\) to be at least \(e\). For each such matrix set
\[
 g=\begin{pmatrix}a_g&b_g\\c_g&d_g\end{pmatrix},\qquad
 A_g(z)=a_g+b_g z,\qquad
 P_g(z)=c_g+(d_g-a_g)z-b_g z^2 .
\]

\begin{proposition}\label{prop:extreme}
The number \(i_{\max}\) is a maximum, attained over a finite
extension on a cyclic \(\mathcal R\otimes\cO'\)-lattice.
It equals the largest \(r\in[0,e]\) for which some
\(z\in\overline E^\times\) satisfies
\begin{equation}\label{eq:extreme}
     v_\varpi(A_g(z))\ge0,\qquad
     v_\varpi(P_g(z))-v_\varpi(z)\ge r
             \quad\text{for all the listed }g.
\end{equation}
These inequalities reduce to finitely many linear optimizations
in one real variable with rational breakpoints. In particular
the greatest normalized length of the first module in
\eqref{eq:intersect} is \(\max(0,i_{\max}-\epsilon)\).
Under the unit input, at the excluded vertical prime full
equality for all stable lattices after all coefficient extensions
is equivalent to \(\epsilon\ge i_{\max}\).
When \(i_{\max}=e\) this is also equivalent to generation of
the common line over \(\mathcal B\).
\end{proposition}

\begin{proof}
For any stable \(T'\) choose a vector \((1,z)\) as in the proof of
Theorem~\ref{th:intersect}. Then
\[
    g(1,z)^{\rm t}
        = A_g(z)(1,z)^{\rm t}
                    +(P_g(z)/z)(0,z)^{\rm t}.
\]
Membership in \(T'\) implies \eqref{eq:extreme} with
\(r=i(T')/d'\). Conversely suppose \eqref{eq:extreme} holds.
Choose \(E'\) containing \(z\), let \(\lambda\) generate the
ideal of the \(P_g(z)/z\) over \(\cO'\), and take the cyclic
lattice generated by \((1,z)\) under \(\mathcal R\otimes\cO'\).
The same decomposition shows this is exactly the lattice with
basis \((1,z),(0,\lambda z)\). The identity is in the order,
so \((1,z)\) is available for subtracting the first term.
The generator \(c\) gives \(-2\) as the second coefficient,
so \(\lambda\ne0\). The normalized index is
\(v_\varpi(\lambda)\ge r\).

We detail attainment, including the possibility of ramified
extensions. The two scaled matrix units bound
\[
              r-s\le v_\varpi(z)\le s-r .
\]
Omit identically zero polynomials. Take the finite set
\(\mathcal Z\) consisting of zero and the roots of all the
remaining linear and quadratic polynomials in
\eqref{eq:extreme}. If \(\beta\in\mathcal Z\) maximizes
\(t=v_\varpi(z-\beta)\), then for each \(\rho\in\mathcal Z\)
\[
 v_\varpi(z-\rho)=\min\{t,v_\varpi(\beta-\rho)\}.
\]
This is the ultrametric inequality with equality for unequal
distances, and maximality in the case of a tie.
Conversely for each finite rational \(t\), a point with these
distances exists after finite extension. Add to \(\beta\)
an element of valuation \(t\) whose leading residue avoids
the finitely many cancellations at that valuation. A finite
extension can realize the denominator of \(t\), contain all
the roots and provide a sufficiently large residue field.

Factor the polynomials, with multiplicities. For each \(\beta\)
substitute the displayed minimum for each root distance, also
for \(v_\varpi(z)\) using the root zero. All inequalities are
piecewise linear in \(t\), with rational data. The variable is
bounded below by \(-s\). If \(\beta=0\) it is also bounded
above by \(s\). If \(\beta\ne0\), for sufficiently large \(t\)
the denominator valuation is constant, all polynomials
nonzero at \(\beta\) have constant valuation, and every polynomial
vanishing there automatically meets its inequality for \(r\le e\).
Thus that last interval can be truncated at a sufficiently large
rational endpoint, also treating \(z=\beta\). Impose the first
inequalities and maximize the minimum of the second bounds and
\(e\) on these finitely many closed intervals, retaining \(r\ge0\).
The feasible set is nonempty since a stable lattice exists.
There is a rational maximizing \(t\) on one of the pieces.
It gives an algebraic \(z\) and the claimed cyclic lattice.
The remaining statements follow from \eqref{eq:intersect} and
Proposition~\ref{prop:line}.
\end{proof}

\begin{corollary}\label{cor:ends}
For two distinct residual characters, after a splitting
extension if necessary, two lattices suffice to compute
\(i_{\max}\). Choose an element with distinct residual
eigenvalues and a rational eigenbasis for that element.
Write \(\varpi^a\cO,\varpi^b\cO\) for the upper right and lower
left ideals of \(\mathcal R\) in this basis, taking the
coefficient field of the statement to contain these eigenvalues.
Then use the two lattices with bases
\[
              (e_1,\varpi^{-a}e_2),\qquad(e_1,\varpi^{b}e_2).
\]
The valuation normalization in this assertion is over the chosen
field, rescaled by its ramification index for the original test.
\end{corollary}

\begin{proof}
The two diagonal projectors belong to the order by the
unit eigenvalue difference. Thus every stable lattice over
any extension is, up to homothety, generated by \(e_1,\lambda e_2\).
The diagonal entries of the order are integral since there
exists such a stable lattice. Stability is exactly
\(-a\le v_\varpi(\lambda)\le b\). For
\(1-c=\left(\begin{smallmatrix}x&y\\z&w\end{smallmatrix}\right)\)
the smallest valuation of the four entries in the new basis is
\[
  \min\{v_\varpi(x),v_\varpi(w),v_\varpi(y)+v_\varpi(\lambda),
                                 v_\varpi(z)-v_\varpi(\lambda)\}.
\]
It is \(e-i(T')/d'\) by the real index calculation since the
negative line is saturated. As a minimum of affine functions it
has its minimum at an endpoint. This proves the claim.
\end{proof}

These results express the extra questions in terms of one
ideal in the principal variable and the integral Galois image.
They do not assert that \(\mathfrak a=2\Lambda\) for every form.
The signed conclusions use no such condition.

\section{The integral quotient and the closed point}\label{sec:closed}

This section includes lattices with fixed vectors in the residual
representation. We work over the two-dimensional regular local ring
\(\Lambda=\cO[[X]]\), with maximal ideal \(\mathfrak m=(\varpi,X)\).
Keep one sign \(b\), with the inverse variable. Write
\[
 \begin{aligned}
 H&=\mathcal H_b^1,\qquad Y=H^2(D),\qquad
      (F)=\operatorname{char}_\Lambda Y,\qquad
      (\delta)=\mathfrak d_\infty(T_b),\\
 z&\text{ a generator of }\mathcal Z_b,\qquad
 Z=H\cap\Lambda z,\qquad J=\{a\in\Lambda:az\in H\}.
 \end{aligned}
\]
We distinguish \(Y\) from ordinary \(\mathcal H_b^2\). Double
duals below are over \(\Lambda\).

\begin{theorem}\label{th:closed}
For every stable lattice, including both signs of any globally
reducible reduction,
\begin{equation}\label{eq:closed}
 \operatorname{Fitt}_{0,\Lambda}(H/Z)
   =\operatorname{char}_\Lambda(H/Z)
   =(U_{f,b})\operatorname{char}_\Lambda\mathcal H_b^2 .
\end{equation}
With \(\mathrm N_0\) the factor \((U_{f,b})\) disappears.
The following test uses only \(D\) and the class multiplier.
Put \(Q=H^{**}/H\) and \(i=\operatorname{length}_{\cO}(\delta Q)\).
The module \(\delta Q\) is cyclic over \(\cO\). If \(i>0\),
write \(X=\alpha\) on it with \(\alpha\in\varpi\cO\), determined
modulo \(\varpi^i\). If \(i=0\) take \(\alpha=0\). Then
\begin{equation}\label{eq:closedtest}
 \begin{aligned}
 j&=\max\{0,i-v_\varpi((FU_{f,b})(\alpha))\},\\
 J&=(\varpi^j,X-\alpha),\qquad Z=Jz,\qquad
       (H+\Lambda z)/H\simeq\Lambda/J .
 \end{aligned}
\end{equation}
Use \(v_\varpi(0)=+\infty\). Thus \(z\in H\) exactly when \(j=0\).
With the unit conclusion, the test uses \(F\) alone in place of
\(FU_{f,b}\).
\end{theorem}

\begin{proof}
Since \(H\) is torsion free of rank one, \(H^{**}\) is free of
rank one by factoriality. In a basis identify \(H\) with an
ideal \(I\) of finite colength, so \(Q=\Lambda/I\).
Theorem~\ref{th:ordinary} gives, in that basis,
\[
        \Lambda z=(G_0),\qquad G_0=\delta F U_{f,b}
\]
by comparing divisors. In particular \(z\in H^{**}\) without
the numerical hypothesis. Thus \(H/Z\) is a submodule of
\(\Lambda/(G_0)\) with finite cokernel. This gives the characteristic
ideal in \eqref{eq:closed}. If this submodule is nonzero it has
depth one, since a nonzerodivisor in the maximal ideal on the
ambient hypersurface acts injectively on the submodule.
Auslander--Buchsbaum gives projective dimension one. A square free
presentation now gives a principal Fitting ideal, which agrees
with the characteristic ideal by localization at each prime of
height one. The zero module gives the unit ideal as required.

We give a description of \(Q\) to prove the cyclicity assertion.
Write \(G_\infty=\ker\Psi\) and
\[
       N=(V_b/T_b)^{G_\infty}
\]
with \(\Gamma\) acting by lifts in \(G\).
For a finitely generated module \(B\), write \(B_{\rm fin}\)
for its largest finite-length submodule. There is an exact sequence
\begin{equation}\label{eq:cohQ}
                    0\longrightarrow Q\longrightarrow N
                        \longrightarrow Y_{\rm fin}.
\end{equation}
There is no surjectivity assertion on the right.

To prove this, use a finite free model
\(P^0\xrightarrow{d_0}P^1\xrightarrow{d_1}P^2\) of \(D\).
Here \(d_0\) is injective by the principal variable. Write
\(B=\operatorname{coker}d_0,\ L=\operatorname{im}d_1\).
Both are torsion free, since \(L\) is in \(P^2\) and \(B\)
is an extension of \(L\) by \(H\).
Local cohomology at \(\mathfrak m\), applied to the two free
presentations and to \(0\to H\to B\to L\to0\), gives
\[
 \begin{gathered}
 H^1_{\mathfrak m}(H)=Q,\qquad
 H^1_{\mathfrak m}(L)=Y_{\rm fin},\\
 0\longrightarrow Q\longrightarrow H^1_{\mathfrak m}(B)
                         \longrightarrow H^1_{\mathfrak m}(L),\\
 H^1_{\mathfrak m}(B)
      =\ker\big(P^0\otimes\mathcal E
                        \longrightarrow P^1\otimes\mathcal E\big),
 \quad
 \mathcal E=H^2_{\mathfrak m}(\Lambda)
       =\Lambda[1/(\varpi X)]/(\Lambda[1/\varpi]+\Lambda[1/X]).
 \end{gathered}
\]
Indeed local cohomology of a free module vanishes below degree
two, and \(H^{**}/H\) has finite length.

Taking the coefficient of \(X^{-1}\) in the product with a test
series, modulo \(\cO\), identifies \(\mathcal E\) with the
continuous \(\cO\)-linear dual of \(\Lambda\) into \(E/\cO\),
where \(E=\operatorname{Frac}\cO\) and that quotient is discrete.
The identification follows by writing a finite negative Laurent
tail with coefficients modulo \(\cO\). Thus \(\mathcal E\) is the
union of the finite duals of the radical quotients. For such a
finite coefficient module the degree-zero kernel after tensoring
the model is the invariant group on the corresponding coefficients.
In detail, the real filling has the same degree-zero invariants
as ordinary cochains after this base change. The compact and finite
local base changes used in Proposition~\ref{prop:real} apply also
to a finite module killed by a power of \(\mathfrak m\), by
tensoring the split models at that precision. The real summand
is a direct summand of the underlying free module. Passing to
the union therefore gives
\[
 H^1_{\mathfrak m}(B)=
 \left(T_b\otimes_{\cO}\mathcal E(\Psi^{-1})\right)^G=N .
\]
For the last equality view a tensor as a functional \(\varphi\)
from \(\Lambda\) to \(V_b/T_b\). Invariance is exactly
\(\varphi([\Psi(g)]a)=g\varphi(a)\). Evaluation at \(1\)
identifies such functionals with \(N\), including its stated
action. Conversely any element of \(N\) has finite orbit and
defines the indicated continuous functional on the completed
group ring. This proves \eqref{eq:cohQ}.

As \(c\in G_\infty\), a representative \(v\) of an element of
\(N\) satisfies \((1-c)v\in T_b^-\).
Then \(\delta(1-c)v\in(1-c)T_b\). Subtracting a suitable vector
of \(T_b\) from \(\delta v\) leaves a vector fixed by \(c\).
Consequently
\[
               \delta Q\ \subseteq\ \delta N\
                             \subseteq V_b^+/T_b^+ .
\]
Every finite submodule of the last group is cyclic over \(\cO\).
The action of \(X\) on \(\delta Q\) is by the asserted scalar,
nilpotent modulo its annihilator since \(Q\) has finite length.
Since the given generator of \(Q=\Lambda/I\) generates
\(\delta Q\) after multiplication by \(\delta\), the image of
\(G_0\) in \(Q\) generates \(FU_{f,b}(\delta Q)\), where the
series acts by evaluation at \(\alpha\). Its annihilator is
exactly \eqref{eq:closedtest}, independently of all lifts. This
annihilator is \(J\), proving the assertions.
\end{proof}

\begin{corollary}\label{cor:extra}
Enlarge the support by a set of good odd primes \(D_1\).
The length \(j\) for the new support is
\[
 j_{\rm new}=\max\left\{0,j-
    \sum_{q\in D_1}v_\varpi\left(
      P_{f,q}\big(q^{-1}\eta(q)^{-b}[\Psi(q)]^{-1}\big)
                          \big|_{X=\alpha}\right)\right\}.
\]
Every such prime lowers the obstruction by at least \(v_\varpi(2)\)
until it vanishes. For a fixed form and coefficient place there
is a single additional prime that removes the obstruction for
every stable lattice and both branches, including after finite
coefficient extension.
\end{corollary}

\begin{proof}
Inflation preserves \(H\) by the support triangle in
Proposition~\ref{prop:horizontal}. Thus it preserves \(Q,\delta Q\)
and the action of \(X\). The supported element is multiplied by
the displayed factors, giving the first formula.

Write \(A_q=[\Psi(q)]\), and let \(d_q\) be the determinant of
arithmetic Frobenius \(g_q\) on \(T_b\). Its action on \(N\)
is \(A_q\). Thus Cayley--Hamilton gives, on \(N\),
\[
 P_{f,q}\big(q^{-1}\eta(q)^{-b}A_q^{-1}\big)
       =(1-q^{-1})(1-q^{-1}d_q A_q^{-2}).
\]
Here the trace of \(g_q\) on \(T_b\) acts as \(A_q+d_qA_q^{-1}\)
by the same identity. Apply this to the cyclic obstruction
submodule of \(\delta Q\) to obtain the decrease, since \(q\)
is odd.

Finally there is an integer \(n\) independent of the lattice
and coefficient extension such that \(2^nN=0\) for both signs.
Indeed in the original coefficient field the span of the
representation of \(G\) is the full matrix algebra by absolute
irreducibility. The two-sided ideal generated by the differences
\(g-1\), \(g\in G_\infty\), in this algebra is nonzero, since a
representation through \(\Gamma\) cannot be absolutely irreducible
of dimension two. Thus the ideal contains the identity. Express
it as a finite sum and clear denominators by \(2^n\), simultaneously
for both signs. This puts \(2^n\) times the identity into the
corresponding ideal of the integral group algebra image.
Every such product annihilates \(N\) since \(G_\infty\) is normal,
also on every extended stable lattice. A prime \(q\) outside the
support with \(q\equiv1\bmod 2^n\) now suffices by the displayed
factorization and Dirichlet's theorem.
\end{proof}

\section{A finite test at the original support}\label{sec:residual}

One can decide the closed-point question of
Theorem~\ref{th:closed} without a characteristic series. The
finite calculation in Part II (\cite[Section 1]{PartII}) at odd primes suggests
using a top cohomology group. At two a further quotient can be
needed in the calculation. We compute it by maps on finite
groups in degrees zero and one. There is no restriction on the
number of residual fixed vectors.

Keep the notation of Section~\ref{sec:closed}. Use
\(\delta=\varpi^d\) as generator of \(\mathfrak d_\infty(T_b)\)
and write \(\ell\) for length over \(\cO\). Set
\[
 a=\ell(\delta N),\qquad
 N=(V_b/T_b)^{\ker\Psi},\qquad U=U_{f,b}.
\]
The group \(N\) has finite length by the uniform annihilator
in Corollary~\ref{cor:extra}. If \(a=0\) then \(j=0\).
Otherwise let \(X\) act on \(\delta N\) as \(\alpha\),
choosing any lift to \(\varpi\cO\). This is possible by the same
real-place calculation as for \(\delta Q\), and restricts to
the required scalar there. Write
\[
 \mathfrak b=(\varpi^a,X-\alpha),\qquad
 A_0=\Lambda/\mathfrak b,\qquad
 D(C)=D(T_b)\otimes_\Lambda^{\mathbf L} C .
\]
For finite coefficient modules \(C\) use \(T_b\otimes_\cO C\)
with inverse variable and the prescribed real summand. In
particular \(H^2(D(A_0))=Y/\mathfrak bY\).
Define \(R_\delta\) to be the image in this last group of
\(N[\delta]\to Y_{\rm fin}\) in \eqref{eq:cohQ}.

\begin{theorem}\label{th:residual}
Suppose \(a>0\). At the original support the obstruction ideal
and its colength are
\begin{equation}\label{eq:residual}
 \begin{aligned}
 J&=(\varpi^j,X-\alpha),\\
 j&=\max\{0,a-v_\varpi(U(\alpha))
             -\ell(H^2(D(A_0))/R_\delta)\}.
 \end{aligned}
\end{equation}
Under \(\mathrm N_0\) omit \(v_\varpi(U(\alpha))\). Even without
that input, only the image of \(U\) modulo \(\mathfrak b\)
matters. All the other data are determined by finite Galois
actions and finite group cocycles. For \(d=0\) one simply has
\begin{equation}\label{eq:residual1}
       j=\max\{0,3a-v_\varpi(U(\alpha))-\ell H^1(D(A_0))\}.
\end{equation}
\end{theorem}

\begin{proof}
Take the free model, \(B\) and \(L\) of the proof of
Theorem~\ref{th:closed}. The double dual \(B^{**}\) is free
by regularity in dimension two. The quotient by \(B\) has
finite length and is \(H^1_{\mathfrak m}(B)=N\), by the
local cohomology sequence. Write
\[
       \partial:B^{**}\longrightarrow P^2
\]
for the extension of the differential. The map \(N\to Y\)
is induced by \(\partial\), up to sign. Indeed apply local
cohomology to the map of inclusions \(B\subset B^{**}\)
to \(L\subset P^2\). The connecting maps identify the first
quotient with \(H^1_{\mathfrak m}(B)\) and the finite part
of the second with \(H^1_{\mathfrak m}(L)\).

Let \(n=\operatorname{rank}P^2\). Then \(B^{**}\) has rank
\(n+1\). Choose coordinates on it in which
\[
      B^{**}\longrightarrow N\xrightarrow{\delta}
             \delta N\simeq A_0
\]
is the first coordinate reduced modulo \(\mathfrak b\).
Such coordinates exist by surjectivity over the local ring.
Write \(\partial=(h,C_0)\) with \(C_0\) square of size \(n\).
The preimage of \(N[\delta]\) in \(B^{**}\) consists of
vectors with first coordinate in \(\mathfrak b\). Consequently
\begin{equation}\label{eq:residual2}
 H^2(D(A_0))/R_\delta
       \simeq\operatorname{coker}(C_0\bmod\mathfrak b).
\end{equation}

The inverse determinant vector \(w\) in \(B^{**}\) is the
cofactor vector of \(\partial\) up to a unit of \(\Lambda\).
Indeed in codimension one the sequence resolving \(B\)
identifies \(\det P^1/\det P^0\), in tensor quotient notation,
with \(\det B^{**}\) integrally. The identification extends
over \(\Lambda\) because it is an isomorphism of free lines
at every height-one prime and \(\Lambda\) is normal. Contracting
with the rows of \(\partial\) gives the asserted vector.
Thus the image of \(z=\delta U w\), up to a unit, in \(N\)
is \(U\det C_0\) times a generator of \(\delta N\).
Membership in \(H\) for a multiple of \(z\) is equivalent to
vanishing of this image, since \(\partial z=0\) and
\(H=\ker(\partial|_B)\). The empty determinant is one.
The determinant modulo \(\mathfrak b\) has truncated
valuation the minimum of \(a\) and the length in
\eqref{eq:residual2}, by elementary divisors over
\(A_0=\cO/\varpi^a\). Taking the annihilator proves
\eqref{eq:residual}.

We next remove all dependence on a free model from the finite
calculation. By the Euler rank of \(D\),
\begin{equation}\label{eq:residual3}
 \ell H^2(D(A_0))=\ell H^1(D(A_0))
                         -\ell H^0(D(A_0))-a .
\end{equation}
When \(d=0\), \(R_\delta=0\) and \(N=\delta N\) has length
\(a\). The identification \(A_0\simeq\varpi^{-a}\cO/\cO\) as
coefficient modules over \(\cO\) identifies the invariants
with elements of \(N[\varpi^a]\) on which \(X=\alpha\). Indeed
the inverse variable tests precisely that character of
\(\Gamma\) on invariants under \(\ker\Psi\). Here this gives
all of \(N\), proving \eqref{eq:residual1}.

Suppose \(d>0\). Take \(f_0=X^m\) killing \(N\), for instance
\(m\ge\max(1,\ell N)\), and put
\[
 I=(\delta,f_0),\quad L_0=\mathfrak m^{a+d},\qquad
 \rho=(f_0,-\delta)^t,\quad \sigma=(\delta,f_0).
\]
Use the two short exact sequences of finite coefficients
\begin{align}
 0&\longrightarrow I/L_0 I\longrightarrow
          \Lambda/L_0 I\longrightarrow\Lambda/I\longrightarrow0,
       \label{eq:finiteone}\\
 0&\longrightarrow A_0\xrightarrow{\rho}
        \Lambda^2/(\rho\mathfrak b+L_0\Lambda^2)
          \xrightarrow{\sigma} I/L_0 I\longrightarrow0 .
       \label{eq:finitetwo}
\end{align}
In the second, exactness in the middle follows from the sole
syzygy \(\rho\) of the regular sequence and
\(\sigma L_0\Lambda^2=L_0 I\). For injectivity use
\(\delta x\in L_0\Rightarrow x\in\mathfrak m^a
\subseteq\mathfrak b\), by the polynomial associated graded
ring of \(\Lambda\).

The composite of the connecting maps for \(D\) is
\[
 H^0(D(\Lambda/I))\xrightarrow{\partial_0}
 H^1(D(I/L_0 I))\xrightarrow{\partial_1}
 H^2(D(A_0)).
\]
Its image is \(R_\delta\). To check this assertion, lift an
element of the initial kernel to \(u\in P^0\) and write
\(d_0u=\delta v+f_0 v'\) in \(P^1\).
In \(B^{**}\) the images of \(v,v'\) have the form
\(f_0 x,-\delta x\) for a unique \(x\in B^{**}\), by
regularity. Its image in \(N\) belongs to \(N[\delta]\).
Conversely for any such image choose a lift \(x\) and lift
\(f_0 x,-\delta x\in B\) to \(v,v'\). Their indicated
combination maps to zero in \(B\), so is \(d_0u\) for some
\(u\). The first connecting map takes \(u\) to the class of
this combination modulo \(L_0 I\). Lifting it by \((v,v')\)
in \eqref{eq:finitetwo} gives differential
\((f_0\partial x,-\delta\partial x)\). Hence the composite
gives \(\partial x\) modulo \(\mathfrak b\) and boundaries,
as claimed. In particular
\[
 \ell R_\delta=
 \ell\operatorname{im}\partial_0-
 \ell\big(\operatorname{im}\partial_0\cap
                 \operatorname{im} H^1(D(C_2))\big),
 \qquad C_2=\Lambda^2/(\rho\mathfrak b+L_0\Lambda^2),
\]
where the second image is taken under \(\sigma\).

For completeness a finite bound \(\varpi^h N=0\) comes from
the group algebra identity in Corollary~\ref{cor:extra}.
Thus \(N\) itself can be taken inside
\(\varpi^{-h}T_b/T_b\), testing the image of \(\ker\Psi\) in
this finite action. This image can equivalently be found
using a finite principal quotient, since the kernel of the
finite action maps to an open subgroup of \(\Gamma\).
One can also increase \(h\) successively until the invariant
lengths at \(h\) and \(h+1\) agree, which suffices by elementary
divisors of \(N\).

Finally use a common field of the finitely many coefficient
actions in the calculation, followed by its maximal abelian
extension of exponent dividing a common additive exponent of
the coefficients, unramified outside the places over \(S\).
This is finite and Galois over \(\Q\) by the local conductor
bound and global class field theory as in
Section~\ref{sec:finitetest}. Every degree-one cocycle factors
through the resulting finite group, by restriction to the
kernel of the actions. Keep exactly the classes whose value
at \(c\) belongs to the prescribed summand, as in
Proposition~\ref{prop:real}. Degree zero uses invariants, and
\(\partial_0\) is computed by taking the coboundary of an
arbitrary lift in \eqref{eq:finiteone}. Thus these data suffice
for \eqref{eq:residual3} and both images in the intersection.
No inflation assertion for degree two of a finite quotient is
required.
\end{proof}

\section{Taking the sign quotient of the tower cohomology}
\label{sec:quotient}

There are two operations at issue. Section~\ref{sec:ordinary}
specialized the coefficients before taking cohomology. Here we
start with the cohomology of the entire tower. We take the
quotient by the sign relation and remove torsion in degree one.
We determine the correction relating these operations. Its
divisor vanishes for every residual extension of characters.

Keep the arithmetic transport, the support \(S\), the ring
\(\mathcal B=\Lambda[\Delta]\), and its generator \(\delta=[-1]\).
Write \(M=T\otimes\Lambda(\Psi^{-1})\). For open support put
\[
 W=H^1(G_i,M),\qquad Q=H^2(G_i,M),\qquad
 \mathcal Y=\Lambda\,Y(T)\subset W\otimes_\Lambda\operatorname{Frac}\Lambda
\]
as in Theorem~\ref{th:fulltower}. Here \(Y\) denotes the supported
full Kato map, and \(\mathcal Y\) is stable under \(\delta\) by
negative equivariance. In this and the next section \(W,Q\)
denote tower cohomology, not residual coefficients or a
double-dual quotient. The same statements labelled for primitive
support use \(\mathbf H^1,\mathbf H^2\) of
\cite[\S\S8.2,12.2]{Ka} and the full Kato lattice of
\cite[Theorem 12.5(4), definition of \(Z(f,T)\)]{Ka}, transported
as in \eqref{eq:arith}. We use only the definition in that part
of the theorem. The support comparison identifies the two
modules \(W\).

For \(\varepsilon=(-1)^b\) and a \(\mathcal B\)-module \(L\)
write \(L_\varepsilon=L/(\delta-\varepsilon)L\) and
\(L^\varepsilon=\ker(\delta-\varepsilon\mid L)\). Set
\begin{equation}\label{eq:coin}
 \begin{gathered}
 N_\varepsilon=1+\varepsilon\delta,\qquad
 P_b=W_\varepsilon/(W_\varepsilon)_{\Lambda\text{-tors}},\\
 Z_b^{\rm quot}=\operatorname{im}\big(
 \mathcal Y\longrightarrow P_b\otimes_\Lambda\operatorname{Frac}\Lambda
 \big).
 \end{gathered}
\end{equation}
The map in the second line is the rational quotient. In
particular it makes sense before any integral containment is known.

Restriction identifies \(\mathcal H_b^1\) with \(W^\varepsilon\).
Indeed \(H^0(G_i,M)=0\) already over \(\Lambda\), and
inflation-restriction applies. The norm identifies \(P_b\)
with \(N_\varepsilon W\subset W^\varepsilon\). It kills precisely
the torsion on \(W_\varepsilon\), by rational splitting and
torsion freeness of \(W\). Write \(r_b\) for the restriction of
\(\mathcal H_b^1\) to real degree one. Define
\begin{equation}\label{eq:realerror}
 \begin{gathered}
 D_b^\infty=(T_b^-/(c-1)T_b)\otimes\Lambda,\qquad
 r_b:W^\varepsilon\longrightarrow D_b^\infty,\qquad
 K_b^\infty=\ker r_b/N_\varepsilon W .
 \end{gathered}
\end{equation}
Here \(c\) acts on \(T_b\) with the twist. The norm lands in the
kernel by the restriction formula for corestriction from
\(\Q(i)\) at the real place, whose decomposition group intersects
\(G_i\) trivially. The quotient \(K_b^\infty\) is killed by
\(2\) because \(N_\varepsilon\) acts as \(2\) on
\(W^\varepsilon\). For primitive support use the same \(r_b\)
through the identification of \(W\).

\begin{theorem}\label{th:coin}
For every stable lattice and either support,
\(Z_b^{\rm quot}\subset P_b\) at every height-one prime.
Globally one has
\begin{equation}\label{eq:coinfit}
 \operatorname{Fitt}_{0,\Lambda}
    \big(P_b/(P_b\cap Z_b^{\rm quot})\big)
        \operatorname{char}_\Lambda K_b^\infty
       =(U_{f,b})\operatorname{char}_\Lambda Q_\varepsilon .
\end{equation}
If the residual semisimplification is a sum of characters,
then \(K_b^\infty\) is finite and
\(\operatorname{char}_\Lambda K_b^\infty=\Lambda\).
Under \(\mathrm N_0\) in this case the Fitting ideal in
\eqref{eq:coinfit} is exactly the characteristic ideal of
\(Q_\varepsilon\), including at the prime over \(2\).
\end{theorem}

\begin{proof}
We work first at open support. Induce from \(G_i\) to \(G\),
using the full sign ring. The relative complex \(C^+\) with
these coefficients has degree two equal in cohomology to
\(Q\), since the induced real representation is regular on
each coefficient vector and has no positive real cohomology.
This complex admits a free model in degrees one and two
over \(\mathcal B\), by Proposition~\ref{prop:real} as used in
Section~\ref{sec:signring}. Its top cohomology commutes with
the sign quotient by right exactness. The triangle with the
filling now gives an exact sequence
\begin{equation}\label{eq:realexact}
 \begin{split}
 0\longrightarrow K_b^\infty\longrightarrow
 W^\varepsilon/N_\varepsilon W\xrightarrow{\,r_b\,}D_b^\infty
 \longrightarrow Q_\varepsilon
 \longrightarrow H^2(D(M_b))\longrightarrow0.
 \end{split}
\end{equation}
Here the map to \(D_b^\infty\) is real restriction by the
cochain definition of the filling.

Localize at a height-one prime of \(\Lambda\), and let \(\ell\)
denote length there. The last quotient of ordinary degree two
by the filled degree two has length \(\ell D_b^\infty\), by
Theorem~\ref{th:ordinary}. Consequently
\begin{equation}\label{eq:coinexcess}
 \ell\mathcal H_b^2-\ell(W^\varepsilon/N_\varepsilon W)
                    =\ell Q_\varepsilon-\ell K_b^\infty .
\end{equation}
The norm takes \(Z_b^{\rm quot}\) to \(\mathcal Z_b\)
under restriction, since evaluation of a full class is twisted
corestriction. We verify that the latter image lies in
\(N_\varepsilon W\) at the indicated localization.

Away from \(2\) this follows from Theorem~\ref{th:ordinary}
because the norm surjects onto \(W^\varepsilon\). At \((\varpi)\)
it follows for an absolutely irreducible reduction from
integrality of \(Y\) on the modular image lattice and homothety.
For a residual character filtration use
Proposition~\ref{prop:contain}. The isomorphism
\(E_s:W_A\to T\otimes A\) carries \(\delta\) to \(-c\).
Indeed on an arbitrary representative it is
\[
 (1-(csc)_M)^{-1}y(csc)-(1-s_M)^{-1}y(s).
\]
Conjugation interchanges the two terms with coefficient action
by \(c\). On the rational quotient of sign \(\varepsilon\)
the operator \(E_sY\) acts by the scalar \(a_b\in A\) of
\eqref{eq:eigens}. In these coordinates \((P_b)_A\) is the
image of \(T\otimes A\) on the same rational quotient.
Multiplication by \(a_b\) preserves this image regardless of
whether \(E_sY\) preserves the whole lattice. This proves
the needed containment. A splitting extension of the residue
field is harmless by faithful flatness.

Moreover in this last case \(Q_A=0\) by
Theorem~\ref{th:intersect}. Hence \(r_b\) in
\eqref{eq:realexact} is surjective there. By \(E_s\) its source
\(W^\varepsilon/N_\varepsilon W\) has the same length as
\(D_b^\infty\), since the numerator corresponds to the actual
negative lattice in \(T_b\) and the norm to \(1-c\) there.
Thus \((K_b^\infty)_A=0\). As it is killed by two, this
proves finiteness.

Subtract \(\ell(W^\varepsilon/N_\varepsilon W)\) from both
sides of \eqref{eq:ordinary}. By the norm identification and
\eqref{eq:coinexcess} this is precisely the length formula for
\eqref{eq:coinfit}. To compare primitive support, at a prime
over \(2\) the two full degree-two groups agree and the full
Euler multipliers are units, by Theorem~\ref{th:fulltower}.
Away from \(2\) the sign quotient is exact. The local comparison
in Proposition~\ref{prop:horizontal} increases both the
degree-two length and the class index by the valuation of the
deleted factors. Containment for the primitive class there
also follows directly from the rational Kato map.
This proves the length assertion for both supports.

We recall a fact that gives the global Fitting assertion here and
will apply also in rank two. Let \(M_0\) be a finitely generated
torsion-free \(\Lambda\)-module and \(L_0\) a free lattice
spanning its generic fibre. Then \(M_0/(M_0\cap L_0)\)
embeds in \(B_0/L_0\), where \(B_0=(M_0+L_0)^{**}\)
is free by regularity in dimension two. The latter quotient
has a square free presentation with injective first map, hence
has no nonzero finite submodule. The same holds for the former.
If nonzero, it therefore has depth one and projective dimension
one. A square free presentation identifies its initial Fitting
ideal with its characteristic ideal by localization. For zero
both are the unit ideal. Apply this to \(P_b\) and the free
rank-one image \(Z_b^{\rm quot}\), which is cyclic by projection
of \(T\) onto a rational sign line and nonzero by reciprocity.
This completes the proof.
\end{proof}

In particular the real module \(D_b^\infty\) in
\eqref{eq:realexact} may have a nontrivial divisor even when
\(K_b^\infty\) has none. The real index in
Theorem~\ref{th:ordinary} and the norm index in
\eqref{eq:coinexcess} account for this distinction.

\section{The integral image on the full tower}\label{sec:rawtower}

We keep the action of \(\delta\) throughout. The next result
determines the largest part of the Kato source giving integral
classes at all height-one primes at once. It also separates the
obstruction in height one from any remaining finite group.
For the residual case of interest we then compute a Fitting ideal
over \(\mathcal B\) itself.

Use \(W,Q,Y,\mathcal Y\) with either support of
Section~\ref{sec:quotient}. Double duals here are over \(\Lambda\)
until indicated otherwise. Let \(i=\ell_\cO(T/(T^++T^-))\),
\(e=v_\varpi(2)\). Take the common coordinates \(U_0,U_1\) of
Proposition~\ref{prop:line} at open support, also when studying
the primitive lattice. Define
\begin{equation}\label{eq:rawdef}
 \begin{gathered}
 j=
 \begin{cases}
  \max\{0,i-\epsilon\},&\text{for a residual character filtration},\\
  0,&\text{for absolutely irreducible reduction},
 \end{cases}
 \qquad \epsilon=\min\{e,v_{(\varpi)}(U_0-U_1)\},\\
 T^\circ=T^++T^-+\varpi^jT,\qquad
 \mathcal Y^\circ=\Lambda\,Y(T^\circ),\qquad Z=W\cap\mathcal Y .
 \end{gathered}
\end{equation}
The filtration may be taken after residue field extension.
The source \(T^\circ\) is a lattice stable under conjugation.
We require no stability under other Galois elements for this
submodule of Betti inputs. The integer \(j\) here concerns
the full tower in height one. The integer in
\eqref{eq:closedtest} concerned one branch at the closed point.

\begin{theorem}\label{th:raw}
For both open and primitive support the following identities
hold on every stable lattice, without \(\mathrm N_0\).
\begin{align}
 \operatorname{Fitt}_{0,\Lambda}(W/Z)
          &=(\varpi^j U_0 U_1)\operatorname{char}_\Lambda Q,
                \label{eq:rawfit}\\
 \mathcal Y\cap W^{**}&=\mathcal Y^\circ,\qquad
 \mathcal Y/\mathcal Y^\circ\simeq\Lambda/\varpi^j\Lambda,
                \label{eq:badquot}
\end{align}
where \(\delta\) acts trivially on the last quotient.
The remaining obstruction \(\mathcal Y^\circ/Z\) is finite.
It vanishes when \((T/\varpi T)^G=0\). For fixed \(f\) and
coefficient place one can add a single good odd prime to the
open support so that, simultaneously for every stable lattice
over every finite coefficient extension,
\begin{equation}\label{eq:uniformfull}
            Z=\mathcal Y^\circ .
\end{equation}
In particular at this enlarged support full containment is
equivalent to \(j=0\).
\end{theorem}

\begin{proof}
Both generic signs are nonzero, so \(Y\) identifies
\(T\otimes\Lambda\) with the free lattice \(\mathcal Y\),
with \(\delta\) acting by \(-c\) on the input. At all
height-one primes away from two this lattice lies in \(W\).
At the vertical prime the obstruction has length \(j\)
by Theorems~\ref{th:fulltower} and~\ref{th:intersect}, and
homothety in the absolutely irreducible case. The vertical
comparison holds for primitive support by the invertible
Euler factors over \(A[\Delta]\). The images of both actual
eigenlines are integral there. Indeed in the character case
\(E_sY\) acts on them by integral eigenvalues, and in the
other case the entire lattice is integral.

Quotienting first by the saturated rank-one sublattice \(T^-\)
shows that \(T/(T^++T^-)\) is cyclic of length \(i\).
Thus after localization the obstruction is the quotient of
\(A/\varpi^i A\) of length \(j\). Its kernel in this cyclic
module is exactly the image of multiplication by \(\varpi^j\).
Contract back to \(\Lambda\), using
\(\varpi^j A\cap\Lambda=\varpi^j\Lambda\). Since \(W^{**}\) is
the intersection of the height-one lattices, this proves
\eqref{eq:badquot}. On the quotient \(c\) is the identity
because \((1-c)T\subset T^-\), and \(2\) acts by zero since
\(j\le i\le e\). Hence \(-c\) also acts as the identity.

At each height-one prime the difference of the lengths of
\(W/Z\) and \(\mathcal Y/Z\) is the valuation of
\(\det\mathcal Y\) relative to \(\det W\), by taking indices
from the common sublattice. The exterior calculation of
Theorem~\ref{th:fulltower}, with the inverse determinant
computed in the DVR, gives this valuation as
\(v_{\mathfrak p}(U_0U_1)+\ell_{\mathfrak p}Q_{\mathfrak p}\).
For primitive support the Euler divisors on both sides cancel
by the same support comparison. The length of \(\mathcal Y/Z\)
is zero there away from two and is \(j\) at \((\varpi)\).
The last paragraph of the proof of Theorem~\ref{th:coin}
applies with \(M_0=W,L_0=\mathcal Y\), proving
\eqref{eq:rawfit}.

For the assertion in codimension two we have injections
\[
   \mathcal Y^\circ/Z\lhook\joinrel\longrightarrow
    W^{**}/W\lhook\joinrel\longrightarrow
              (V_f/T)^{\ker\chi_{\rm cyc}}=:N_i .
\]
Here \(W^{**}/W\) is finite. To verify the second inclusion
work at open support using \(G_i\) and its ordinary cochains.
They have a perfect model in degrees zero through two over
\(\Lambda\), by the induced calculation of
Theorem~\ref{th:fulltower}. As in \eqref{eq:cohQ}, local
cohomology identifies \(W^{**}/W\) with a submodule of the
degree-zero kernel of this model tensored with
\(H^2_{\mathfrak m}(\Lambda)\). Identify the latter coefficient
with the continuous dual used there. Invariants are functionals
\(\varphi\) satisfying
\(\varphi([\Psi(g)]u)=g\varphi(u)\) for \(g\in G_i\).
Evaluation at \(1\) gives \(N_i\), since
\(\ker(\Psi|_{G_i})=\ker\chi_{\rm cyc}\). This is equivariant
for \(\Gamma\) and for the involution. Indeed conjugation acts
on the values by \(c\) and fixes the principal variable. All
connecting maps are natural, as can also be seen by using the
induced coefficient for the free model. Thus the full
cyclotomic group acts on \(N_i\) by lifts. The calculation works
for the primitive \(W\) by its identification with the open
degree-one module.

If \(N_i\ne0\), its \(\varpi\)-torsion is a nonzero residual
subspace with action through a finite \(2\)-group. Its
invariants are nonzero by nilpotence of the augmentation ideal.
This proves the asserted vanishing in the absence of global
fixed vectors.

For uniformity repeat the integral group algebra argument of
Corollary~\ref{cor:extra}, this time with
\(\ker\chi_{\rm cyc}\). The two-sided ideal generated by
\(g-1\) for this kernel in the rational image algebra is
nonzero by absolute irreducibility and commutativity of the
cyclotomic quotient. The image algebra is the full matrix
algebra. Clearing denominators in an expression for the identity
therefore gives a single \(2^n\) killing \(N_i\) for all the
lattices in question. The ideal acts by zero on these invariants
because the kernel is normal.

Take a good \(q\) outside the chosen support with
\(q\equiv1\bmod 2^n\). Write \(D_q=[q]\in\mathcal B\)
for the full cyclotomic element and \(d_q\) for the determinant
of arithmetic Frobenius on \(T\). On \(N_i\) that Frobenius
acts as \(D_q\), so Cayley--Hamilton gives
\[
 P_{f,q}(q^{-1}D_q^{-1})
           =(1-q^{-1})(1-q^{-1}d_qD_q^{-2}) .
\]
This factor kills \(N_i\). Inflation preserves \(W\).
The supported class acquires this factor and \(j\) is
unchanged by Proposition~\ref{prop:line}. Hence the new
\(\mathcal Y^\circ\) lies in \(W\), and \eqref{eq:badquot}
gives \eqref{eq:uniformfull}. Existence of \(q\) follows from
Dirichlet's theorem.
\end{proof}

\subsection{A Fitting ideal over the unsplit group ring}

For an ideal of \(\mathcal B\) containing a nonzerodivisor,
let \(I^{\rm ref}\) denote its double dual over \(\mathcal B\)
in the total quotient ring. This retains the integral order at
the vertical prime. In fact the coefficient of the identity in
a product gives a perfect \(\Lambda\)-pairing on \(\mathcal B\).
By adjunction the \(\mathcal B\)-double dual is the
\(\Lambda\)-double dual with its induced action. Explicitly a
\(\Lambda\)-functional \(l\) corresponds to the
\(\mathcal B\)-functional \(v\mapsto l(v)+l(\delta v)\delta\).
Consequently the reflexive ideal is determined by its
localizations at all height-one primes of \(\Lambda\), keeping
\(\Delta\) in each. Write
\(\mathfrak F(L)=\operatorname{Fitt}_{0,\mathcal B}(L)\).

\begin{theorem}\label{th:ringfit}
Suppose the residual representation has a filtration by
characters. With either support, form the following ideal in
\(\mathcal B\) using the common orientation of \eqref{eq:rawdef}.
\begin{equation}\label{eq:bigideal}
 \begin{aligned}
 J_{i,j}(U)=\big(&\varpi^j U_0U_1,\ (1+\delta)U_0,\
           \varpi^j(1-\delta)U_1,\\
     &\varpi^{j-i}\big((1+\delta)U_0+(1-\delta)U_1\big)\big).
 \end{aligned}
\end{equation}
The last generator is integral. One has
\begin{equation}\label{eq:ringfit}
   \mathfrak F(W/Z)^{\rm ref}
             =\big(J_{i,j}(U)\,\mathfrak F(Q)\big)^{\rm ref}.
\end{equation}
Under \(\mathrm N_0\) this simplifies to
\begin{equation}\label{eq:ringunit}
 \begin{gathered}
 \mathfrak F(W/Z)^{\rm ref}
       =\big((\varpi^j,1-\delta)\,\mathfrak F(Q)\big)^{\rm ref},\\
 (W/Z)_A\simeq(\mathcal Y/Z)_A
              \simeq A[\Delta]/(\varpi^j,1-\delta).
 \end{gathered}
\end{equation}
Thus when \(i\le\epsilon\) the unsplit reflexive Fitting
ideals of \(W/Z\) and \(Q\) agree under the numerical input.
In particular this holds on the modular image lattice. No
congruence of the two independently trivialized signed series
is used.
\end{theorem}

\begin{proof}
The definition of \(j\) gives
\(\varpi^j(U_0-U_1)\in\varpi^i\Lambda\). Since \(i\le e\), this also
holds with the sum in place of the difference. This proves
integrality. At primes away from two, the two evaluations
of \(J_{i,j}(U)\) are exactly the principal ideals of the
respective \(U_b\). There the signs are direct factors and
the real error vanishes. The length calculation of
Theorem~\ref{th:coin} proves \eqref{eq:ringfit} there.

At \((\varpi)\) use \(E_s\) to identify \(W_A\) with
\(T\otimes A\), with \(\delta\) acting as \(-c\), and recall
\(Q_A=0\). On the eigenlines the map is given by \(U_b\)
times the signs of a single unit of \(A[\Delta]\), by the
proof of Theorem~\ref{th:intersect}. This remains true for
primitive support because its Euler comparison uses a unit of
that same ring. Composing with the inverse of the unit does
not affect the cokernel up to isomorphism.

In rational sign coordinates for \(c\), ordered positive then
negative, write a basis of \(T\) as \(v=(1,z)\),
\(t=(0,\varpi^i z)\), as in Theorem~\ref{th:intersect}. In
this basis \(T^\circ\) is spanned by \(\varpi^j v,t\).
By \eqref{eq:badquot}, \(Z_A=\mathcal Y^\circ_A\).
A presentation of \((W/Z)_A\) over \(A[\Delta]\) with
generators \(v,t\) has matrix
\[
  \begin{pmatrix}
    1+\delta&0&\varpi^j U_1&0\\
    -2/\varpi^i&\delta-1&\varpi^{j-i}(U_0-U_1)&U_0
  \end{pmatrix}.
\]
Indeed the first two relations present the action of \(-c\)
on an \(A\)-free module with the indicated basis. They reduce
every expression to an \(A\)-linear combination of the two
generators, which are independent before adding the image.
The last two columns are precisely that image, since the
operator in rational coordinates is
\(\operatorname{diag}(U_1,U_0)\). Its input is stable under
\(-c\). The nonzero minors give \eqref{eq:bigideal} up to
signs. This proves \eqref{eq:ringfit} at the last prime and
hence after reflexive hull globally.

Under \(\mathrm N_0\) both \(U_b\) are units. The last
relation eliminates \(t\), leaving exactly
\(1+\delta,\varpi^j\) on \(v\). Since \(2\in\varpi^j\cO\), this is
the ideal \((1-\delta,\varpi^j)\). The vertical assertion on the
other quotient follows from \eqref{eq:badquot} and finiteness
of \(\mathcal Y^\circ/Z\). Equivalently in
\eqref{eq:bigideal} the first two generators already give
\((\varpi^j,1-\delta)\), and the last belongs to this ideal by
writing its parenthesis as
\(2U_0+(\delta-1)(U_0-U_1)\). This proves
\eqref{eq:ringunit}. On the modular lattice \(j=0\) by
Proposition~\ref{prop:congruence}.
\end{proof}

These assertions distinguish three types of integral information.
The two sign quotients have the equality in \eqref{eq:coinfit}
with trivial correction for a residual character filtration
under \(\mathrm N_0\). The full quotient retains the cyclic
error \eqref{eq:ringunit} when \(j>0\). Finally, generation of
the normalized determinant over the full sign ring requires
precision \(e\) in \eqref{eq:precision}, even if the index of
the particular lattice under study is smaller.

\section{The local first variation and the height}\label{sec:jet}

Throughout the remaining analytic and arithmetic sections take
\(p=2\), \(E/\Qp\) finite of characteristic zero with integers
\(\cO\) and \(R=E[[X]]\), as in Section~\ref{sec:integral}.
We retain the hypotheses of Section~\ref{sec:integral}. Assume in
addition that \(V\) is de Rham at \(p\), that
\[
 D_{\rm cris}(V)=D_{\rm cris}(V^\dagger)=0,\qquad
 \dim_E\Fil^0 D_{\rm dR}(V)=1,
\]
and use Bloch--Kato finite conditions. Put
\(D_V=D_{\rm dR}(V)\), \(H=\Fil^0D_V\), \(t_V=D_V/H\).
Fix a section \(\mathfrak s:t_V\to D_V\) and
\(0\ne\alpha\in H\). Take
\[
 \ell=\ell_\alpha=\exp^*/\alpha,\qquad d=d_\alpha
 \quad\text{in \eqref{eq:scale}.}
\]
The two finite lines are orthogonal complements, and the exponential
is an isomorphism from the tangent quotient onto the finite line,
by \cite[Theorems 1.14--1.15 and Corollary 1.16]{Nek}. Write
\(\log_V\) for its inverse. By exponential adjunction,
\begin{equation}\label{eq:dalpha}
 d_\alpha=\pm\langle\alpha,\log_{V^\dagger}y_0\rangle .
\end{equation}
We use the dual exponential with the logarithm of the cyclotomic
character, as in \cite[Proposition II.5]{Ber}. In particular
\eqref{eq:dalpha} involves no division by \(\log_p\gamma\).

\subsection{The two lifts}

For a local finite class \(y\) of \(V^\dagger\), let \(Y_y\) be its
extension of \(E\) by \(V^\dagger\). Write \(Y_y^\dagger=Y_y^\vee(1)\).
Finiteness gives a lift of \(1\) to \(D_{\rm cris}(Y_y)\), unique
and Frobenius fixed since \(D_{\rm cris}(V^\dagger)=0\). Its
annihilator in the dual realizes a section
\(a_y:D_V\to D_{\rm dR}(Y_y^\dagger)\). For \(x\in H^1_f(\Qp,V)\)
put
\begin{equation}\label{eq:lifts}
 s_y(x)=\exp_{Y_y^\dagger}
 \big(\operatorname{pr}a_y\mathfrak s\log_V(x)\big),
\end{equation}
where \(\operatorname{pr}\) passes to the tangent quotient.
The extension is de Rham, since the defining finite cocycle
splits over \(B_{\rm cris}\). The only crystalline part of
\(Y_y^\dagger\) comes from \(E(1)\), so the same exponential
isomorphism applies. Formula \eqref{eq:lifts} is the Hodge lift
in \cite[\S2]{Hex} and \cite[(1.1)]{Pol}.

Here are our cochain conventions. Write
\((x\cup y)(g,h)=x(g)(g y(h))\) for evaluation in \(E(1)\).
A lift of \(x\) to \(Y_y^\dagger\) has the form
\begin{equation}\label{eq:b}
 g\longmapsto\big(x(g),b(g)-x(g)(y(g))\big),
                 \qquad db=-x\cup y .
\end{equation}
Indeed \(g(u,z)=(gu,gz-(gu)(y(g)))\) in the splitting determined
by \(y\). Substitution gives \eqref{eq:b}. Write \(b_p^0(x,y)\)
for a central cochain giving \eqref{eq:lifts}.

For \(x\in\mathcal S(V)\) and \(y\in\mathcal S(V^\dagger)\),
there is a unique cohomology class \(\widetilde x\) lifting
\(x\) to \(Y_y^\dagger\) finite everywhere. For existence, the
global obstruction \(x\cup y\) vanishes by local orthogonality
and the injection of \(H^2(G_{\Q,S},E(1))\) into the sum of local
groups by reciprocity. Start with any global lift. At \(q\ne p\)
in \(S_0\) compare it to zero and at \(p\) to \eqref{eq:lifts}.
The differences are uniquely classes of \(H^1(\Q_q,E(1))\)
since \(H^0(\Q_q,V)=0\). In this last group the finite subgroup
is the kernel of the Kummer valuation. Its image is exactly the
intersection with the finite condition on \(Y_y^\dagger\).
At \(p\) this follows by \(D_{\rm cris}(V)=0\) after tensoring
the extension with \(B_{\rm cris}\). At \(q\ne p\) the local
class \(y_q\) is zero and the extension splits. Now
\[
 H^1(G_{\Q,S},E(1))=\Z[S_0^{-1}]^\times\otimes_{\Z} E
       \xrightarrow{\ (\operatorname{ord}_q)_q\ }E^{S_0}
\]
is an isomorphism by Kummer theory over \(\Q\).
Adjust all valuations at once. This also gives uniqueness.

For \(b\) representing this global lift put
\begin{equation}\label{eq:hodge}
 h_{\mathfrak s}(y,x)=
       \log_p\big[ b_p^0(x_p,y_p)-b|_p\big].
\end{equation}
This is the Hodge height with dual argument first and idelic
logarithm \(+\log_p\) at \(p\), \(\log_p p=0\), as in
\cite[(1.1)]{Pol}. In \eqref{eq:hodge} the difference is the
Kummer class of \(s_{y_p}(x_p)-\widetilde x_p\). The difference is always a cocycle. The other local terms vanish for the chosen lift.

\subsection{Matching the relative sign}

The inverse action has expansion
\[
 [\Psi(g)]^{-1}=1+X\xi(g)\pmod{X^2},\qquad
                  \xi=-\frac{\log_p\chi_{\rm cyc}}{4} .
\]
A cocycle \(x+Xt\) modulo \(X^2\) thus satisfies \(dt=-\xi\cup x\).
For \(x\) finite at \(p\) prescribe the first variation of \(J\)
on this local cocycle by
\begin{equation}\label{eq:jet}
 J(x+Xt)\equiv
 \frac{X}{d_\alpha}\inv_p\big(\xi\cup b_p^0(x,y_0)+t\cup y_0\big)
               \pmod{X^2}.
\end{equation}
We call a lift of \(\ell_\alpha\) satisfying \eqref{eq:jet}
admissible. This is the dyadic version of the prescription of
\cite[\S2]{Hex}. In every occurrence of the deformation
denominator we use \(\log_2\gamma=4\), since the principal
group at two is \(1+4\Z_2\).
The differential of the first summand is \(\xi\cup x\cup y_0\)
and that of the second is its negative. For \(x\mapsto x+de\)
one can take \(t\mapsto t+\xi\cup e\) modulo a coboundary and
\(b_p^0\mapsto b_p^0-e\cup y_0\). For \(y_0\mapsto y_0+de'\)
one can add \(x\cup e'\) to \(b_p^0\), changing the sum by
\(-d(t\cup e')\). These changes follow from \eqref{eq:b}.
Changing the representative of the lift over fixed \(x\) adds a
coboundary to \(b_p^0\), since \(H^0(\Qp,V)=0\).
Scaling \(y_0\) scales the expression in parentheses and
\(d_\alpha\) together by functoriality of the lift. The expression
is linear in \(x+Xt\), and on \(Xt\) it gives \(X\ell_\alpha(t)\).
Choosing an \(R\)-basis lifting a basis of the finite line and a
complement therefore gives admissible \(J\).

\begin{proposition}[Comparison of pairings]\label{prop:height}
For every admissible \(J\) one has, with a single orientation sign,
\[
            \beta_J(y,x)=\pm 4^{-1}h_{\mathfrak s}(y,x).
\]
This holds also on classes with zero localization at \(p\).
\end{proposition}

\begin{proof}
The calculation of \cite[Proposition 16.1]{PartII} is over the
coefficient field and applies with the following two changes.
After inverting $2$ the real filling is quasi-isomorphic to real
cochains, also over the dual numbers. The real primitive is zero
since $\xi|_{\R}=0$, and the real contribution to the compact trace
vanishes. The infinitesimal cocycle is now
$\xi=-\log_2\chi_{\rm cyc}/4$ instead of
$-\log_p\chi_{\rm cyc}/p$. The same cochain differential and
\eqref{eq:jet} reduce the compact trace to
$\inv_2(\xi\cup(b_p^0-b|_2))$; local reciprocity and
\eqref{eq:hodge} give the factor $4^{-1}$ with the common orientation
sign. The argument includes the zero-localization case.
\end{proof}

\section{The central branch and minimal interpolation}\label{sec:central}

Let \(f\) be a normalized cuspidal newform of even weight
\(k=2c\ge2\) and arbitrary nebentype. Suppose the local component at \(p=2\) is supercuspidal. Fix embeddings into
\(\C\) and \(\overline{\Q}_p\), and a coefficient field \(E\) as
above, enlarged when needed. Write \(V_1(f)\) for the
cohomological realization and \(f^*\) for the conjugate newform.
Take
\begin{equation}\label{eq:central}
 a=c-1,\qquad T=T_{f,{\rm ar}}(1-c),\qquad
 V=V_1(f)^\vee(1-c)=V_1(f^*)(c),\qquad
 V^\dagger=V_1(f)(c),
\end{equation}
where \(T_{f,{\rm ar}}\subset V_1(f)^\vee\) is any stable lattice.
The set \(S\) contains infinity, \(p\), the level and every ramified
prime. At \(q\ne p\) write
\[
 P_{f,q}(Z)=\det(1-Z\operatorname{Fr}_{q,{\rm geom}}
                           \mid V_1(f)^{I_q}).
\]
The identifications and local polynomials are those of
\cite[(14.10.1)--(14.10.5)]{Ka}. In particular the reciprocal roots
have absolute value \(q^{c-1/2}\) or \(q^{c-1}\) for both forms.
After twisting by \(c\), neither plane has local invariants.
At \(p\) local-global compatibility gives an absolutely irreducible
Weil representation. Its monodromy is zero and its inertia
invariants vanish, since otherwise it would be unramified and
geometrically reducible. This argument also applies to every
character twist. Thus \(D_{\rm cris}\) is zero for both planes
and the Euler factor at \(p\) is one. Their filtration jumps
are \(-c,c-1\) by modular de Rham comparison
\cite[\S\S9.2--9.4]{Ka}. This verifies the local hypotheses
of Sections~\ref{sec:integral} and~\ref{sec:jet}.

\subsection{Integral transport from arithmetic index one}

Put \(\Delta=\{\pm1\}\), \(\omega=\eta\) the sign character and \(\sigma=(-1)^a\). Choose an algebraic
primitive generator \(e^\sigma\) of the \emph{projected}
\(\sigma\)-lattice of \(f^*\), that is the image of
\((1+\sigma c_\infty)/2\) on the Betti lattice transported
from \(T(-c)\), with \(c_\infty\) complex conjugation.
Put \(\delta_T\cO=\mathfrak d_\infty(T)\).
For an actual eigenlattice generator replace \(\delta_T\)
in the class and leading formulas by \(2\). Indeed the two
inputs after Tate transport are \(\delta_T t^-/2\) and
\(t^-\), respectively, up to integral units. We never project
modulo 2. The rational sign
line is one-dimensional by \cite[pp.~161--162]{Ka}. One may scale
an algebraic vector to the required valuation, since the algebraic
elements of a finite \(p\)-adic field are dense. Let \(z^{(p)}\)
be Kato's rational cyclotomic class on this vector, transported by
the Tate twist \(c\) and projected to the trivial tame branch
\cite[Theorem 12.5(1)]{Ka}. Only the factor at \(p\) is omitted.
For \(\langle q\rangle=q/\omega(q)\) put
\begin{equation}\label{eq:ES}
 E_S(X)=\prod_{\substack{q\in S_0\\q\ne p}}
       P_{f,q}\big(q^{-c}[\langle q\rangle]^{-1}\big),
 \qquad z^S=E_S(X)z^{(p)} .
\end{equation}

\begin{proposition}[Central transport]\label{prop:transport}
Assume \(\mathrm N_0\) of Section~\ref{sec:num}.
The generic complex in Section~\ref{sec:integral} has only a line
in degree one and
\begin{equation}\label{eq:mc}
 z^S=\delta_T U(X)w,\qquad U(X)\in\Lambda^\times .
\end{equation}
This holds in generic cohomology for every \(T\) in
\eqref{eq:central}, also if its reduction has fixed vectors.
\end{proposition}

\begin{proof}
In Section~\ref{sec:kato} the arithmetic representation is
\(V_1(f^*)(k-1)\), the branch \(b\) tensors it by \(\omega^{-b}\)
and the group-ring action is inverse principal. Take \(b=a\)
modulo 2. Apply the integral automorphism
\[
               [u]\longmapsto u^a[u]\qquad(u\in\Gamma)
\]
of \(\Lambda\), with inverse given by exponent \(-a\). This inserts
\(\Psi^{-a}\) in the coefficient action. The resulting twist is
\(\omega^{-a}\Psi^{-a}=\chi_{\rm cyc}^{1-c}\), so the new
representation is exactly \eqref{eq:central}. The same
automorphism takes the old argument of \(P_{f,q}\) to
\[
 q^{-1}\omega(q)^{-a}\langle q\rangle^{-a}
          [\langle q\rangle]^{-1}=q^{-c}[\langle q\rangle]^{-1}.
\]
The untwisted input sign there is \((-1)^{k+b}=\sigma\).
A negative line after the twist by \(c\) corresponds to this same
sign, since \((-1)^c\sigma=-1\).

For the class itself, use one compatible tower of primitive roots
of unity for all Tate transports. At cyclotomic level the twist
maps multiply the coefficient by the corresponding tensor power
of this tower. Changing a twist by \(-a\) changes the Galois
action on the twisted vector by \(\chi_{\rm cyc}^{-a}\).
Equivalently the image of a group-ring translate of the old
vector is the translate of its image multiplied by
\(\chi_{\rm cyc}^{a}\). On \(\Delta\) this takes the old
\(\omega^a\)-component to the trivial component, and on \(\Gamma\)
it is exactly the displayed automorphism. This is the twist
in \cite[Theorem 12.5(1)]{Ka}. The chosen projected
lattice is preserved under this identification, since the
conjugation actions after twisting match. These identifications
carry the supported class to \eqref{eq:ES}. Generic concentration
and the unit identity of Theorem~\ref{th:main} transfer by
flat base change, including the real condition. The projected
input contributes precisely \(\delta_T\). The
choice of topological generator of \(\Gamma\) only changes the
coordinate. No assertion about an integral representative of
\(z^{(p)}\) is required.
\end{proof}

\subsection{Critical values and the surviving local class}

Let \(\alpha\in S(f^*)\) be a nonzero algebraic de Rham vector,
used also in \(H=\Fil^0 D_V\), and normalize the period by
\begin{equation}\label{eq:period}
 \operatorname{per}_{f^*}(\alpha)^\sigma
      =(2\pi i)^{k-1}\Omega^\sigma e^\sigma .
\end{equation}
Here \(i=\sqrt{-1}\) in complex period factors. For
\(1\le j< k\) and \(\chi\) of \(p\)-power conductor \(p^n\)
with \(\chi|_\Delta=\omega^{j-c}\), use the dyadic version of the nodes in
\cite[(2.5)--(2.7)]{Hex}
\begin{equation}\label{eq:nodes}
 X_{j,\chi}=\gamma^{j-c}\chi^{-1}(\gamma)-1,\qquad
 A_{j,\chi}=\frac{p^{nj}}{\tau(\chi)}
   \left[\frac{(j-1)!\,L^{(p)}(f,\chi,j)}
               {(2\pi i)^j\Omega^\sigma}\right]_p .
\end{equation}
The bracket uses the chosen \(p\)-adic embedding.
The Gauss sum \(\tau(\chi)\) is the \(p\)-adic image of
\(\sum_{u\bmod p^n}\chi(u)\exp(2\pi i u/p^n)\).
Use the actual conductor and \(p^n=\tau(1)=1\) at the trivial
character. In particular the nontrivial
character of \(\Delta\) alone has conductor 4. A character
whose principal part has order \(2^m\), \(m\ge1\), has
conductor \(2^{m+2}\) regardless of its sign.
The superscript omits the factor at \(p\).
Every sign \((-1)^{k-j-1}\chi(-1)\) is \(\sigma\). Hence
\cite[Theorem 12.5(1)]{Ka} applied to \(f^*\) gives algebraicity,
since the complex power \((2\pi i)^{k-j-1}\) there divided by
the period coefficient in \eqref{eq:period} gives
\((2\pi i)^{-j}/\Omega^\sigma\).

Since all \(P_{f,q}(q^{-c})\ne0\), define
\begin{equation}\label{eq:localz}
 z_p=\loc_p z^{(p)}=E_S(X)^{-1}\loc_p z^S\in\mathcal H .
\end{equation}
The inverse is taken over \(R\). In particular
\begin{equation}\label{eq:centre}
             A_{c,1}=a!\,\ell_\alpha(z_p\bmod X)
\end{equation}
by the same reciprocity law with the trivial character.

We give a nonvanishing check directly at the central weight.
By \cite[Theorem 13.5(2)]{Ka} for the set \(\{p\}\),
infinitely many finite characters \(\chi\) trivial on \(\Delta\)
have \(L^{(p)}(f,\chi,c)\ne0\). At twist \(k-c=c\), the sum
weighted by \(\chi\) in the reciprocity law selects the
\(\chi^{-1}\)-component of the transported class. Its input
sign is \((-1)^{c-1}\). Thus the local class before completion
has nonzero specialization at infinitely many
\([u]\mapsto\chi^{-1}(u)\). An annihilator in
\(\Lambda[1/p]\) would vanish at all these characters, impossible
for a nonzero element by Weierstrass preparation. The resulting
free cyclic submodule survives localization at \((X)\) and
flat completion. Hence \(z_p\ne0\). No evaluation of an arbitrary
formal series in \(R\) at a noncentral character is used.

\subsection{The prescribed interpolation for arbitrary reduction}

Write \(F(X)\) for Fan's critical interpolation
\cite[(11.5)--(11.7)]{Fan} at multiplicative coordinate
\(\gamma^a(1+X)\) and component \(\eta_0=\omega^a\), scaled to
\eqref{eq:period}. Indeed
\(x^{j-1}\chi^{-1}|_\Delta=\eta_0\) and
\((-1)^{j-1}\chi(-1)=\sigma\). Propositions 2.4 and 11.1 of
\cite{Fan} use one period of this sign. Its ratio to ours is
algebraic by comparing one nonzero central twist, so one scaling
works for all nodes. These propositions use a signed modular
symbol for a newform and require no residual irreducibility. In the notation
of that source the depth offset is \(e=2\) and
\(\Delta_p=\{\pm1\}\). Its uniform symbol bound includes
the bounded loss from the rational sign projector at two.
They give a nonzero analytic function with the values
\eqref{eq:nodes} and growth
\(\|F\|_\rho=O((1-\rho)^{1-k})\) on Gauss discs near the
boundary. The coefficients lie in a fixed finite extension by the
signed symbol construction. We may enlarge \(E\) throughout,
extending all lattices. Fitting ideals commute with that extension,
and equality of original ideals descends by faithful flatness.

Here is an equivalent way to recover this \(F\) using only
\eqref{eq:nodes}. For \(0\le i\le k-2\) and \(\zeta\) of
\(p\)-power order let \(A_i(\zeta)=A_{i+1,\chi}\), with
\(\chi^{-1}(\gamma)=\zeta\) and the prescribed tame part. Put
\[
 \begin{aligned}
 S_{i,m}(Z)&=\frac1{p^m}\sum_{b=0}^{p^m-1}
       \sum_{\operatorname{ord}(\zeta)=p^m}
                    A_i(\zeta)\zeta^{-b} Z^b\qquad(m\ge1),\\
 H_m(Z)&=\frac{p^m\log_p Z}{Z^{p^m}-1},\qquad
 Y_i=\gamma^{a-i}(1+X),\qquad w_X=a+\log_p(1+X)/4 .
 \end{aligned}
\]
Remove the removable singularities of \(H_m\). Then
\begin{equation}\label{eq:F}
 F(X)=\sum_{i=0}^{k-2}
 \left(\prod_{\substack{0\le j\le k-2\\j\ne i}}\frac{w_X-j}{i-j}\right)
 \left(A_i(1)H_0(Y_i)+\sum_{m\ge1}H_m(Y_i)S_{i,m}(Y_i)\right).
\end{equation}
In fact the polynomials of \cite[(11.2)--(11.4)]{Fan} have degree
less than \(p^m\), give \(A_i\) at primitive roots by the finite
character calculation and vanish on lower levels by the zero
fibre sums. Fourier inversion gives the displayed \(S_{i,m}\).
Their coefficients are uniformly bounded by the symbol estimate
there. Dividing \(S_{i,m}\) by \(Z^{p^{m-1}}-1\) preserves this
bound, since its coefficients are finite partial sums. The
remaining cyclotomic polynomial in the denominator of \(H_m S_{i,m}\)
has Gauss norm at least \(|p|_p\) on discs about \(1\). Thus the
terms converge uniformly to zero on strict closed discs, as in
\cite[Proposition 11.1]{Fan}. The actual conductor at \(\zeta=1\)
is handled separately by \(A_i(1)\).

Let \(m=\operatorname{ord}_X(z_p)\), \(\widetilde z=X^{-m}z_p\)
and \(\bar z=\widetilde z\bmod X\ne0\). For any admissible
\(J\) define
\begin{equation}\label{eq:C}
 (h,C_{\mathfrak s}(X))=
 \begin{cases}
 (m,\,a!X^m\ell_\alpha(\bar z)),&\ell_\alpha(\bar z)\ne0,\\
 (m+1,\,a!X^{m+1}[X]J(\widetilde z)),&\ell_\alpha(\bar z)=0 .
 \end{cases}
\end{equation}
The symbol \([X^j]\) extracts a Taylor coefficient. In the
second line \eqref{eq:jet} fixes the coefficient, possibly zero.
This specification only uses the local class and section.
Set
\begin{equation}\label{eq:D}
 D_c(X)=\log_p(1+X)
 \prod_{\substack{1\le j<k\\j\ne c}}
       \frac{\log_p(1+X)-4(j-c)}{4(c-j)}.
\end{equation}
The minimal interpolation with the prescription of
\cite[(2.12)--(2.13)]{Hex} and dyadic logarithmic scale is
\begin{equation}\label{eq:minimal}
 \begin{aligned}
 Q_{\min}&=\left[(C_{\mathfrak s}-F)/D_c\right]_{<h},&
 F_{\min}&=F+D_c Q_{\min},\\
 L^{\min}_{p,\mathfrak s}(f,s)&=
 F_{\min}\big(\exp(4(s-c))-1\big).
 \end{aligned}
\end{equation}
Truncate at degrees strictly less than \(h\), taking zero for
\(h=0\). No rank or regulator occurs in this definition.

\begin{proposition}\label{prop:interpolation}
For any residual representation, \(F_{\min}\) is nonzero, has
the values and growth above and is the unique correction by
\(D_c\) times a polynomial of degree \(<h\) with Taylor expansion
\(C_{\mathfrak s}\) modulo \(X^{h+1}\). In the central completion
one has
\begin{equation}\label{eq:rows}
 \{a!J(z_p): J\text{ admissible}\}
      =C_{\mathfrak s}+X^{h+1}R,\qquad
                    F_{\min}\in C_{\mathfrak s}+X^{h+1}R .
\end{equation}
\end{proposition}

\begin{proof}
The zero set of \(D_c\) consists of the simple nodes
\eqref{eq:nodes} by the kernel of the logarithm. Also
\(D_c=X+O(X^2)\) and \(C_{\mathfrak s}(0)=F(0)\) by
\eqref{eq:centre}. Division gives the unique polynomial and
the central congruence. Each logarithmic factor has Gauss norm
\(O((1-\rho)^{-1})\), so the correction respects the growth.
Nonzero critical values ensure nonvanishing. This proves the
analytic assertion by the prescription in \cite[\S2.7]{Hex},
using the indicated construction. The source itself
requires an odd prime and imposes a residual condition. The
construction above checks the dyadic replacements directly.

One inclusion in \eqref{eq:rows} follows from \eqref{eq:C}.
For the other, extend \(\widetilde z\) to a basis of \(\mathcal H\).
Changing \(J(\widetilde z)\) by any element of \(X^{h+1-m}R\)
realizes every desired tail since \(a!\) is invertible in \(E\).
When \(h=m+1\) this preserves the entire first variation.
When \(h=m\) take the other basis vector to lift the finite line
and leave its value fixed. In that case the change on an element
reducing to the finite line is divisible by \(X^2\) as well.
Thus all the changes are admissible.
\end{proof}

\section{A finite Fourier characterization at two}\label{sec:fourier}

We verify the four conditions of \cite[Theorem A]{Hex} with the
dyadic changes of variables. This also distinguishes the chosen
function from the other analytic functions with the same critical
values and growth. We use no unit or height nondegeneracy claim
in this section.

Put \(d=k-2=2a,\ Y=1+X,\ t_i=\gamma^{a-i}\) and
\[
 \lambda_i(w)=\prod_{\substack{0\le j\le d\\j\ne i}}
                  \frac{w-j}{i-j},\qquad w_X=a+\frac{\log_2 Y}{4}.
\]
Let \(F_i(Z)\) be the last parenthesis of \eqref{eq:F} evaluated at \(Z\).
Then \(F(X)=\sum_i\lambda_i(w_X)F_i(t_iY)\).
For \(N\ge0,\ M=2^N\), use all \(M\)-th roots of unity and put
\[
 \begin{gathered}
 \mathcal D_{N,b}(u)=M^{-1}\sum_{\zeta^M=1}\zeta^{-b}u(\zeta),
 \qquad c_{i,N}(b)=\mathcal D_{N,b}(A_i),\qquad
 P_{i,N}(Z)=\sum_{b=0}^{M-1}c_{i,N}(b)Z^b .
 \end{gathered}
\]
Here \(A_i\) uses the actual conductors of \eqref{eq:nodes}.
For \(0\le b<M\) define
\begin{equation}\label{eq:dytest}
 \begin{aligned}
 \mathcal R_N(b;G)&=
  \mathcal D_{N,b}\big(\zeta\mapsto\zeta G'(\zeta-1)\big)
                         -(b-M/2)c_{a,N}(b)\\
   &\quad -\tfrac14\sum_{i\ne a}
         \lambda_i'(a)H_N(t_i)t_i^b c_{i,N}(b).
 \end{aligned}
\end{equation}
The term \(M/2\) comes from differentiating a kernel, whereas
\(1/4\) comes from the logarithmic scale.

\begin{theorem}\label{th:fourier}
The function \(F_{\min}\) is the unique analytic function \(G\)
on the open disk, over a finite extension of \(E\), satisfying
all four conditions
\begin{enumerate}
\item \(G(X_{j,\chi})=A_{j,\chi}\) at all critical nodes,
\item \(\|G\|_\rho=O((1-\rho)^{1-k})\) as \(\rho\to1^-\),
\item \(G\equiv C_{\mathfrak s}\pmod{X^{h+1}}\),
\item \(\displaystyle\lim_{N\to\infty}
          \max_{h\le b<2^N}|\mathcal R_N(b;G)|_2=0\).
\end{enumerate}
In fact, with \(B\) a common bound for the norms of the
coefficients of all \(S_{i,n}\) in \eqref{eq:F}, and \(M>h\),
\begin{equation}\label{eq:dyspeed}
 \left|\mathcal R_N(b;F_{\min})
                -[Y^b]Q_{\min}(Y-1)\right|_2
     \le B\,2^{s_2(a)-N}\qquad(0\le b<M),
\end{equation}
where \(s_2(a)\) is the sum of the binary digits of \(a\).
\end{theorem}

\begin{proof}
We adapt the torsion calculation in \cite{Hex}. For the first
two conditions the set of solutions is
\(F+D_c\,\cO'[[X]][1/2]\), over a chosen common finite
extension with integer ring \(\cO'\). Indeed the quotient by
\(D_c\) is analytic by its simple zero set, and
\[
  \|\log_2(1+X)\|_\rho
     =\sup_{n\ge0}2^n\rho^{2^n}\asymp (1-\rho)^{-1}.
\]
The equality groups coefficients by their valuation, and the
estimate follows by maximizing \(u\rho^u\) over positive reals
and taking a power of two within a factor two below the maximizer.
Each translated logarithm has the same growth at the boundary.
By multiplicativity \(\|D_c\|_\rho\asymp (1-\rho)^{1-k}\).
This proves boundedness of the quotient coefficients as well as
the converse.

For \(G=F+D_c Q\) put
\[
 q_N(b)=\mathcal D_{N,b}\big(\zeta\mapsto Q(\zeta-1)\big).
\]
Since \(\zeta D_c'(\zeta-1)=1\), this is the first term of
\eqref{eq:dytest} for \(G-F\). We claim the uniform estimate
\begin{equation}\label{eq:dyerror}
        |\mathcal R_N(b;G)-q_N(b)|_2
                          \le B\,2^{s_2(a)-N}.
\end{equation}
To see this, first note the finite identity
\[
  H_N P_{i,N}=A_i(1) H_0+\sum_{1\le n\le N}H_n S_{i,n}.
\]
After division by \(H_N\) each term on the right is a polynomial
of degree \(<M\), since the ratio \(H_n/H_N\) is
\(2^{n-N}\sum_{v=0}^{2^{N-n}-1} Z^{v2^n}\), equal on
\(\mu_M\) to the indicator of \(\mu_{2^n}\).
The layer polynomial vanishes on the smaller group and gives
the required values on the primitive roots. Interpolation proves
the identity. For any polynomial \(P=\sum d_u Z^u\), the Fourier
coefficient of \(P(t\zeta)\) is
\(\sum_{u\equiv b\bmod M}d_u t^u\).
In particular folding at a unit costs no factor \(2^N\).

At \(Y=\zeta\) one has \(w_X=a\) and \(\lambda_a'(a)=0\) by
symmetry. Differentiating gives
\[
 \zeta F'(\zeta-1)=
      \zeta F_a'(\zeta)+\tfrac14\sum_{i\ne a}
                                 \lambda_i'(a)F_i(t_i\zeta).
\]
Termwise differentiation is justified by uniform convergence on
a slightly larger closed disk. Since
\[
   H_N(\zeta(1+v))=
       M\log_2(1+v)/((1+v)^M-1)=1-(M/2)v+O(v^2),
\]
the finite part of the first term after folding gives exactly
\((b-M/2)c_{a,N}(b)\).
For \(n>N\), the coefficients of \(S_{i,n}\) come in opposite
pairs in positions \(u,u+2^{n-1}\), by the zero fibre sums.
For the tail of the first term, \(S_{a,n}(\zeta)=0\)
and \(H_n(\zeta)=1\). Thus differentiating the layer multiplies
the paired coefficients by their respective indices, with
both in the same congruence class modulo \(M\). Their combined
norm is at most \(B2^{1-n}\), so the tail costs at most \(B2^{-N}\).

For \(i\ne a\), \(H_N(t_i\zeta)=H_N(t_i)\), which accounts for
the remaining subtraction in \eqref{eq:dytest}. Write
\(S_{i,n}=(Z^{2^{n-1}}-1)R_{i,n}\). The paired coefficients
give the bound \(B\) on \(R_{i,n}\). At \(n>N\),
\[
 H_n(t_i\zeta)S_{i,n}(t_i\zeta)=
     \frac{2^n\,4(a-i)}{t_i^{2^{n-1}}+1}R_{i,n}(t_i\zeta).
\]
The denominator has valuation exactly one since \(t_i\in1+4\Z_2\).
After multiplication by \(\lambda_i'(a)/4\), the folded tail
has norm at most \(B2^{-N}|(a-i)\lambda_i'(a)|_2\).
Differentiating the Lagrange product at the simple root \(a\) gives
\[
 |(a-i)\lambda_i'(a)|_2=
     \left|\binom{2a}{i}\Big/\binom{2a}{a}\right|_2
     \le 2^{s_2(a)}
\]
by \(v_2(a!)=a-s_2(a)\). This proves \eqref{eq:dyerror},
including \(a=0\) when the sum is empty.

It remains to see that the tail determines the correction.
Orthogonality gives \(q_N(b)=q_{N+1}(b)+q_{N+1}(b+2^N)\).
For \(2^N>h\), if \(b\ge h\), all lifts still have index at
least \(h\). Iterating and using (4) and \eqref{eq:dyerror}
forces \(q_N(b)=0\). For \(b<h\) the remaining coefficients
then stabilize. Fourier inversion gives the same polynomial in
\(Y\) of degree \(<h\) at every torsion point. Its difference
from \(Q(Y-1)\) is bounded and has infinitely many zeros,
so vanishes by Weierstrass preparation. If \(h=0\) the polynomial
is zero. By (3) and Proposition~\ref{prop:interpolation} it
must be \(Q_{\min}(Y-1)\). Conversely its Fourier coefficients
are its polynomial coefficients once \(M>h\). This proves
\eqref{eq:dyspeed} and all four conditions for \(F_{\min}\).
\end{proof}

\section{The central coefficient and the Kato class}\label{sec:coefficient}

Take the notation of Section~\ref{sec:central}. For \(q\ne p\)
and arithmetic Frobenius \(F_q\) define the local ideals
\begin{equation}\label{eq:tam}
 \begin{aligned}
 \mathfrak c_q(T^\dagger)
   &=\mathfrak f\big((H^1(I_q,T^\dagger)_{\rm tors})^{F_q=1}\big),\\
 \mathfrak c_p(T^\dagger,\alpha)
   &=d_\alpha^{-1}\mathfrak f(H^0(\Qp,A^\dagger)).
 \end{aligned}
\end{equation}
The second ideal uses the specified de Rham basis. At \(q\ne p\)
the torsion group before taking invariants is finite. Indeed the
coefficient sequence identifies it with the quotient of
\((A^\dagger)^{I_q}\) by \((V^\dagger)^{I_q}/(T^\dagger)^{I_q}\).
For finiteness, take finitely many inertia elements cutting out
the invariant vector space, and consider the map with components
\(g-1\) on a complement. It is injective, so the vectors with
all these differences integral are contained in a lattice.
Modulo the projection of the original lattice this leaves only
a finite group. At a prime where \(T^\dagger\) is unramified
the quotient is zero.

\begin{lemma}\label{lem:tame}
For \(q\ne p\) one has
\[
 \mathfrak f(H^0(\Q_q,A^\dagger))
          =P_{f,q}(q^{-c})\,\mathfrak c_q(T^\dagger).
\]
\end{lemma}
\begin{proof}
On \((V^\dagger)^{I_q}\) the map \(1-F_q\) is invertible.
It is therefore surjective on the divisible quotient by
\((T^\dagger)^{I_q}\), with kernel of Fitting ideal
\(\det(1-F_q)\cO\) by Smith form. Taking invariants in the
preceding coefficient sequence is consequently exact on the right.
Replacing \(F_q\) by its inverse in this determinant changes it
by a unit because it preserves the lattice in both directions.
Geometric Frobenius on \(V_1(f)(c)\) contributes the factor
\(q^{-c}\), giving the result.
\end{proof}

Define a fractional ideal and a height matrix by
\begin{gather}
 \mathfrak A_\alpha(T)
  =
 \frac{\mathfrak f(\mathfrak X(T^\dagger))\,
              \mathfrak c_p(T^\dagger,\alpha)
              \prod_{q\ne p}\mathfrak c_q(T^\dagger)}
      {\mathfrak f(H^0(\Q,A))\,\mathfrak f(H^0(\Q,A^\dagger))},
       \label{eq:arithT}\\
 B_{\mathfrak s}
  =\big(h_{\mathfrak s}(y_i,x_j)\big)_{1\le i,j\le r},
 \qquad\operatorname{Reg}_{\mathfrak s}(T)=\det B_{\mathfrak s}.
 \label{eq:reg}
\end{gather}
Here \(x_j,y_i\) are respectively bases of the free quotients
of \(\mathcal S(T),\mathcal S(T^\dagger)\). Use these same bases
for every section. The ideal \(\mathfrak A_\alpha(T)\) is nonzero.

\begin{theorem}[Selmer coefficient formula]\label{th:coefficient}
Use the supported determinant input of Proposition~\ref{prop:transport}.
Use the projected Betti convention. For every section
\(\mathfrak s\) and any stable lattice,
\begin{equation}\label{eq:general}
 \begin{aligned}
 \ord_{s=c}L^{\min}_{p,\mathfrak s}(f,s)&\ge r,\\
 \frac{(L^{\min}_{p,\mathfrak s})^{(r)}(f,c)}{r!}\,\cO
   &=(c-1)!\,\mathfrak d_\infty(T)\operatorname{Reg}_{\mathfrak s}(T)\,
                        \mathfrak A_\alpha(T).
 \end{aligned}
\end{equation}
For the actual sign generator replace \(\mathfrak d_\infty(T)\)
by \(2\cO\). For the half of that generator omit this ideal
altogether, scaling both the interpolation data and the local
class. In particular the order is exactly \(r\) if and only if the height
is perfect. In weight two take the inertia-polar section. Using
\cite[Theorem 1.1]{Pol}, the order is then exactly \(r\) for all
the forms under consideration.
\end{theorem}

\begin{proof}
Choose an admissible row realizing the Taylor expansion of \(F_{\min}\)
in \eqref{eq:rows}. Equations \eqref{eq:mc} and \eqref{eq:localz}
then give
\begin{equation}\label{eq:factor}
 F_{\min}(X)=a!\,\delta_T\frac{U(X)}{E_S(X)} B_J(X)
             \quad\text{in }R .
\end{equation}
By Theorem~\ref{th:integral} the coefficients below \(r\) vanish.
By Proposition~\ref{prop:height},
\[ \det\beta_J=(\pm1)^r 4^{-r}\det B_{\mathfrak s}. \]
On changing variables one has
\[
 [ (s-c)^r ] L^{\min}_{p,\mathfrak s}(f,s)
                 =4^r[X^r]F_{\min}(X).
\]
The two powers of 4 cancel. The value \(U(0)\) is an integral
unit. Lemma~\ref{lem:tame} cancels precisely \(E_S(0)\) in
\eqref{eq:integral} after division in \(E\). Treating the individual
Euler factors as integral units could change the result.
The remaining \(p\)-term is \(d_\alpha^{-1}\mathfrak f(H^0(\Qp,A^\dagger))\).
The projected Betti generator contributes
\(\delta_T\cO=\mathfrak d_\infty(T)\), by \eqref{eq:mc}.
This proves \eqref{eq:general}, retaining \(a!=(c-1)!\) even when
\(p\mid a!\). The other normalizations follow since multiplying
the Betti input by any nonzero scalar multiplies \(z_p\),
the Fourier data, the prescribed jet and the minimal function
by that scalar, leaving \(m,h\) unchanged.

For clarity, the polar choice uses the reduced set of fixed lines
of nonidentity projective inertia elements, transported to the
de Rham plane over a splitting field. If \(H\) is outside this
set, average the sections with these images, once per line.
If \(H\) belongs to the set, take the other common fixed line
of its stabilizer. This descends by \cite[Theorem 1.1(a)]{Pol}.
For \(c=1\) our representation is continuous, odd, unramified
outside a finite set, and de Rham of supercuspidal type with
jumps \(-1,0\). Oddness follows also from
\cite[(14.10.2)]{Ka} and the even parity of the nebentype.
The rational conditions defining \(\mathcal S\) are exactly those
in \cite{Pol}, including the unramified conditions away from \(p\).
Its Theorem 1.1(b) therefore gives perfection of \eqref{eq:hodge}.
Here oddness
is the determinant condition at complex conjugation. This
preprint includes \(p=2\) explicitly in its discussion of
modularity in \S1.6, and imposes no condition on the residual
image in Theorem 1.1. For \(c>1\) its
weight-two assertion is not used.
\end{proof}

\subsection{What happens if the coefficient vanishes?}

In all weights \(h\ge r\). Indeed \(m\ge\max(0,r-1)\) by
Theorem~\ref{th:integral} and \eqref{eq:mc} and \eqref{eq:localz}
with the unit at the central point understood over \(E\).
If \(h=m<r\), the first line of \eqref{eq:C} gives a nonzero
coefficient below \(r\), a contradiction. If one height is perfect
then \(h=r\), since \(F_{\min}\equiv C_{\mathfrak s}\bmod X^{h+1}\)
has order \(r\) for that section and \(h\) is independent of the
section. For any perfect height the coefficient in
\eqref{eq:C} is nonzero.

More generally, if \(C_{\mathfrak s}\ne0\), the first nonzero
coefficient in the analytic variable is
\(4^h[X^h]C_{\mathfrak s}\) in degree \(h\).
If \(C_{\mathfrak s}=0\), put \(b_j=[X^j](F/D_c)\). Then
\begin{equation}\label{eq:fallback}
 n=1+\min\{j\ge h:b_j\ne0\},\qquad
 [ (s-c)^n ]L^{\min}_{p,\mathfrak s}(f,s)=4^n b_{n-1}.
\end{equation}
In fact \(F(0)=0\) here. At zero \eqref{eq:minimal} gives
\(F_{\min}=D_c\sum_{j\ge h}b_jX^j\). The minimum exists by
nonvanishing, and \(D_c\) starts with \(X\). This also explains
the distinction between the degree-\(r\) assertion and an exact
order assertion for a general section.

\section{A simultaneous formula for the global class}\label{sec:vector}

The last row of the determinant gives more information than the
ideal of a scalar coefficient. In particular one can distinguish
vanishing of the global leading class from vanishing of its
localization.

For \(r>0\) put
\begin{equation}\label{eq:leadingclass}
 Z_{r-1}=\operatorname{sp}_{X=0}\big(X^{1-r}z^{(p)}\big),\qquad
 \mathbf L^\dagger_i=\langle\alpha,
                   \log_{V^\dagger}(\loc_p y_i)\rangle .
\end{equation}
Here the division is in the completed global cohomology and
\(\mathbf L^\dagger\) denotes the resulting column. Use
\(\mathbf Z_{r-1}\) for the coordinates of \(Z_{r-1}\) in the
basis \(x_j\).

\begin{theorem}[Cofactor formula]\label{th:vector}
Under the hypotheses of Theorem~\ref{th:coefficient}, fix all
bases and the projected primitive input. There is a generator
\(\eta_*\) of \(\mathfrak d_\infty(T)\mathfrak A_\alpha(T)\) independent of the section,
such that for every \(\mathfrak s\)
\begin{equation}\label{eq:uniform}
       [ (s-c)^r ]L^{\min}_{p,\mathfrak s}(f,s)
             =a!\,\eta_*\,\det B_{\mathfrak s}.
\end{equation}
For \(r>0\) the class in \eqref{eq:leadingclass} is defined,
belongs to \(\mathcal S(V)\), and satisfies
\begin{equation}\label{eq:vector}
      4^{r-1}\mathbf Z_{r-1}
        =\pm\eta_*\,\operatorname{adj}(B_{\mathfrak s})
                              \mathbf L^\dagger .
\end{equation}
The sign is fixed by conventions. The adjugate of a one-by-one
matrix is \((1)\), even for a zero entry.
\end{theorem}

\begin{proof}
Over \(R\), split degree zero as in Theorem~\ref{th:integral}.
In this model \(H^1\) is the kernel in a free module. It embeds
in generic cohomology and is saturated over \(R\), since its
quotient is a submodule of a free module. The bound on the
maximal minors and \eqref{eq:mc} give the required divisibility
of \(z^{(p)}\) in this kernel. The specialization of the divided
class is in the kernel at zero. Its image under
\(\ell_\alpha\circ\loc_p\) vanishes because
\(J(z_p)\in X^r R\) for every admissible row by
Theorem~\ref{th:integral}. This proves the Selmer condition.

Fix the free model, bases, degree-zero splitting, and a single
integral representative of the central map to \(J_*[-1]\) in the
coordinate \(L_0\). As in the proof of \eqref{eq:minor}, all
normalized rows \(d_\alpha J\circ\loc_p\) can be represented on
the complement with this same constant row. Call the row \(M(X)\).
For a constant linear form \(L\) on the degree-one complement,
replace it by
\[
                   M(X)+tX L,\qquad t\in E .
\]
Denote by \(\beta_t\) the connecting matrix for this square
presentation with the original identification of its special fibre.
There is a scalar \(\kappa\in E^\times\), independent of the
chosen admissible row, \(L\) and \(t\), such that
\begin{equation}\label{eq:perturb}
 [X^r]\big(d_\alpha J(z_p)+tX L(z^{(p)})\big)
     =\kappa\det\beta_t,\qquad
 \kappa\cO=d_\alpha\mathfrak d_\infty(T)\mathfrak A_\alpha(T).
\end{equation}
Here \(L\) is applied to the vector of coordinates in the fixed
model. To check the uniformity, expand the determinant in the
new last row. The cofactor vector still represents \(w\) with
the same factor \(u(X)/\det D_*(X)\) in \eqref{eq:minor}.
Multiply by \(\delta_T U(X)/E_S(X)\) to obtain \(z^{(p)}\).
In degree \(r\) all those factors contribute only their constants
since the constant matrix, still of corank \(r\), is unchanged.
Fix Smith bases for that matrix once. The product of its nonzero
pivots, both determinants of basis changes, and the comparison
of its free cokernel with the dual Selmer lattice are now fixed.
Only the derivative from kernel to free cokernel depends on the
new row. These observations give the scalar in \eqref{eq:perturb},
whose ideal follows from \eqref{eq:index}, \eqref{eq:degreezero}
and Lemma~\ref{lem:tame}. This argument never divides by a
height determinant.

Write \(\epsilon=\pm1\) for the sign in
Proposition~\ref{prop:height}. At \(t=0\) the connecting matrix
is \(\epsilon B_{\mathfrak s}/4\). Scaling the row by
\(d_\alpha\) leaves this matrix unchanged under the compact
support identification. Using \eqref{eq:rows} and changing the
variable gives \eqref{eq:uniform} with
\(\eta_*=\epsilon^r\kappa/d_\alpha\). This works also in rank zero.

For \(r>0\), the class of the last target basis vector in the
rational cokernel pairs with \(y_i\) as
\(\pm\mathbf L^\dagger_i/d_\alpha\), with a common sign.
Indeed take a local cocycle \(v_p\) with \(L_0(v_p)=1\).
The compact support class with global component zero and local
component \(v_p\) at \(p\), zero elsewhere, maps to that target
class. Its pairing is, up to sign, \(\inv_p(v_p\cup\loc_p y_i)\).
The latter is the coefficient of \(\loc_p y_i\) in the line
spanned by \(y_0\), which gives the stated value by
\eqref{eq:dalpha} and adjunction. Consequently, for
\(l^{\rm t}=(L(x_1),\ldots,L(x_r))\),
\[
 \beta_t=\epsilon 4^{-1}B_{\mathfrak s}
                \ \pm\ t\,d_\alpha^{-1}\mathbf L^\dagger l^{\rm t}.
\]
For any square \(B\) one has
\(\det(B+tuv^{\rm t})=\det B+t v^{\rm t}\operatorname{adj}(B)u\)
by multilinearity. Comparing the coefficients of \(t\) in
\eqref{eq:perturb} now gives
\[
 L(Z_{r-1})=\pm 4^{1-r}\eta_*\,
           l^{\rm t}\operatorname{adj}(B_{\mathfrak s})
                             \mathbf L^\dagger .
\]
All linear forms on the Selmer space extend to this complement.
This proves \eqref{eq:vector}.
\end{proof}

In particular, if the height is perfect and the localization on
the dual Selmer group is nonzero, the global class has order exactly
\(r-1\) in the completed cohomology. Indeed the column in
\eqref{eq:leadingclass} is nonzero by exponential comparison.
Its product with the invertible adjugate is nonzero, and reduction
of a kernel vector modulo \(X\) is injective on the quotient
of that kernel by \(X\) by saturation. The assertion does not
require the localization of \(Z_{r-1}\) itself to be nonzero.

\section{The N\'eron normalization and elliptic BSD}\label{sec:curves}

Let \(E/\Q\) be an elliptic curve of supercuspidal type at \(p=2\). Use its weight-two newform by modularity.
Take \(T=T_p E\), with \(T^\dagger=T\) by the principal
polarization, and take a N\'eron differential \(\alpha\). For
the arithmetic identification with Mordell--Weil groups in this
section use finiteness of \(\Sha(E/\Q)[p^\infty]\), supplied by
\cite[Theorem 1.1]{Fin}. We give this step separately to indicate
exactly where the finiteness input enters.

\subsection{Betti and de Rham coordinates}

Let \(a^+\) be a primitive generator of
\(H_1(E(\C),\Z)^+\) with \(\Omega_0=\int_{a^+}\alpha>0\).
Use the dual generator on the plus cohomology line.
It is a primitive generator of the projected lattice because
restriction to the fixed homology cycles is surjective and
unchanged by plus projection. By Lemma~\ref{lem:cinf},
\[
       \mathfrak d_\infty(T)=c_\infty(E)\Zp,\qquad
          c_\infty(E)=\#\pi_0(E(\R)).
\]
Transport all realizations
by the same rational modular parametrization. More explicitly,
pullback identifies \(H^1(E)\) rationally with the newform
constituent and passage to the newform quotient is an isomorphism
on this constituent. Use the image of \(T_pE\) under this comparison
after the Tate twist, the image of its Betti generator, and the
image of \(\alpha\) under the de Rham comparison. In weight two
the period map is integration of the differential
\cite[\S4.10 and \S9.2]{Ka}. Functoriality gives
\[
       (2\pi i)\Omega^+=\Omega_0,\qquad
 A_{1,\chi}=\frac{p^n}{\tau(\chi)}
                \left[\frac{L(E,\chi,1)}{\Omega_0}\right]_p
                  \quad(\chi|_\Delta=1).
\]
This extends the period convention of \cite[\S3.1]{Hex} to 2. A rational
rescaling of the comparison acts on both vectors. The transported
lattice need not be the lattice cut out by integral modular curve
cohomology. Proposition~\ref{prop:transport} applies to this very
lattice, so no condition on the Manin constant is used.
The full real period is \( \#\pi_0(E(\R))\,\Omega_0\),
with multiplier one or two.

The data may here be taken over \(\Qp\). For the Fourier series
this follows also from \eqref{eq:F}. Use the parametrization
from \(X_0(N)\) for \(N\) the conductor of \(E\).
Differences of cusps have torsion image on \(E\). Indeed for
a prime \(v\equiv1\bmod N\), \(T_v\) acts by \(v+1\) on cusps.
Its representatives of determinant \(v\) reduce modulo \(N\)
to upper unipotents, and making an image column primitive can
only divide it by \(v\). This preserves the cusp by the description
of cusps by primitive columns modulo \(N\) up to the upper triangular
action and sign. On the newform quotient \(T_v\) acts by
\(a_v\), and \(v+1-a_v=\#E(\mathbf F_v)>0\). Thus multiplication
on \(E\) by this integer makes each image path closed.
Pullback by multiplication scales the differential by the same
integer. Adding the conjugate path projects twice to the plus
part, so the plus modular symbols divided by \(\Omega_0\) are
rational. Hence the finite character values are Fourier
sums of rational numbers by \cite[(2.12)--(2.14)]{Fan}, and
inverse Fourier transformation gives coefficients in \(\Qp\).
The local class, row prescription, and polar section are defined
over \(\Qp\).

\subsection{The Selmer groups and their torsion}

For \(A=E[p^\infty]\) the discrete Selmer group is the usual
\(p^\infty\)-Selmer group. At \(p\) the finite rational subspace
is the Kummer space, and its logarithm is the usual elliptic
logarithm by \cite[Example 3.11, (3.11.1)--(3.11.2)]{BK}.
On compact cohomology the Kummer subgroup is saturated, since
its quotient is a Tate module. Its discrete counterpart is the
image of the rational subspace by the Kummer maps. At \(q\ne p\)
one has \(E(\Q_q)\otimes\Qp/\Zp=0\) because there is an open
pro-\(q\) subgroup of finite index. The whole compact group is
finite in degree one there, hence equals its saturated Kummer
subgroup. At the real place the discrete Kummer subgroup is zero
and the compact one is all \(H^1(\R,T)\), since \(E(\R)\)
is divisible up to its finite component group and
\(H^1(\R,E)\) is killed by two. Outside \(S\) a discrete
class with these conditions is unramified, as required for
\(G_{\Q,S}\).
The Kummer sequences now give
\[
 \begin{gathered}
 0\to E(\Q)\otimes\Qp/\Zp\to\mathcal S(A)
       \to\Sha(E/\Q)[p^\infty]\to0,\\
 0\to E(\Q)\otimes\Zp\to\mathcal S(T)
       \to T_p\Sha(E/\Q)\to0 .
 \end{gathered}
\]
For the second sequence take the inverse limit of the finite
Kummer sequences. The groups of local Kummer images form
surjective systems, the finite-level global groups satisfy
Mittag--Leffler and the compact local conditions are exactly the
limits just described. Finiteness gives
\[
 \mathfrak X(T)=\Sha(E/\Q)[p^\infty],\qquad
 \mathcal S(T)=E(\Q)\otimes\Zp,\qquad
 H^0(\Q,A)=E(\Q)[p^\infty].
\]
Thus \(r=\operatorname{rank}E(\Q)\), and integrally the two
global denominators together give \(\# E(\Q)_{\rm tors}^2\)
up to a \(p\)-unit.

\subsection{All finite places}

Let \(c_q(E)=[E(\Q_q):E_0(\Q_q)]\), with \(E_0\) the points
reducing to the identity component of the N\'eron model.
For \(q\ne p\), the kernel of reduction is pro-\(q\) and the
connected smooth special fibre has \(qP_{f,q}(q^{-1})\)
rational points. This count follows from \(q+1-a_q\) at good
reduction, \(q-1\) or \(q+1\) for a split or nonsplit torus,
and \(q\) for the additive group. Hence
\[
 v_p(\#E(\Q_q)[p^\infty])
         =v_p(c_q(E)P_{f,q}(q^{-1})).
\]
Lemma~\ref{lem:tame} shows that \(\mathfrak c_q(T)=c_q(E)\Zp\).

At \(p\) put \(\log_\alpha E(\Qp)=p^l\Zp\). By
\eqref{eq:dalpha} and Kummer comparison,
\(d_\alpha\Zp=p^l\Zp\). The measure of \(E(\Qp)\) for
\(|\alpha|_p\), normalized by \(\operatorname{vol}(\Zp)=1\),
can be computed in two ways. The connected fibre is additive
because the representation is supercuspidal, so it has \(p\)
rational points. Each residue tube has measure \(p^{-1}\)
in a smooth coordinate, and there are \(c_p(E)\) cosets
of \(E_0(\Qp)\). On the other hand the logarithm preserves
measure on a sufficiently small open subgroup, has image
\(p^l\Zp\) on the whole group, and has kernel the torsion
subgroup. Comparison yields
\begin{equation}\label{eq:volume}
           c_p(E)=\# E(\Qp)_{\rm tors}\,p^{-l},
 \qquad \mathfrak c_p(T,\alpha)=c_p(E)\Zp .
\end{equation}
In the ideal equality, only the \(p\)-primary part of the torsion
contributes. One may work on the formal subgroup with parameter in
\(4\Z_2\) or deeper. Integrating the invariant differential
there gives a logarithm with linear term a unit and higher
terms of strictly smaller norm, invertible by successive
approximation. No assumption on \(\log_\alpha E(\Q_2)\)
being \(2\Z_2\) is involved.

\begin{corollary}[Elliptic leading term]\label{cor:ell}
With the stated determinant, height and finiteness inputs, put
\[
        \mathcal A_E=
        \frac{\#\Sha(E/\Q)[p^\infty]\prod_{q<\infty}c_q(E)}
             {\#E(\Q)_{\rm tors}^2}.
\]
Let \(P_1,\ldots,P_r\) be a basis of \(E(\Q)\) modulo torsion and
\(B=(h_{\rm pol}(P_i,P_j))_{i,j}\). Then
\begin{equation}\label{eq:ell}
 \ord_{s=1}L^{\min}_{p,{\rm pol}}(E,s)=r,\qquad
 \frac{(L^{\min}_{p,{\rm pol}})^{(r)}(E,1)}{r!}
              \ \sim_p\ c_\infty(E)\,\mathcal A_E\det B .
\end{equation}
Here \(\sim_p\) denotes equality up to \(\Zp^\times\).
For \(r=0\), the left coefficient is
\([L(E,1)/\Omega_0]_p\) and the regulator is one.
\end{corollary}

\begin{proof}
The calculations above give
\(\mathfrak A_\alpha(T)=\mathcal A_E\Zp\).
Theorem~\ref{th:coefficient} with \(a=0\), the real ideal
computed above and the weight-two polar input of \cite{Pol}
give both assertions.
For \(r=0\) use \eqref{eq:centre} and \eqref{eq:minimal}.
\end{proof}

\subsection{The total real period}

If \(\Omega_\infty=c_\infty(E)\Omega_0\) is used in the
interpolation, scale the Betti vector and hence the local jet
by \(1/c_\infty(E)\) at the same time. Then
\[
 \begin{gathered}
 L^{\min,\infty}_{2,{\rm pol}}(E,s)
        =L^{\min}_{2,{\rm pol}}(E,s)/c_\infty(E),\\
 \frac{(L^{\min,\infty}_{2,{\rm pol}})^{(r)}(E,1)}{r!}
     \ \sim_2\
 \det B\,\frac{\#\Sha(E/\Q)[2^\infty]\prod_{q<\infty}c_q(E)}
                 {\#E(\Q)_{\rm tors}^2}.
 \end{gathered}
\]
This follows from the linear scaling proved in
Theorem~\ref{th:coefficient}. In particular the two conventions
differ in valuation by one when \(E(\R)\) has two components.
For the actual primitive plus eigenvector of integral cohomology,
the multiplier of \(\mathcal A_E\det B\) is always 2.

\section{What the formulas measure before the numerical input}
\label{sec:loss}

We now omit \(\mathrm N_0\). This section gives a converse and
a precise version of both possible losses in the leading term.
It does not use Theorem~\ref{th:main} as a unit assertion.
Keep the even weight, the projected input and the local and
analytic data of Section~\ref{sec:central}.
In the central coordinate put
\[
 U^{\rm cen}(X)\Lambda=\mathcal T_a(U_{f,b})\Lambda,\qquad
 a=c-1,\quad b\equiv a\bmod 2,\quad
             \mathcal T_a([u])=u^a[u].
\]
Choose the generator given by the actual equality
\(z^S=\delta_T U^{\rm cen}(X) w\). It is nonzero and integral
by Theorem~\ref{th:div} and the transport in
Proposition~\ref{prop:transport}, before its unit step.
Write
\[
 \nu=\ord_X U^{\rm cen},\qquad u_\nu=[X^\nu]U^{\rm cen}\ne0 .
\]

\begin{theorem}\label{th:loss}
For any section with perfect height,
\begin{equation}\label{eq:loss}
 \begin{aligned}
   \ord_{s=c} L_{2,\mathfrak s}^{\min}(f,s)&=r+\nu,\\
   \frac{(L_{2,\mathfrak s}^{\min})^{(r+\nu)}(f,c)}{(r+\nu)!}\,\cO
     &= 4^\nu u_\nu(c-1)!\,\mathfrak d_\infty(T)
                \operatorname{Reg}_{\mathfrak s}(T)\,
                       \mathfrak A_\alpha(T).
 \end{aligned}
\end{equation}
Consequently the two ordinary signed lengths of
\eqref{eq:ordinary} agree at every height-one prime of this
branch if and only if both the predicted order \(r\) and the
predicted leading ideal \eqref{eq:general} hold on this branch.
For every section, even with degenerate height, one still has
\[
 \ord_{s=c} L_{2,\mathfrak s}^{\min}(f,s)\ge r+\nu,\qquad
 [(s-c)^r]L_{2,\mathfrak s}^{\min}(f,s)\,\cO
    =U^{\rm cen}(0)(c-1)!\,\mathfrak d_\infty(T)
               \operatorname{Reg}_{\mathfrak s}(T)\,
                       \mathfrak A_\alpha(T).
\]
\end{theorem}

\begin{proof}
The construction of \(F_{\min}\) still works. In fact the proof
of \eqref{eq:rows} uses local nonvanishing by the character tests,
regularity of the rational class, and the specified first variation.
Neither an order nor a constant term of \(U^{\rm cen}\) is used.
Pick a realizing row. Then
\[
 F_{\min}=a!\,\delta_T U^{\rm cen} B_J/E_S
\]
in the completion. By Theorem~\ref{th:integral} and
Proposition~\ref{prop:height}, \(B_J\) has order at least \(r\)
and exactly \(r\) for a perfect height. In the latter case its
coefficient ideal in degree \(r\) contains the factor \(4^{-r}\)
from \(\det\beta_J\). Taking the product in degree \(r+\nu\),
cancelling \(E_S(0)\) by Lemma~\ref{lem:tame}, and changing
variable multiplies this factor by \(4^{r+\nu}\), proving
\eqref{eq:loss}. The same multiplication in degree \(r\)
gives the last formula. With perfect height the predicted
order forces \(\nu=0\), and the leading ideal then forces
\(u_0\) to be a unit. This is equivalent to \(U^{\rm cen}\)
being a unit in the local ring. The twist is an automorphism
and \eqref{eq:ordinary} measures precisely its divisors.
\end{proof}

\subsection{A test with no prescribed exceptional characters}

There is also a test using only the numerical rank-zero comparison
in weight two. Fix a form \(f\) of weight two and one sign \(b\).
Use a coefficient DVR with ramification index
\(e=v_\varpi(2)\) and put
\[
 \mu=\min_j v_\varpi([X^j]U_{f,b}),\qquad
 \lambda=\ord_X\big(\overline{\varpi^{-\mu}U_{f,b}}\big).
\]
Thus \(\mu,\lambda\) measure the defect of the main equality,
not the invariants of the entire Selmer group.
For a character \(\theta\) of sign \((-1)^b\) whose restriction
to \(\Gamma\) has exact order \(2^m\), let \(g=f\otimes\theta\)
be primitive. If \(2^{m-1}>e\lambda\) then
\begin{equation}\label{eq:lossrate}
       v_2(U_{g,0}(0))=\mu/e+\lambda/2^{m-1}.
\end{equation}
Indeed \(\theta(\gamma)^{-1}-1\) has valuation \(2^{1-m}\)
for \(m\ge1\). On substituting this value in the normalized
series the term of degree \(\lambda\) is the unique term of
smallest valuation, by the displayed strict inequality.
Apply Lemma~\ref{lem:twotwist}. This also shows why a limit
of these valuations equal to zero would by itself miss a
positive \(\lambda\).

For every sufficiently large \(m\), the whole orbit \(A_g\) has
nonzero central value by the simultaneous Rohrlich argument
of Theorem~\ref{th:main}. Define the numerical excess by
\[
 d(A_g)= v_2\left(
 \left[\frac{L(A_g,1)}{\Omega_{A_g}}\right]_2
 \frac{\#A_g(\Q)_{\rm tors}\,\#A_g^\vee(\Q)_{\rm tors}}
 {\#\Sha(A_g/\Q)[2^\infty]\prod_{q<\infty}c_q(A_g)}
 \right).
\]
This uses only the groups proved finite in
Proposition~\ref{prop:defect}. By that proposition it is a sum
of nonnegative valuations, one of which is \eqref{eq:lossrate}.
Consequently it suffices for the signed equality for \(f,b\)
that \(d(A_g)=0\) even once at any conductor for which that
orbit has nonzero central value. For this last assertion one
can use Lemma~\ref{lem:twotwist} directly, without a lower
bound involving \(\lambda\). Thus the numerical use of
\(\mathrm N_0\) can be restricted to one nonvanishing
twist per weight-two form and sign needed by the transfer.
The argument applies uniformly with no choice of sample curves.

\subsection{Which part of the equality follows from relative volumes?}
\label{sec:rate}

In weight two it is possible to recover all horizontal lengths
from a strictly relative numerical comparison. We make explicit
what this comparison measures. For a weight-two orbit of \(f\)
write \(f^\sigma\), \(1\le\sigma\le g\), for the distinct
conjugate forms, with a fixed \(2\)-adic embedding. Fix one sign
\(b\). At that sign define
\[
 M_b=\sum_{\sigma=1}^g\frac{\mu_{\sigma,b}}{e_\sigma},
 \qquad L_b=\sum_{\sigma=1}^g\lambda_{\sigma,b},
\]
using the invariants of \eqref{eq:lossrate} separately. These
quantities are independent of coefficient enlargement.
Here \(M_b,L_b\) denote numbers only in this subsection.

For \(m\ge1\) take all characters of sign \((-1)^b\)
with principal part of exact order \(2^m\). There are
\(h_m=2^{m-1}\) of them. The multiset
\[
                   \{f^\sigma\otimes\theta\}_{\sigma,\theta}
\]
of primitive twists is Galois stable. Form \(A_{m,b}\) as the
product over the resulting full orbits of the associated
modular abelian varieties, repeating each orbit with its
multiplicity. It has dimension \(g h_m\). No disjointness
of coefficient and character fields is required. For all large
\(m\), every entry has nonzero central value.

\begin{proposition}\label{prop:rate}
Without \(\mathrm N_0\), for all sufficiently large \(m\)
one has the exact formula
\begin{equation}\label{eq:rate}
        D_{m,b}:=d(A_{m,b})=h_m M_b+L_b .
\end{equation}
In particular
\[
  L_b=2D_{m,b}-D_{m+1,b},\qquad
  M_b=(D_{m+1,b}-D_{m,b})/h_m .
\]
Suppose only that the normalized absolute values
\(\lvert L(A_{m,b},1)\rvert/B_{A_{m,b}}^{\rm ar}\)
are multiplicative under passage from \(m\) to \(m+1\) in
the sense that each new value is the square of the old one.
It suffices for this to hold at arbitrarily large pairs of
consecutive depths. Then every \(U_{f^\sigma,b}\) is a power
of the coefficient uniformizer times a unit. This gives all
horizontal equalities for that weight-two orbit and sign.
To get every vertical equality in addition it suffices
that \(D_{m,b}=o(h_m)\) along an unbounded subsequence.
\end{proposition}

\begin{proof}
Use \eqref{eq:defect} with the indicated multiplicities. For
each \(\sigma\) the \(h_m\) valuations in \eqref{eq:lossrate}
are equal for large \(m\), and the threshold may be chosen
simultaneously. Adding gives \eqref{eq:rate}. In the relative
test each normalized value is a positive real number.
In the comparison of two consecutive depths its square relation
also gives the corresponding signed relation up to a sign, since
the original complete \(L\)-values are real. The normalized
signed ratios are algebraic by the period comparison and Kato's
rank-zero finiteness for each orbit. Thus the equality passes to
\(2\)-adic valuations, giving \(D_{m+1,b}=2D_{m,b}\).
As every \(\lambda_{\sigma,b}\) is nonnegative, the sum
\(L_b=0\) implies \(\lambda_{\sigma,b}=0\) for each \(\sigma\).
The assertion about the vertical factors follows from
\eqref{eq:rate} by the same argument for \(M_b\). None of these
tests uses the polar height.
\end{proof}

The relative test itself follows, if desired, from just the
geometric-isogeny comparison of \cite[Theorem 1.2]{SAC}, without
using its absolute Theorem 1.3. Indeed over a common finite
extension killing the characters, the first rational Tate module
of \(A_{m,b}\) is that of \(A_f^{h_m}\). More precisely they
become isomorphic after coefficient extension by the good-prime
polynomials, semisimplicity and density. The isomorphism descends
to the original rational local field by taking an invertible
element in the space of equivariant homomorphisms, since the
determinant polynomial on this space is nonzero and the field
infinite. Faltings' isogeny theorem therefore gives a geometric
isogeny. Thus \(A_{m+1,b}\) is geometrically isogenous to
\(A_{m,b}^2\). The discrepancy of the cited relative theorem
is additive and invariant under geometric isogeny. The ranks
are zero by \eqref{eq:defect} and its proof. The entire modular
continuation determines the central germ on all the relevant
branches. This gives the claimed square relation. The calculation
separates the information about horizontal factors from the
additional information about the absolute scale.

\section{Higher order and the limits of a first variation}\label{sec:higher}

Here we give a determinant description of the actual leading
term even if the height is singular. Use the notation and the integral divisibility of
Section~\ref{sec:loss}, without \(\mathrm N_0\).
In particular \(\nu\) and \(u_\nu\) are the order and
leading coefficient of the integral determinant quotient
in the central coordinate. We work with the projected input.
No perfection or finiteness theorem for abelian varieties is needed.

\subsection{Successive connecting maps}

Use \(P=P(X)\) from the proof of Theorem~\ref{th:integral} for an
admissible row \(J\), with source \(\mathcal U\) and target
\(\mathcal W\) free over \(R\). A subscript zero on one of these
modules denotes its reduction modulo \(X\). For \(j\ge1\) define
\begin{align*}
 U_j&=\{v(0):v\in\mathcal U,\ Pv\in X^j\mathcal W\},\\
 D_j&=\{(X^{1-j}Pv)(0):v\in\mathcal U,\ Pv\in X^{j-1}\mathcal W\},
 &W_j&=\mathcal W_0/D_j .
\end{align*}
In particular \(U_1=\ker P(0)\) and \(W_1=\operatorname{coker}P(0)\)
over \(E\). Give them the lattices \(\mathcal S(T)_{\rm fr}\)
and \(\mathscr B_{\rm fr}\) under the compact support identification.
The second lattice can be smaller than \(N_{\rm fr}\).
Take intersection lattices in subspaces and image lattices in
quotients thereafter.

Define the \(j\)-th Bockstein by
\[
 \partial_j:U_j\longrightarrow W_j,\qquad
 v(0)\longmapsto (X^{-j}Pv)(0)\bmod D_j
                    \quad(Pv\in X^j\mathcal W).
\]
Replacing \(v\) by another permissible lift changes \(v\) by
\(Xv'\) with \(Pv'\in X^{j-1}\mathcal W\), giving the same class.
One has \(D_j\subset D_{j+1}\) by multiplying the lift by \(X\).
The image of \(\partial_j\) is \(D_{j+1}/D_j\), and the kernel
is \(U_{j+1}\), since a zero class allows subtraction of such
an \(Xv'\) to gain one order. Thus there is an isomorphism
\[
 \bar\partial_j: U_j/U_{j+1}
           \xrightarrow{\ \sim\ }\ker(W_j\to W_{j+1}).
\]
Its determinant in the indicated lattices is defined up to an
integral unit. At \(j=1\), before passing to these subquotients,
the matrix of \(\partial_1\) in the Selmer coordinates is
\(\pm B_{\mathfrak s}/4\).

If \(J(z_p)\ne0\), the determinant of \(P\) is nonzero by
\eqref{eq:minor} and the identity
\(J(z_p)=\delta_T U^{\rm cen} B_J/E_S\).
The sequence then terminates with \(U_j=W_j=0\) for all large
\(j\). Indeed \(P^{-1}\) has bounded pole order, forcing
\(v(0)=0\) for large \(j\), and the two spaces have the same
dimension at each step. Put
\begin{equation}\label{eq:deriveddef}
 t_j=\dim_E(U_j/U_{j+1}),\quad
 n_J=\sum_{j\ge1}j t_j,\qquad
 \mathfrak R_J=\prod_{j\ge1}
           \left(4^{j t_j}\det\bar\partial_j\right)\cO .
\end{equation}
These are the order and the regulator ideal for the specified row.
The factors of \(4\) implement the coordinate \(s-c\).
If the height is perfect then only the first map contributes
and \(\mathfrak R_J=(\det B_{\mathfrak s})\cO\).

\begin{theorem}[Higher coefficient]\label{th:higher}
For any admissible \(J\) with \(J(z_p)\ne0\), the series
\(G_J(s)=a!J(z_p)|_{X=\exp(4(s-c))-1}\), regarded formally, satisfies
\begin{equation}\label{eq:derived}
 \begin{aligned}
 \ord_{s=c}G_J
   &=n_J+\nu=\nu+\sum_{j\ge1}\dim_E U_j
       \ \ge\ r+\dim_E\ker B_{\mathfrak s}+\nu,\\
 \big([ (s-c)^{n_J+\nu}]G_J\big)\cO
   &=4^\nu u_\nu\,a!\,\mathfrak d_\infty(T)\,\mathfrak R_J\,\mathfrak A_\alpha(T).
 \end{aligned}
\end{equation}
If \(C_{\mathfrak s}\ne0\), this computes the leading term of
\(L^{\min}_{p,\mathfrak s}\) using \emph{any} admissible row, and
\(n_J+\nu=h\). For arbitrary \(C_{\mathfrak s}\) it applies to
\(L^{\min}_{p,\mathfrak s}\) with any row realizing its expansion
as in \eqref{eq:rows}.
\end{theorem}

\begin{proof}
The Smith-pivot and successive connecting-map calculation in
\cite[Theorem 22.1]{PartII} gives
$\ord_X\det P=\sum j t_j=\sum\dim_E U_j$; the first two
dimensions are $r$ and $\dim\ker B_{\mathfrak s}$. It also computes
the valuation of the remaining determinant as
\begin{equation}\label{eq:graded}
 \lambda(N_{\rm tors})+\lambda(N_{\rm fr}/\mathscr B_{\rm fr})
       +\sum_{j\ge1}v(\det\bar\partial_j),
\end{equation}
counting the free index once. This argument is over $E[[X]]$
with integral bases of its constant-coefficient lattices and does
not require an odd residue characteristic.
Substitute \eqref{eq:graded} in \eqref{eq:minor} and use
\eqref{eq:index} and \eqref{eq:degreezero}. In passing from $B_J$
to $a!J(z_p)$ the multiplier has degree-$\nu$ coefficient
$a!\delta_Tu_\nu/E_S(0)$; Lemma~\ref{lem:tame} restores the
deleted Euler factors. The projected input gives
$\mathfrak d_\infty(T)$, and the variable change contributes
$4^{n_J+\nu}=4^\nu\prod_j4^{jt_j}$. This proves
\eqref{eq:derived}. The final assertions follow from
\eqref{eq:rows}.
\end{proof}

\begin{remark}\label{rem:limits}
The ideal in \eqref{eq:derived} is independent of the free
presentation by the equality itself. In the zero-prescription
case the first variation alone cannot pick a higher regulator.
Indeed \eqref{eq:rows} permits every tail in \(X^{h+1}R\).
For the minimal choice one must also use the Fourier data of
\eqref{eq:fallback}. In particular a row chosen to realize that
tail does not supply an independent arithmetic prediction of it.
The lower bound
\(\ord_{s=c} L^{\min}_{p,\mathfrak s}\ge r+\dim\ker B_{\mathfrak s}+\nu\)
is independent of any such choice.
\end{remark}

\begin{corollary}\label{cor:lastdivisor}
Suppose \(r>0\) and one section has perfect height.
For a section with singular height one has \(h=r+\nu\),
\(C_{\mathfrak s}=0\) and
\[
 \ord_{s=c} L^{\min}_{p,\mathfrak s} =
 n=1+\min\{j\ge r+\nu:[X^j](F/D_c)\ne0\}.
\]
For every realizing row the elementary divisors of \(P\) over
\(E[[X]]\) with positive order consist of \(r-1\) copies of
\(X\) and one copy of \(X^{n-\nu-r+1}\), up to units.
The last exponent is at least two. Without prescribing the
Fourier tail, all last exponents at least two occur as the
admissible row varies.
\end{corollary}

\begin{proof}
By Theorem~\ref{th:integral} the local class has order
\(m\ge r-1+\nu\). The prescription \eqref{eq:C} and
\eqref{eq:rows} force \(h\ge r+\nu\), since \(h=m<r+\nu\)
would give a nonzero coefficient below the lower bound for
every row. A perfect section gives equality by
Theorem~\ref{th:loss}, as \(h\) is independent of the section.
If a singular section has \(C_{\mathfrak s}\ne0\), then
\eqref{eq:rows} gives order \(h\), contrary to
\eqref{eq:derived}. Hence the prescription is zero and
\eqref{eq:fallback} gives the stated minimum.

In particular \(h=m+1\). The set of admissible values for
\(a!J(z_p)\) is the whole ideal \(X^{r+\nu+1}R\).
A row attaining its lowest possible order gives
\(\dim\ker B_{\mathfrak s}\le1\) by \eqref{eq:derived},
so the nullity is exactly one. In Smith bases over \(E[[X]]\)
the dimensions of \(U_j\) count precisely the elementary
divisors of order at least \(j\). Thus exactly \(r\) have
positive order, one of which has order at least two. They sum to
\(n-\nu\) for a realizing row. For any integer \(l\ge2\)
one can instead choose \(a!J(z_p)=X^{r+\nu+l-1}\),
giving last exponent \(l\).
\end{proof}

\section{Computing the correction from all critical twists}
\label{sec:moments}

We give an explicit form of the correction and of the first
coefficient after a zero prescription. In higher weight it
involves the other critical integers as well as the twists at
the centre. Keep \(a=c-1\), \(d=2a\), \(Y=1+X\), \(t_i\),
the functions \(A_i\) and the bound \(B\) of
Section~\ref{sec:fourier}. Put
\[
 \xi_{i,\zeta}=t_i^{-1}\zeta,\qquad
 \kappa_i=(-1)^{i-a}\binom{2a}{i}\bigg/\binom{2a}{a}.
\]
Here \(\xi_{i,\zeta}\) is a scalar labelling a node. For \(j\ge1\)
and \(N\ge0\) define the finite sums
\begin{equation}\label{eq:moment}
 \mathscr C_{j,N}=
      \sum_{i=0}^{2a}\kappa_i
        \sum_{\substack{\zeta^{2^N}=1\\(i,\zeta)\ne(a,1)}}
          \frac{\xi_{i,\zeta} A_i(\zeta)}
               {(\xi_{i,\zeta}-1)^j}.
\end{equation}
The conductor rule of \eqref{eq:nodes} is used even for the
terms \(\zeta=1\) off centre. No ordering inside a layer is
required.

\begin{proposition}\label{prop:moments}
The limits \(\mathscr C_j=\lim_N\mathscr C_{j,N}\) exist and
\begin{equation}\label{eq:momentbound}
 \begin{gathered}
  \max_{1\le j\le 2^N}|\mathscr C_j-\mathscr C_{j,N}|_2
          \le B\,2^{s_2(a)-N},\\
  \frac{F(X)}{D_c(X)}
      =\frac{A_a(1)}{X}
                  -\sum_{j\ge1}\mathscr C_jX^{j-1}
                      \qquad\text{in }E((X)).
 \end{gathered}
\end{equation}
If \(h>0\) and \(b=[X^h]C_{\mathfrak s}\), then
\begin{equation}\label{eq:corr}
 \begin{aligned}
  Q_{\min}(X)&=\sum_{j=1}^h\mathscr C_jX^{j-1}+bX^{h-1},\\
  F_{\min}(X)&=D_c(X)\left(bX^{h-1}
                         -\sum_{j>h}\mathscr C_jX^{j-1}\right).
 \end{aligned}
\end{equation}
In particular if \(b=0\) the order in \(s-c\) is
\(n=\min\{j>h:\mathscr C_j\ne0\}\) and the first coefficient
is \(-4^n\mathscr C_n\). For \(h=0\), \(Q_{\min}=0\)
and the central value is \(A_a(1)\ne0\).
\end{proposition}

\begin{proof}
The Lagrange denominators give the meromorphic identity
\[
 \frac{\lambda_i(w_X)}{D_c(X)}
       =\frac{\kappa_i}{4(w_X-i)}
       =\frac{\kappa_i}{\log_2(t_iY)} .
\]
Indeed \(D_c=4(w_X-a)\lambda_a(w_X)\), and the factorial
ratio gives exactly \(\kappa_i\), including its sign.
Consequently division in \eqref{eq:F} leaves for the \(i\)-th
term, before multiplication by \(\kappa_i\), the expression
\[
 \frac{A_i(1)}{Z-1}+\sum_{m\ge1}
       \frac{2^m S_{i,m}(Z)}{Z^{2^m}-1},
       \qquad Z=t_iY .
\]
Work first with the sum through \(m=N\). The proper rational
function for layer \(m\ge1\) has zero numerator on all lower
layers and residue \(\zeta A_i(\zeta)\) at a primitive
\(2^m\)-th root. Its partial fractions in \(Y\) therefore have
terms \(\xi_{i,\zeta}A_i(\zeta)/(Y-\xi_{i,\zeta})\).
The depth-zero term has the identical form at \(\zeta=1\).
Only \((a,1)\) gives a pole at \(X=0\), and \(\kappa_a=1\).
The remaining expansions give \(-\mathscr C_{j,N}\) in degree
\(j-1\).

For the error, use \(S_{i,m}=(Z^{2^{m-1}}-1)R_{i,m}\)
as in Section~\ref{sec:fourier}. Then the remaining summand is
\[
 \frac{2^m R_{i,m}(t_i(1+X))}
             {1+t_i^{2^{m-1}}(1+X)^{2^{m-1}}}.
\]
For \(m>N\), reduce modulo \(X^{2^N}\). The denominator has
constant coefficient of valuation one, and all other retained
coefficients have valuation at least one by the binomial theorem
in characteristic two. Thus its inverse in the truncated ring has
coefficient norm at most \(2\). Substitution in the numerator
polynomial \(R_{i,m}\) costs no precision, so the bound before
multiplication by \(\kappa_i\) is \(B2^{1-m}\).
As \(|\kappa_i|_2\le2^{s_2(a)}\), this proves convergence and
the estimate. These limits are the Laurent coefficients of
\(F/D_c\) because the partial sums for \(F\) converge on a fixed
closed disk about zero, and division there as series by
\(X\) and the fixed formal unit \(D_c/X\) preserves coefficientwise
convergence. This proves \eqref{eq:momentbound}.

For \(h>0\), \eqref{eq:C} gives \(A_a(1)=0\) and
\(C_{\mathfrak s}=bX^h\). Since \(D_c=X+O(X^2)\), truncation
gives \eqref{eq:corr} and then the stated leading coefficient.
The minimum exists by nonvanishing of \(F_{\min}\).
For \(h=0\) the first case of \eqref{eq:C} applies with \(m=0\).
\end{proof}

\begin{corollary}\label{cor:which}
For a perfect height set \(n=r+\nu\), before the numerical
input. If \(n=0\), every interpolant satisfying (1) and (2)
of Theorem~\ref{th:fourier} has the same nonzero central value.
If \(n>0\), write \(b=[X^n]C_{\mathfrak s}\). The interpolants
with these two properties and with the same order and leading
ideal as \(F_{\min}\) are precisely \(F+D_c Q\), with
\[
 Q=Q_{\min}+(u-1)bX^{n-1}+X^nW,\qquad
 u\in(\cO')^\times,\quad W\in\cO'[[X]][1/2]
\]
over the chosen common field. In particular, the original
\(F\) has that order and leading ideal exactly when
\(\mathscr C_1=\cdots=\mathscr C_{n-1}=0\) and
\(-\mathscr C_n/b\in(\cO')^\times\). With \(\mathrm N_0\)
these are tests for the ideal of \eqref{eq:general} with
order \(r\).
\end{corollary}

\begin{proof}
Theorem~\ref{th:loss} gives order \(n\).
As in Corollary~\ref{cor:lastdivisor}, \(h\ge r+\nu\)
if \(r>0\). For \(r=0\), \(m\ge\nu\) by regularity of
\(\loc_p w\), so the same inequality holds.
The jet forces \(h=n\), with nonzero coefficient.
Now use the description of all bounded multipliers in
Theorem~\ref{th:fourier}. For \(n>0\), the coefficients below
\(n\) vanish exactly when \(X^{n-1}\) divides \(Q-Q_{\min}\).
The coefficient in degree \(n\) then equals
\(b+[X^{n-1}](Q-Q_{\min})\). Changing variable multiplies it by
the same \(4^n\) in each comparison. This proves the criterion,
including the assertion for \(Q=0\) by \eqref{eq:corr}.
\end{proof}

The estimate in \eqref{eq:momentbound} determines the valuation
of a nonzero moment as soon as the norm of its finite sum exceeds
the bound. A finite sum below the bound alone cannot certify the
vanishing of a moment.

\section{The product formula on the actual Tate lattice}
\label{sec:variety}

Return to the rational decomposition, \(A,T_A\) and the two
period matrices \(M_B,M_D\) of Section~\ref{sec:two}. We now
allow arbitrary rank. We may use any rational differential
basis generating the N\'eron lattice at 2. Orient the fixed
homology basis so that \(\det\mathcal P>0\), and keep
\(\Omega_A=c_\infty(A)\det\mathcal P\) for this choice.
Changes of such a differential basis have determinant a
rational \(2\)-unit. At each summand choose the polar section
of \cite[Theorem 1.1(a)]{Pol}, allowing a general section if
specified. Define the total-period product
\begin{equation}\label{eq:product}
 \mathcal L_2(A,s)=
   \left[\frac{\det M_D}{c_\infty(A)\det M_B}\right]_2
         \prod_{i=1}^g L^{\min}_{2,{\rm pol}}(f_i,s;b_i,\alpha_i).
\end{equation}
Write \(\mathcal F_A(X)\) for the same product before
substitution \(X=\exp(4(s-1))-1\). Only this latter series is
evaluated at torsion nodes. We use compatible rational motivic
decompositions as in Section~\ref{sec:two} and the dual
decomposition in the first height argument.

The \(b_i,\alpha_i\) may now be any nonzero algebraic vectors
on the stated lines. Rescaling them by \(u,v\) multiplies the
corresponding series by \(u/v\) by \eqref{eq:nodes} and
\eqref{eq:C}--\eqref{eq:minimal}. This change cancels in
\eqref{eq:product}. Reordering the summands has no effect.
A change of basis on a multiplicity space acts on both matrices
with the same determinant if one uses the same generators on
identical summands. Thus we may use generators over each
newform field and their conjugates. At \(\chi|_\Delta=1\),
of actual conductor \(2^n\), the product has the value
\begin{equation}\label{eq:prodnode}
 \mathcal F_A(\chi^{-1}(\gamma)-1)=
 \left(\frac{2^n}{\tau(\chi)}\right)^g
       \left[\frac{L(A,\chi,1)}{\Omega_A}\right]_2 .
\end{equation}
Indeed \(\prod_i P_i=\det\mathcal P\det M_D/\det M_B\) and the
factors at 2 are one. The normalization is a product construction.
No uniqueness from these product values alone is needed.

For the polar choice the product has coefficients in \(\Q_2\).
To see this, automorphisms over \(\Q_2\) permute the conjugate
choices, and the permutation signs on the two determinants
cancel. At a given coefficient place the classes with their
Betti inputs are the scalar extensions of the map over the
completed form field. The local prescription is natural under
these extensions, as is the polar rule. For the Fourier data
use \cite[Theorem 12.5(1)]{Ka}. In weight two the algebraic
ratio in \eqref{eq:nodes} is a sum
\(\sum_v\chi(v)\sigma_v(t)\) with \(t\) the exponential
coordinate in the tensor of the coefficient and cyclotomic
fields. Here \(\sigma_v\) acts on the latter. An automorphism
sending the root of unity to its \(u\)-th power transforms
this sum into the corresponding sum on the conjugated data
times \(\chi^{\rm new}(u)^{-1}\), by reindexing. The same
factor occurs for the Gauss sum. This proves covariance of
\eqref{eq:F} by finite inversion and convergence, hence also
of the minimal rule. Alternatively the ideal comparisons below
can all be made in a splitting field.

\subsection{A formula independent of the three nonvanishing inputs}

Write \(D_A=\Sha(A/\Q)[2^\infty]\),
\(e_A=\operatorname{corank}_{\Z_2}D_A\) and
\(\rho_A=\operatorname{rank}A(\Q)+e_A\). Set
\[
 \mathcal A_A^{\rm red}=
 \frac{\#(D_A/(D_A)_{\rm div})\prod_{q<\infty}c_q(A)}
      {\#A(\Q)_{\rm tors}\,\#A^\vee(\Q)_{\rm tors}}.
\]
The Selmer groups of \(A\) and \(A^\vee\) have this same
compact rank \(\rho_A\). In fact the Kummer descriptions in
Proposition~\ref{prop:defect} and Section~\ref{sec:curves}
precede the use of finiteness. The discrete sequence has
divisible first term \(A(\Q)\otimes\Q_2/\Z_2\), hence splits
as a sequence of abelian groups. Its quotient by the maximal
divisible subgroup is \(D_A/(D_A)_{\rm div}\). This is finite
by \eqref{eq:divdual}. The compact sequence, or the dual of
the discrete divisible part, gives the asserted rank. Rational
isogeny or Corollary~\ref{cor:many} gives equality on the dual.

Let \(B_A^{\rm Sel}\) be the matrix on integral bases of the
free compact Selmer groups, with \(T_2 A\) in the first variable
and \(T_2 A^\vee\) in the second. Use the direct sum of the
rational height pairings on the indicated decomposition.
This pairing is defined over \(\Q_2\) for the polar choice by
the same naturality. On splitting the rational representations
the two variables in dual summands pair as in \eqref{eq:hodge}.
Mixed terms vanish since evaluation on different summands is
zero and one may lift in the summand of the second variable.
Put
\[
 U_A(X)=\prod_i U_{f_i,0}(X),\quad
 \nu_A=\ord_X U_A,\quad u_A=[X^{\nu_A}]U_A .
\]
These are in a common coefficient extension, with the series
and its leading coefficient taken up to integral units.

\begin{theorem}\label{th:proddef}
For all such \(A\), before assuming \(\mathrm N_0\), finiteness
of \(D_A\) or perfection of the height,
\begin{equation}\label{eq:proddef}
 \begin{aligned}
 \ord_{s=1}\mathcal L_2(A,s)
   &\ge \rho_A+\nu_A+\dim\ker B_A^{\rm Sel},\\
 [(s-1)^{\rho_A+\nu_A}]\mathcal L_2(A,s)\,\cO
   &=4^{\nu_A}u_A\det B_A^{\rm Sel}\,\mathcal A_A^{\rm red}\cO .
 \end{aligned}
\end{equation}
With a perfect height the order is exactly \(\rho_A+\nu_A\).
These assertions also hold for other choices of sections over
a common coefficient extension, using their heights throughout.
\end{theorem}

\begin{proof}
Use the \(b_i\) on the actual eigenlattices, and let
\(J_A=M_D\bigoplus_i J_i\) where each \(J_i\) realizes the
minimal expansion by \eqref{eq:rows}. The \(g\) outputs are in
the \(\omega\) coordinates, with constant row map equal to
the dual exponential. Write \(B_A(X)\) for their exterior
evaluation on \(w_A\) as in Section~\ref{sec:two}. The exterior
identity proved there before any specialization gives
\[
 \mathcal F_A(X)=u(X)
 \frac{2^g I_-}{c_\infty(A)\det M_B}
                  \frac{U_A(X) B_A(X)}{E_{S,A}(X)}
       \quad\text{in }E[[X]],\qquad u(X)\in\Lambda^\times.
\]
Indeed \(\det M_D\) is absorbed by \(J_A\) and the actual
inputs give \(2^g I_-\). Both computations are valid without
\(L(A,1)\ne0\). The first fraction is an integral unit by
\eqref{eq:MB}. This is precisely where failing to distinguish
the actual and projected Betti lattices would affect the
answer. In particular the proof uses the integral determinant
of \(T_A\), even when \(T_\oplus\subsetneq T_A\).

By Corollary~\ref{cor:many} the square presentation after
appending the \(g\) rows has nullity \(\rho_A\) at zero.
The first Bockstein is \(\pm B_A^{\rm Sel}/4\) by direct sum
and Proposition~\ref{prop:height}. The output change by \(M_D\)
transports the identification of the rational fibre along
with it. Split off the constant nonzero pivots over \(E[[X]]\).
The residual square block is divisible by \(X\), and after
division by \(X\) its reduction gives the first Bockstein.
A second splitting therefore contributes at least its nullity
in additional powers of \(X\). In degree \(\rho_A\) the coefficient
formula of the corollary gives
\[
   ([X^{\rho_A}]B_A)\cO=
      4^{-\rho_A}\det B_A^{\rm Sel}\,
                  \mathcal A_A^{\rm red} E_{S,A}(0)\cO .
\]
Here the dual logarithm lattice and all finite local volumes
are exactly those computed at the end of the proof of
Proposition~\ref{prop:defect}. That computation uses only the
local groups and differentials, in any global rank.
The finite discrete quotient was identified above. The two
degree-zero terms give the two torsion denominators.
Now \(E_{S,A}(0)\ne0\). Multiply by the series in the exterior
identity, use the order \(\nu_A\) and substitute \(X=\exp(4(s-1))-1\).
The contribution \(4^{\rho_A+\nu_A}\) proves \eqref{eq:proddef}.
\end{proof}

\begin{corollary}[Total real period]\label{th:product}
Use \(\mathrm N_0\), weight-two polar perfection
\cite[Theorem 1.1]{Pol}, and finiteness for \(A,A^\vee\)
from \cite[Theorem 1.1]{Fin}. Then for
\(r_A=\operatorname{rank}A(\Q)\),
\begin{equation}\label{eq:bsdA}
 \begin{aligned}
  \ord_{s=1}\mathcal L_2(A,s)&=r_A,\\
  \frac{\mathcal L_2^{(r_A)}(A,1)}{r_A!}
   &\sim_2 \operatorname{Reg}_2^{\rm pol}(A)
       \frac{\#\Sha(A/\Q)[2^\infty]\prod_{q<\infty}c_q(A)}
       {\#A(\Q)_{\rm tors}\,\#A^\vee(\Q)_{\rm tors}} .
 \end{aligned}
\end{equation}
The regulator uses the Mordell--Weil groups modulo torsion.
For the connected real period multiply the function and the
right hand side in the second line by \(c_\infty(A)\).
\end{corollary}

\begin{proof}
By Kummer theory the two free Selmer lattices become the
completed Mordell--Weil lattices and \(\rho_A=r_A\).
The pairing is perfect on rational spaces by the weight-two
theorem on each summand, as in Theorem~\ref{th:coefficient}.
Theorem~\ref{th:main} gives \(\nu_A=0,\ u_A\in\cO^\times\).
Use \eqref{eq:proddef} and descend equality of ideals to
\(\Z_2\). The change of convention follows from \eqref{eq:product}.
\end{proof}

\section{A single BSD identity testing every branch}\label{sec:cyclo}

Take an elliptic curve \(E/\Q\) with supercuspidal component at \(p=2\).
In this section \(F\) is a finite subfield of
\(\Q(\mu_{p^\infty})\), \(d=[F:\Q]\) and
\(\Theta=\operatorname{Hom}(\operatorname{Gal}(F/\Q),
\overline\Q_p^\times)\). Use the same \(\Q\)-cyclotomic variable
\(X=\exp(4(s-1))-1\) at every level. We will obtain a test for
\emph{all} branches already for \(F=\Q(i)\).

\subsection{The function, the height and the period}

Put \(A_F=\operatorname{Res}_{F/\Q}E_F\), where \(E_F\) is
base change. Over the algebraic closure \(A_F\) is a product
indexed by embeddings of \(F\), with its product principal
polarization defined over \(\Q\). In all three rational
realizations,
\[
 H^1(A_F)=H^1(E)\otimes H^0(\operatorname{Spec}F).
\]
Indeed the pullbacks from the factors identify the two sides
over a splitting field with the same permutation action.
The character decomposition and \eqref{eq:Phi} give the system
of Section~\ref{sec:two} for \(f_\theta=f_E\otimes\theta\),
\(\theta\in\Theta\), with \(f_E\) the newform of \(E\).
For a character factoring through \(\operatorname{Gal}(F/\Q)\)
its line in the full cyclotomic field is already in
\(H^0(\operatorname{Spec}F)\). These compatible realizations are
all that is needed in the proof of Corollary~\ref{th:product}.
In particular there is no integral decomposition assumption
when \(p\mid d\).

Define \(L_F(s)=\mathcal L_p(A_F,s)\) by the normalized product
\eqref{eq:product}. Define \(h_F\) on \(E(F)=A_F(\Q)\) using
the polar height of Section~\ref{sec:variety} and the product
polarization. Thus the section is chosen on the induced
representation over \(\Q\). No separate choice of a Hodge
complement over \(F\) is intended. We use
\(\operatorname{Reg}^{\rm MW}_F\) for its determinant modulo
torsion. The product uses the characters of \(\Q\) in its
interpolation rule. Its series in \(X\) at the nodes \(\chi^{-1}(\gamma)-1\),
\(\chi|_\Delta=1\), has values
\begin{equation}\label{eq:cyclonode}
 \left(\frac{p^n}{\tau(\chi)}\right)^d
       \left[\frac{L(E/F,\chi|_{G_F},1)}{\Omega_F}\right]_p ,
 \qquad \Omega_F=\Omega_{A_F} .
\end{equation}
This follows from induction of the restricted character,
which gives the sum of \(\chi\theta\) over \(\Theta\), and
Artin formalism. The conductor in the prefactor is that of
\(\chi\) over \(\Q\). In particular no descent of that
prefactor to restricted characters is claimed.

Here are explicit comparisons at all places, including
ramification at \(p\). One has
\begin{equation}\label{eq:weil}
 \Sha(A_F/\Q)=\Sha(E/F),\qquad
 c_q(A_F)=\prod_{w\mid q}c_w(E_F).
\end{equation}
The first equality follows by Shapiro globally and locally,
including the archimedean places. For the second, the local
N\'eron model is the product of the restrictions of the local
N\'eron models along the integer rings. Indeed Weil restriction
along these finite free maps is smooth here, and satisfies the
mapping property by base change of smooth test schemes.
Reduction of the restricted model maps onto the restriction of
the special fibre along the residue fields. The kernel is
geometrically connected. To see this, filter the ring
\(\mathcal O_{F_w}/q\mathcal O_{F_w}\) by the powers of its
maximal ideal. Smooth lifting across successive square-zero
thickenings has vector group kernels given by the Lie algebra
tensored with the successive ideals. Restriction along the
separable residue extension preserves these connected kernels.
Thus membership in the identity component is exactly the
corresponding condition over each \(F_w\). Taking indices proves
\eqref{eq:weil}.

Choose a differential \(\alpha_F\) over \(F\) generating at all
\(w\mid p\), by weak approximation. If \((\beta_j)\) is a basis
of the inverse different trace-dual to an integral basis of
\(\mathcal O_F\), the differentials
\(\operatorname{Tr}_{F/\Q}(\beta_j\alpha_F)\) form a N\'eron
basis at \(p\) on \(A_F\). Indeed the Lie algebra of the
restricted model is obtained by restriction of scalars, so
evaluation is the trace pairing. Write \(D_F\) for the field
discriminant. Up to a rational \(p\)-unit the period is
\begin{equation}\label{eq:fieldperiod}
 |\Omega_F|=
 |D_F|^{-1/2}
  \prod_{w\ {\rm real}}\int_{E(F_w)}|\alpha_{F,w}|
  \prod_{w\ {\rm complex}}\int_{E(F_w)}
         |\alpha_{F,w}\wedge\overline{\alpha_{F,w}}| .
\end{equation}
For the displayed trace basis this is exact. On taking the
exterior product, the embedding matrix of the \(\beta_j\)
has absolute determinant \(|D_F|^{-1/2}\), and the two
conjugate embeddings give the indicated density at a complex
place. Here a complex differential \(a\,dz\) gives
\(\lvert a\,dz\wedge\overline{a\,dz}\rvert=2|a|^2\,dx\,dy\)
for \(z=x+iy\). The real domains include all components,
so this is the total period. The number of real components is
\(c_\infty(E)^{r_1(F)}\), where \(r_1(F)\) counts real embeddings,
since the complex groups are connected. Thus changing to a basis integral at \(p\) by a
rational matrix invertible over \(\Zp\) changes this period only
by the stated unit.

\subsection{The formula and its converse}

Put \(r_F=\operatorname{rank} E(F)\),
\(\mathcal D_F=\Sha(E/F)[p^\infty]\),
\(e_F=\operatorname{corank}_{\Zp}\mathcal D_F\) and
\(\rho_F=r_F+e_F\). Define
\[
  \mathcal A_F^{\rm red}=
  \frac{\#(\mathcal D_F/(\mathcal D_F)_{\rm div})
                    \prod_{w\nmid\infty}c_w(E_F)}
       {\#E(F)_{\rm tors}^{\,2}} .
\]
Let \(B_F^{\rm Sel}\) be the matrix of the same height on the
free compact Selmer lattice of \(A_F\) with the polarization.
Existence and the rank of this lattice follow as in
Section~\ref{sec:variety} by Kummer theory and \eqref{eq:weil}.

\begin{theorem}\label{th:field}
With the three inputs of Corollary~\ref{th:product}, for every
such \(F\) and without a residual hypothesis,
\begin{equation}\label{eq:field}
 \begin{aligned}
             \ord_{s=1}L_F(s)&=r_F,\\
 \frac{L_F^{(r_F)}(1)}{r_F!}
   &\sim_p \operatorname{Reg}^{\rm MW}_F\,
       \frac{\#\Sha(E/F)[p^\infty]\prod_{w\nmid\infty}c_w(E_F)}
            {\#E(F)_{\rm tors}^{\,2}} .
 \end{aligned}
\end{equation}

For every residual representation, with none of the
three conclusions on the determinant unit, finiteness or
perfection assumed, use \(\mathcal A_F^{\rm red}\) in place of
the arithmetic fraction in \eqref{eq:field}. The resulting pair
of assertions is equivalent to the conjunction of
\begin{enumerate}
 \item finiteness of \(\mathcal D_F\),
 \item nondegeneracy of \(h_F\) on \(E(F)\otimes\Qp\),
 \item the supported main conjecture for \(E\) on every branch
       \(b_\theta\) with
       \(\theta|_\Delta=\omega^{-b_\theta}\), \(b_\theta\in\{0,1\}\), \(\theta\in\Theta\).
\end{enumerate}
Whenever \(F\) contains \(\Q(i)\), the third condition covers
every branch. With the finiteness and height inputs retained,
the single formula including its order for \(F=\Q(i)\)
is therefore equivalent to the signed supported main conjecture on both branches
for \(E\) at \(p\).
\end{theorem}

\begin{proof}
The direct assertion follows from the proof of
Corollary~\ref{th:product}, the polarization, and \eqref{eq:weil}.
For the converse use just the integral coordinate, before the unit step.
Write \(U_b=U_{f_E,b}\) over \(\Zp[[X]]\). In a common
coefficient extension with integers \(\cO\) put
\begin{equation}\label{eq:UF}
 \begin{gathered}
 U_F(X)=\prod_{\theta\in\Theta}
   U_{b_\theta}\big(\theta(\gamma)^{-1}(1+X)-1\big),\\
 \nu_F=\ord_X U_F,\qquad u_F=[X^{\nu_F}]U_F.
 \end{gathered}
\end{equation}
The factors are nonzero and integral by
Theorem~\ref{th:div} and Lemma~\ref{lem:twotwist}, without a
residual condition. By the same lemma the product is the
coordinate \(U_{A_F}\) of Section~\ref{sec:variety} up to a unit.
We explain that section's applicability even for wild \(F\).
The character decomposition is the rational one above, with all
embeddings, and its associated forms have supercuspidal
component at 2. Their complete set of conjugates, counted with
multiplicity, gives a product of modular abelian varieties with
the same rational Tate modules as \(A_F\). Indeed \eqref{eq:Phi}
gives the isomorphism after coefficient extension, and an
invertible equivariant map descends by the determinant polynomial
argument of Section~\ref{sec:rate}. Faltings' theorem gives a
rational isogeny. Alternatively one may use the decomposition
in all three realizations directly. It is crucial that
\eqref{eq:proddef} uses the actual Tate lattice of \(A_F\).
Kummer theory before finiteness and \eqref{eq:weil} identify the
rank and the reduced quotient with \(\rho_F\) and the one
in \(\mathcal A_F^{\rm red}\). Thus \eqref{eq:proddef} gives
\begin{equation}\label{eq:fieldloss}
 \begin{aligned}
 \ord_{s=1}L_F&\ge
     \nu_F+\rho_F+\dim_{\Qp}\ker B_F^{\rm Sel},\\
 \big([ (s-1)^{\rho_F+\nu_F} ]L_F\big)\cO
   &=4^{\nu_F} u_F\,\det B_F^{\rm Sel}\,
                    \mathcal A_F^{\rm red}\cO .
 \end{aligned}
\end{equation}
In detail the first connecting matrix is the height divided
by \(4\) up to sign. The substitution contributes
\(4^{\rho_F+\nu_F}\), leaving \(4^{\nu_F}\).
The local comparisons in \eqref{eq:weil} do not use finiteness.

Order \(r_F\) forces \(e_F=\nu_F=0\) and zero nullity.
Cofinite generation then gives finiteness and identifies the
free lattice with Mordell--Weil. Equality of the leading ideals
says \(U_F(0)\) is a unit. Since all factors are integral, this
holds exactly when each is a unit. Every substitution in
\eqref{eq:UF} is a local automorphism, so the condition is
\(U_{b_\theta}\in\Zp[[X]]^\times\) for every \(\theta\).
The implications reverse by \eqref{eq:fieldloss}. The two sign
characters of conductor dividing 4 occur when \(F\supseteq\Q(i)\).
\end{proof}

\section{Variation up the cyclotomic tower}\label{sec:growth}

There is also a numerical version of the all-branch test.
It gives the exact change in the valuation of the leading
quotient at every sufficiently high layer. Throughout this
section allow every residual representation at \(p=2\) and use only forward
integrality and perfection of the induced polar height on the
full rational Selmer spaces. The latter follows on each
summand from \cite[Theorem 1.1]{Pol}. No finiteness assertion
on \(\Sha\) is needed.

For \(m\ge0\) let \(F_m=\Q(\mu_{2^{m+2}})\), and put
\(N_m=\ord_{s=1}L_{F_m}\). For any nonzero analytic function
\(G\) near \(1\) write
\[
       G^*(1)=[(s-1)^{\ord_{s=1}G}]G(s).
\]
Use the actual leading coefficient to define
\begin{equation}\label{eq:dm}
 D_m=v_p\left(\frac{L_{F_m}^*(1)}
   {\det B_{F_m}^{\rm Sel}\,\mathcal A_{F_m}^{\rm red}}\right).
\end{equation}
These numbers use only the interpolations and the arithmetic
invariants. If finiteness is known, the denominators are precisely
the arithmetic right sides of \eqref{eq:field}.

For each sign branch \(b\), let \(\mu_b,\lambda_b\) be the
Weierstrass invariants of the nonzero integral coordinate
\(U_b\) of \(E\). Thus
\(\mu_b=\min_j v_p([X^j]U_b)\) and \(\lambda_b\) is the least
index at which the minimum is attained. These invariants use
coefficients in \(\Zp\) and are independent of determinant units.

\begin{theorem}\label{th:growth}
The differences \(N_m-\rho_{F_m}\) are nonnegative, nondecreasing
and eventually constant. The \(D_m\) are nonnegative nondecreasing
integers and for all sufficiently large \(m\) one has
\begin{equation}\label{eq:growth}
       D_m-D_{m-1}
           =2^{m-1}\sum_{b=0}^1\mu_b
                       +\sum_{b=0}^1\lambda_b .
\end{equation}
The signed supported main conjecture on all branches of \(E\) is
equivalent to boundedness of \(D_m\) even along an arbitrary
infinite subsequence. It is also equivalent to \(D_0=0\).
\end{theorem}

\begin{proof}
The character group at layer \(m\) has one character for
each pair \((b,\zeta)\), with \(\theta|_\Delta=\omega^{-b}\)
and \(\theta(\gamma)^{-1}=\zeta\), \(\zeta^{p^m}=1\).
Put
\[
 n_{b,\zeta}=\ord_{X=0} U_b(\zeta(1+X)-1),\qquad
 v_{b,\zeta}=v_p\left([X^{n_{b,\zeta}}]
                         U_b(\zeta(1+X)-1)\right).
\]
These numbers are nonnegative by integrality and the local
substitution. They do not depend on the choice of integral
unit multiplying \(U_b\). Perfectness and \eqref{eq:fieldloss}
give exact equalities
\[
 \begin{aligned}
 N_m-\rho_{F_m}
      &=\sum_b\sum_{\zeta^{p^m}=1} n_{b,\zeta},\\
 D_m&=\sum_b\sum_{\zeta^{p^m}=1}
                        (2n_{b,\zeta}+v_{b,\zeta}).
 \end{aligned}
\]
The extra \(2n_{b,\zeta}\) in the second sum is the contribution
from \(v_2(4)=2\) in the change to the variable \(s\). Integrality of \(D_m\)
also follows from \eqref{eq:dm} over \(\Qp\).
A nonzero series \(U_b\) has finitely many zeros in the open
disc by preparation, so the first sum stabilizes.

For \(\zeta\) of exact order \(p^m\), \(m\ge1\), write
\(e=\varphi(p^m)\). Then \(v_p(\zeta-1)=1/e\). If
\(e>\max_b\lambda_b\), the coefficient of degree \(\lambda_b\)
in \(U_b\) gives the unique term of minimum valuation in
\(U_b(\zeta-1)\). Earlier coefficients have valuation at least
\(\mu_b+1\), while later terms gain strictly more than
\(\lambda_b/e\) from evaluation. Hence \(n_{b,\zeta}=0\)
and \(v_{b,\zeta}=\mu_b+\lambda_b/e\). There are \(e\) such
roots, proving \eqref{eq:growth} with this explicit threshold.

If the valuations are bounded along any infinite subsequence,
both sums of nonnegative invariants must vanish. Each
\(\mu_b=\lambda_b=0\), which is exactly the simultaneous unit
condition. Conversely units give \(D_m=0\) at every layer.
At \(m=0\) only \(\zeta=1\) occurs and every branch occurs once.
Vanishing of the second sum then forces all the constant terms
to be units. This proves the last assertion.
\end{proof}

Thus the three research inputs of Corollary~\ref{th:product} give
\(D_m=0\) and
\(N_m=r_{F_m}\) at every level. The criterion
\eqref{eq:growth} itself uses no reverse divisibility.

\section{The polar height in every even weight}
\label{sec:mixed}\label{sec:polar}

We work rationally. Use the simultaneous realizations and period
theorem of \cite[Definition 9.1, Theorems 9.2, 23.1, 42.3, 43.1,
Lemma 50.2 and Proposition 50.3]{ATC}, with the admissible tensor
price of \cite[Theorem 2.2]{Curve}. The localization result
\cite[Proposition 50.5]{ATC} for nonnegative weights is not applied
to the central plane of weight $-1$. The rational argument of
\cite[Sections 29--30]{PartII} applies, using pure systems over
$k_0=\overline{\Q}$ with their chosen embeddings into $\C$ and
$\overline{\Q}_2=\Omega$. The two Selmer dimensions agree by
Poitou--Tate duality (Theorem~\ref{th:integral}); there is no real
contribution in rational cohomology. Let $M$ be the simple pure
system realizing $V_\Omega$, $M'=M^\vee(1)$, and $\mathscr P$ the
field over $k_0$ generated by the entries of the transported inertia
operators on $M$ in algebraic de Rham bases, as in Part II,
Section 30. The polar section of \cite[Theorem 1.1(a)]{Pol} is
defined over this field.

\begin{theorem}[Polar nondegeneracy]\label{th:perfection}
Subject to the simultaneous realization and period inputs just
specified, the inertia-polar height is perfect on
\(\mathcal S(V^\dagger)\times\mathcal S(V)\) in every even
weight and for every residual image. If \(r>0\), both localization
maps are nonzero. In any bases let \(u,v\) be the columns of
local logarithms of \(x_j,y_i\) in nonzero scalar coordinates
of the respective tangent lines, and \(B_0\) the polar height
matrix with the dual argument first. Then
\begin{equation}\label{eq:contraction}
                u^{\rm t}\operatorname{adj}(B_0)v\ne0.
\end{equation}
For \(r>0\) exactly one section over the original coefficient field has
degenerate height. In the coordinates of the simultaneous system
its parameter is transcendental over \(\mathscr P\), taking a
reference section and nonzero direction over \(\mathscr P\).
In rank zero every section gives the empty perfect pairing.
\end{theorem}

\begin{proof}
Apply the proof of \cite[Theorem 30.1]{PartII}. We detail the
hypotheses at two. Supercuspidality gives absolute simplicity
and $D_{\rm cris}(V)=D_{\rm cris}(V^\dagger)=0$; the Hodge
filtration has the same two jumps $-c,c-1$. After scalar extension
to $\Omega$ the realization and mixed-extension comparisons are
precisely the ones of Part II, Section 29. Positive-degree real
cohomology vanishes; the construction of the everywhere-finite
mixed lift uses the $S$-unit valuation isomorphism over $\Q$
and the local finite conditions as in Section~\ref{sec:jet}.
The alternating self-duality and translation statements
(Part II, Lemmas 29.1 and 29.2) are characteristic-zero linear and
Tannakian arguments; in particular the diagonal bracket $2E_{ii}$
is allowed over $\Omega$. The local crystalline invariant lifts
are unique because $1-\varphi$ is invertible on the Tate line,
also at $2$. The inertia action defining the polar section uses
the same descent comparison. Thus the period matrix from Part II,
Section 30, represents the height in \eqref{eq:hodge}; the
genericity and unipotent translations there give nonzero
localizations, perfection and the contraction
\eqref{eq:contraction}. The rank-one variation of the section
and the transcendence argument use only these rational comparisons;
they apply without any integral sign projection.
\end{proof}

\section{Higher-weight leading terms and their localizations}
\label{sec:even}

We return to integral bases and the minimal function
\eqref{eq:minimal}. Write \(L_{\rm pol}(s)=L^{\min}_{p,{\rm pol}}(f,s)\).
For emphasis, \(\mathfrak X(T^\dagger)\) in the next formula
is the finite quotient \eqref{eq:sha}. No choice of a Chow group
or of an integral lattice of algebraic cycles is required.

\begin{theorem}[Even-weight central formula]\label{th:even}
Let \(k=2c\ge2\), with arbitrary nebentype, \(p=2\) and
supercuspidal component at \(p\). Use \(\mathrm N_0\) in Theorem~\ref{th:main}, the polar rule of
\cite[Theorem 1.1(a)]{Pol} and the realization and period
inputs of Sections~\ref{sec:mixed}--\ref{sec:polar}. For every
stable lattice, without a restriction on its reduction,
\begin{equation}\label{eq:high}
 \begin{aligned}
  \ord_{s=c} L_{\rm pol}(s)&=r=\dim_E H^1_f(\Q,V^\dagger),\\
  \frac{L_{\rm pol}^{(r)}(c)}{r!}\,\cO
     &=(c-1)!\,\mathfrak d_\infty(T)\operatorname{Reg}_{\rm pol}(T)\,
       \frac{\mathfrak f(\mathfrak X(T^\dagger))\,
                    \mathfrak c_p(T^\dagger,\alpha)
                    \prod_{q\ne p}\mathfrak c_q(T^\dagger)}
            {\mathfrak f(H^0(\Q,A))\,
                    \mathfrak f(H^0(\Q,A^\dagger))}.
 \end{aligned}
\end{equation}
The right side is nonzero. We use the projected Betti lattice.
With the actual eigenlattice generator the real ideal is
\(2\cO\) instead. With half that generator it is \(\cO\). The local ideals are those of
\eqref{eq:tam}. If \(r>0\), the orders of the global Kato class
and its localization, in the completed cohomology, satisfy
\begin{equation}\label{eq:bothorders}
      \ord_X z^{(p)}=\ord_X z_p=r-1,\qquad
      0\ne\loc_p Z_{r-1}\in H^1_f(\Qp,V).
\end{equation}
In rank zero both orders are zero.

With the additional central-order input
\cite[Theorem 1.1]{Order}, one also has
\begin{equation}\label{eq:complex}
                 r=\ord_{s=c}L(f,s).
\end{equation}
\end{theorem}

\begin{proof}
Theorem~\ref{th:perfection} supplies precisely the nonvanishing
required by Theorem~\ref{th:coefficient}. Thus \eqref{eq:general}
is a leading ideal. In positive rank apply the local logarithm
to \eqref{eq:vector}. In a nonzero scalar coordinate this gives
\[
 4^{r-1}\log_V(\loc_p Z_{r-1})
       =\pm\eta_*\,u^{\rm t}\operatorname{adj}(B_{\rm pol})
                                  \mathbf L^\dagger .
\]
Here \(u_j\) is the coordinate of \(\log_V(\loc_p x_j)\) and
\(\mathbf L^\dagger\) is a column of the allowed dual coordinates
by filtered duality. This expression is nonzero by
\eqref{eq:contraction}. The divisibilities and the finite
condition follow from Theorem~\ref{th:vector}, proving
\eqref{eq:bothorders}. For \(r=0\), \eqref{eq:centre} and
\eqref{eq:high} give a nonzero dual exponential at zero.

For \eqref{eq:complex} apply \cite[Theorem 1.1]{Order}
to \(V^\dagger=V_1(f)(c)\) over \(\Q\). It is absolutely
simple, geometric, and of weight \(-1\) since the good geometric
Frobenius eigenvalues have absolute value
\(q^{(k-1)/2-c}=q^{-1/2}\). Take a field isomorphism
\(\overline{\Q}_p\simeq\C\) matching the fixed embeddings of
the algebraic numbers. The local polynomial at \(q\ne p\) is
\(P_{f,q}(q^{-c-z})\) in the variable \(z\) of that paper.
Indeed invariants of inertia in the representation are the
inertia invariants in the kernel of Weil--Deligne monodromy.
At \(p\) the polynomial is one. Thus the full finite \(L\)-function
there is \(L(f,c+z)\). The local conditions are exactly the
unramified and crystalline-kernel conditions used here. This
proves \eqref{eq:complex} independently of the assertion about
the \(p\)-adic order.
\end{proof}

\section{Removing Euler factors before specialization}
\label{sec:unramified}

For the other critical integers a deleted Euler factor can
vanish at the point of specialization. We give a determinant
calculation that includes this case. It will also apply to
odd weights, for which there is no central critical integer.

Use the conventions of Section~\ref{sec:integral} with these
changes. Assume rational invariants vanish globally and at \(p\)
on the two planes. Retain the local hypotheses at \(p\), the
generic line in degree one and the same inverse action.
At \(q\ne p\) allow arbitrary local invariants and take the
unramified rational condition on both planes. Again propagate
the conditions by inverse image to lattices and by image to
discrete quotients. At \(q\notin S_0\) this last condition is
the full unramified subgroup by right exactness of Frobenius
coinvariants for the unramified coefficient sequence.

Write \(W=V^\dagger,\ T'=T^\dagger,\ A'=A^\dagger\).
For \(q\in S_0\setminus\{p\}\) set
\[
 \begin{aligned}
 \Xi_q&=(T')^{I_q}\otimes_{\cO}\Lambda,\qquad
 \mathcal U_q=[\,\Xi_q\xrightarrow{F_q[\langle q\rangle]-1}\Xi_q\,],
       &\deg&=0,1,\\
 \mathcal L_q&=\operatorname{RHom}_{\Lambda}
                      (\mathcal U_q,\Lambda)[-2],
       &\deg&=1,2 .
 \end{aligned}
\]
Here \(F_q\) is arithmetic Frobenius on the indicated coefficients.
The positive variable on the dual is essential. Use cup product
and the local invariant with the inflation of the unramified
complex \(\mathcal U_q\) to define
\(R\Gamma(\Q_q,\mathbb T)\to\mathcal L_q\). More explicitly,
\(\mathcal U_q\) computes the procyclic cohomology of the inertia
invariants of \(T'\otimes\Lambda(\Psi)\). Inertia acts trivially
on the variable, so the invariants are as displayed. The pairing
lands in \(\Lambda(1)\) with trivial variable action. Cup product
followed by the degree-two trace thus gives the adjoint map.
These constructions commute with specialization at \(X=0\),
using the free two-term model, or the compatible finite coefficient
quotients and their limits as in Section~\ref{sec:integral}.

Set
\begin{equation}\label{eq:adjust}
 \begin{aligned}
 C^\circ&=\operatorname{Fib}\left(C\longrightarrow
                 \bigoplus_{q\in S_0\setminus\{p\}}\mathcal L_q\right),\\
 E(X)&=\prod_{q\in S_0\setminus\{p\}}
       \det(1-F_q^{-1}[\langle q\rangle]^{-1}\mid\Xi_q).
 \end{aligned}
\end{equation}
Each local determinant is nonzero in \(\Lambda\), since
\([\langle q\rangle]\) is a nonconstant series and the determinant
polynomial has constant term one. Thus \(C^\circ\) has the same
generic line as \(C\). For suitable determinant bases the generic
image \(w^\circ\) of \(\det^{-1}C^\circ\) is
\begin{equation}\label{eq:adjustedw}
                         w^\circ=w/E(X).
\end{equation}
Indeed the extra factor of the inverse determinant is
\(\det\mathcal L_q\). For a generically invertible differential
from degree one to degree two the basis of this line maps to
the reciprocal determinant. Factoring \(F_q[\langle q\rangle]\)
out of \(F_q[\langle q\rangle]-1\) costs just a unit.

\begin{proposition}[Specialization with local invariants]
\label{prop:adjust}
The image of \(w^\circ\) in the completed global degree-one
cohomology is regular. Put
\(b^\circ=\ell_\alpha(\loc_p w^\circ\bmod X)\), with
\(\ell_\alpha,d_\alpha\) as in Section~\ref{sec:jet}.
If \(b^\circ\ne0\), both rational Selmer groups vanish,
\(\mathcal S(A')\) is finite, and
\[
                    b^\circ\cO=\mathfrak A_\alpha(T).
\]
The definitions \eqref{eq:tam} and \eqref{eq:arithT} apply
unchanged even when \(E(0)=0\).
\end{proposition}

\begin{proof}
At \(X=0\) write a subscript \(*\) for derived specialization.
Use the integral map \(R\Gamma(\Qp,T)\to J_*[-1]\) with
coordinate \(L_0=d_\alpha\ell_\alpha\) from
Section~\ref{sec:integral}. Put
\[
          C_0^\circ=\operatorname{Fib}
                (C^\circ_*\longrightarrow J_*[-1]).
\]
Write \(K_q\) for the fibre of the local map to
\(\mathcal L_{q,*}\) at \(q\ne p\) in the support, and \(K_p\)
for the fibre of the integral map at \(p\).
The compact support triangle is
\[
 R\Gamma_c(G_{\Q,S},T)\longrightarrow C_0^\circ
        \longrightarrow F_\infty(T)\oplus\bigoplus_{q\in S_0}K_q\longrightarrow .
\]

We compute the local terms, in particular the finite error
from inertia. For \(q\ne p\) put \(B_q=W^{I_q}/(T')^{I_q}\).
There is an exact sequence
\[
 0\longrightarrow B_q\longrightarrow(A')^{I_q}
   \longrightarrow D_q\longrightarrow0,\qquad
              D_q=H^1(I_q,T')_{\rm tors}.
\]
Finiteness follows as in Section~\ref{sec:coefficient}.
Local duality identifies \(K_q\) with the \(E/\cO\)-dual,
shifted by \(-2\), of the cone on
\begin{equation}\label{eq:unrammap}
 [\,B_q\xrightarrow{F_q-1}B_q\,]\longrightarrow
                             R\Gamma(\Q_q,A').
\end{equation}
Indeed the domain is \(\mathcal U_{q,*}\otimes E/\cO\)
and the dual of the arrow is exactly the cup product map above,
by local Tate duality on finite modules and passage to limits. This uses the ordinary linear duality
on discrete torsion modules from Section~\ref{sec:integral}.

The image on \(H^1\) in \eqref{eq:unrammap} is the propagated
finite subgroup, since \(W^{I_q}\to B_q\) is surjective and
coinvariants are right exact. Therefore \(H^1(K_q)\) maps
injectively to local \(H^1(T)\) with image its exact annihilator,
which is \(H^1_f(\Q_q,T)\) by rational unramified orthogonality
and propagation. Equivalently, unramified classes cup to zero
by cohomological dimension one on the quotient, and the local
Euler formula gives complementary rational dimensions.
The degree-zero cohomology of the cone in \eqref{eq:unrammap}
is an extension of the kernel on \(H^1\) by the cokernel on
\(H^0\). The lengths of these two groups add to
\(\lambda(D_q^{F_q=1})\). In fact taking Frobenius invariants
and coinvariants of the sequence for \(B_q\) gives
\[
 0\longrightarrow\operatorname{coker}H^0
   \longrightarrow D_q^{F_q=1}
   \longrightarrow\ker H^1\longrightarrow0,
\]
where the kernel is unchanged by the injective inflation from
the unramified quotient. The map on \(H^0\) is injective.
It follows that
\[
 H^3(K_q)=0,\qquad
 \mathfrak f(H^2(K_q))=\mathfrak c_q(T').
\]
At \(p\), \(H^1(K_p)=H^1_f(\Qp,T)\),
\(H^2(K_p)=H^2(\Qp,T)\), and \(H^3(K_p)=0\).

At the real place the filling is the one in
Section~\ref{sec:real}. Its \(H^1\) is the full real
\(H^1(\R,T)\) and hence cuts out zero on the discrete dual.
It has no \(H^2\). The map on ordinary \(H^0\) is an
isomorphism. In particular the compact calculation with
ordinary cochains still has the same finite-place correction.

Let \(N=H^2(C_0^\circ)\). The local targets have no \(H^0\)
and the map from \(H^1\) of each local fibre is injective.
Thus \(H^1(C_0^\circ)=\mathcal S(T)\). By compact support
duality the triangle gives
\begin{equation}\label{eq:adjustedN}
 0\longrightarrow\mathcal S(A')^*\longrightarrow N
  \longrightarrow\bigoplus_{q\in S_0}H^2(K_q)
  \longrightarrow H^0(\Q,A')^*\longrightarrow0 .
\end{equation}
Here the last surjectivity follows already from the \(p\)-term
by injectivity of restriction on invariants. In particular
\(H^3(C_0^\circ)=H^3(C^\circ_*)=0\).

Take a bounded free model of \(C^\circ\) in degrees zero to
three. The differential onto degree three is surjective by
the last vanishing and Nakayama, so split off degree three
over \(\Lambda\). Global invariants vanish in degree zero.
Moreover the torsion of \(H^1(C^\circ_*)\) is still \(H^0(\Q,A)\),
since \(H^1(\mathcal L_{q,*})\) is free and \(H^0(\mathcal L_{q,*})=0\).
Thus the degree-zero Smith calculation \eqref{eq:degreezero}
and the cofactor construction of \eqref{eq:minor} apply to
\(C^\circ\). In particular \(w^\circ\) is regular over \(R\),
and the map \(C^\circ\to C\) gives the asserted image.

For clarity, after splitting the nonzero degree-zero block over
\(R\) the remaining rows have size \(n\) by \(n+1\) by generic
rank. At zero the integral map to \(J_*[-1]\) is represented
on the complement since it kills the nonzero Smith pivots.
Append it to obtain a square matrix \(P_0\). Expansion of the
last row gives \(d_\alpha b^\circ=\pm u\det P_0/\det D_*(0)\)
with \(u\in\cO^\times\). Its kernel is the free Selmer lattice
and its cokernel is \(N\). Hence \(b^\circ\ne0\) implies that
\(\mathcal S(V)=0\) and \(N\) is finite. By
\eqref{eq:adjustedN}, \(\mathcal S(A')\) is finite. The image
of \(\mathcal S(W)\) in that group is divisible with kernel a
lattice, so \(\mathcal S(W)=0\) as well. In particular
\(\mathfrak X(T')=\mathcal S(A')\).
Now take lengths in \eqref{eq:adjustedN}. The \(p\)-term has
length \(\lambda H^0(\Qp,A')\) and the Smith denominator has
valuation \(\lambda H^0(\Q,A)\). Division by \(d_\alpha\)
gives precisely \(\mathfrak A_\alpha(T)\).
\end{proof}

\section{All critical integers off the centre}\label{sec:critical}

The central interpolation of \cite{Hex} is specified for even
weight. For odd weight \(k\), \(k/2\) is not an integer and
there is no corresponding central integral Tate twist. There
is nevertheless an arithmetic identity at \emph{every}
critical integer in odd weight. The same argument covers all
noncentral critical integers in even weight. It needs none of
the period genericity, polar nondegeneracy or finiteness inputs.

Let \(f\) be a normalized cuspidal newform, supercuspidal at
\(p=2\), of any weight \(k\ge3\). Fix an integer
\(1\le j\le k-1\), \(2j\ne k\), and set
\begin{equation}\label{eq:criticalplanes}
 \begin{gathered}
  V_j=V_1(f^*)(k-j),\qquad W_j=V_1(f)(j)=V_j^\vee(1),\\
  T_j\subset V_j,\qquad T'_j=T_j^\dagger,\qquad
  A_j=V_j/T_j,\qquad A'_j=W_j/T'_j,\qquad
  \sigma_j=(-1)^{k-j-1}.
 \end{gathered}
\end{equation}
Use any stable lattice \(T_j\) and a primitive generator of the projected Betti lattice
of sign \(\sigma_j\) on \(T_j(j-k)\). Take \(\alpha\) and
\(\Omega_f^{\sigma_j}\) as in \eqref{eq:period} with this
vector and sign. Define the nonzero algebraic value in
its \(p\)-adic embedding by
\[
      \mathcal V_j(f)=(j-1)!
          \left[\frac{L(f,j)}{(2\pi i)^j\Omega_f^{\sigma_j}}\right]_p .
\]
In this section \(\mathfrak A_\alpha(T_j)\) always uses
\eqref{eq:criticalplanes} and the local logarithm of \(W_j\)
in \eqref{eq:dalpha}.

\begin{theorem}[Critical value away from the centre]\label{th:critical}
Under \(\mathrm N_0\) as in Theorem~\ref{th:main}, with no condition on the residual image,
\begin{equation}\label{eq:off}
 \begin{gathered}
 H^1_f(\Q,V_j)=H^1_f(\Q,W_j)=0,\qquad
                         \#\mathcal S(A'_j)<\infty,\\
 \mathcal V_j(f)\cO=(j-1)!\,\mathfrak d_\infty(T_j)\mathfrak A_\alpha(T_j).
 \end{gathered}
\end{equation}
In particular the finite factor at the top of \eqref{eq:arithT}
is the Fitting ideal of the full discrete Selmer group on \(A'_j\).

For every residual representation one can drop \(\mathrm N_0\). The two vanishing assertions and finiteness
still hold. The value ideal becomes
\begin{equation}\label{eq:offloss}
        \mathcal V_j(f)\cO
         =U_{f,j}(0)(j-1)!\,\mathfrak d_\infty(T_j)\mathfrak A_\alpha(T_j),
           \qquad 0\ne U_{f,j}(0)\in\cO ,
\end{equation}
where \(U_{f,j}\) is the supported half-input coordinate in twist
\eqref{eq:criticalplanes} on the trivial tame component.
Consequently the ideal in \eqref{eq:off} at this one integer
tests the full branch \(j-1\bmod 2\) at arithmetic index one.
\end{theorem}

\begin{proof}
At \(p\) the two Weil planes are absolutely irreducible,
with no inertia invariants. The filtration jumps are
\(j-k,j-1\) and \(-j,k-j-1\), respectively. This gives
the hypotheses at \(p\), including that \(\alpha\) generates
\(\Fil^0D_{\rm dR}(V_j)\), by \cite[\S\S9.2--9.4]{Ka} and
\cite[Theorems 0 and 1]{Sa}. There are no global rational
invariants. For \(q\ne p\) use the unramified conditions
of Section~\ref{sec:unramified}.

At arithmetic index one take \(b=j-1\bmod 2\).
The integral automorphism \([u]\mapsto u^{j-1}[u]\)
inserts the principal part of \(\chi_{\rm cyc}^{1-j}\)
and the branch supplies its tame part. Thus it gives \(V_j\)
and transports the input of sign \((-1)^{k+b}=\sigma_j\).
The group translates and the classes transform as in the
proof of Proposition~\ref{prop:transport}, since the extra
Tate exponent is \(1-j\). The supported product is exactly
\(E(X)\) of \eqref{eq:adjust}, with factors
\(P_{f,q}(q^{-j}[\langle q\rangle]^{-1})\). Hence in the
generic line, with \(\delta_j\cO=\mathfrak d_\infty(T_j)\)
and a compatible choice of generators,
\[
             E(X)z_j^{(p)}=\delta_j U_{f,j}(X)w,\qquad
             z_j^{(p)}=\delta_j U_{f,j}(X)w^\circ .
\]
Use the determinant bases of \eqref{eq:adjustedw}.
Theorem~\ref{th:div} gives \(U_{f,j}\in\Lambda\) without
a numerical special-value hypothesis, by the integral
automorphism just described. With \(\mathrm N_0\) it belongs to
\(\Lambda^\times\), by Theorem~\ref{th:main}. These applications
use the same transported real summand as the input. The identity
in \eqref{eq:off} for an actual sign generator has \(2\cO\)
in place of \(\mathfrak d_\infty(T_j)\), and the same change
applies to \eqref{eq:offloss}.

The class \(z_j^{(p)}\) is the actual image of the rational
primitive class by restriction of the open and Tate transport
by \(k-j\). In particular it is regular before comparison with
\(w^\circ\), by \cite[\S12.2 and Theorem 12.5(1)]{Ka}.
The equality in the generic line therefore gives equality
after localization at \(p\) in \(\mathcal H\), which is free
over \(R\). This uses the regularity of Proposition~\ref{prop:adjust}
and avoids dividing by \(E(0)\).

Apply the same reciprocity law at \(j\) with trivial character.
The signed period exponent is \(k-j-1\), so that
\[
           0\ne\mathcal V_j(f)
              =(j-1)!\,\ell_\alpha(\loc_p z_j^{(p)}\bmod X)
              =(j-1)!\,\delta_j U_{f,j}(0)b^\circ .
\]
It gives algebraicity, and the omitted \(p\)-factor is one.
Nonvanishing on the right of the centre follows from
\cite[Theorem 13.5(1)]{Ka} since \(j\ge(k+1)/2\) there.
On the left use the functional equation with \(f^*\) at
\(k-j\). Both critical gamma factors are finite and nonzero.
Consequently \(b^\circ\ne0\) and \(U_{f,j}(0)\ne0\).
Proposition~\ref{prop:adjust} proves all the group assertions
and the two ideal formulas. The unit criterion follows since
\(\Lambda\) is local and the remaining ideal can be cancelled.
\end{proof}

\subsection{Twisted values and the interpolation nodes}

For any finite character \(\theta\) of \(p\)-power conductor
let \(g=f\otimes\theta\) be primitive. On the transported
lattice one has
\begin{equation}\label{eq:offtwist}
 U_{g,j}\Lambda
   =\mathcal T_{\theta,j}(U_{f,b})\Lambda,\qquad
 \mathcal T_{\theta,j}([u])=u^{j-1}\theta(u)^{-1}[u],\qquad
 \theta|_\Delta=\omega^{j-1-b}.
\end{equation}
Here the statement is about the fractional ideals before
any unit input. We give the changes to the marked-point proof of
Lemma~\ref{lem:twotwist}. The marked-point correspondence
\eqref{eq:Phi} has coefficient pullback \(m^{k-2}\) from the symmetric power of the isogeny
in both parities of \(k\). The source sign is now
\((-1)^{k+b}=\sigma_j\theta(-1)\), so the image has sign
\(\sigma_j\). Transport at the finite levels by \(k-j\).
For each character \(\chi\) trivial on \(\Delta\) the two
signed tests are equal by
\[
 (2\pi i)^{k-j-1}L^{(p)}(f,\chi\theta,j)e'
   =(2\pi i)^{k-j-1}L^{(p)}(g,\chi,j)e'.
\]
Indeed the same conjugation rule for \(\Phi\) and both
period maps apply. The target values are all nonzero by the
preceding argument applied to the primitive twists of \(g\),
which remain supercuspidal at \(p\). The generic line argument
of Lemma~\ref{lem:twotwist} thus applies before completion.
The extra twist is \(1-j\) together with \(\theta\), giving
the indicated principal multiplier and the trivial target
tame component. Its Euler argument is
\(q^{-j}\theta(q)[\langle q\rangle]^{-1}\).
For the identity character this is just the Tate substitution.
In both cases the transported half of the actual sign input
and the real filling match on the two sides. This proves
\eqref{eq:offtwist}. For any reduction,
at any fixed noncentral \(j\), testing \eqref{eq:off} for the
two twists by the characters of \(\Delta\) is therefore equivalent to testing all
supported branches. This uses no period genericity.

When \(k=2c\) and \(\theta|_\Delta=\omega^{j-c}\),
the value in \eqref{eq:nodes} is on the original branch.
For \(\theta\) of actual conductor \(p^n\) we have
\begin{equation}\label{eq:nodevalue}
 A_{j,\theta}(f)=
  \frac{p^{nj}}{\tau(\theta)}
  \left[\frac{\Omega_g^{\sigma_j}}{\Omega_f^{(-1)^{c-1}}}\right]_p
  \mathcal V_j(g).
\end{equation}
Indeed the two \(L\)-values agree at every factor and the ratio
of periods is algebraic by the two nonzero algebraic normalized
values. Thus \eqref{eq:off} computes the ideal at every such
node. In particular no unit status for the Gauss sum, conductor
power or period ratio may be presumed.

\section{Changing the sign and the marked character}
\label{sec:bothtwists}

We first record the effect on the common line. The construction
will then give a leading formula at every finite central twist.
The simultaneous interpolation below is an extension of the
one-point prescription. Its relation to the original function
will be specified exactly.

\subsection{Both signs in the same twist calculation}

Let \(f\) have any weight \(k\ge2\), let \(\theta\) have finite
\(2\)-power conductor and put \(g=f\otimes\theta\) primitive.
Use a common field containing the character values and the
comparison scalars. On the full group ring put
\[
     \mathcal T_\theta([u])=\theta(u)^{-1}[u]
                             \qquad(u\in\Z_2^\times).
\]
This is an integral automorphism since on \(\Delta\) it preserves or
exchanges the two signs, and the principal substitution is local
as in Lemma~\ref{lem:twotwist}. We denote the restriction to
\(\Lambda\) by the same symbol. Write \(\theta(-1)=(-1)^l\).

\begin{proposition}\label{prop:twopair}
On the arithmetic branches, with subscripts taken modulo 2,
\begin{equation}\label{eq:twopair}
     (U_{g,b})=\mathcal T_\theta((U_{f,b+l})),\qquad
     \mathfrak a_g=\mathcal T_\theta(\mathfrak a_f).
\end{equation}
Consequently, for every such twist the normalized index of its
modular image lattice is at most \(\epsilon_f\) of
\eqref{eq:precision}, when all valuations use \(v_\varpi(\varpi)=1\)
in the source field. If any of these indices reaches
\(e=v_\varpi(2)\), the sign section generates the full line under
\(\mathrm N_0\). In the character-filtration case, reaching
\(i_{\max}\) already suffices for the extra full-tower containment
for all lattices.
\end{proposition}

\begin{proof}
Use the marked correspondence of Lemma~\ref{lem:twotwist} with
the symmetric-power change in \eqref{eq:offtwist}. For a trivial
character use the identity. Transport the entire source lattice
tensored with the character by \(\Phi\) to the target. In
arithmetic index one the class is compared after Tate transport
by \(k-1\) on both sides. A target character \(\chi\) of sign
\((-1)^b\) tests the source at \(\chi\theta\). Thus the source
Betti sign is \((-1)^{k+b+l}\) and the target sign is
\((-1)^{k+b}\). Conjugating \(\Phi\) on the cyclotomic
factor multiplies it by \(\theta\), as in \eqref{eq:Phi}.
For both signs the period comparisons in the two realizations
therefore give the same target vector \(e'\) times
\[
  (2\pi i)^{k-2}L^{(2)}(f,\chi\theta,1)
       =(2\pi i)^{k-2}L^{(2)}(g,\chi,1).
\]
This uses \cite[Theorem 12.5(1)]{Ka}. For \(k=2\) the nonzero
tests on each sign are provided by Theorem 13.5(2) there.
For \(k>2\) use the functional equation and Theorem 13.5(1)
at \(k-1\ge(k+1)/2\), as in the noncentral calculation.
Thus the generic line comparison is valid on both signs,
with no undetermined scalar. This is before completion at a
finite character. The factors of the marked isogeny, including
\(m^{k-2}\) for conductor \(m>1\), have been retained in the
actual map in both realizations.

The inverse action shows that the change of ring is exactly
\(\mathcal T_\theta\). In particular the Euler argument of
\eqref{eq:support} on the target has the additional multiplier
\(\theta(q)\) inside the polynomial of \(f\). The transported
representation identifies the two relative complexes over the
full ring, and the input determinants are transported by the
same lattice isomorphism. On each sign this matches the
negative lattices and the halves of the actual inputs,
so the generic sections agree under this single comparison.
Thus changes to common integral bases are by a unit of the
full ring. Use Proposition~\ref{prop:line} to change lattices
and support. Interchanging the two coordinates only negates
their difference, proving \eqref{eq:twopair}.
Apply Proposition~\ref{prop:congruence} to the modular
lattice of \(g\). The principal automorphism preserves
\((\varpi)\)-adic content after extension, giving the bound.
The two final assertions follow from
Propositions~\ref{prop:line} and~\ref{prop:extreme}. In the
latter assertion all indices compare in the same representation
up to a character twist, which preserves the collection of
stable lattices and the sum of their two sign lattices.
\end{proof}

\subsection{One interpolation with prescribed jets at all central twists}
\label{sec:allnodes}

Let \(k=2c\) and fix \(l=0\) or \(1\). Use the component
\(\omega^{a+l}\) with \(a=c-1\). Use \eqref{eq:nodes} with
\[
     \chi|_\Delta=\omega^{j-c+l},\qquad
     \sigma_f=(-1)^{a+l}
\]
and the period \(\Omega_f^{\sigma_f}\) of a primitive projected
input of this sign. Denote the resulting data by \(A^{[l]}_{j,\chi}\).
The proof of \eqref{eq:F} gives \(F^{[l]}\) with these values.
Indeed \(x^{j-1}\chi^{-1}|_\Delta=\omega^{a+l}\), and the sign
in \cite[Proposition 2.4]{Fan} and the reciprocity test is
\(\sigma_f\). There are nonzero central tests on each sign by
\cite[Theorem 13.5(2)]{Ka}. Thus the period rescaling, the
bound and zero fibre sums in \cite[Proposition 11.1]{Fan} apply
with the same exponents. Write \(\mathcal R_N^{[l]}\) for
\eqref{eq:dytest} using these data.

For each finite \(\theta\) on \(\Z_2^\times\) of sign
\((-1)^l\), use the following point, local parameter and
conductor given respectively by
\[
 x_\theta=\theta(\gamma)^{-1}-1,\quad
 Z_\theta=\theta(\gamma)(1+X)-1,\quad
 q_\theta=2^{n_\theta}.
\]
Here \(q_\theta\) is the actual conductor, including \(1\) and
\(4\). Let \(g_\theta=f\otimes\theta\) be primitive. On this
form take the central data of Section~\ref{sec:central},
writing \(T_\theta,\alpha_\theta,\Omega_{g_\theta}^{(-1)^a}\)
for the central lattice, differential coordinate and period,
and \(h_\theta,C_\theta\) for its prescription in variable
\(Z_\theta\). We may transport the lattice by the correspondence
above. Use a chosen section on each plane, for instance its
polar section. At \(\theta=1\) use the original data.
Define a nonzero scalar
\begin{equation}\label{eq:nodefactor}
 \beta_\theta=\frac{q_\theta^c}{\tau(\theta)}
       \left[\frac{\Omega_{g_\theta}^{(-1)^a}}
                       {\Omega_f^{\sigma_f}}\right]_2 .
\end{equation}
The period ratio is algebraic even when the central value
is zero. To see this, take an auxiliary finite character
\(\lambda\) trivial on \(\Delta\) with
\(L(g_\theta,\lambda,c)\ne0\). The same complete finite value
is \(L(f,\theta\lambda,c)\). Divide the two nonzero algebraic
normalized ratios given by the central reciprocity tests.
In particular the factor in \eqref{eq:nodefactor} is defined
without cancelling two zero values. We have
\[
       A^{[l]}_{c,\theta}=\beta_\theta C_\theta(0).
\]
The product \(\beta_\theta C_\theta\) is unchanged by rescaling
the Betti and de Rham generators of \(g_\theta\), since the
period and the prescription scale inversely. Neither the
conductor factor nor the period ratio is discarded.

Let \(\Theta_l^0\) be the set of such characters with
\(A^{[l]}_{c,\theta}=0\). It is finite by
\cite[Theorem 13.5(2)]{Ka}. Exactly these characters have
\(h_\theta>0\), by \eqref{eq:centre} and \eqref{eq:C}.
Put \(H_l=\sum_{\theta\in\Theta_l^0}h_\theta\).
In particular the finitely many nontrivial prescriptions and
their coefficients can be handled over a single finite extension.
The evaluation of any identity at another character can be
made after further finite extension.

\begin{theorem}\label{th:allnodes}
There is a unique analytic \(G_l\) over a finite extension with
the critical values \(A^{[l]}_{j,\chi}\), the growth in
Theorem~\ref{th:fourier}, and the two conditions
\begin{gather}
 G_l(X)\equiv\beta_\theta C_\theta(Z_\theta)
     \pmod {Z_\theta^{h_\theta+1}}\quad\text{at every }x_\theta,
                   \label{eq:alljets}\\
 \lim_{N\to\infty}\max_{H_l\le b<2^N}
              |\mathcal R_N^{[l]}(b;G_l)|_2=0 .\label{eq:alltail}
\end{gather}
Explicitly \(G_l=F^{[l]}+D_c Q_l\), where \(Q_l\) is the polynomial
of degree \(<H_l\) with simultaneous remainders
\begin{equation}\label{eq:allremainders}
 Q_l\equiv
       \frac{\beta_\theta C_\theta(Z_\theta)-F^{[l]}(X)}{D_c(X)}
        \pmod {Z_\theta^{h_\theta}}\qquad(\theta\in\Theta_l^0).
\end{equation}
Use \(Q_l=0\) if \(H_l=0\).

Suppose the height chosen on \(g_\theta\) is perfect.
Let \(r_\theta,\nu_\theta,u_{\theta,\nu_\theta}\) be its Selmer
rank and the order and leading coefficient of its central
coordinate as in Section~\ref{sec:loss}. Put
\[
   \mathcal G_\theta(s)=
       G_l\big(\theta(\gamma)^{-1}\exp(4(s-c))-1\big).
\]
Without assuming \(\mathrm N_0\), the exact formula is
\begin{equation}\label{eq:allspecial}
 \begin{aligned}
 \ord_{s=c}\mathcal G_\theta
        &=h_\theta=r_\theta+\nu_\theta,\\
 \frac{\mathcal G_\theta^{(h_\theta)}(c)}{h_\theta!}\cO
        &=\beta_\theta\,4^{\nu_\theta}u_{\theta,\nu_\theta}
             (c-1)!\,\mathfrak d_\infty(T_\theta)\\[-2pt]
        &\qquad{}\cdot\operatorname{Reg}_{\mathfrak s_\theta}(T_\theta)
                                      \mathfrak A_{\alpha_\theta}(T_\theta).
 \end{aligned}
\end{equation}
With \(\mathrm N_0\) one has \(\nu_\theta=0\) and the coefficient
\(u_{\theta,0}\) may be omitted in the ideal. With the polar
inputs of Theorem~\ref{th:even} this is the polar formula at
every central twist, in every even weight.
\end{theorem}

\begin{proof}
The node set is unchanged since the principal character labels
are unchanged. The zeros of \(D_c\) there are simple and
\(D_c(X)=D_c(Z_\theta)\), by the vanishing of the logarithm
on roots of unity. Thus the quotients in \eqref{eq:allremainders}
are regular at their respective points. The points \(x_\theta\)
are distinct on the fixed component and \(Z_\theta\) is a
nonzero scalar times \(X-x_\theta\).
The Chinese remainder theorem gives the stated polynomial over
the common field, using a total of \(H_l\) coefficients.
The jets of order zero are already prescribed by the values.

The proof of Theorem~\ref{th:fourier} through
\eqref{eq:dyerror} uses only these nodes, the growth and the
bounds on the layer polynomials. It therefore applies on the
present component. The same compatibility and stabilization
argument with cutoff \(H_l\) makes \eqref{eq:alltail}
equivalent to the bounded multiplier being a polynomial of
degree \(<H_l\). In particular the tail estimate for \(G_l\)
is \(B_l2^{s_2(a)-N}\) once \(2^N>H_l\), with \(B_l\) the
bound on this component. This proves uniqueness, and the
prescribed critical values prove nonvanishing.

In the coordinate \(Z_\theta\) the jet \eqref{eq:alljets}
agrees with that of the minimal function of \(g_\theta\)
times \(\beta_\theta\). In fact the whole formal germ divided
by \(\beta_\theta a!\) is the value of an admissible row on
the local class of \(g_\theta\), by \eqref{eq:rows}. This
statement is about the germ, not an equality of the two
interpolations at other nodes. With perfect height, the
argument of Corollary~\ref{cor:which} gives
\(h_\theta=r_\theta+\nu_\theta\) and nonzero prescribed
coefficient in this degree. The variable is now
\(Z_\theta=\exp(4(s-c))-1\). Apply Theorem~\ref{th:loss} on
\(g_\theta\) and multiply the coefficient by
\(\beta_\theta\). This proves \eqref{eq:allspecial}.
\end{proof}

\subsection{Comparison with the original one-point prescription}

On \(l=0\) the original \(F_{\min}\) and \(G_0\) always have
the same central jet through \(h_1\) (subscript \(1\) denotes
the trivial character). Their difference is
\(D_c(Q_0-Q_{\min})\). They agree as functions exactly when
\(Q_{\min}\) satisfies \eqref{eq:allremainders} at the other
exceptional characters, by the degree bounds and uniqueness.
In particular no change occurs if every nontrivial central
twist on that component has nonzero complex value. For a
perfect central height, both functions give the identical first
nonzero Taylor coefficient at the trivial character. The
one-point function of Theorem~\ref{th:fourier} remains the
one used in \eqref{eq:general} and \eqref{eq:high}.

Finally, under perfection at the two characters with trivial
principal part, testing the predicted order \(r_\theta\)
and the ideal in \eqref{eq:allspecial} with the defect factor
removed at just these two characters is equivalent to the
signed main conjecture for \(f\) on both branches.
Indeed \eqref{eq:twopair} and the central Tate substitution
identify the two tested coordinates up to units with the
translates of \(U_{f,b}\) for \(b\equiv a+l\bmod 2\).
Each test forces order zero of its coordinate and a unit
constant, by cancellation of the nonzero scalar
\(\beta_\theta\) and the nonzero arithmetic and height factors.
Conversely both unit conditions imply all the predicted formulas
at twists having perfect height, by the same automorphisms.

\section{One numerical test for all weights of bounded odd level}
\label{sec:bounded}

We conclude with a reduction in which neither the weight nor the
conductor exponent at \(2\) occurs in the numerical input. The
test is an equivalence before using \(\mathrm N_0\). In particular
it specifies how much of a rank-zero comparison suffices at fixed
odd level. One can use just a single quadratic twist over a real
field in the dyadic tower.

\subsection{Keeping the exact bound on the odd conductor}

Fix an odd \(D_0\ge5\). Write \(\mathscr F(D_0)\) for all the
newforms in this paper with odd part of the level dividing \(D_0\),
in all weights, with all embeddings. In Section~\ref{sec:fixed}
the test uses a full odd frame. We now keep just one point of exact
order \(D_0\) at the odd level. On the open curves
\[
 Y_j^\flat=Y(2^j,D_0 2^j)_{\overline{\Q}},\qquad
 M_j^\flat=H^1(Y_j^\flat,\cO)(1)
\]
there is still a full frame at \(2^j\). The description is by
the two markings of \cite[\S2.1]{Ka}, using the Chinese remainder
theorem. At \(j=n+1\) apply the same rational character projector
of Section~\ref{sec:curvemap}, and take its image lattice
\(L_n^\flat\). Let \(\mathscr G^\flat(D_0)\) be the distinct
primitive forms \(g\) whose \(g^*\)-summands occur in the
rational space of \(L_2^\flat\), including the coefficient
embeddings and without counting oldform multiplicities. Thus
the dyadic frame for this set is at \(8\).

\begin{proposition}\label{prop:bounded}
The set \(\mathscr G^\flat(D_0)\) consists of weight-two members
of \(\mathscr F(D_0)\). It is stable under conjugation of
coefficients and under primitive twisting by \(\eta\).
For either fixed \(b=0,1\),
\begin{equation}\label{eq:bounded}
 \{v(f,b'): f\in\mathscr F(D_0),\ b'=0,1\}
   =\{v(g,b):g\in\mathscr G^\flat(D_0)\}.
\end{equation}
Recall \(v(f,b)=\ord_X\overline U_{f,b}\), possibly infinite.
The equality of sets holds also after restriction on both sides
to any fixed system of the residual good Hecke coefficients off
\(2D_0\), in particular for a prescribed pair of residual
characters.
\end{proposition}

\begin{proof}
Here are details for passage from the full odd frame. The trace
\(M_j\to M_j^\flat\) is surjective by the sheaf trace and the
graph argument. It commutes with the \(2\)-frame, the good
corrected operators and the Galois action. It induces a
surjection on the image lattices by applying the rational
projectors to this surjection. Rationally the target is the
summand invariant by the stabilizer of the second marking at
the odd level. This follows also by the trace and pullback
identities on the finite cover. Hence the constituents are
supercuspidal at two by Lemma~\ref{lem:twotrace}, and their
odd conductor divides \(D_0\) by the newform theorem for
\(\Gamma_1\) level. More precisely at each odd \(l\) the
stabilizer is \(K_1(l^{v_l(D_0)})\), up to the convention
for the frame, so the local representation admits a nonzero
vector at this conductor bound. No bound on the new
conductor at \(2\) is needed. The test space is defined over \(\Q\)
on Betti cohomology since the last character has values
\(\pm1\). Good Hecke polynomials and multiplicity one give
the claimed stability under conjugation.

We check the integral points in the transfer. For \(n\ge2\)
the trace modulo \(\varpi\) from \(M_{n+1}^\flat\) to
\(M_{n-1}^\flat\) still factors through \(L_n^\flat/\varpi\).
Indeed the group at the odd marking contains the full
principal subgroup there. The geometric images at the last and
penultimate layers are the same trace-zero matrix spaces over
\(\mathbf F_2\) as in Lemma~\ref{lem:twotrace}, by lifting
special linear matrices with identity at the odd primes.
The marking of order \(D_0\) avoids any stabilizer ambiguity.
The last character is nontrivial on the geometric group. The
torsion of the character coinvariants thus again reduces to
multiples of the cocycle \((\chi-1)/2\) of that proof. Transfer
through the preceding layer kills it by the \(8/e\) equal terms
with \(e=1\) or 2. This proves the factorization with both arrows
surjective.

For \(N\mid D_0 2^{n-1}\) the moment maps to \(W_f\) use
only the \(2\)-frame and the second marking at odd primes.
Trace transitivity and the factorization just proved show that
\(\rho_j\) in \eqref{eq:rho} factors through \(L_n^\flat/\varpi\).
Indeed after the trace to \(Y_{n-1}^\flat\) one decorates with
the \(2\)-frame and traces to the point of order \(N\).
Their images still span \(W_f\). The integral maps
\(Y_{L,H}\) descend to \(L_n^\flat\). To see this, push the
cohomology forward by trace. Rationally the maps act on
isotypic summands with identity on multiplicities, so the push
kills the kernel of trace on inputs. Integrally the target
after localization has no \(\varpi\)-torsion by the same
invariants argument as in Lemma~\ref{lem:descent}. Surjectivity
of trace gives descent without dividing by its degree.
The pushforward commutes with \(E_s\), and \eqref{eq:moment2}
therefore holds on this quotient.

These facts permit the characteristic-polynomial proof of
Theorem~\ref{th:transfer} with the new lattice, localized at the
given residual system. To pass down in \(n\), the coinvariant
formula \eqref{eq:deck} now uses \(M_1^\flat\). Indeed the
pushforward has the same regular \(P_n\)-fibres, and the
composition to level 1 still factors as just proved. The
operator on these coinvariants is independent of \(n\).
It is the quotient of \eqref{eq:downpath} by the fixed trace
\(M_1/\varpi\to M_1^\flat/\varpi\), by commutation of the two
traces. Apply Lemma~\ref{lem:leadingcoinv} with the ranks of
the new spaces and the prescribed sufficiently large auxiliary
depth when needed. The shift \eqref{eq:shift} uses the same
support and residual system. This proves the inclusion into
the right hand set of \eqref{eq:bounded} with both signs allowed.
The reverse inclusion follows from the conductor assertion.

Finally multiply by \(\eta(z)\) on the component of
\(Y_3^\flat\) on which the pairing of the \(8\)-frame has
exponent \(z\) relative to a fixed primitive root. This is
an involution. It commutes with the last projector since the
determinant of \(1+4Z\) is one modulo 4. It preserves parabolic
cohomology and intertwines the corrected good operator of
index \(q\) with \(\eta(q)\) times that operator. Indeed the
ordinary correspondence preserves the pairing component in
the convention of \cite[\S\S4.5,4.9]{Ka}, and the correcting
matrix acts by \(q^{-1}\) on the exponent. The scalar Euler
operator is unchanged. Thus multiplicity one identifies the
new summand as the twist by \(\eta\). The residual system is
unchanged. Lemma~\ref{lem:twotwist} gives
\(v(g\otimes\eta,0)=v(g,1)\), with primitive twist understood.
This removes the second sign in the set and proves the result.
\end{proof}

\subsection{Integral gluing in a family closed under sign change}

There is a stronger integral conclusion for this test family.
We give it also for use with other finite collections. The
common orientation is essential.

\begin{proposition}\label{prop:batchglue}
In any weight let a finite multiset of forms be stable under
primitive twisting by \(\eta\). Take the tensor product of their
normalized lines \(\mathcal L_T\) over a common
\(\mathcal B=\Lambda[\Delta]\), with the product of their
generic sections. This section is integral over \(\mathcal B\).
It is a basis if and only if every individual signed coordinate
is a unit. These assertions apply in particular to
\(\mathscr G^\flat(D_0)\), also within a fixed residual system.

Individually, if a form is fixed by twisting by any odd quadratic
character of \(2\)-power conductor, its section is integral over
\(\mathcal B\). In this case the extra vertical containment on
the full tower holds on every stable lattice.
\end{proposition}

\begin{proof}
For a two-element orbit of twisting by \(\eta\), the proof of
\eqref{eq:twopair} identifies the second pair with the reversed
first pair times a unit of \(\mathcal B\), since the principal
substitution is the identity. The product is thus the diagonal
element with value \(U_0U_1\), up to such a unit. It is integral
by Theorem~\ref{th:div}.

For a fixed point we give the argument for an odd quadratic
\(\theta\) of \(2\)-power conductor. The correspondence
\(\Phi\) in the proof of \eqref{eq:twopair} acts on the
arithmetic plane by an invertible operator \(J\) satisfying
\(gJg^{-1}=\theta(g)J\). By absolute irreducibility \(J^2\)
is scalar. Extend the coefficients and rescale to \(J^2=1\).
Rescaling does not affect the normalized section, since the
same scalar acts on the class and its input. The lines of
\(J\) are exchanged by complex conjugation \(c\), since
\(\theta(c)=-1\). For a nonzero vector \(v\) on the positive
line of \(J\), use \(T=\cO v+\cO cv\). This lattice is stable.
Indeed \(\ker\theta\) acts by units on each line by compactness,
and the other coset is represented by \(c\). In this basis
\(J=\operatorname{diag}(1,-1)\) is the identity modulo \(2\).

The automorphism \(\mathcal T_\theta\) of the full coefficient
ring is also the identity modulo \(2\). The semilinear map on
the relative complex and the input in the proof of
Proposition~\ref{prop:twopair} is induced by \(J\) and this
automorphism. Thus it reduces to the identity on the relative
complex and the input modulo \(2\), and so on their normalized
determinant by base change. In a common basis its semilinear
multiplier is consequently one modulo \(2\mathcal B\).
The same comparison carries the generic section to itself.
Taking one sign gives \(U_0\equiv U_1\bmod 2\Lambda\), since
the principal substitution is trivial modulo \(2\). This
calculation descends by faithful flatness and
Proposition~\ref{prop:line}. The extra vertical containment
follows by Theorem~\ref{th:intersect} when the reduction has a
character filtration and by homothety in the absolutely simple
case. Finally products of integral signs are units exactly when
each factor is a unit. Inverses of congruent units are congruent.
This proves all the statements.
\end{proof}

In particular one can test the simultaneous signed conclusion
of all weights at bounded odd level by generation of an actual
line over the full sign group ring in weight two. This assertion
does not require the individual forms in a two-element orbit
to satisfy the stronger gluing congruence separately.

\subsection{The quadratic twist and a uniform bound}

Take \(A_*\) over \(\Q\) to be the product of the modular
abelian varieties for the distinct complete orbits in
\(\mathscr G^\flat(D_0)\), once per orbit. Let \(g_*=\dim A_*\).
For \(m\ge1\) put
\[
 K_m=\Q(\mu_{2^{m+2}})^+,\qquad K_0=\Q,\qquad
 h_m=[K_{m-1}:\Q]=2^{m-1}.
\]
Let \(B_m/K_{m-1}\) be the quadratic twist of \(A_*\) by
\(K_m/K_{m-1}\), using the scalar involution, and put
\(A_m=\operatorname{Res}_{K_{m-1}/\Q}B_m\).
Use any \(m\) for which \(L(B_m/K_{m-1},1)\ne0\). Such \(m\)
include all sufficiently large ones, as shown below.
Define the integer
\begin{equation}\label{eq:singledef}
 \begin{split}
 d_m=v_2\left(
 \left[\frac{L(A_m,1)}{\Omega_{A_m}}\right]_2
 \frac{\# A_m(\Q)_{\rm tors}\,\# A_m^\vee(\Q)_{\rm tors}}
 {\#\Sha(A_m/\Q)[2^\infty]\prod_{q<\infty} c_q(A_m)}
 \right).
 \end{split}
\end{equation}
All groups and the algebraicity needed here will follow from
the forward comparison. In the empty family take the product
to be the zero abelian variety and \(d_m=0\).

\begin{theorem}\label{th:single}
For every indicated \(m\) one has \(d_m\ge0\). The following
are equivalent without any assumption of a numerical BSD formula,
polar perfection or positive-rank finiteness.
\begin{enumerate}
\item The signed integral main equality \eqref{eq:MC} holds
      on both signs for every \(f\in\mathscr F(D_0)\).
\item The product section for \(\mathscr G^\flat(D_0)\) in
      Proposition~\ref{prop:batchglue} generates its line over
      the full sign group ring.
\item \(d_m=0\), equivalently the two-primary rank-zero
      numerical identity for the single twist \(B_m/K_{m-1}\).
      It suffices to have \(d_m<1\) at one such level.
\end{enumerate}
More generally, if \(d_m<h_m\) at one such level then for
every \(f\in\mathscr F(D_0)\), on both signs,
\begin{equation}\label{eq:unibound}
 v_{(\varpi)}(U_{f,b})=0,\qquad
    \deg_{\rm W}(U_{f,b})\le d_m .
\end{equation}
Here \(\deg_{\rm W}\) is the degree of the distinguished
polynomial in Weierstrass preparation. In this case \(d_n=d_m\)
at every \(n\ge m\) for which the comparison is defined.
\end{theorem}

\begin{proof}
The finite representation induced from the nontrivial character
of \(\operatorname{Gal}(K_m/K_{m-1})\) to
\(\operatorname{Gal}(K_m/\Q)\) is the sum of all characters of
exact order \(2^m\) of the latter cyclic group. Indeed these
are exactly the characters restricting nontrivially. Equivalently
they are the even characters \(\beta\) of dyadic conductor with
\(\beta(\gamma)\) of exact order \(2^m\). Thus
\[
 L(B_m/K_{m-1},s)=L(A_m,s)
     =\prod_{g\in\mathscr G^\flat(D_0)}\ \prod_\beta
                                      L(g\otimes\beta,s).
\]
The twists are primitive, with factor one at \(2\).
This uses induction of the Tate modules and Artin formalism.
The multiplicities in this equality are retained even for
coincident twists. As for \eqref{eq:UF}, the complete multiset
is Galois stable and \(A_m\) is isogenous over \(\Q\) to the
product of the corresponding modular abelian varieties, by the
rational Tate module comparison and Faltings' theorem. The
nonvanishing assertion follows from \cite[Theorem 13.5(2)]{Ka}
applied to the finite set of weight-two forms. In particular
one can use Proposition~\ref{prop:defect} on the actual lattice
of \(A_m\) whenever the indicated value is nonzero.

For the comparison over the real field, Shapiro and the
component argument of \eqref{eq:weil} apply in dimension \(g_*\).
Under Weil restriction both torsion orders are those over
\(K_{m-1}\), since duality of abelian varieties commutes with
the product over embeddings and its descent. Use a basis of
differentials on \(B_m\) generating the N\'eron lattice at the
primes over two. By the trace-dual calculation of
\eqref{eq:fieldperiod} on each vector, the period in
\eqref{eq:singledef} agrees up to a rational \(2\)-unit with
\[
 |D_{K_{m-1}}|^{-g_*/2}
    \prod_{w\mid\infty}\int_{B_m(K_{m-1,w})}|\omega_w| ,
\]
where \(\omega\) is the top wedge of this basis. All embeddings
are real. Finite normalization factors away from two in the
number-field period are rational \(2\)-units. These are exactly
the factors in the rank-zero comparison over \(K_{m-1}\).
The rank is zero, and the two-primary group is finite by
Proposition~\ref{prop:defect}. Full finiteness also follows
here from \cite[Corollary 14.3]{Ka} on the nonvanishing
modular orbits, isogeny and Shapiro.

We compute with a single nonzero series
\[
                P_*(X)=\prod_{g\in\mathscr G^\flat(D_0)}
                                 U_{g,0}(X)\in\Z_2[[X]]
\]
for suitable choices of bases. To justify the rational
coefficient ring, take the orbits of the embeddings under
\(\operatorname{Gal}(\overline{\Q}_2/\Q_2)\). For a representative
use the completed Hecke field of \(g\) itself. The newform
quotient, its image lattice, and the map of
\cite[Theorem 12.5(1)]{Ka} are defined over this coefficient
field with lattice over its integers. Under a coefficient
embedding the quotient and the rational Kato map transport to
those for the conjugate form. This last assertion can be seen
without transforming complex periods. The classes on the
spanning paths in Proposition~\ref{prop:full} are obtained
from the integral \(2\)-adic Chern classes by the corresponding
newform projection, the same rational smoothing and Tate
transport. The conjugate projector is the projector for the
conjugated good eigenvalues. At good primes conjugation of
the form by the star operation uses the inverse nebentype,
hence is compatible with these coefficient embeddings.
Transport also the actual sign generator and the integral
determinant basis. The product on each local orbit is thus
a coefficient norm, and each series is integral by
Theorem~\ref{th:div}. The unit ambiguity does not affect
any of the valuations.

Now \eqref{eq:defect} and Lemma~\ref{lem:twotwist} give
\begin{equation}\label{eq:single}
                 d_m=\sum_{\ord(\zeta)=2^m}
                                  v_2(P_*(\zeta-1)).
\end{equation}
This sum is a valuation of a nonzero norm to \(\Q_2\), so
is a nonnegative integer. A series over \(\Z_2\) is a unit
if and only if its value at even one of these points is a
unit. This follows by reduction at the maximal ideal in the
extension ring. Consequently \(d_m=0\) is equivalent to the
unit condition on sign zero for every factor of \(P_*\).
Proposition~\ref{prop:bounded} and the local unit criterion
give exactly assertion (1), with no loss from oldform
multiplicities. Proposition~\ref{prop:batchglue} gives (2).

For the bound, if \(2\mid P_*\) each of the \(h_m\) valuations
in \eqref{eq:single} is at least one. Otherwise put
\(\lambda_*=\ord_X\overline P_*\). If \(\lambda_*\ge h_m\),
every term of the series at these arguments again has valuation
at least one. Hence \(d_m<h_m\) forces \(\lambda_*<h_m\),
and the term in degree \(\lambda_*\) is the unique term of
least valuation \(\lambda_*/h_m\). This proves
\(d_m=\lambda_*\), with the same result at each higher
admissible level. Reduction of the product in a common
coefficient field now gives
\[
              d_m=\sum_{g\in\mathscr G^\flat(D_0)}v(g,0).
\]
Every summand is finite and nonnegative. By \eqref{eq:bounded}
every \(v(f,b)\) is at most \(d_m\). Its finiteness means that
the series has no vertical divisor, and in that case it is
precisely the Weierstrass degree. This proves
\eqref{eq:unibound}.
\end{proof}

For a fixed residual system the transfer and the two-sign
product criterion work without enlarging the system. In
forming an abelian variety over \(\Q\) one must retain complete
coefficient orbits. One can take just the union of those orbits
meeting the selected test set and its sign change. The same
numerical vanishing is sufficient for the selected system.
Necessity in this restricted numerical version concerns all
the included embeddings, since the rational product also
counts any other systems introduced by conjugation.

There is also a single test on \(A_*\) itself if one uses
the \(2\)-adic function instead of a complex twist. Assume just
the weight-two perfection input on its rational Selmer spaces.
Then the conjunction of order \(\rho_{A_*}\) and the
total-period leading ideal with \(\det B_{A_*}^{\rm Sel}\)
and \(\mathcal A_{A_*}^{\rm red}\) is equivalent to (1).
Indeed \eqref{eq:proddef} forces the order of \(P_*\) at zero
to be zero and its constant term to be a unit, and conversely.
With the independent finiteness input this is precisely
\eqref{eq:bsdA}. The complex twist test in
Theorem~\ref{th:single} requires no such perfection input.
Neither test assumes that the numerical defect vanishes.

\section{Simultaneous integral twists at the odd primes}
\label{sec:abelian}

We can allow arbitrarily many new odd primes in the conclusions
of Section~\ref{sec:bounded}, provided they arise by Dirichlet
twists of \(2\)-power order. We prove a group ring statement
for each real sign. It also gives an individual gluing theorem
for any odd quadratic self-twist, including all CM forms in the
problem.

Let \(m\) be odd and squarefree, with \(m=1\) allowed. Let \(H\)
be a \(2\)-group quotient of \((\Z/m)^\times\). Allow common
factors of \(m\) and the level. Write \(\tau:G\to H\) for the
quotient character at support \(S_m=S\cup\{q:q\mid m\}\).
Put
\[
 e(g)=\tfrac{1-\eta(g)}2\in\{0,1\},\qquad h_\infty=\tau(c),
 \qquad \tau^+(g)=\tau(g)h_\infty^{e(g)},\qquad R_H=\Lambda[H].
\]
Thus \(\tau^+(c)=1\), including when \(-1\) has nontrivial
image in the original quotient. The new finite character may
use conductor four as well. Use the action
\[
 M_{b,H}=T\eta^{-b}\otimes R_H\big(\Psi^{-1}(\tau^+)^{-1}\big)
\]
with group elements on the ring factor. Over \(G_i\) the two
finite quotient actions coincide. On the full group ring the
change from the old coordinates to these sends the old dyadic
element \([-1]\) to \(\delta[h_\infty]\) and fixes \(H,\Gamma\).
The image of conjugation in the group of variables is now
\(\delta\).

Use a common basis over \(R_H[\Delta]\) of the normalized
relative line of Section~\ref{sec:signring}, with the extra
action \((\tau^+)^{-1}\). Denote its two specializations by
\[
 \mathscr D_{b,H}=
    \det_{R_H}^{-1}D(M_{b,H})\otimes
                   (T_b^-\otimes R_H)^{-1}.
\]
We compare generic sections obtained by taking the supported
Kato class on half the actual negative generator and dividing
out that generator. For a character \(\chi\) of \(H\) write
\(\operatorname{sp}_\chi([h])=\chi(h)^{-1}\),
\(\chi(-1)=(-1)^{l_\chi}\), and \(f_\chi=f\otimes\chi\) for
the primitive twist by the odd-conductor character. All sign
subscripts are read modulo two.

\begin{theorem}\label{th:abelian}
The generic sections just specified exist and belong to
\(\mathscr D_{b,H}\) for every stable lattice. Write their
coordinates as \(U_{b,H}\in R_H\). After transport to the
twisted plane and coefficient enlargement, their specializations
satisfy
\begin{equation}\label{eq:tamesp}
      (\operatorname{sp}_\chi U_{b,H})
                       =(U_{f_\chi,b+l_\chi}) .
\end{equation}
The comparison of the two signs is induced by one map of
normalized relative lines, with the corresponding sign change.
For either fixed \(b\), the following are equivalent.
\begin{enumerate}
\item The signed main equality holds for \(f,b\).
\item The section generates \(\mathscr D_{b,H}\).
\item The signed main equality holds for \(f_\chi,b+l_\chi\)
      for one character of \(H\), equivalently for all of them.
\end{enumerate}
Before any numerical input one has
\begin{equation}\label{eq:tameorder}
                v(f_\chi,b+l_\chi)=v(f,b).
\end{equation}
This includes the infinite value. The equivalences use no
semisimplicity of the integral group ring.
\end{theorem}

\subsection{Construction and specialization}

We first justify the auxiliary construction at this generality.
In Proposition~\ref{prop:full} take the smoothed classes at
\(m2^j\) with the indicated support, retaining the full odd
quotient and the original dyadic signs. The construction by
trace from a common divisible level in
\cite[\S\S5.1, 6.3, 8.1, 8.9--8.11]{Ka} imposes no coprimality
between \(m\) and the level. Take the smoothing integers
congruent to one modulo their product, imposing also the old
coprimality conditions. Trace compatibility at fixed support
is \cite[Proposition 8.12]{Ka}. The sign in the period test
of \cite[Theorems 6.6(1) and 9.7]{Ka} is the sign of the
\emph{total} external character before the first Tate twist.
Indeed the external functional in \eqref{eq:pathvalue} runs
over all units modulo \(m2^j\). For the new sign \(b\) the
old dyadic sign at \(\chi\) is \(b+l_\chi\), so that the
total sign exponent is \(b\). Consequently negative
equivariance in Proposition~\ref{prop:full} holds with respect
to \(\delta\) in the new coordinates. Shapiro over \(G_i\)
uses exactly \(\tau|_{G_i}\), and \(c\) acts on that
cohomology by the original conjugation and coefficient action
without an additional translation in \(H\).

The proof on the spanning paths of Proposition~\ref{prop:full}
now applies. The smoothing factors are units over \(A[H][\Delta]\)
since their reductions after both augmentations are unchanged.
After inverting two each character gives a primitive twist
with the factors in \(S_m\) deleted. The Galois representation
is identified by the good Euler polynomials and semisimplicity.
The local type at two is unchanged up to an unramified twist.
This gives generic rank one and the same infinitely many
nonzero tests on each sign. In particular all path relations
hold, including when a twist drops the conductor at a prime
of \(m\). The half evaluations are integral over \(A[H]\) by
Lemma~\ref{lem:descent} on the modular lattice.

For the specialization of the class we give the comparison
including its scalar. Work first before the final \(\kappa-2\)
Tate twists, at test index \(\kappa-1\). Write \(g=f_\chi\).
Use the marked correspondence in the proof of
Lemma~\ref{lem:twotwist}, with the actual conductor \(d\mid m\)
of \(\chi\) in place of the dyadic conductor and with the
symmetric power as in \eqref{eq:offtwist}. If \(d=1\) use
the identity. We need an isomorphism
\[
 J:V_1(f^*)\otimes\chi\longrightarrow V_1(g^*),
                 \qquad {}^\sigma J=\chi(\sigma)J
\]
in the convention of \eqref{eq:Phi}, with the same map in
Betti and de Rham realizations. At a common upper level the
sum of marked pullbacks weighted by \(\chi(u)\) is nonzero
on the holomorphic line, since its first Fourier coefficient
is a nonzero Gauss sum times \(d^{\kappa-2}\). Its expansion
up to this scalar is
\[
        \sum_{(n,d)=1} a_n(g^*)\,q^n.
\]
Indeed the primitive local twists do not change the twisted
coefficient rule away from \(d\). This is a vector in the
oldspace of \(g^*\), also when it is depleted at some primes.
For example each deletion is the local reciprocal Euler
polynomial in the operator \(q^n\mapsto q^{ln}\) at the
deleted prime \(l\), applied to the primitive expansion.
One can increase the common upper level.

In particular one may follow the sum by a rational
correspondence over \(\Q\), with coefficients extended, to
the newvector copy that is nonzero on this vector. To see
this, the degeneracy pullbacks of the newvector span the
oldspace. A nonzero vector in their span pairs nontrivially
with at least one pullback by positivity of the Petersson
product. Its adjoint trace, up to a nonzero scalar, followed
by the newform projector works. These degeneracy maps are
defined over \(\Q\), and the finite character transformation
of the marked sum is therefore preserved. This gives \(J\)
by comparison and absolute irreducibility. In particular we
do not assume that the trace along the original change of
marking is nonzero on a depleted vector.

Let \(F=\Q(\mu_{2^j})\), \(F'=F(\mu_m)\). Applying \(J\)
over \(F'\) and corestricting to \(F\) computes specialization
in the odd variable followed by the representation comparison.
In fact on an induced module the map is the sum of the
translates with the character on the coefficient line. In
the inverse variable action this is evaluation
\([h]\mapsto\chi(h)^{-1}\). For the dual exponential \(t\)
over \(F'\), with all places over \(2\) used, the resulting
test by a dyadic character \(\beta\) is exactly
\begin{equation}\label{eq:tametrace}
 \sum_{a\in{\rm Gal}(F/\Q)}
  \beta(a)a\,\operatorname{Tr}_{F'/F}(J_{\rm dR}t)
       = J_{\rm dR}
           \sum_{u\in{\rm Gal}(F'/\Q)}(\beta\chi)(u)\,u(t).
\end{equation}
This follows by dual exponential compatibility with trace
and the transformation of \(J\). There is no division by the
order of either the full odd group or its quotient.

For \(\beta(-1)=(-1)^{b+l_\chi}\) the signed period on the
right is the transported source period on sign \((-1)^b\)
before the first twist. The two supported \(L\)-values agree
since
\[
 L_{S_{m,0}}(f,\beta\chi,\kappa-1)
             = L_{S_{m,0}}(g,\beta,\kappa-1).
\]
Here \(S_{m,0}\) is the finite part of \(S_m\). The period
comparison uses \(J_B\) on the input as well. By uniqueness
on the generic line, the specialized and target classes
therefore agree. One may clear smoothing denominators before
the tests, as in \eqref{eq:pathvalue}. The final Tate
transport commutes with this comparison because it uses roots
in the dyadic layer. On coefficients
\[
   \eta^{-b}(\chi\circ\tau^+)
              =(\chi\circ\tau)\eta^{-b-l_\chi},
\]
where \(\chi\) on \(H\) and its Dirichlet realization have
been identified. Thus the actual negative input lattices
correspond when the target is given the transported lattice.
Their halves correspond too. The relative complexes over the
full sign ring are identified with the indicated change of
sign, and the same map is used on the input determinant.
This proves \eqref{eq:tamesp} in the generic lines with no
loss of a scalar, before using integrality.

\subsection{Two integrality arguments}

\begin{proof}[Proof of Theorem~\ref{th:abelian}]
First use the modular lattice. The cofactor proof of
Theorem~\ref{th:div} gives \(U_{b,H}\in A[H]\).
Here are the details involving the enlarged group. At its
residual augmentation the action of \(\tau^+\) disappears,
so Lemma~\ref{lem:mu} applies at \(S_m\) for every
character filtration. In the other case use
Proposition~\ref{prop:directions} at \(S_m\) with new primes
disjoint from the enlarged support. On adding their even
quotients the same full construction works with the product
of \(H\) and these quotients. The Euler multipliers on
augmentation of just the new factors contain the old element
\([\tau^+(l)]^{-1}\) in the argument. They are units since
reduction and augmentation remove this element and the
admissibility condition \eqref{eq:adm} was imposed at the
enlarged support. Inflation is again a quasi-isomorphism,
and the derivatives modulo the old maximal ideal are just
the same connecting maps. Thus Lemma~\ref{lem:lift} gives
the integral cofactor multiple over \(A[H]\).

Second, \eqref{eq:tamesp} and Theorem~\ref{th:div} for the
individual twists give integral specializations in the
unlocalized power series rings. Fourier inversion over a
splitting extension puts each group coefficient in
\(|H|^{-1}\cO'[[X]]\), where \(\cO'\) denotes the extended
integers. Intersect with \(A'=\cO'[[X]]_{(\varpi')}\).
Since \(|H|\) is a power of two the intersection is
\(\cO'[[X]]\). Descent gives \(U_{b,H}\in R_H\).
For every stable lattice the normalized relative line is
unchanged under comparison. Indeed the proof of
Proposition~\ref{prop:line} works over \(R_H[\Delta]\).
The cone for a quotient killed by \(\varpi\) has a bounded
free relative model over \(R_H[\Delta]/\varpi\), with the
same Euler rank computed at the residual augmentation.
The factor from its terms cancels the input determinant
factor. The generic section is linear in that input.
This proves the integral assertion for every lattice.

The ring \(R_H\) is local with maximal ideal generated by
\(\varpi,X\) and \(h-1\) for \(h\in H\). Every finite character
specialization is local. All send the same series to the same
series modulo the new uniformizer since all these character
values reduce to one. This gives the equivalences by
\eqref{eq:tamesp} at \(\chi\) and at the trivial character.
It gives the equality of reduced orders, since unit changes
of bases have nonzero constant reductions.
\end{proof}

\subsection{All finite abelian two-primary twists}

The prescription is compatible as the odd conductor grows.
We record the precise line in which this holds. For \(m\)
squarefree let \(H_m\) be the maximal \(2\)-group quotient of
\((\Z/m)^\times\). The inverse limit of the \(R_{H_m}\) is
\[
 R_\infty=\cO[[\Gamma\times\varprojlim_m H_m]] .
\]
In the coordinates using \(\tau^+\) this is the group ring
of the maximal totally real abelian pro-\(2\) extension of
\(\Q\). Indeed by Kronecker--Weber the full abelian pro-\(2\)
group is the product of \(\Delta,\Gamma\) and the \(H_m\)
in the limit, since the deeper unit groups at odd primes are
pro-odd. Quotient by the image of conjugation as above.

\begin{corollary}\label{cor:infinite}
For either fixed sign the lines \(\mathscr D_{b,H_m}\), with
their sections, form by support comparison an inverse system
whose limit is free of rank one over \(R_\infty\). Its section
is a generator if and only if the original signed equality
holds for \(f,b\). In particular \(\mathrm N_0\) implies this
integral assertion on both signs.
\end{corollary}

\begin{proof}
For \(m\mid m'\) first specialize the larger line to the
smaller group by base change with \(S_{m'}\) retained.
At the same support the class specializes by trace compatibility.
All primes of \(S_{m'}\setminus S_m\) are good, odd, and
unramified for the smaller quotient. For such a prime \(l\)
the support triangle for \(D\) has local quotient the
two-term complex of Frobenius minus one on the unramified
coefficient twisted by \(-1\), in degrees one and two.
Its free modules have the same rank and its determinant is
\[
       P_{f,l}\big(l^{-1}\eta(l)^{-b}
                    [\Psi(l)]^{-1}[\tau^+(l)]^{-1}\big)
\]
up to the harmless determinant sign. This element is a
nonzerodivisor since its image is nonzero on every rational
character, by the infinite principal Frobenius. Thus in the
generic identification by inflation the new line is the old
line multiplied by the product of these Euler factors.
This assertion about lattices follows directly by using the
square free presentation, also over \(R_{H_m}\). The section
is multiplied by precisely the same product, by the character
tests or \cite[Proposition 8.12]{Ka}. Divide by the product
as a map between these two lines. This is an integral
isomorphism even when the product is not a unit of the ring.
It gives transitive transition maps, by inflation, specialization
and multiplication of the indicated products. These can be
checked after rational splitting since the lines are free.

There is a cofinal chain of conductors obtained by adjoining
successive odd primes. Each transition on rings is a local
surjection and the corresponding specialized line maps
isomorphically to the older one. Lift a basis along this chain,
using that a lift of a generator is a generator by locality.
This identifies the limit with a free line. An element is a
basis precisely when all its coordinates are units in the
finite quotients, since inverses then form a compatible
system. Apply Theorem~\ref{th:abelian}. The statement concerns
the limit of the determinant lines. It needs no assertion
about the amplitude of a complex with unrestricted ramification.
\end{proof}

Write \(\mathscr F^{\rm tw}(D_0)\) for the enlargement of
\(\mathscr F(D_0)\) by all primitive Dirichlet twists of
\(2\)-power order, with any conductor. Every such twisting
character is \(\theta=\chi\theta_2\), where \(\chi\) factors
through some \(H_m\) and \(\theta_2\) has \(2\)-power conductor.
If \(\theta(-1)=(-1)^l\), then
\begin{equation}\label{eq:twfamily}
             v(f\otimes\theta,b+l)=v(f,b).
\end{equation}
Indeed use \eqref{eq:tameorder}, then \eqref{eq:twopair}
since the principal substitution is the identity after
reduction. All twists preserve the residual semisimplification.
It follows that the set on the left of \eqref{eq:bounded}
is unchanged on replacing \(\mathscr F(D_0)\) by
\(\mathscr F^{\rm tw}(D_0)\), also at a given residual
semisimplification. Thus assertion (1) of
Theorem~\ref{th:single} is equivalent to the same assertion
for this larger family. It is also equivalent to generation
in Corollary~\ref{cor:infinite} on both signs throughout the
original family.

\subsection{Quadratic congruences and individual gluing}

\begin{proposition}\label{prop:quadglue}
For every quadratic Dirichlet character \(\theta\), of any
conductor, one has
\[
                     \mathfrak a_{f\otimes\theta}=\mathfrak a_f
\]
over common coefficients. In suitable common bases on the
respective sign rings,
\begin{equation}\label{eq:quadglue}
      U_{f\otimes\theta,b+l}\equiv U_{f,b}\pmod{2\Lambda},
               \qquad b=0,1,\qquad\theta(-1)=(-1)^l .
\end{equation}
In particular the normalized section of an individual form
fixed by any odd quadratic twist is integral over
\(\mathcal B\). This includes every CM form under consideration.
For an arbitrary odd quadratic \(\theta\), the product section
of any finite multiset stable under \(\theta\) is integral
over \(\mathcal B\). In each case the integral section is a
generator if and only if all its signed factors are units.
\end{proposition}

\begin{proof}
For the odd part \(\chi\) use a single basis over
\(R_H[\Delta]\), with common support. The two specializations
of \(R_H\) at \(\chi\) and at \(1\) coincide modulo \(2\),
since each character value is \(1\) or \(-1\).
The simultaneous comparison of Theorem~\ref{th:abelian}
transports the basis to the twisted full line, changing signs
by \(l_\chi\). For the dyadic part \(\theta_2\) use
Proposition~\ref{prop:twopair}. The principal substitution is
the identity modulo \(2\). Together these prove
\eqref{eq:quadglue} and equality of the ideals by
Proposition~\ref{prop:line}. In other common bases the
congruences hold up to a single unit modulo two on the pair.

For a fixed point under an odd twist one must check this unit.
Compose the two representation comparisons, giving a self-twist
operator \(J\) obeying \(gJg^{-1}=\theta(g)J\). As in
Proposition~\ref{prop:batchglue} scale it to satisfy \(J^2=1\)
and take the stable lattice with basis \(v,cv\) from its two
eigenlines. The lattice can be used already in
Theorem~\ref{th:abelian}. Scaling the comparison has no effect
on the normalized rational sections, by linearity. Transport
the lattice in the intermediate step, making the final lattice
this original one. The two coefficient specializations at the
odd part agree modulo two also as maps to the full sign ring,
after accounting for the sign change. Indeed a sign change
sends \(\delta\) to \(-\delta\). The dyadic substitution also
reduces to the identity on this ring. Finally \(J\) is identity
modulo two in this lattice. By base change of the relative
complex and the input determinant, the two induced full bases
therefore agree modulo \(2\mathcal B\). In particular the
multiplier just discussed reduces to one. This proves the
individual congruence \(U_0\equiv U_1\bmod 2\Lambda\) and the
claim for a fixed point. For a CM form use the quadratic
character of its imaginary quadratic field, which fixes the
primitive form by induction.

In a two-element orbit \eqref{eq:quadglue} interchanges the
two factors modulo \(2\), so the sign products agree modulo
\(2\). Combining the orbits proves the product assertion.
A congruent pair of units has congruent inverses, proving the
last statement.
\end{proof}

For a representation with a character filtration the normalized
maximum of the extra vertical obstruction in
Theorem~\ref{th:intersect} is consequently invariant under every
quadratic twist. Indeed the stable lattices are the same on
tensoring by a unit character and the two real lattices are
only permuted. Thus \(i_{\max}\) is unchanged, and \(\epsilon\)
is unchanged by the ideal identity. For an individual odd
quadratic self-twist the extra full-tower containment holds
on every lattice by that theorem and, in the absolutely simple
case, by homothety.

\subsection{An even defect and a sharper threshold}
\label{sec:halve}

For the test in Theorem~\ref{th:single} take \(m\ge2\).
There is a useful gain of a factor of two, independent of the
coefficient fields and possible inner twists.

\begin{theorem}\label{th:halve}
At every such nonvanishing layer one has \(d_m\in2\Z_{\ge0}\).
The bound
\[
                         d_m\le1
\]
at just one such layer is necessary and sufficient for both
signed equalities throughout \(\mathscr F^{\rm tw}(D_0)\).
If only \(d_m<h_m\), then for every member of this enlarged
family on either sign,
\begin{equation}\label{eq:halfbound}
       v_{(\varpi)}(U_{f,b})=0,\qquad
                       \deg_{\rm W}(U_{f,b})\le d_m/2 .
\end{equation}
These statements need no numerical upper bound as an input
to their proofs. They provide tests for the upper bound.
\end{theorem}

\begin{proof}
Let \(\rho\) be the nontrivial even quadratic character of
conductor \(8\), so \(\rho(5)=-1\). First,
\(\mathscr G^\flat(D_0)\) is stable under primitive twisting
by \(\rho\). In the component multiplication of the proof of
Proposition~\ref{prop:bounded} use \(\rho(z)\) in place of
\(\eta(z)\). On the last frame kernel,
\[
        \rho(\det(1+4Z))=(-1)^{\operatorname{tr}Z}.
\]
Thus the character of the projector changes from \(Q_0\) to
\(Q_0+1\), with \(1\) the identity matrix. These are conjugate
over \(\mathbf F_2\), since both have the irreducible polynomial
\(Z^2+Z+1\). A lifted change of frame carries one projector
to the other, commuting with the good corrected operators.
Their eigenvalues have undergone exactly the twist by \(\rho\).
This proves stability as in Proposition~\ref{prop:bounded}.

There is no fixed point. Indeed a nonzero comparison \(J\)
for an even quadratic self-twist would commute with conjugation
\(c\) on the Betti plane. It preserves the holomorphic line
in the complex realization by its construction from isogenies.
That line has both sign coordinates nonzero, since \(c\)
takes it to the other Hodge type. A diagonal operator preserving
it must be scalar. Comparison of the same algebraic maps gives
a nonzero scalar in the Galois realization too, contradicting
\(gJg^{-1}=\rho(g)J\) for \(g\) with \(\rho(g)=-1\).
Thus the test set is a disjoint union of pairs, with equal
values \(v(g,0)\) by \eqref{eq:twopair}.

Take the rational product \(P_*\in\Z_2[[X]]\) of the proof of
Theorem~\ref{th:single}. Its ideal is invariant under
\(X\mapsto-2-X\), because \(\rho(\gamma)=-1\) and the product
includes the whole test set. This is first an equality of
ideals over common splitting integers by \eqref{eq:twopair}
and descends by faithful flatness. Write
\(P_*=2^\mu u W\) with \(u\) a unit and \(W\) monic distinguished.
Then \(W(X)=(-1)^{\deg W}W(-2-X)\) by uniqueness of preparation.
Its degree is even since an odd degree would give \(W(-1)=0\),
whereas its constant reduction as a function of \(X+1\) at
zero is a unit. Thus \(W(Y-1)\) is an even polynomial in \(Y\).
There exists \(Q\in\Z_2[Z]\) such that
\[
                        W(X)=Q((1+X)^2-1).
\]
Using \eqref{eq:single} and the two-to-one squaring map from
primitive roots of order \(2^m\) to those of order \(2^{m-1}\)
now gives
\[
       d_m=h_m\mu+
           2\,v_2\left(\prod_{\ord(\xi)=2^{m-1}}Q(\xi-1)\right).
\]
The product is a nonzero rational \(2\)-adic integer and \(h_m\)
is even. This proves the parity assertion without selecting an
orbit representative compatible with coefficient conjugation.
Consequently \(d_m\le1\) forces \(d_m=0\), proving the
equivalence. Under \(d_m<h_m\) the last computation of
Theorem~\ref{th:single} gives \(d_m=\sum_g v(g,0)\).
Every term occurs at least twice, with all terms nonnegative.
Apply \eqref{eq:bounded} and \eqref{eq:twfamily} to obtain
\eqref{eq:halfbound}.
\end{proof}

In particular one may replace \(\mathrm N_0\) in the proofs
of both the main equality and the leading formula at an
individual \(f\) by this single inequality for any \(D_0\)
with \(f\in\mathscr F^{\rm tw}(D_0)\). The same replacement
works simultaneously for the entire family. It has no bearing
on perfection of the height, which is a separate input to the
exact order formula.

\section{Leading terms over abelian extensions of two-power degree}
\label{sec:fieldall}

The odd variables give a way to detect both signed main
equalities for an elliptic curve using the leading formula
over \emph{any} nonreal abelian extension of \(2\)-power
degree. There is also a lower bound on the discrepancy at
every finite level, with a contribution from each cyclic
subfield of a failing sign.

Take an elliptic curve \(E/\Q\) of the given supercuspidal
type. Let \(F/\Q\) be finite abelian of \(2\)-power degree,
with no conductor restriction. Use the definitions of
Section~\ref{sec:cyclo} for \(A_F,L_F,h_F,\rho_F\) and
\(\mathcal A_F^{\rm red}\), now with \(\Theta\) the full
character group of this extension. The normalization is the
product on the actual Tate lattice of the restriction of
scalars, and the analytic variable is still \(s-1\).
Define
\[
 b(\theta)\in\{0,1\},\qquad
 (-1)^{b(\theta)}=\theta(-1)
\]
using the total parity at infinity. For \(b=0,1\) let
\(n_b(F)\) be the number of intermediate fields \(C\) with
\(C/\Q\) cyclic, totally real for \(b=0\) and nonreal for
\(b=1\). Include \(\Q\) in \(n_0\). Let \(\mathcal E\)
denote the set of signs \(b\) for which \(U_{f_E,b}\)
fails to be a unit.

\begin{theorem}\label{th:fieldall}
Under the three inputs of Corollary~\ref{th:product},
\eqref{eq:field} holds over every \(F\) just specified.
The converse criterion of Theorem~\ref{th:field} holds
with the set of signs \(\{b(\theta):\theta\in\Theta\}\).
This is the singleton \(\{0\}\) for totally real \(F\)
and both signs otherwise.

Assume only perfection of the induced polar height on the
rational Selmer spaces, as supplied by \cite[Theorem 1.1]{Pol}.
Use the actual leading coefficient \(L_F^*(1)\) of
Section~\ref{sec:growth}. Then
\begin{equation}\label{eq:cyclicdef}
  D(F)=v_2\left(\frac{L_F^*(1)}
       {\det B_F^{\rm Sel}\,\mathcal A_F^{\rm red}}\right)
                \ \ge\ \sum_{b\in\mathcal E} n_b(F).
\end{equation}
If the right side vanishes, then \(D(F)=0\) and the order
is \(\rho_F\). In particular for any nonreal \(F\) the
strict inequality
\[
                   D(F)<\min\{n_0(F),n_1(F)\}
\]
is equivalent to the two signed main equalities for \(E\).
Along any increasing chain of these fields of unbounded
degree that contains a nonreal member, boundedness of
\(D(F)\) on a subsequence of unbounded degree has the
same equivalence. For an entirely real such chain it is
equivalent to the equality on sign zero.
\end{theorem}

\begin{proof}
Write each \(\theta=\chi\theta_2\) as in
\eqref{eq:twfamily}. Choose a common odd modulus for the
\(\chi\), with \(H\) its maximal \(2\)-group quotient.
For \(f_E\) use the integral sections of
Theorem~\ref{th:abelian} over \(\Z_2[[X]][H]\).
Use a common support for this comparison. Define
\[
  Z_\theta(X)=\mathcal T_{\theta_2}
          (\operatorname{sp}_\chi U_{b(\theta),H}),
       \qquad Z_F(X)=\prod_{\theta\in\Theta}Z_\theta(X).
\]
Here \(\mathcal T_{\theta_2}\) acts on the principal variable.
The intermediate sign for \(f_E\otimes\chi\) is the parity
of \(\theta_2\), so the final sign is zero.
By \eqref{eq:tamesp} and \eqref{eq:twopair} the individual
ideals are those of the primitive twists on sign zero. Their
unit condition is exactly \(b(\theta)\notin\mathcal E\).
This last equivalence needs the group ring assertion, since
an odd-conductor twist cannot just be inserted in the
principal variable.

We check the arithmetic interpretation. In
\(H^1(A_F)=H^1(E)\otimes H^0(\operatorname{Spec}F)\)
the rational permutation factor splits over the character
field with multiplicity one for each \(\theta\).
The two marked comparisons of Section~\ref{sec:abelian}
and \eqref{eq:Phi} identify these summands with the
twisted newform planes, in Betti, de Rham and Galois
realizations. Equivalently, make the comparisons over
a common cyclotomic field. On tensoring by the character
lines their transformation formulas make them invariant.
Each line of the given permutation factor already descends
from the common field to \(F\), since the corresponding
character is trivial on \(G_F\). This gives the same
rational decomposition used in Section~\ref{sec:cyclo}.
One can also descend the Tate module comparison and use
Faltings' theorem as there. Every twist remains supercuspidal
at \(2\). The proofs of \eqref{eq:cyclonode}, \eqref{eq:weil}
and \eqref{eq:fieldperiod} apply with this decomposition.
The local arguments in those proofs use arbitrary finite
extensions, including at odd ramified places.

Theorem~\ref{th:proddef} therefore gives \eqref{eq:fieldloss}
with \(Z_F\) in place of \(U_F\). In particular, without
perfection or finiteness, order \(r_F\) forces zero radical,
zero order of \(Z_F\), and finiteness of the \(2\)-primary
Tate--Shafarevich group. Under those conditions the leading
ideal with the reduced arithmetic quotient is equivalent to
\(Z_F(0)\) a unit. The converse follows from the same formula.
A finite abelian character group separates the identity
from nontrivial conjugation, proving the sign assertion and
the direct implication with the three stated inputs.

For the lower bound write \(\nu_\theta=\ord_X Z_\theta\)
and \(u_\theta=[X^{\nu_\theta}]Z_\theta\). With a perfect
height the actual discrepancy is
\begin{equation}\label{eq:cyclicloss}
 D(F)=\sum_{\theta\in\Theta}
                  \big(2\nu_\theta+v_2(u_\theta)\big).
\end{equation}
Indeed \(4^{\sum\nu_\theta}\) is the change of variable
left in \eqref{eq:fieldloss}. If \(\theta\) has order \(d\),
all coefficients of \(Z_\theta\) lie in
\(\Z_2[\mu_d]\). Both factors of \(\theta\) have order dividing
\(d\) by the product decomposition of the character group.
The assertion follows by the specialization and integral
substitution defining \(Z_\theta\), including when \(d=1,2\).
For \(b(\theta)\in\mathcal E\) the summand in
\eqref{eq:cyclicloss} is at least \(1/\varphi(d)\).
Indeed a positive order contributes at least two. Otherwise
the constant term is a nonunit in the indicated extension,
whose ramification index is \(\varphi(d)\).
For every other character the summand is zero. There are
exactly \(\varphi(d)\) characters with any given kernel
of cyclic quotient order \(d\), and they have the same
parity. This proves \eqref{eq:cyclicdef} including the
trivial field. If all represented signs are units, each
order and summand is zero.

Finally the character groups in an increasing chain form an
increasing union. If their orders are unbounded, there are
infinitely many even characters, since the even subgroup
has index at most two. Once an odd character occurs, it
gives infinitely many odd ones as well by multiplication.
Any one kernel of finite cyclic quotient gives only finitely
many characters. Thus for each represented parity the
corresponding \(n_b(F)\) tends to infinity. Apply
\eqref{eq:cyclicdef} to finish the proof.
\end{proof}

In particular the general lower bound for an extension of
exponent two that is nonreal is \([F:\Q]/2\) as soon as
one sign fails. This follows because all nontrivial characters
have order two and each parity has \([F:\Q]/2\) characters.
It does not require control of Selmer groups in a tower.

\subsection{A rank-zero comparison per degree}

There is a related criterion using complex values alone for
the full family in Theorem~\ref{th:halve}. It tolerates a
total upper bound growing with the auxiliary degree. Recall
the weight-two test variety \(A_*\) of Section~\ref{sec:bounded}.
Put
\[
                L_*=\sum_{g\in\mathscr G^\flat(D_0)} v(g,0)
                        \quad\text{in } \Z_{\ge0}\cup\{+\infty\}.
\]
This sum is zero exactly for the simultaneous main equalities
throughout \(\mathscr F^{\rm tw}(D_0)\). When finite it is
even by the fixed-point-free involution in
Theorem~\ref{th:halve}.

Let \(F/\Q\) now be abelian of \(2\)-power degree \(n_F\)
and \emph{odd} conductor. Put
\[
      e_F^{\rm ch}=\varphi(\exp\operatorname{Gal}(F/\Q)),
      \qquad H_{F,m}=h_m/e_F^{\rm ch},\quad h_m=2^{m-1},
      \qquad m\ge2 ,
\]
using the exponent of the finite group, equal to one for
the trivial group. Let \(B_{F,m}\) be the twist of \(A_*\)
over \(F K_{m-1}\) by the quadratic extension \(F K_m/F K_{m-1}\),
with the real cyclotomic fields \(K_m\) of
Section~\ref{sec:bounded}. Let \(A_{F,m}\) be its restriction
of scalars to \(\Q\). For \(L(A_{F,m},1)\ne0\) put
\(d_{F,m}\) equal to \eqref{eq:singledef} with \(A_{F,m}\)
in place of \(A_m\), using the total period and the actual
lattice. Every fixed \(F\) admits all sufficiently large \(m\).

\begin{theorem}\label{th:average}
Before assuming \(\mathrm N_0\) or a height or finiteness
input, at every such nonvanishing layer one has
\begin{equation}\label{eq:avg}
       \frac{d_{F,m}}{n_F}\ \ge\ \min\{H_{F,m},L_*\},
       \qquad
       \frac{d_{F,m}}{n_F}=L_* \quad\text{if } L_*<H_{F,m}.
\end{equation}
In particular, at any one such layer with \(H_{F,m}\ge2\)
the strict upper bound
\begin{equation}\label{eq:avgtest}
                       d_{F,m}<2n_F
\end{equation}
is equivalent to the signed equalities throughout
\(\mathscr F^{\rm tw}(D_0)\). More generally, if
\(d_{F,m}<n_F H_{F,m}\), the bound in \eqref{eq:halfbound}
holds with \(d_{F,m}/(2n_F)\) on the right.
Along any sequence of nonvanishing layers with
\(H_{F,m}\to\infty\), allowing \(F\) to vary,
\[
                   \lim\frac{d_{F,m}}{n_F}=L_* .
\]
For finite \(L_*\) the sequence is eventually constant.
\end{theorem}

\begin{proof}
The fields \(F\) and \(K_m\) are disjoint by their coprime
cyclotomic conductors. The character calculation of
Theorem~\ref{th:single} now gives
\[
  L(A_{F,m},s)=
    \prod_{g\in\mathscr G^\flat(D_0)}
      \ \prod_{\theta\in\widehat{\operatorname{Gal}(F/\Q)}}
      \ \prod_{\beta} L(g\otimes\theta\beta,s),
\]
where \(\beta\) runs over the even dyadic characters with
principal part of exact order \(2^m\). Indeed induction from
the direct product subgroup trivial on \(F\) and fixing
\(K_{m-1}\) gives all these characters once. Each form in
the product is the primitive twist. The sum of the associated
planes is the rational Tate representation after coefficient
extension. As in Theorem~\ref{th:single}, Galois stability
with multiplicities and Faltings' theorem identify the required
rational isogeny class. For any fixed \(F\) apply
\cite[Theorem 13.5(2)]{Ka} to the finite set of forms
\(g\otimes\theta\). This proves the nonvanishing assertion.
Proposition~\ref{prop:defect} supplies the required finiteness
and the valuation comparison on the actual lattice.

Use \(H=\operatorname{Gal}(F/\Q)\) with its odd modulus.
For \(b=0,1\) we can take integral series
\[
        P_{b,H}(X)=
          \prod_{g\in\mathscr G^\flat(D_0)} U_{g,b,H}(X)
                       \ \in\ \Z_2[[X]][H].
\]
In fact make the same conjugate choices of lattices and
bases as in the proof of Theorem~\ref{th:single}, now
with \(H\) retained. The smoothed classes use the same
Chern class before projection. Its trace, the support,
coefficient variables, real action \(\tau^+\), normalized
determinant and half evaluation commute with conjugation of
the completed coefficient field. Thus over a splitting
field the product has fixed coefficients, integral by
Theorem~\ref{th:abelian}. For \(\theta\) in the displayed
character group set
\[
               P_\theta=\operatorname{sp}_\theta P_{b(\theta),H}.
\]
It has coefficients in \(\Z_2[\mu_{\exp H}]\). In particular
its coefficient ring has ramification index at most
\(e_F^{\rm ch}\), regardless of the multiplicities or Hecke
fields in the product. By \eqref{eq:tamesp} it generates the
product ideal for the twists \(g\otimes\theta\) on sign zero.
Its reduced order is exactly \(L_*\) by \eqref{eq:tameorder}
and stability of the test set under \(\eta\). The last
stability is needed when \(b(\theta)=1\).

Use Lemma~\ref{lem:twotwist} on the even dyadic characters
in the comparison of Proposition~\ref{prop:defect}. It gives
\begin{equation}\label{eq:avgsum}
          d_{F,m}=\sum_{\theta}\sum_{\ord(\zeta)=2^m}
                                 v_2(P_\theta(\zeta-1)).
\end{equation}
For each series all coefficients in degrees below \(L_*\)
have valuation at least \(1/e_F^{\rm ch}\), also when
\(L_*=+\infty\). The other terms at the indicated point
have valuation at least \(L_*/h_m\). When \(L_*<H_{F,m}\),
the term in degree \(L_*\) is the unique one of minimum
valuation, equal to \(L_*/h_m\). Summing over the \(h_m\)
points for each of \(n_F\) characters proves \eqref{eq:avg}.

A strict bound below \(H_{F,m}\) per degree therefore forces
\(L_*=d_{F,m}/n_F<\infty\). The paired orders of
Theorem~\ref{th:halve} bound every reduced order in the
enlarged family by \(L_*/2\), proving the asserted estimate.
With \eqref{eq:avgtest} and \(H_{F,m}\ge2\) this forces
\(L_*=0\), and conversely this value makes every comparison
zero. For finite \(L_*\), eventually \(H_{F,m}>L_*\) in
the limit assertion. For infinite \(L_*\), the lower bound
itself tends to infinity. This proves all the claims.
\end{proof}

Thus the lower bound, its equality range and the reduction
to \eqref{eq:avgtest} are independent of a numerical BSD
theorem. A proof of the strict upper bound for the required
families is still needed on this route. Section~\ref{sec:two}
uses a numerical research input, and Section~\ref{sec:volume}
uses two related external comparisons, to obtain the reverse
inequality in the original rank-zero calculation.

\section{A criterion without an exponent restriction}\label{sec:threshold}

One can test at every nonvanishing layer by keeping track of the
individual character orders. Retain \(D_0,F,m,H,d_{F,m}\) of
Theorem~\ref{th:average}. For \(\theta\in\widehat H\) set
\(e_\theta=\varphi(\ord\theta)\), with \(\varphi(1)=1\), and put
\[
  D_\theta=\max\{h_m,e_\theta\},\qquad
  \mathcal B_{F,m}=2\sum_{\theta\in\widehat H}\frac{h_m}{D_\theta}.
\]

\begin{corollary}\label{cor:threshold}
Write \(b_*\) for the number of members
\(g\in\mathscr G^\flat(D_0)\) with \(v(g,0)>0\), including
infinite orders. Without \(\mathrm N_0\) one has
\begin{equation}\label{eq:threshold}
   d_{F,m}\ \ge\
          \sum_{\theta\in\widehat H} h_m
                        \min\{1,b_*/D_\theta\}.
\end{equation}
At any one such layer, \(d_{F,m}<\mathcal B_{F,m}\) is equivalent
to the signed main equalities throughout
\(\mathscr F^{\rm tw}(D_0)\). If \(\exp H\le2^m\), the bound is
\(2n_F\). For cyclic \(H\) of order \(2^a\) with \(a>m\), it is
\(2(2^m+(a-m)2^{m-1})\).
\end{corollary}

\begin{proof}
The number of nonunit factors is \(b_*\) on either sign by
the permutation by \(\eta\) in Proposition~\ref{prop:bounded}.
It is even by the fixed-point-free permutation by \(\rho\)
in Theorem~\ref{th:halve}. If it is zero, \eqref{eq:avgsum}
gives \(d_{F,m}=0\). Suppose it is positive.

Fix \(\theta\), take \(b=b(\theta)\), and consider any of
the \(b_*\) nonunit factors on that sign. Let \(e_g\) be the
ramification index of the completed Hecke field of \(g\)
at the chosen embedding. Its local conjugates all occur as
distinct members counted by \(b_*\), by the coefficient
comparison in Theorem~\ref{th:single}. Their number is the
local degree, so \(e_g\le b_*\).

Take \(U_{g,b,H}\) over the integers of that field, as in
Theorem~\ref{th:average}. It belongs to the maximal ideal by
Theorem~\ref{th:abelian}. This ideal is generated by a
uniformizer, \(X\), and the elements \([u]-1\) for \(u\in H\).
At \(\operatorname{sp}_\theta\) and \(X=\zeta-1\) with
\(\ord\zeta=2^m\), their valuations are \(1/e_g\), \(1/h_m\)
and at least \(1/e_\theta\), respectively. Thus each such
factor contributes at least \(1/\max\{b_*,D_\theta\}\).
Summing first over these factors and then over the \(h_m\)
roots gives \eqref{eq:threshold} by \eqref{eq:avgsum}.

Both \(b_*\) and \(D_\theta\) are at least two in this case,
so the sum is at least \(\mathcal B_{F,m}\). This proves
the equivalence by Theorem~\ref{th:halve}. In the first
exponent range every \(D_\theta=h_m\). In the cyclic case
\(2^m\) characters have order at most \(2^m\), and each
larger order \(2^j\) gives \(2^{j-1}\) characters of index
\(e_\theta=2^{j-1}\). Summing gives the stated number.
\end{proof}

\section*{Use of generative AI}
The work was developed under human guidance, with the text primarily
generated by AI. Some parts have been checked and understood by a
human, but not all.

\renewcommand{\bibliofont}{\small}

\end{document}